\documentclass[11pt]{article}
\usepackage[a4paper,left=21mm,right=21mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb}
\usepackage{needspace}
\usepackage{multicol}
\usepackage{array}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage{colortbl}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=1,pdfpagemode=UseOutlines,hypertexnames=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}\DeclareUnicodeCharacter{2248}{\ensuremath{\approx}}
\DeclareUnicodeCharacter{25A1}{\raisebox{-.08em}{\ensuremath{\square}}\hskip.06em plus .05em\relax}\DeclareUnicodeCharacter{25CB}{\raisebox{-.02em}{\ensuremath{\bigcirc}}}
\DeclareUnicodeCharacter{2070}{\textsuperscript{0}}\DeclareUnicodeCharacter{2074}{\textsuperscript{4}}\DeclareUnicodeCharacter{2075}{\textsuperscript{5}}\DeclareUnicodeCharacter{2076}{\textsuperscript{6}}\DeclareUnicodeCharacter{2078}{\textsuperscript{8}}\DeclareUnicodeCharacter{2080}{\textsubscript{0}}
\DeclareUnicodeCharacter{2153}{\ensuremath{\tfrac13}}\DeclareUnicodeCharacter{2159}{\ensuremath{\tfrac16}}\DeclareUnicodeCharacter{0394}{\ensuremath{\Delta}}\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\usepackage{tikz}
\usepackage{glyphsource}
\GlyphSourceBegin{TC}{0}{LKARRU+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<0585> <300A>
<0586> <300B>
<0587> <300C>
<0588> <300D>
<0A0D> <3479>
<0AF9> <3558>
<0EAE> <38B2>
<12BA> <3C84>
<2527> <4E00>
<2528> <4E01>
<252C> <4E03>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<2545> <4E14>
<254A> <4E16>
<254D> <4E19>
<255B> <4E24>
<255D> <4E26>
<2562> <4E2A>
<2565> <4E2D>
<256D> <4E32>
<2583> <4E43>
<258E> <4E4B>
<2591> <4E4E>
<259D> <4E56>
<259E> <4E57>
<25A0> <4E58>
<25A1> <4E59>
<25A6> <4E5D>
<25A9> <4E5F>
<25D0> <4E7E>
<25DE> <4E86>
<25E1> <4E88>
<25E4> <4E8B>
<25E5> <4E8C>
<25E7> <4E8E>
<25EC> <4E91>
<25EE> <4E92>
<25F0> <4E94>
<2601> <4E9F>
<260F> <4EA6>
<262E> <4EB7>
<2633> <4EBA>
<263A> <4EC1>
<2647> <4ECA>
<264C> <4ECD>
<2668> <4EE3>
<266B> <4EE4>
<266C> <4EE5>
<268D> <4EFB>
<26A6> <4F0D>
<26A9> <4F10>
<26DD> <4F38>
<26E2> <4F3C>
<26EE> <4F46>
<26F9> <4F4D>
<2704> <4F55>
<270A> <4F59>
<270E> <4F5C>
<2731> <4F75>
<2743> <4F7F>
<274F> <4F86>
<2755> <4F8B>
<2771> <4F9D>
<278B> <4FAF>
<27A5> <4FBF>
<27AE> <4FC2>
<27DC> <4FDF>
<27DF> <4FE1>
<27EF> <4FEE>
<27F4> <4FF1>
<280F> <5002>
<281A> <5009>
<2822> <500D>
<282A> <5012>
<2843> <501F>
<2849> <5023>
<2857> <502A>
<2859> <502B>
<2886> <5047>
<28DD> <5076>
<2902> <508D>
<2951> <50B3>
<2974> <50C5>
<29EB> <5104>
<2A5D> <5143>
<2A5E> <5144>
<2A65> <5148>
<2A66> <5149>
<2A69> <514B>
<2A6E> <514D>
<2A92> <5165>
<2A99> <5169>
<2AA0> <516B>
<2AA5> <516D>
<2AAB> <5171>
<2AB1> <5176>
<2AB9> <517C>
endbfchar
100 beginbfchar
<2AC5> <5185>
<2ACE> <518D>
<2AF4> <51A5>
<2AFA> <51AA>
<2B0C> <51B6>
<2B56> <51E1>
<2B78> <51FA>
<2B8D> <5206>
<2B8F> <5207>
<2BA2> <5217>
<2BAA> <521D>
<2BBC> <5229>
<2BBE> <522B>
<2BC5> <5230>
<2BD6> <523B>
<2BE6> <5247>
<2BE8> <5249>
<2BEE> <524D>
<2BFC> <5256>
<2C28> <526F>
<2C78> <529B>
<2C7C> <529F>
<2C7D> <52A0>
<2CB0> <52C5>
<2CCE> <52D8>
<2D0C> <52FE>
<2D0D> <52FF>
<2D0F> <5300>
<2D32> <5316>
<2D34> <5317>
<2D8D> <5341>
<2D8F> <5343>
<2D93> <5347>
<2D96> <534A>
<2DA2> <5352>
<2DA7> <5357>
<2DCE> <5373>
<2DD0> <5374>
<2DD5> <5377>
<2DDF> <537D>
<2E0C> <539F>
<2E13> <53A5>
<2E26> <53AF>
<2E3D> <53BB>
<2E44> <53C0>
<2E4A> <53C3>
<2E4E> <53C5>
<2E52> <53C8>
<2E58> <53CD>
<2E64> <53D6>
<2E66> <53D7>
<2E7A> <53E3>
<2E7B> <53E4>
<2E7C> <53E5>
<2E7D> <53E6>
<2E81> <53EA>
<2E89> <53EF>
<2E8D> <53F2>
<2E8E> <53F3>
<2EA3> <5404>
<2EA7> <5408>
<2EAB> <540C>
<2EAC> <540D>
<2EB1> <5411>
<2EBF> <541B>
<2ED0> <5426>
<2EFA> <543E>
<2F0F> <544A>
<2F39> <5468>
<2F57> <547D>
<2F6A> <548C>
<2FC1> <54C9>
<3029> <5510>
<3080> <5546>
<308C> <554F>
<30A6> <555F>
<30D9> <5584>
<3105> <559C>
<3121> <55AA>
<3129> <55AE>
<317F> <55DC>
<31E7> <5617>
<3342> <56DB>
<3346> <56DE>
<334A> <56E0>
<3373> <56FA>
<3390> <570B>
<339F> <5713>
<33A3> <5716>
<33BC> <5728>
<33C6> <5730>
<33E5> <5747>
<340E> <5764>
<343D> <5782>
<34A0> <57CE>
<34BB> <57DF>
<357F> <5854>
<35CA> <5880>
<35FD> <589E>
<3661> <58D8>
endbfchar
100 beginbfchar
<3686> <58EB>
<3688> <58EC>
<36BF> <590F>
<36CB> <5914>
<36CD> <5915>
<36CF> <5916>
<36D3> <591A>
<36E6> <5927>
<36EA> <5929>
<36EC> <592A>
<36ED> <592B>
<36FD> <5937>
<372F> <5957>
<374B> <5965>
<3781> <597D>
<378D> <5982>
<37C4> <5999>
<3841> <59CB>
<3850> <59D1>
<3977> <5A49>
<3BEC> <5B50>
<3BF5> <5B57>
<3BF7> <5B58>
<3C14> <5B6B>
<3C2B> <5B78>
<3C4D> <5B88>
<3C54> <5B8B>
<3C6F> <5B98>
<3C73> <5B9A>
<3C75> <5B9B>
<3C77> <5B9C>
<3C80> <5BA2>
<3CAB> <5BB6>
<3CB2> <5BB9>
<3CC5> <5BC4>
<3CC9> <5BC6>
<3CFD> <5BDF>
<3D0E> <5BE6>
<3D10> <5BE7>
<3D17> <5BE9>
<3D1B> <5BEB>
<3D2E> <5BF3>
<3D4C> <5C06>
<3D57> <5C0B>
<3D5D> <5C0F>
<3D62> <5C11>
<3D68> <5C16>
<3D6C> <5C1A>
<3D7D> <5C24>
<3D94> <5C31>
<3DB5> <5C45>
<3DD0> <5C55>
<3DE5> <5C62>
<3DEA> <5C64>
<3DFB> <5C6C>
<3E04> <5C71>
<410D> <5DDD>
<411C> <5DE6>
<4127> <5DEE>
<412C> <5DF1>
<412D> <5DF2>
<412F> <5DF4>
<413B> <5DFD>
<4143> <5E03>
<4168> <5E1D>
<417E> <5E2B>
<4190> <5E36>
<4193> <5E38>
<41EE> <5E73>
<41EF> <5E74>
<41F3> <5E76>
<41FE> <5E7C>
<4200> <5E7D>
<4203> <5E7E>
<4222> <5E8F>
<422B> <5E95>
<4234> <5E9A>
<4248> <5EA6>
<4251> <5EAB>
<4268> <5EB6>
<428E> <5EC9>
<42CA> <5EE2>
<42CD> <5EE3>
<42FF> <5EFA>
<4301> <5EFB>
<4324> <5F0F>
<432F> <5F15>
<4353> <5F26>
<4356> <5F27>
<4373> <5F35>
<437C> <5F3A>
<43CD> <5F62>
<43F9> <5F7C>
<4402> <5F80>
<4409> <5F85>
<4413> <5F8C>
<4419> <5F90>
<441A> <5F91>
<4422> <5F97>
<442D> <5F9E>
endbfchar
100 beginbfchar
<4433> <5FA1>
<443E> <5FA9>
<4455> <5FB4>
<445B> <5FB7>
<4467> <5FBD>
<446F> <5FC3>
<4471> <5FC5>
<4489> <5FD7>
<448C> <5FD8>
<44F8> <601D>
<4546> <6052>
<4573> <606D>
<4578> <606F>
<4579> <6070>
<459F> <6089>
<45C3> <609F>
<45CB> <60A3>
<4607> <60C5>
<462D> <60DC>
<4633> <60DF>
<464B> <60F3>
<4671> <6108>
<4680> <610F>
<4734> <616E>
<475B> <617F>
<4762> <6182>
<476F> <618A>
<47A8> <61AB>
<47E4> <61C9>
<4860> <620A>
<4869> <6210>
<486A> <6211>
<486B> <6212>
<4870> <6216>
<488E> <622A>
<48AE> <623E>
<48B4> <6240>
<48B5> <6241>
<48D0> <624B>
<490D> <6275>
<491D> <627F>
<491E> <6280>
<4942> <6298>
<4966> <62B5>
<4981> <62C9>
<4999> <62D8>
<49CB> <62FE>
<49D7> <6307>
<49DD> <6309>
<4A81> <6377>
<4A9F> <6388>
<4ACA> <63A2>
<4AD6> <63A8>
<4B13> <63D0>
<4CA5> <64B0>
<4CD1> <64C7>
<4CF7> <64DA>
<4DB1> <652F>
<4DC0> <6539>
<4DD0> <6545>
<4DF7> <6562>
<4E07> <656C>
<4E1B> <6578>
<4E35> <6587>
<4E58> <659C>
<4E65> <65A4>
<4E72> <65AF>
<4E75> <65B0>
<4E88> <65B9>
<4E8C> <65BC>
<4E97> <65C1>
<4ED7> <65E0>
<4EDD> <65E2>
<4EE3> <65E5>
<4EE4> <65E6>
<4F06> <6600>
<4F20> <660E>
<4F2A> <6613>
<4F2B> <6614>
<4F46> <6625>
<4F50> <662D>
<4F52> <662F>
<4F6C> <6642>
<4FBC> <667A>
<4FD0> <6687>
<5040> <66C9>
<5085> <66F0>
<5089> <66F4>
<5091> <66F8>
<50A1> <6700>
<50A8> <6703>
<50B1> <6708>
<50B3> <6709>
<50C3> <6714>
<50D3> <671B>
<50D7> <671D>
<50F0> <672A>
<50F1> <672B>
<50F3> <672C>
<50F9> <6731>
endbfchar
50 beginbfchar
<5121> <674E>
<514A> <676F>
<514C> <6771>
<517F> <6790>
<518B> <6797>
<5191> <679C>
<5212> <67F3>
<5226> <6801>
<5255> <6821>
<5263> <682A>
<527B> <6839>
<5293> <6848>
<52F1> <6885>
<5317> <689D>
<533A> <68AF>
<549E> <6975>
<554A> <69D0>
<55A3> <6A02>
<55ED> <6A2A>
<5603> <6A39>
<5784> <6B0A>
<5794> <6B12>
<57B1> <6B21>
<57CB> <6B32>
<57E0> <6B3D>
<5808> <6B50>
<582C> <6B62>
<582D> <6B63>
<582F> <6B64>
<5831> <6B65>
<5837> <6B69>
<584A> <6B74>
<5850> <6B78>
<5856> <6B7B>
<5865> <6B86>
<5869> <6B8A>
<58AB> <6BB5>
<58CC> <6BC5>
<58E0> <6BCD>
<58E4> <6BCF>
<58F1> <6BD4>
<5916> <6BEB>
<5976> <6C23>
<F236> <504F>
<F243> <5168>
<F246> <5177>
<F273> <53CA>
<F27B> <5448>
<F64C> <3001>
<F64D> <3002>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{3001}{F64C}{1000}\GC{3002}{F64D}{1000}\GC{300A}{0585}{1000}\GC{300B}{0586}{1000}\GC{300C}{0587}{1000}%
\GC{300D}{0588}{1000}\GC{3479}{0A0D}{1000}\GC{3558}{0AF9}{1000}\GC{38B2}{0EAE}{1000}\GC{3C84}{12BA}{1000}%
\GC{4E00}{2527}{1000}\GC{4E01}{2528}{1000}\GC{4E03}{252C}{1000}\GC{4E09}{2532}{1000}\GC{4E0A}{2533}{1000}%
\GC{4E0B}{2534}{1000}\GC{4E0D}{2536}{1000}\GC{4E14}{2545}{1000}\GC{4E16}{254A}{1000}\GC{4E19}{254D}{1000}%
\GC{4E24}{255B}{1000}\GC{4E26}{255D}{1000}\GC{4E2A}{2562}{1000}\GC{4E2D}{2565}{1000}\GC{4E32}{256D}{1000}%
\GC{4E43}{2583}{1000}\GC{4E4B}{258E}{1000}\GC{4E4E}{2591}{1000}\GC{4E56}{259D}{1000}\GC{4E57}{259E}{1000}%
\GC{4E58}{25A0}{1000}\GC{4E59}{25A1}{1000}\GC{4E5D}{25A6}{1000}\GC{4E5F}{25A9}{1000}\GC{4E7E}{25D0}{1000}%
\GC{4E86}{25DE}{1000}\GC{4E88}{25E1}{1000}\GC{4E8B}{25E4}{1000}\GC{4E8C}{25E5}{1000}\GC{4E8E}{25E7}{1000}%
\GC{4E91}{25EC}{1000}\GC{4E92}{25EE}{1000}\GC{4E94}{25F0}{1000}\GC{4E9F}{2601}{1000}\GC{4EA6}{260F}{1000}%
\GC{4EB7}{262E}{1000}\GC{4EBA}{2633}{1000}\GC{4EC1}{263A}{1000}\GC{4ECA}{2647}{1000}\GC{4ECD}{264C}{1000}%
\GC{4EE3}{2668}{1000}\GC{4EE4}{266B}{1000}\GC{4EE5}{266C}{1000}\GC{4EFB}{268D}{1000}\GC{4F0D}{26A6}{1000}%
\GC{4F10}{26A9}{1000}\GC{4F38}{26DD}{1000}\GC{4F3C}{26E2}{1000}\GC{4F46}{26EE}{1000}\GC{4F4D}{26F9}{1000}%
\GC{4F55}{2704}{1000}\GC{4F59}{270A}{1000}\GC{4F5C}{270E}{1000}\GC{4F75}{2731}{1000}\GC{4F7F}{2743}{1000}%
\GC{4F86}{274F}{1000}\GC{4F8B}{2755}{1000}\GC{4F9D}{2771}{1000}\GC{4FAF}{278B}{1000}\GC{4FBF}{27A5}{1000}%
\GC{4FC2}{27AE}{1000}\GC{4FDF}{27DC}{1000}\GC{4FE1}{27DF}{1000}\GC{4FEE}{27EF}{1000}\GC{4FF1}{27F4}{1000}%
\GC{5002}{280F}{1000}\GC{5009}{281A}{1000}\GC{500D}{2822}{1000}\GC{5012}{282A}{1000}\GC{501F}{2843}{1000}%
\GC{5023}{2849}{1000}\GC{502A}{2857}{1000}\GC{502B}{2859}{1000}\GC{5047}{2886}{1000}\GC{504F}{F236}{1000}%
\GC{5076}{28DD}{1000}\GC{508D}{2902}{1000}\GC{50B3}{2951}{1000}\GC{50C5}{2974}{1000}\GC{5104}{29EB}{1000}%
\GC{5143}{2A5D}{1000}\GC{5144}{2A5E}{1000}\GC{5148}{2A65}{1000}\GC{5149}{2A66}{1000}\GC{514B}{2A69}{1000}%
\GC{514D}{2A6E}{1000}\GC{5165}{2A92}{1000}\GC{5168}{F243}{1000}\GC{5169}{2A99}{1000}\GC{516B}{2AA0}{1000}%
\GC{516D}{2AA5}{1000}\GC{5171}{2AAB}{1000}\GC{5176}{2AB1}{1000}\GC{5177}{F246}{1000}\GC{517C}{2AB9}{1000}%
\GC{5185}{2AC5}{1000}\GC{518D}{2ACE}{1000}\GC{51A5}{2AF4}{1000}\GC{51AA}{2AFA}{1000}\GC{51B6}{2B0C}{1000}%
\GC{51E1}{2B56}{1000}\GC{51FA}{2B78}{1000}\GC{5206}{2B8D}{1000}\GC{5207}{2B8F}{1000}\GC{5217}{2BA2}{1000}%
\GC{521D}{2BAA}{1000}\GC{5229}{2BBC}{1000}\GC{522B}{2BBE}{1000}\GC{5230}{2BC5}{1000}\GC{523B}{2BD6}{1000}%
\GC{5247}{2BE6}{1000}\GC{5249}{2BE8}{1000}\GC{524D}{2BEE}{1000}\GC{5256}{2BFC}{1000}\GC{526F}{2C28}{1000}%
\GC{529B}{2C78}{1000}\GC{529F}{2C7C}{1000}\GC{52A0}{2C7D}{1000}\GC{52C5}{2CB0}{1000}\GC{52D8}{2CCE}{1000}%
\GC{52FE}{2D0C}{1000}\GC{52FF}{2D0D}{1000}\GC{5300}{2D0F}{1000}\GC{5316}{2D32}{1000}\GC{5317}{2D34}{1000}%
\GC{5341}{2D8D}{1000}\GC{5343}{2D8F}{1000}\GC{5347}{2D93}{1000}\GC{534A}{2D96}{1000}\GC{5352}{2DA2}{1000}%
\GC{5357}{2DA7}{1000}\GC{5373}{2DCE}{1000}\GC{5374}{2DD0}{1000}\GC{5377}{2DD5}{1000}\GC{537D}{2DDF}{1000}%
\GC{539F}{2E0C}{1000}\GC{53A5}{2E13}{1000}\GC{53AF}{2E26}{1000}\GC{53BB}{2E3D}{1000}\GC{53C0}{2E44}{1000}%
\GC{53C3}{2E4A}{1000}\GC{53C5}{2E4E}{1000}\GC{53C8}{2E52}{1000}\GC{53CA}{F273}{1000}\GC{53CD}{2E58}{1000}%
\GC{53D6}{2E64}{1000}\GC{53D7}{2E66}{1000}\GC{53E3}{2E7A}{1000}\GC{53E4}{2E7B}{1000}\GC{53E5}{2E7C}{1000}%
\GC{53E6}{2E7D}{1000}\GC{53EA}{2E81}{1000}\GC{53EF}{2E89}{1000}\GC{53F2}{2E8D}{1000}\GC{53F3}{2E8E}{1000}%
\GC{5404}{2EA3}{1000}\GC{5408}{2EA7}{1000}\GC{540C}{2EAB}{1000}\GC{540D}{2EAC}{1000}\GC{5411}{2EB1}{1000}%
\GC{541B}{2EBF}{1000}\GC{5426}{2ED0}{1000}\GC{543E}{2EFA}{1000}\GC{5448}{F27B}{1000}\GC{544A}{2F0F}{1000}%
\GC{5468}{2F39}{1000}\GC{547D}{2F57}{1000}\GC{548C}{2F6A}{1000}\GC{54C9}{2FC1}{1000}\GC{5510}{3029}{1000}%
\GC{5546}{3080}{1000}\GC{554F}{308C}{1000}\GC{555F}{30A6}{1000}\GC{5584}{30D9}{1000}\GC{559C}{3105}{1000}%
\GC{55AA}{3121}{1000}\GC{55AE}{3129}{1000}\GC{55DC}{317F}{1000}\GC{5617}{31E7}{1000}\GC{56DB}{3342}{1000}%
\GC{56DE}{3346}{1000}\GC{56E0}{334A}{1000}\GC{56FA}{3373}{1000}\GC{570B}{3390}{1000}\GC{5713}{339F}{1000}%
\GC{5716}{33A3}{1000}\GC{5728}{33BC}{1000}\GC{5730}{33C6}{1000}\GC{5747}{33E5}{1000}\GC{5764}{340E}{1000}%
\GC{5782}{343D}{1000}\GC{57CE}{34A0}{1000}\GC{57DF}{34BB}{1000}\GC{5854}{357F}{1000}\GC{5880}{35CA}{1000}%
\GC{589E}{35FD}{1000}\GC{58D8}{3661}{1000}\GC{58EB}{3686}{1000}\GC{58EC}{3688}{1000}\GC{590F}{36BF}{1000}%
\GC{5914}{36CB}{1000}\GC{5915}{36CD}{1000}\GC{5916}{36CF}{1000}\GC{591A}{36D3}{1000}\GC{5927}{36E6}{1000}%
\GC{5929}{36EA}{1000}\GC{592A}{36EC}{1000}\GC{592B}{36ED}{1000}\GC{5937}{36FD}{1000}\GC{5957}{372F}{1000}%
\GC{5965}{374B}{1000}\GC{597D}{3781}{1000}\GC{5982}{378D}{1000}\GC{5999}{37C4}{1000}\GC{59CB}{3841}{1000}%
\GC{59D1}{3850}{1000}\GC{5A49}{3977}{1000}\GC{5B50}{3BEC}{1000}\GC{5B57}{3BF5}{1000}\GC{5B58}{3BF7}{1000}%
\GC{5B6B}{3C14}{1000}\GC{5B78}{3C2B}{1000}\GC{5B88}{3C4D}{1000}\GC{5B8B}{3C54}{1000}\GC{5B98}{3C6F}{1000}%
\GC{5B9A}{3C73}{1000}\GC{5B9B}{3C75}{1000}\GC{5B9C}{3C77}{1000}\GC{5BA2}{3C80}{1000}\GC{5BB6}{3CAB}{1000}%
\GC{5BB9}{3CB2}{1000}\GC{5BC4}{3CC5}{1000}\GC{5BC6}{3CC9}{1000}\GC{5BDF}{3CFD}{1000}\GC{5BE6}{3D0E}{1000}%
\GC{5BE7}{3D10}{1000}\GC{5BE9}{3D17}{1000}\GC{5BEB}{3D1B}{1000}\GC{5BF3}{3D2E}{1000}\GC{5C06}{3D4C}{1000}%
\GC{5C0B}{3D57}{1000}\GC{5C0F}{3D5D}{1000}\GC{5C11}{3D62}{1000}\GC{5C16}{3D68}{1000}\GC{5C1A}{3D6C}{1000}%
\GC{5C24}{3D7D}{1000}\GC{5C31}{3D94}{1000}\GC{5C45}{3DB5}{1000}\GC{5C55}{3DD0}{1000}\GC{5C62}{3DE5}{1000}%
\GC{5C64}{3DEA}{1000}\GC{5C6C}{3DFB}{1000}\GC{5C71}{3E04}{1000}\GC{5DDD}{410D}{1000}\GC{5DE6}{411C}{1000}%
\GC{5DEE}{4127}{1000}\GC{5DF1}{412C}{1000}\GC{5DF2}{412D}{1000}\GC{5DF4}{412F}{1000}\GC{5DFD}{413B}{1000}%
\GC{5E03}{4143}{1000}\GC{5E1D}{4168}{1000}\GC{5E2B}{417E}{1000}\GC{5E36}{4190}{1000}\GC{5E38}{4193}{1000}%
\GC{5E73}{41EE}{1000}\GC{5E74}{41EF}{1000}\GC{5E76}{41F3}{1000}\GC{5E7C}{41FE}{1000}\GC{5E7D}{4200}{1000}%
\GC{5E7E}{4203}{1000}\GC{5E8F}{4222}{1000}\GC{5E95}{422B}{1000}\GC{5E9A}{4234}{1000}\GC{5EA6}{4248}{1000}%
\GC{5EAB}{4251}{1000}\GC{5EB6}{4268}{1000}\GC{5EC9}{428E}{1000}\GC{5EE2}{42CA}{1000}\GC{5EE3}{42CD}{1000}%
\GC{5EFA}{42FF}{1000}\GC{5EFB}{4301}{1000}\GC{5F0F}{4324}{1000}\GC{5F15}{432F}{1000}\GC{5F26}{4353}{1000}%
\GC{5F27}{4356}{1000}\GC{5F35}{4373}{1000}\GC{5F3A}{437C}{1000}\GC{5F62}{43CD}{1000}\GC{5F7C}{43F9}{1000}%
\GC{5F80}{4402}{1000}\GC{5F85}{4409}{1000}\GC{5F8C}{4413}{1000}\GC{5F90}{4419}{1000}\GC{5F91}{441A}{1000}%
\GC{5F97}{4422}{1000}\GC{5F9E}{442D}{1000}\GC{5FA1}{4433}{1000}\GC{5FA9}{443E}{1000}\GC{5FB4}{4455}{1000}%
\GC{5FB7}{445B}{1000}\GC{5FBD}{4467}{1000}\GC{5FC3}{446F}{1000}\GC{5FC5}{4471}{1000}\GC{5FD7}{4489}{1000}%
\GC{5FD8}{448C}{1000}\GC{601D}{44F8}{1000}\GC{6052}{4546}{1000}\GC{606D}{4573}{1000}\GC{606F}{4578}{1000}%
\GC{6070}{4579}{1000}\GC{6089}{459F}{1000}\GC{609F}{45C3}{1000}\GC{60A3}{45CB}{1000}\GC{60C5}{4607}{1000}%
\GC{60DC}{462D}{1000}\GC{60DF}{4633}{1000}\GC{60F3}{464B}{1000}\GC{6108}{4671}{1000}\GC{610F}{4680}{1000}%
\GC{616E}{4734}{1000}\GC{617F}{475B}{1000}\GC{6182}{4762}{1000}\GC{618A}{476F}{1000}\GC{61AB}{47A8}{1000}%
\GC{61C9}{47E4}{1000}\GC{620A}{4860}{1000}\GC{6210}{4869}{1000}\GC{6211}{486A}{1000}\GC{6212}{486B}{1000}%
\GC{6216}{4870}{1000}\GC{622A}{488E}{1000}\GC{623E}{48AE}{1000}\GC{6240}{48B4}{1000}\GC{6241}{48B5}{1000}%
\GC{624B}{48D0}{1000}\GC{6275}{490D}{1000}\GC{627F}{491D}{1000}\GC{6280}{491E}{1000}\GC{6298}{4942}{1000}%
\GC{62B5}{4966}{1000}\GC{62C9}{4981}{1000}\GC{62D8}{4999}{1000}\GC{62FE}{49CB}{1000}\GC{6307}{49D7}{1000}%
\GC{6309}{49DD}{1000}\GC{6377}{4A81}{1000}\GC{6388}{4A9F}{1000}\GC{63A2}{4ACA}{1000}\GC{63A8}{4AD6}{1000}%
\GC{63D0}{4B13}{1000}\GC{64B0}{4CA5}{1000}\GC{64C7}{4CD1}{1000}\GC{64DA}{4CF7}{1000}\GC{652F}{4DB1}{1000}%
\GC{6539}{4DC0}{1000}\GC{6545}{4DD0}{1000}\GC{6562}{4DF7}{1000}\GC{656C}{4E07}{1000}\GC{6578}{4E1B}{1000}%
\GC{6587}{4E35}{1000}\GC{659C}{4E58}{1000}\GC{65A4}{4E65}{1000}\GC{65AF}{4E72}{1000}\GC{65B0}{4E75}{1000}%
\GC{65B9}{4E88}{1000}\GC{65BC}{4E8C}{1000}\GC{65C1}{4E97}{1000}\GC{65E0}{4ED7}{1000}\GC{65E2}{4EDD}{1000}%
\GC{65E5}{4EE3}{1000}\GC{65E6}{4EE4}{1000}\GC{6600}{4F06}{1000}\GC{660E}{4F20}{1000}\GC{6613}{4F2A}{1000}%
\GC{6614}{4F2B}{1000}\GC{6625}{4F46}{1000}\GC{662D}{4F50}{1000}\GC{662F}{4F52}{1000}\GC{6642}{4F6C}{1000}%
\GC{667A}{4FBC}{1000}\GC{6687}{4FD0}{1000}\GC{66C9}{5040}{1000}\GC{66F0}{5085}{1000}\GC{66F4}{5089}{1000}%
\GC{66F8}{5091}{1000}\GC{6700}{50A1}{1000}\GC{6703}{50A8}{1000}\GC{6708}{50B1}{1000}\GC{6709}{50B3}{1000}%
\GC{6714}{50C3}{1000}\GC{671B}{50D3}{1000}\GC{671D}{50D7}{1000}\GC{672A}{50F0}{1000}\GC{672B}{50F1}{1000}%
\GC{672C}{50F3}{1000}\GC{6731}{50F9}{1000}\GC{674E}{5121}{1000}\GC{676F}{514A}{1000}\GC{6771}{514C}{1000}%
\GC{6790}{517F}{1000}\GC{6797}{518B}{1000}\GC{679C}{5191}{1000}\GC{67F3}{5212}{1000}\GC{6801}{5226}{1000}%
\GC{6821}{5255}{1000}\GC{682A}{5263}{1000}\GC{6839}{527B}{1000}\GC{6848}{5293}{1000}\GC{6885}{52F1}{1000}%
\GC{689D}{5317}{1000}\GC{68AF}{533A}{1000}\GC{6975}{549E}{1000}\GC{69D0}{554A}{1000}\GC{6A02}{55A3}{1000}%
\GC{6A2A}{55ED}{1000}\GC{6A39}{5603}{1000}\GC{6B0A}{5784}{1000}\GC{6B12}{5794}{1000}\GC{6B21}{57B1}{1000}%
\GC{6B32}{57CB}{1000}\GC{6B3D}{57E0}{1000}\GC{6B50}{5808}{1000}\GC{6B62}{582C}{1000}\GC{6B63}{582D}{1000}%
\GC{6B64}{582F}{1000}\GC{6B65}{5831}{1000}\GC{6B69}{5837}{1000}\GC{6B74}{584A}{1000}\GC{6B78}{5850}{1000}%
\GC{6B7B}{5856}{1000}\GC{6B86}{5865}{1000}\GC{6B8A}{5869}{1000}\GC{6BB5}{58AB}{1000}\GC{6BC5}{58CC}{1000}%
\GC{6BCD}{58E0}{1000}\GC{6BCF}{58E4}{1000}\GC{6BD4}{58F1}{1000}\GC{6BEB}{5916}{1000}\GC{6C23}{5976}{1000}%
\GlyphSourceBegin{TC}{1}{KQIQPA+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<598F> <6C34>
<5992> <6C37>
<5993> <6C38>
<599E> <6C42>
<59B1> <6C4E>
<59C8> <6C5D>
<59F3> <6C7A>
<5A5B> <6CC1>
<5A65> <6CC9>
<5A77> <6CD5>
<5A81> <6CDB>
<5A97> <6CE8>
<5AA3> <6CEF>
<5AC6> <6D0B>
<5ADD> <6D1E>
<5B0A> <6D3D>
<5B12> <6D41>
<5B5A> <6D77>
<5B6F> <6D88>
<5C24> <6DF1>
<5C2C> <6DF5>
<5C31> <6DF7>
<5C35> <6DFA>
<5C5F> <6E19>
<5C61> <6E1B>
<5C80> <6E2C>
<5CBD> <6E4F>
<5E17> <6F14>
<5E42> <6F2B>
<6125> <70BA>
<61B3> <7109>
<61E5> <7121>
<620F> <7136>
<627B> <7169>
<62BE> <718A>
<6316> <71B1>
<6365> <71D4>
<63CD> <7206>
<643E> <723E>
<646B> <7253>
<6496> <7269>
<64AC> <7279>
<64B3> <727D>
<650A> <72B6>
<6517> <72C0>
<65CD> <7336>
<6628> <7368>
<6665> <7387>
<6668> <7389>
<666A> <738B>
<6692> <73A9>
<66C1> <73CD>
<66EE> <73ED>
<6712> <7406>
<67C0> <746A>
<67D4> <7474>
<692C> <751A>
<6933> <751F>
<693F> <7528>
<694E> <7531>
<694F> <7532>
<698A> <755B>
<699D> <7565>
<699F> <7567>
<69A5> <756B>
<69AE> <7570>
<69B6> <7576>
<69CE> <7587>
<69DC> <7591>
<6A37> <75C5>
<6A62> <75DB>
<6BB1> <767B>
<6BB3> <767C>
<6BB4> <767D>
<6BB5> <767E>
<6BC0> <7686>
<6BC1> <7687>
<6C27> <76CA>
<6C4A> <76E1>
<6C62> <76EE>
<6C6C> <76F4>
<6C72> <76F8>
<6C83> <7701>
<6CAB> <771F>
<6DEB> <77E2>
<6DEE> <77E3>
<6DF1> <77E5>
<6E00> <77EE>
<6E0B> <77F3>
<6E3C> <7814>
<6EE6> <788E>
<700F> <793A>
<7044> <7956>
<7054> <795E>
<7063> <7965>
<70F2> <79AE>
<7118> <79C1>
<713C> <79D8>
<7152> <79E6>
<7171> <79FB>
endbfchar
100 beginbfchar
<71D3> <7A31>
<71EF> <7A3F>
<720A> <7A4D>
<7256> <7A76>
<7260> <7A7A>
<726D> <7A7F>
<7273> <7A81>
<72DE> <7AAE>
<7325> <7AC7>
<7331> <7ACB>
<733E> <7AD2>
<7356> <7ADF>
<7358> <7AE0>
<737A> <7AEF>
<73B9> <7B11>
<73EF> <7B2C>
<741E> <7B46>
<7424> <7B49>
<743F> <7B54>
<749F> <7B87>
<74C6> <7B97>
<74DD> <7BA1>
<7515> <7BC0>
<75A3> <7C00>
<75EC> <7C21>
<773E> <7CBE>
<774A> <7CC5>
<77D3> <7D00>
<77DB> <7D04>
<77DF> <7D06>
<781B> <7D20>
<781F> <7D22>
<7835> <7D2F>
<7837> <7D30>
<7898> <7D61>
<78B7> <7D72>
<78F9> <7D93>
<790D> <7D9C>
<79B3> <7DE8>
<79E7> <7E01>
<7A4D> <7E31>
<7A6A> <7E3D>
<7A72> <7E41>
<7AEB> <7E79>
<7B00> <7E82>
<7C47> <7F6E>
<7C6E> <7F83>
<7CAF> <7FA9>
<7D0B> <7FD2>
<7D10> <7FD4>
<7D6C> <7FFB>
<7D7B> <8001>
<7D7E> <8003>
<7D81> <8005>
<7D8C> <800C>
<7DDC> <8033>
<7DE2> <8036>
<7E20> <8056>
<7E32> <805E>
<7EBB> <80A1>
<7F11> <80CC>
<7F7B> <80FD>
<7FAC> <8117>
<7FD9> <812B>
<8172> <81E3>
<817C> <81E8>
<817F> <81EA>
<818F> <81F3>
<8192> <81F4>
<81B5> <8207>
<81B9> <8209>
<81BC> <820A>
<81DB> <821B>
<8200> <822A>
<82AD> <826E>
<82AF> <826F>
<82BA> <8277>
<8371> <82D0>
<8390> <82DF>
<83A1> <82E5>
<83A3> <82E6>
<8439> <832B>
<847D> <8349>
<8542> <83AB>
<85CD> <83EF>
<85FE> <8403>
<864E> <842C>
<867B> <843D>
<86B5> <8457>
<86D0> <8462>
<8750> <8499>
<87D1> <84CB>
<87D3> <84CC>
<88A4> <8521>
<8952> <8569>
<8A74> <85DD>
<8AC3> <85FB>
<8AE7> <860A>
<8B9C> <8655>
<8BA3> <865A>
endbfchar
100 beginbfchar
<8BA5> <865B>
<8BB0> <865F>
<8D95> <878D>
<8F04> <884C>
<8F05> <884D>
<8F0F> <8853>
<9019> <88DC>
<919B> <897F>
<919F> <8981>
<91A8> <8986>
<91B2> <898B>
<91C2> <8996>
<9202> <89BD>
<9209> <89C0>
<921B> <89D2>
<9242> <89E3>
<9280> <8A00>
<9284> <8A02>
<928F> <8A08>
<92AC> <8A16>
<92B1> <8A18>
<92B6> <8A1B>
<92DE> <8A2D>
<935D> <8A69>
<9365> <8A6D>
<9372> <8A73>
<93CA> <8A9E>
<93D7> <8AA4>
<93DD> <8AA6>
<93E6> <8AAA>
<93EB> <8AAC>
<9448> <8AD6>
<9496> <8AF8>
<94B1> <8B02>
<94B4> <8B04>
<94EE> <8B19>
<94F7> <8B1D>
<953A> <8B39>
<9585> <8B58>
<95BA> <8B6F>
<95E2> <8B80>
<95FA> <8B8A>
<977A> <8CA0>
<978D> <8CAB>
<9798> <8CB4>
<97A1> <8CBB>
<97E2> <8CE4>
<980B> <8CFE>
<988B> <8D64>
<991D> <8DB3>
<995E> <8DE1>
<9972> <8DEF>
<9996> <8E08>
<9A2E> <8E5F>
<9AC3> <8EAB>
<9B4F> <8F03>
<9B57> <8F09>
<9B94> <8F2A>
<9BD1> <8F49>
<9C5B> <8FA8>
<9C61> <8FAD>
<9CBD> <8FD1>
<9CC7> <8FD4>
<9CF3> <8FE8>
<9D09> <8FF0>
<9D6F> <9015>
<9D7D> <901A>
<9D90> <9020>
<9DC0> <9032>
<9DD4> <9039>
<9DD5> <903A>
<9DEA> <9042>
<9DF7> <9047>
<9DFE> <904A>
<9E0B> <904E>
<9E15> <9051>
<9E1B> <9053>
<9E2C> <9059>
<9E4D> <9065>
<9E59> <9069>
<9E83> <9078>
<9E8A> <907A>
<9EA9> <9084>
<9EB9> <908A>
<9EC7> <908F>
<9EF8> <90B1>
<9F23> <90CE>
<9F49> <90E8>
<A067> <9178>
<A0F3> <91B2>
<A12E> <91CB>
<A12F> <91CC>
<A130> <91CD>
<A134> <91D0>
<A135> <91D1>
<A18A> <9210>
<A307> <9304>
<A34A> <932B>
<A350> <932F>
<A353> <9332>
endbfchar
72 beginbfchar
<A498> <93E1>
<A565> <9451>
<A5A0> <9470>
<A6BC> <9577>
<A6C8> <9580>
<A6D4> <958B>
<A6E1> <9593>
<A73F> <95CA>
<A754> <95D5>
<A75D> <95DC>
<A7D4> <963F>
<A7E7> <964D>
<A809> <9664>
<A811> <966A>
<A81D> <9670>
<A82F> <9678>
<A836> <967D>
<A845> <9685>
<A847> <9686>
<A884> <96A8>
<A897> <96B1>
<A8A6> <96B8>
<A8C3> <96C6>
<A8E3> <96D6>
<A8EB> <96D9>
<A8F3> <96DC>
<A903> <96E3>
<A929> <96F6>
<AA0D> <9752>
<AA26> <975E>
<AA31> <9761>
<AA33> <9762>
<AA34> <9763>
<AA3C> <9769>
<AB33> <97F3>
<AB3A> <97F6>
<AB53> <9803>
<AB57> <9806>
<AB59> <9808>
<AB5C> <980B>
<AB93> <982D>
<ABC5> <984C>
<ABE2> <985E>
<ABF4> <9867>
<ACFD> <98FE>
<AD1B> <990A>
<AD3F> <9918>
<AE42> <9996>
<AF0D> <9A10>
<AFA6> <9A5F>
<B08B> <9AD9>
<B164> <9B3C>
<B172> <9B42>
<B1B0> <9B5A>
<B1D0> <9B6F>
<B355> <9C57>
<B671> <9E79>
<B678> <9E7D>
<B742> <9EC4>
<B868> <9F4A>
<B86C> <9F4B>
<E65F> <FF01>
<E678> <FF1A>
<E679> <FF1B>
<E67D> <FF1F>
<F1DC> <7FF0>
<F1F8> <8C79>
<F402> <77E9>
<F414> <7A0B>
<F512> <8D77>
<F515> <8DDD>
<F64F> <FF0C>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{6C34}{598F}{1000}\GC{6C37}{5992}{1000}\GC{6C38}{5993}{1000}\GC{6C42}{599E}{1000}\GC{6C4E}{59B1}{1000}%
\GC{6C5D}{59C8}{1000}\GC{6C7A}{59F3}{1000}\GC{6CC1}{5A5B}{1000}\GC{6CC9}{5A65}{1000}\GC{6CD5}{5A77}{1000}%
\GC{6CDB}{5A81}{1000}\GC{6CE8}{5A97}{1000}\GC{6CEF}{5AA3}{1000}\GC{6D0B}{5AC6}{1000}\GC{6D1E}{5ADD}{1000}%
\GC{6D3D}{5B0A}{1000}\GC{6D41}{5B12}{1000}\GC{6D77}{5B5A}{1000}\GC{6D88}{5B6F}{1000}\GC{6DF1}{5C24}{1000}%
\GC{6DF5}{5C2C}{1000}\GC{6DF7}{5C31}{1000}\GC{6DFA}{5C35}{1000}\GC{6E19}{5C5F}{1000}\GC{6E1B}{5C61}{1000}%
\GC{6E2C}{5C80}{1000}\GC{6E4F}{5CBD}{1000}\GC{6F14}{5E17}{1000}\GC{6F2B}{5E42}{1000}\GC{70BA}{6125}{1000}%
\GC{7109}{61B3}{1000}\GC{7121}{61E5}{1000}\GC{7136}{620F}{1000}\GC{7169}{627B}{1000}\GC{718A}{62BE}{1000}%
\GC{71B1}{6316}{1000}\GC{71D4}{6365}{1000}\GC{7206}{63CD}{1000}\GC{723E}{643E}{1000}\GC{7253}{646B}{1000}%
\GC{7269}{6496}{1000}\GC{7279}{64AC}{1000}\GC{727D}{64B3}{1000}\GC{72B6}{650A}{1000}\GC{72C0}{6517}{1000}%
\GC{7336}{65CD}{1000}\GC{7368}{6628}{1000}\GC{7387}{6665}{1000}\GC{7389}{6668}{1000}\GC{738B}{666A}{1000}%
\GC{73A9}{6692}{1000}\GC{73CD}{66C1}{1000}\GC{73ED}{66EE}{1000}\GC{7406}{6712}{1000}\GC{746A}{67C0}{1000}%
\GC{7474}{67D4}{1000}\GC{751A}{692C}{1000}\GC{751F}{6933}{1000}\GC{7528}{693F}{1000}\GC{7531}{694E}{1000}%
\GC{7532}{694F}{1000}\GC{755B}{698A}{1000}\GC{7565}{699D}{1000}\GC{7567}{699F}{1000}\GC{756B}{69A5}{1000}%
\GC{7570}{69AE}{1000}\GC{7576}{69B6}{1000}\GC{7587}{69CE}{1000}\GC{7591}{69DC}{1000}\GC{75C5}{6A37}{1000}%
\GC{75DB}{6A62}{1000}\GC{767B}{6BB1}{1000}\GC{767C}{6BB3}{1000}\GC{767D}{6BB4}{1000}\GC{767E}{6BB5}{1000}%
\GC{7686}{6BC0}{1000}\GC{7687}{6BC1}{1000}\GC{76CA}{6C27}{1000}\GC{76E1}{6C4A}{1000}\GC{76EE}{6C62}{1000}%
\GC{76F4}{6C6C}{1000}\GC{76F8}{6C72}{1000}\GC{7701}{6C83}{1000}\GC{771F}{6CAB}{1000}\GC{77E2}{6DEB}{1000}%
\GC{77E3}{6DEE}{1000}\GC{77E5}{6DF1}{1000}\GC{77E9}{F402}{1000}\GC{77EE}{6E00}{1000}\GC{77F3}{6E0B}{1000}%
\GC{7814}{6E3C}{1000}\GC{788E}{6EE6}{1000}\GC{793A}{700F}{1000}\GC{7956}{7044}{1000}\GC{795E}{7054}{1000}%
\GC{7965}{7063}{1000}\GC{79AE}{70F2}{1000}\GC{79C1}{7118}{1000}\GC{79D8}{713C}{1000}\GC{79E6}{7152}{1000}%
\GC{79FB}{7171}{1000}\GC{7A0B}{F414}{1000}\GC{7A31}{71D3}{1000}\GC{7A3F}{71EF}{1000}\GC{7A4D}{720A}{1000}%
\GC{7A76}{7256}{1000}\GC{7A7A}{7260}{1000}\GC{7A7F}{726D}{1000}\GC{7A81}{7273}{1000}\GC{7AAE}{72DE}{1000}%
\GC{7AC7}{7325}{1000}\GC{7ACB}{7331}{1000}\GC{7AD2}{733E}{1000}\GC{7ADF}{7356}{1000}\GC{7AE0}{7358}{1000}%
\GC{7AEF}{737A}{1000}\GC{7B11}{73B9}{1000}\GC{7B2C}{73EF}{1000}\GC{7B46}{741E}{1000}\GC{7B49}{7424}{1000}%
\GC{7B54}{743F}{1000}\GC{7B87}{749F}{1000}\GC{7B97}{74C6}{1000}\GC{7BA1}{74DD}{1000}\GC{7BC0}{7515}{1000}%
\GC{7C00}{75A3}{1000}\GC{7C21}{75EC}{1000}\GC{7CBE}{773E}{1000}\GC{7CC5}{774A}{1000}\GC{7D00}{77D3}{1000}%
\GC{7D04}{77DB}{1000}\GC{7D06}{77DF}{1000}\GC{7D20}{781B}{1000}\GC{7D22}{781F}{1000}\GC{7D2F}{7835}{1000}%
\GC{7D30}{7837}{1000}\GC{7D61}{7898}{1000}\GC{7D72}{78B7}{1000}\GC{7D93}{78F9}{1000}\GC{7D9C}{790D}{1000}%
\GC{7DE8}{79B3}{1000}\GC{7E01}{79E7}{1000}\GC{7E31}{7A4D}{1000}\GC{7E3D}{7A6A}{1000}\GC{7E41}{7A72}{1000}%
\GC{7E79}{7AEB}{1000}\GC{7E82}{7B00}{1000}\GC{7F6E}{7C47}{1000}\GC{7F83}{7C6E}{1000}\GC{7FA9}{7CAF}{1000}%
\GC{7FD2}{7D0B}{1000}\GC{7FD4}{7D10}{1000}\GC{7FF0}{F1DC}{1000}\GC{7FFB}{7D6C}{1000}\GC{8001}{7D7B}{1000}%
\GC{8003}{7D7E}{1000}\GC{8005}{7D81}{1000}\GC{800C}{7D8C}{1000}\GC{8033}{7DDC}{1000}\GC{8036}{7DE2}{1000}%
\GC{8056}{7E20}{1000}\GC{805E}{7E32}{1000}\GC{80A1}{7EBB}{1000}\GC{80CC}{7F11}{1000}\GC{80FD}{7F7B}{1000}%
\GC{8117}{7FAC}{1000}\GC{812B}{7FD9}{1000}\GC{81E3}{8172}{1000}\GC{81E8}{817C}{1000}\GC{81EA}{817F}{1000}%
\GC{81F3}{818F}{1000}\GC{81F4}{8192}{1000}\GC{8207}{81B5}{1000}\GC{8209}{81B9}{1000}\GC{820A}{81BC}{1000}%
\GC{821B}{81DB}{1000}\GC{822A}{8200}{1000}\GC{826E}{82AD}{1000}\GC{826F}{82AF}{1000}\GC{8277}{82BA}{1000}%
\GC{82D0}{8371}{1000}\GC{82DF}{8390}{1000}\GC{82E5}{83A1}{1000}\GC{82E6}{83A3}{1000}\GC{832B}{8439}{1000}%
\GC{8349}{847D}{1000}\GC{83AB}{8542}{1000}\GC{83EF}{85CD}{1000}\GC{8403}{85FE}{1000}\GC{842C}{864E}{1000}%
\GC{843D}{867B}{1000}\GC{8457}{86B5}{1000}\GC{8462}{86D0}{1000}\GC{8499}{8750}{1000}\GC{84CB}{87D1}{1000}%
\GC{84CC}{87D3}{1000}\GC{8521}{88A4}{1000}\GC{8569}{8952}{1000}\GC{85DD}{8A74}{1000}\GC{85FB}{8AC3}{1000}%
\GC{860A}{8AE7}{1000}\GC{8655}{8B9C}{1000}\GC{865A}{8BA3}{1000}\GC{865B}{8BA5}{1000}\GC{865F}{8BB0}{1000}%
\GC{878D}{8D95}{1000}\GC{884C}{8F04}{1000}\GC{884D}{8F05}{1000}\GC{8853}{8F0F}{1000}\GC{88DC}{9019}{1000}%
\GC{897F}{919B}{1000}\GC{8981}{919F}{1000}\GC{8986}{91A8}{1000}\GC{898B}{91B2}{1000}\GC{8996}{91C2}{1000}%
\GC{89BD}{9202}{1000}\GC{89C0}{9209}{1000}\GC{89D2}{921B}{1000}\GC{89E3}{9242}{1000}\GC{8A00}{9280}{1000}%
\GC{8A02}{9284}{1000}\GC{8A08}{928F}{1000}\GC{8A16}{92AC}{1000}\GC{8A18}{92B1}{1000}\GC{8A1B}{92B6}{1000}%
\GC{8A2D}{92DE}{1000}\GC{8A69}{935D}{1000}\GC{8A6D}{9365}{1000}\GC{8A73}{9372}{1000}\GC{8A9E}{93CA}{1000}%
\GC{8AA4}{93D7}{1000}\GC{8AA6}{93DD}{1000}\GC{8AAA}{93E6}{1000}\GC{8AAC}{93EB}{1000}\GC{8AD6}{9448}{1000}%
\GC{8AF8}{9496}{1000}\GC{8B02}{94B1}{1000}\GC{8B04}{94B4}{1000}\GC{8B19}{94EE}{1000}\GC{8B1D}{94F7}{1000}%
\GC{8B39}{953A}{1000}\GC{8B58}{9585}{1000}\GC{8B6F}{95BA}{1000}\GC{8B80}{95E2}{1000}\GC{8B8A}{95FA}{1000}%
\GC{8C79}{F1F8}{1000}\GC{8CA0}{977A}{1000}\GC{8CAB}{978D}{1000}\GC{8CB4}{9798}{1000}\GC{8CBB}{97A1}{1000}%
\GC{8CE4}{97E2}{1000}\GC{8CFE}{980B}{1000}\GC{8D64}{988B}{1000}\GC{8D77}{F512}{1000}\GC{8DB3}{991D}{1000}%
\GC{8DDD}{F515}{1000}\GC{8DE1}{995E}{1000}\GC{8DEF}{9972}{1000}\GC{8E08}{9996}{1000}\GC{8E5F}{9A2E}{1000}%
\GC{8EAB}{9AC3}{1000}\GC{8F03}{9B4F}{1000}\GC{8F09}{9B57}{1000}\GC{8F2A}{9B94}{1000}\GC{8F49}{9BD1}{1000}%
\GC{8FA8}{9C5B}{1000}\GC{8FAD}{9C61}{1000}\GC{8FD1}{9CBD}{1000}\GC{8FD4}{9CC7}{1000}\GC{8FE8}{9CF3}{1000}%
\GC{8FF0}{9D09}{1000}\GC{9015}{9D6F}{1000}\GC{901A}{9D7D}{1000}\GC{9020}{9D90}{1000}\GC{9032}{9DC0}{1000}%
\GC{9039}{9DD4}{1000}\GC{903A}{9DD5}{1000}\GC{9042}{9DEA}{1000}\GC{9047}{9DF7}{1000}\GC{904A}{9DFE}{1000}%
\GC{904E}{9E0B}{1000}\GC{9051}{9E15}{1000}\GC{9053}{9E1B}{1000}\GC{9059}{9E2C}{1000}\GC{9065}{9E4D}{1000}%
\GC{9069}{9E59}{1000}\GC{9078}{9E83}{1000}\GC{907A}{9E8A}{1000}\GC{9084}{9EA9}{1000}\GC{908A}{9EB9}{1000}%
\GC{908F}{9EC7}{1000}\GC{90B1}{9EF8}{1000}\GC{90CE}{9F23}{1000}\GC{90E8}{9F49}{1000}\GC{9178}{A067}{1000}%
\GC{91B2}{A0F3}{1000}\GC{91CB}{A12E}{1000}\GC{91CC}{A12F}{1000}\GC{91CD}{A130}{1000}\GC{91D0}{A134}{1000}%
\GC{91D1}{A135}{1000}\GC{9210}{A18A}{1000}\GC{9304}{A307}{1000}\GC{932B}{A34A}{1000}\GC{932F}{A350}{1000}%
\GC{9332}{A353}{1000}\GC{93E1}{A498}{1000}\GC{9451}{A565}{1000}\GC{9470}{A5A0}{1000}\GC{9577}{A6BC}{1000}%
\GC{9580}{A6C8}{1000}\GC{958B}{A6D4}{1000}\GC{9593}{A6E1}{1000}\GC{95CA}{A73F}{1000}\GC{95D5}{A754}{1000}%
\GC{95DC}{A75D}{1000}\GC{963F}{A7D4}{1000}\GC{964D}{A7E7}{1000}\GC{9664}{A809}{1000}\GC{966A}{A811}{1000}%
\GC{9670}{A81D}{1000}\GC{9678}{A82F}{1000}\GC{967D}{A836}{1000}\GC{9685}{A845}{1000}\GC{9686}{A847}{1000}%
\GC{96A8}{A884}{1000}\GC{96B1}{A897}{1000}\GC{96B8}{A8A6}{1000}\GC{96C6}{A8C3}{1000}\GC{96D6}{A8E3}{1000}%
\GC{96D9}{A8EB}{1000}\GC{96DC}{A8F3}{1000}\GC{96E3}{A903}{1000}\GC{96F6}{A929}{1000}\GC{9752}{AA0D}{1000}%
\GC{975E}{AA26}{1000}\GC{9761}{AA31}{1000}\GC{9762}{AA33}{1000}\GC{9763}{AA34}{1000}\GC{9769}{AA3C}{1000}%
\GC{97F3}{AB33}{1000}\GC{97F6}{AB3A}{1000}\GC{9803}{AB53}{1000}\GC{9806}{AB57}{1000}\GC{9808}{AB59}{1000}%
\GC{980B}{AB5C}{1000}\GC{982D}{AB93}{1000}\GC{984C}{ABC5}{1000}\GC{985E}{ABE2}{1000}\GC{9867}{ABF4}{1000}%
\GC{98FE}{ACFD}{1000}\GC{990A}{AD1B}{1000}\GC{9918}{AD3F}{1000}\GC{9996}{AE42}{1000}\GC{9A10}{AF0D}{1000}%
\GC{9A5F}{AFA6}{1000}\GC{9AD9}{B08B}{1000}\GC{9B3C}{B164}{1000}\GC{9B42}{B172}{1000}\GC{9B5A}{B1B0}{1000}%
\GC{9B6F}{B1D0}{1000}\GC{9C57}{B355}{1000}\GC{9E79}{B671}{1000}\GC{9E7D}{B678}{1000}\GC{9EC4}{B742}{1000}%
\GC{9F4A}{B868}{1000}\GC{9F4B}{B86C}{1000}\GC{FF01}{E65F}{1000}\GC{FF0C}{F64F}{1000}\GC{FF1A}{E678}{1000}%
\GC{FF1B}{E679}{1000}\GC{FF1F}{E67D}{1000}%
\GlyphSourceBegin{TC}{2}{TXADPE+Jigmo2}{0 -120 1000 880}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
4 beginbfchar
<0001> <D848DCC4>
<0002> <D852DCE5>
<0003> <D85CDC51>
<0004> <D86DDF4A>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{220C4}{0001}{1000}%
\GC{248E5}{0002}{1000}%
\GC{27051}{0003}{1000}%
\GC{2B74A}{0004}{1000}%

\GlyphSourceBegin{TCB}{0}{QCCXQP+NotoSerifCJKsc-Bold}{-1011 -1046 2926 1806}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<0585> <300A>
<0586> <300B>
<2527> <4E00>
<252C> <4E03>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<258E> <4E4B>
<25A0> <4E58>
<25A6> <4E5D>
<25E4> <4E8B>
<25E5> <4E8C>
<25F0> <4E94>
<262E> <4EB7>
<2647> <4ECA>
<26F9> <4F4D>
<2731> <4F75>
<282A> <5012>
<2843> <501F>
<2902> <508D>
<2A5D> <5143>
<2AA0> <516B>
<2AA5> <516D>
<2AAB> <5171>
<2AFA> <51AA>
<2B0C> <51B6>
<2B8D> <5206>
<2BBE> <522B>
<2BEE> <524D>
<2C28> <526F>
<2D0C> <52FE>
<2D8D> <5341>
<2DD5> <5377>
<2E0C> <539F>
<2E44> <53C0>
<2E52> <53C8>
<2E8E> <53F3>
<2EA7> <5408>
<2EAB> <540C>
<2EAC> <540D>
<2F6A> <548C>
<308C> <554F>
<3342> <56DB>
<339F> <5713>
<36E6> <5927>
<36EA> <5929>
<36EC> <592A>
<378D> <5982>
<3BEC> <5B50>
<3C73> <5B9A>
<3CB2> <5BB9>
<3CC5> <5BC4>
<3D0E> <5BE6>
<3D5D> <5C0F>
<411C> <5DE6>
<4127> <5DEE>
<4193> <5E38>
<41EE> <5E73>
<4222> <5E8F>
<422B> <5E95>
<4251> <5EAB>
<42CD> <5EE3>
<4324> <5F0F>
<4353> <5F26>
<4413> <5F8C>
<4422> <5F97>
<442D> <5F9E>
<4870> <6216>
<4CA5> <64B0>
<4E1B> <6578>
<4E58> <659C>
<4E88> <65B9>
<4E97> <65C1>
<4F20> <660E>
<5085> <66F0>
<5091> <66F8>
<5121> <674E>
<527B> <6839>
<533A> <68AF>
<549E> <6975>
<57B1> <6B21>
<57E0> <6B3D>
<582D> <6B63>
<5831> <6B65>
<58E0> <6BCD>
<5A77> <6CD5>
<5A81> <6CDB>
<5ADD> <6D1E>
<5B5A> <6D77>
<5B6F> <6D88>
<5C2C> <6DF5>
<5C31> <6DF7>
<5C80> <6E2C>
<6665> <7387>
<6BC1> <7687>
<6C27> <76CA>
<6C6C> <76F4>
<6C72> <76F8>
<6E00> <77EE>
endbfchar
31 beginbfchar
<720A> <7A4D>
<7331> <7ACB>
<774A> <7CC5>
<77DB> <7D04>
<7A6A> <7E3D>
<7C47> <7F6E>
<7D6C> <7FFB>
<7EBB> <80A1>
<817F> <81EA>
<847D> <8349>
<87D3> <84CC>
<8BA3> <865A>
<8BB0> <865F>
<921B> <89D2>
<92B1> <8A18>
<9496> <8AF8>
<9585> <8B58>
<9B4F> <8F03>
<9D7D> <901A>
<9EB9> <908A>
<9F49> <90E8>
<A498> <93E1>
<A6BC> <9577>
<A809> <9664>
<A845> <9685>
<A8EB> <96D9>
<A8F3> <96DC>
<B08B> <9AD9>
<B742> <9EC4>
<B868> <9F4A>
<F243> <5168>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{300A}{0585}{1000}\GC{300B}{0586}{1000}\GC{4E00}{2527}{1000}\GC{4E03}{252C}{1000}\GC{4E09}{2532}{1000}%
\GC{4E0A}{2533}{1000}\GC{4E0B}{2534}{1000}\GC{4E0D}{2536}{1000}\GC{4E4B}{258E}{1000}\GC{4E58}{25A0}{1000}%
\GC{4E5D}{25A6}{1000}\GC{4E8B}{25E4}{1000}\GC{4E8C}{25E5}{1000}\GC{4E94}{25F0}{1000}\GC{4EB7}{262E}{1000}%
\GC{4ECA}{2647}{1000}\GC{4F4D}{26F9}{1000}\GC{4F75}{2731}{1000}\GC{5012}{282A}{1000}\GC{501F}{2843}{1000}%
\GC{508D}{2902}{1000}\GC{5143}{2A5D}{1000}\GC{5168}{F243}{1000}\GC{516B}{2AA0}{1000}\GC{516D}{2AA5}{1000}%
\GC{5171}{2AAB}{1000}\GC{51AA}{2AFA}{1000}\GC{51B6}{2B0C}{1000}\GC{5206}{2B8D}{1000}\GC{522B}{2BBE}{1000}%
\GC{524D}{2BEE}{1000}\GC{526F}{2C28}{1000}\GC{52FE}{2D0C}{1000}\GC{5341}{2D8D}{1000}\GC{5377}{2DD5}{1000}%
\GC{539F}{2E0C}{1000}\GC{53C0}{2E44}{1000}\GC{53C8}{2E52}{1000}\GC{53F3}{2E8E}{1000}\GC{5408}{2EA7}{1000}%
\GC{540C}{2EAB}{1000}\GC{540D}{2EAC}{1000}\GC{548C}{2F6A}{1000}\GC{554F}{308C}{1000}\GC{56DB}{3342}{1000}%
\GC{5713}{339F}{1000}\GC{5927}{36E6}{1000}\GC{5929}{36EA}{1000}\GC{592A}{36EC}{1000}\GC{5982}{378D}{1000}%
\GC{5B50}{3BEC}{1000}\GC{5B9A}{3C73}{1000}\GC{5BB9}{3CB2}{1000}\GC{5BC4}{3CC5}{1000}\GC{5BE6}{3D0E}{1000}%
\GC{5C0F}{3D5D}{1000}\GC{5DE6}{411C}{1000}\GC{5DEE}{4127}{1000}\GC{5E38}{4193}{1000}\GC{5E73}{41EE}{1000}%
\GC{5E8F}{4222}{1000}\GC{5E95}{422B}{1000}\GC{5EAB}{4251}{1000}\GC{5EE3}{42CD}{1000}\GC{5F0F}{4324}{1000}%
\GC{5F26}{4353}{1000}\GC{5F8C}{4413}{1000}\GC{5F97}{4422}{1000}\GC{5F9E}{442D}{1000}\GC{6216}{4870}{1000}%
\GC{64B0}{4CA5}{1000}\GC{6578}{4E1B}{1000}\GC{659C}{4E58}{1000}\GC{65B9}{4E88}{1000}\GC{65C1}{4E97}{1000}%
\GC{660E}{4F20}{1000}\GC{66F0}{5085}{1000}\GC{66F8}{5091}{1000}\GC{674E}{5121}{1000}\GC{6839}{527B}{1000}%
\GC{68AF}{533A}{1000}\GC{6975}{549E}{1000}\GC{6B21}{57B1}{1000}\GC{6B3D}{57E0}{1000}\GC{6B63}{582D}{1000}%
\GC{6B65}{5831}{1000}\GC{6BCD}{58E0}{1000}\GC{6CD5}{5A77}{1000}\GC{6CDB}{5A81}{1000}\GC{6D1E}{5ADD}{1000}%
\GC{6D77}{5B5A}{1000}\GC{6D88}{5B6F}{1000}\GC{6DF5}{5C2C}{1000}\GC{6DF7}{5C31}{1000}\GC{6E2C}{5C80}{1000}%
\GC{7387}{6665}{1000}\GC{7687}{6BC1}{1000}\GC{76CA}{6C27}{1000}\GC{76F4}{6C6C}{1000}\GC{76F8}{6C72}{1000}%
\GC{77EE}{6E00}{1000}\GC{7A4D}{720A}{1000}\GC{7ACB}{7331}{1000}\GC{7CC5}{774A}{1000}\GC{7D04}{77DB}{1000}%
\GC{7E3D}{7A6A}{1000}\GC{7F6E}{7C47}{1000}\GC{7FFB}{7D6C}{1000}\GC{80A1}{7EBB}{1000}\GC{81EA}{817F}{1000}%
\GC{8349}{847D}{1000}\GC{84CC}{87D3}{1000}\GC{865A}{8BA3}{1000}\GC{865F}{8BB0}{1000}\GC{89D2}{921B}{1000}%
\GC{8A18}{92B1}{1000}\GC{8AF8}{9496}{1000}\GC{8B58}{9585}{1000}\GC{8F03}{9B4F}{1000}\GC{901A}{9D7D}{1000}%
\GC{908A}{9EB9}{1000}\GC{90E8}{9F49}{1000}\GC{93E1}{A498}{1000}\GC{9577}{A6BC}{1000}\GC{9664}{A809}{1000}%
\GC{9685}{A845}{1000}\GC{96D9}{A8EB}{1000}\GC{96DC}{A8F3}{1000}\GC{9AD9}{B08B}{1000}\GC{9EC4}{B742}{1000}%
\GC{9F4A}{B868}{1000}%

\usepackage{bookmark}
\definecolor{Ink}{HTML}{182D3E}\definecolor{Sea}{HTML}{185966}\definecolor{Ochre}{HTML}{88471F}\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Sea Mirror of Circle Measurements (Ceyuan haijing). Chinese text and English AI translation},pdfsubject={測圓海鏡. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Li Ye (1192–1279)},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newcommand{\BookName}{ceyuan-zh-en-}

\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\BookName#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\raggedright\hyphenpenalty=10000\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\THead}{\noindent{\sffamily\footnotesize\bfseries\color{Ink}PART\hfill PAGE}\par\vskip 6pt\Rule}
\newcommand{\TFill}{\vfil}
\newcommand{\TRow}[3]{\par\TFill\noindent\hbox to\linewidth{\parbox[t]{.2\linewidth}{\raggedright\Go{ch-#1}{\large\strut #2}}\parbox[t]{.68\linewidth}{\raggedright\Go{ch-#1}{\large\strut #3\strut}}\hfill{\sffamily\bfseries\Go{ch-#1}{\PageFor{ch-#1}}}}\par\TFill\Rule}
\newcommand{\ARow}[2]{\par\TFill\noindent\hbox to\linewidth{\hskip .2\linewidth\Go{#1}{#2}\hfil{\sffamily\bfseries\Go{#1}{\PageFor{#1}}}}\par\TFill\Rule}
\newcommand{\PRow}[3]{\par\vskip 2.2pt\noindent\hbox to\linewidth{\hskip.2\linewidth\parbox[t]{.17\linewidth}{\raggedright\Go{pr-#1}{\strut#2}}\parbox[t]{.55\linewidth}{\raggedright\Go{pr-#1}{\strut#3\strut}}\hfill{\sffamily\small\Go{pr-#1}{\PageFor{pr-#1}}}}\par}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\thepage}\par}
\newmarks\PlaceMarks \newmarks\ChapterMarks
\newcommand{\ReadHeader}{\begingroup\normalfont\sffamily\footnotesize\color{Ink}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Sea Mirror}\quad\firstmarks\ChapterMarks\hfil\Go{list}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{measures}{Triangles}\quad\Go{edition}{Edition}}\kern4pt\Rule}\endgroup}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead\def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\Go{cover}{\bfseries Sea Mirror}\quad\textcolor{Ink}{Editorial appendix}\hfil\Go{list}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{measures}{Triangles}\quad\Go{edition}{Edition}}\kern4pt\Rule}}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\ZhSize}{\fontsize{12}{19.5}\selectfont\lineskiplimit=1pt \lineskip=4pt\relax}
\newcommand{\zhsmall}{\fontsize{10.3}{19.5}\selectfont\color{black!75}\NoteGroup}
\newcommand{\EnSize}{\fontsize{10.4}{13.6}\selectfont}
\newcommand{\UnitNo}[2]{\leavevmode\AtKey{u-#1}\llap{\normalfont\sffamily\scriptsize\color{Ochre}#2\hskip 8pt}}
\newcommand{\Chapter}[5]{\clearpage\marks\ChapterMarks{\unexpanded{#5}}{\noindent\Drop{ch-#1}{1}{#4}{\fontsize{21}{27}\selectfont\color{Ink}\textbf{#2}\par}\nobreak\vskip 3pt\noindent{\LARGE\color{Ink}\raggedright #3\par}}\nobreak\vskip 7pt\Rule\nobreak\vskip 9pt\relax}
\newcommand{\UnitMark}[2]{}
\newcommand{\Unit}[4]{\par\addvspace{15pt plus 4pt minus 2pt}\Needspace{5\baselineskip}\noindent\UnitNo{#1}{#2}{\ZhSize\ignorespaces #3\par}\nobreak\vskip 4pt\noindent{\EnSize\ignorespaces #4\par}}
\newcommand{\UnitHead}[4]{\par\addvspace{20pt plus 4pt minus 2pt}\Needspace{8\baselineskip}\noindent\UnitNo{#1}{#2}\ProblemMark\gdef\ProblemMark{}{\color{Ink}\fontsize{13}{19}\selectfont\hyphenpenalty=10000 \textbf{#3}\quad{\large\itshape #4}\par}\nobreak}
\newcommand{\UnitEnd}[4]{\par\nobreak\vskip 16pt plus 4pt minus 4pt\noindent\UnitNo{#1}{#2}\ProblemMark\gdef\ProblemMark{}{\color{Ink}\fontsize{13}{19}\selectfont\hyphenpenalty=10000 \textbf{#3}\quad{\large\itshape #4}\par}\nobreak}

\newcommand{\ProblemMark}{}
\newcommand{\Diagram}[2]{\par\nobreak\vskip 9pt plus 2pt\noindent\hbox to\linewidth{\hfil #1\hfil}\par\nobreak\vskip 5pt{\centering\small\interlinepenalty10000\leavevmode\color{Ink}#2\par}\vskip 4pt plus 2pt}
\newcommand{\Pinyin}[2]{\mbox{\pdfliteral direct{/Span<</ActualText<#1>>>BDC}#2\pdfliteral direct{EMC}}}
\newcommand{\GlossHead}[1]{\par\addvspace{15pt}\Needspace{8\baselineskip}\noindent{\large\color{Ink}#1}\par\nobreak\vskip 5pt\Rule\nobreak\vskip 5pt}
\newcommand{\GlossSep}{\hskip .5em plus .1em}
\newcommand{\TermRow}[7]{\par\Needspace{3\baselineskip}\noindent\hbox to\linewidth{%
 \parbox[t]{.27\linewidth}{\raggedright\strut{\fontsize{12.6}{17.5}\selectfont\color{Ink}\textbf{#2}}\par\vskip 1pt{\small\itshape #3}\strut}\hfil
 \parbox[t]{.42\linewidth}{\raggedright\strut #4\ifx\relax#5\relax\else\par\vskip 1pt{\small\color{black!75}#5}\fi\strut}\hfil
 \parbox[t]{.27\linewidth}{\raggedright\strut{\small #6}\par\vskip 1pt{\footnotesize\color{black!75}#7}\strut}}\par\nobreak\vskip 3pt\Rule\vskip 4pt}
\newcommand{\SlipLine}[4]{\par\vskip1.2pt\noindent\hbox to\linewidth{\parbox[t]{.075\linewidth}{\raggedright\strut #1}\hfil\parbox[t]{.255\linewidth}{\raggedright\strut #2\strut}\hfil\parbox[t]{.235\linewidth}{\raggedright\strut #3\strut}\hfil\parbox[t]{.405\linewidth}{\raggedright\strut #4\strut}}}

\newcount\RodPlace \newdimen\RodU \RodU=.21em
\newcommand{\RodStroke}[4]{\hbox to 0pt{\kern#1\vrule width #3 height\dimexpr#2+#4\relax depth-#2\hss}}
\newcommand{\RodUp}[1]{\hbox to 6\RodU{\hss\ifcase#1\relax\hskip 4\RodU\or\RodA1\or\RodA2\or\RodA3\or\RodA4\or\RodA5\or\RodB1\or\RodB2\or\RodB3\or\RodB4\fi\hss}}
\newcommand{\RodA}[1]{\hbox to\dimexpr#1\RodU-.6\RodU\relax{\RodLoop{#1}{0}{0pt}{5.4\RodU}}}
\newcommand{\RodB}[1]{\hbox to 3.6\RodU{\RodStroke{0pt}{4.95\RodU}{3.6\RodU}{.45\RodU}\kern\dimexpr1.8\RodU-.5\dimexpr#1\RodU-.6\RodU\relax\relax\RodLoop{#1}{0}{0pt}{4.95\RodU}}}
\newcommand{\RodLoop}[4]{\ifnum#2<#1\relax\RodStroke{\dimexpr#2\RodU\relax}{#3}{.42\RodU}{#4}\expandafter\RodLoop\expandafter{\number#1\expandafter}\expandafter{\number\numexpr#2+1\relax}{#3}{#4}\fi}
\newcommand{\RodFlat}[1]{\hbox to 6\RodU{\hss\ifcase#1\relax\hskip 4\RodU\or\RodC1\or\RodC2\or\RodC3\or\RodC4\or\RodC5\or\RodD1\or\RodD2\or\RodD3\or\RodD4\fi\hss}}
\newcommand{\RodC}[1]{\hbox to 5\RodU{\RodPile{#1}{0}}}
\newcommand{\RodD}[1]{\hbox to 5\RodU{\RodStroke{2.29\RodU}{\dimexpr#1\RodU-.58\RodU\relax}{.42\RodU}{\dimexpr5.98\RodU-#1\RodU\relax}\RodPile{#1}{0}}}
\newcommand{\RodPile}[2]{\ifnum#2<#1\relax\RodStroke{0pt}{\dimexpr#2\RodU\relax}{5\RodU}{.42\RodU}\expandafter\RodPile\expandafter{\number#1\expandafter}\expandafter{\number\numexpr#2+1\relax}\fi}
\makeatletter
\newcommand{\Rods}[1]{\mbox{\RodPlace=0\relax\@tfor\Rod@d:=#1\do{\advance\RodPlace1\relax}\@tfor\Rod@d:=#1\do{\advance\RodPlace-1\relax\ifodd\RodPlace\RodFlat{\Rod@d}\else\RodUp{\Rod@d}\fi}}}
\makeatother
\newdimen\TU \TU=1.4pt
\makeatletter
\newcommand{\RodBar}[4]{\rlap{\kern#1\TU\raise#2\TU\hbox{\vrule\@width#3\TU\@height#4\TU}}}
\newcommand{\RodForm}[3]{\setbox0\hbox to#2\TU{\vrule\@width\z@\@height5.4\TU\relax#3\hss}\immediate\pdfxform0 \expandafter\xdef\csname rod@#1\endcsname{\noexpand\pdfrefxform\the\pdflastxform\space}\expandafter\gdef\csname rodw@#1\endcsname{#2}}
\newcommand{\RodDigit}[3]{\RodForm{#1}{#2}{#3}}
\edef\RodScale{\strip@pt\dimexpr.99626\TU\relax}
\RodForm{0}{3.4}{\pdfliteral{q \RodScale\space 0 0 \RodScale\space 0 0 cm .42 w 3.19 2.7 m 3.19 3.523 2.523 4.19 1.7 4.19 c .877 4.19 .21 3.523 .21 2.7 c .21 1.877 .877 1.21 1.7 1.21 c 2.523 1.21 3.19 1.877 3.19 2.7 c S Q}}
\RodDigit{u1}{0.44}{\RodBar{0}{0}{0.44}{5.4}}
\RodDigit{f1}{4.3}{\RodBar{0}{2.48}{4.3}{0.44}}
\RodDigit{u2}{1.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}}
\RodDigit{f2}{4.3}{\RodBar{0}{1.98}{4.3}{0.44}\RodBar{0}{2.98}{4.3}{0.44}}
\RodDigit{u3}{2.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}\RodBar{2}{0}{0.44}{5.4}}
\RodDigit{f3}{4.3}{\RodBar{0}{1.48}{4.3}{0.44}\RodBar{0}{2.48}{4.3}{0.44}\RodBar{0}{3.48}{4.3}{0.44}}
\RodDigit{u4}{3.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}\RodBar{2}{0}{0.44}{5.4}\RodBar{3}{0}{0.44}{5.4}}
\RodDigit{f4}{4.3}{\RodBar{0}{0.98}{4.3}{0.44}\RodBar{0}{1.98}{4.3}{0.44}\RodBar{0}{2.98}{4.3}{0.44}\RodBar{0}{3.98}{4.3}{0.44}}
\RodDigit{u5}{4.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}\RodBar{2}{0}{0.44}{5.4}\RodBar{3}{0}{0.44}{5.4}\RodBar{4}{0}{0.44}{5.4}}
\RodDigit{f5}{4.3}{\RodBar{0}{0.48}{4.3}{0.44}\RodBar{0}{1.48}{4.3}{0.44}\RodBar{0}{2.48}{4.3}{0.44}\RodBar{0}{3.48}{4.3}{0.44}\RodBar{0}{4.48}{4.3}{0.44}}
\RodDigit{u6}{3.4}{\RodBar{0}{4.96}{3.4}{0.44}\RodBar{1.48}{0}{0.44}{4.96}}
\RodDigit{f6}{4.3}{\RodBar{1.93}{0.44}{0.44}{4.96}\RodBar{0}{0}{4.3}{0.44}}
\RodDigit{u7}{3.4}{\RodBar{0}{4.96}{3.4}{0.44}\RodBar{0.98}{0}{0.44}{4.96}\RodBar{1.98}{0}{0.44}{4.96}}
\RodDigit{f7}{4.3}{\RodBar{1.93}{1.44}{0.44}{3.96}\RodBar{0}{0}{4.3}{0.44}\RodBar{0}{1}{4.3}{0.44}}
\RodDigit{u8}{3.64}{\RodBar{0}{4.96}{3.64}{0.44}\RodBar{0.6}{0}{0.44}{4.96}\RodBar{1.6}{0}{0.44}{4.96}\RodBar{2.6}{0}{0.44}{4.96}}
\RodDigit{f8}{4.3}{\RodBar{1.93}{2.44}{0.44}{2.96}\RodBar{0}{0}{4.3}{0.44}\RodBar{0}{1}{4.3}{0.44}\RodBar{0}{2}{4.3}{0.44}}
\RodDigit{u9}{4.64}{\RodBar{0}{4.96}{4.64}{0.44}\RodBar{0.6}{0}{0.44}{4.96}\RodBar{1.6}{0}{0.44}{4.96}\RodBar{2.6}{0}{0.44}{4.96}\RodBar{3.6}{0}{0.44}{4.96}}
\RodDigit{f9}{4.3}{\RodBar{1.93}{3.44}{0.44}{1.96}\RodBar{0}{0}{4.3}{0.44}\RodBar{0}{1}{4.3}{0.44}\RodBar{0}{2}{4.3}{0.44}\RodBar{0}{3}{4.3}{0.44}}
\newif\ifTianNeg \newcount\TianN \newcount\TianI \newcount\TianL \newdimen\TianA \newdimen\TianB
\def\TianCutY#1元#2\TianStop{\def\TianNum{#1}\let\TianSide\@empty\ifx\TianStop#2\TianStop\TianCutT#1太\TianStop\else\def\TianSide{元}\def\TianHex{5143}\fi}
\def\TianCutT#1太#2\TianStop{\ifx\TianStop#2\TianStop\else\def\TianNum{#1}\def\TianSide{太}\def\TianHex{592A}\fi}
\def\TianPoint#1.#2.#3\TianStop{\def\TianWhole{#1}\def\TianPart{#2}}
\newcommand{\TianEach}[2]{\expandafter\@tfor\expandafter\TianD\expandafter:\expandafter=#1\do{#2}}
\newcommand{\TianStroke}[1]{\rlap{\pdfliteral{q \RodScale\space 0 0 \RodScale\space 0 0 cm .5 w 1 J \strip@pt\dimexpr#1pt*5/12-1.2pt\relax\space 4.4 m \strip@pt\dimexpr#1pt+2.2pt\relax\space -.9 l S Q}}}
\newcommand{\TianPut}[1]{\advance\TianI1 \ifnum\TianD=0 \def\TianKey{0}\else\edef\TianKey{#1\TianD}\fi
 \ifTianNeg\ifnum\TianI=\TianL\TianStroke{\csname rodw@\TianKey\endcsname}\fi\fi\csname rod@\TianKey\endcsname\kern1.5\TU}
\def\TianRow#1{\TianNegfalse\@ifnextchar-{\TianNegtrue\TianRowB}{\TianRowB-}#1\TianStop}
\def\TianRowB-#1\TianStop{\TianCutY#1元\TianStop\expandafter\TianPoint\TianNum..\TianStop
 \TianN=0 \TianI=0 \TianL=0 \TianEach\TianWhole{\advance\TianN1 \advance\TianI1 \ifnum\TianD>0 \TianL=\TianI\fi}\TianEach\TianPart{\advance\TianI1 \ifnum\TianD>0 \TianL=\TianI\fi}%
 \setbox0\hbox{\TianI=0 \TianEach\TianWhole{\advance\TianN-1 \ifodd\TianN\TianPut f\else\TianPut u\fi}%
  \ifx\TianPart\@empty\else\raise.3\TU\hbox{\vrule\@width.7\TU\@height.7\TU}\kern1.1\TU \TianN=\ifnum\TianWhole=0 1 \else0 \fi\TianEach\TianPart{\ifodd\TianN\TianPut u\else\TianPut f\fi\advance\TianN1 }\fi\unkern}}
\def\TianRows#1;{\ifx;#1;\else\TianDo{#1}\expandafter\TianRows\fi}
\newcommand{\TianMarkBox}{\ifx\TianSide\@empty\else\kern1.2\TU\raise1.7\TU\hbox{\fontsize{6.4}{7}\selectfont\TianSide}\fi}
\newcommand{\TianMeasure}[1]{\TianRow{#1}\dimen0=.5\wd0 \ifdim\dimen0>\TianA\TianA=\dimen0 \fi\setbox2\hbox{\TianMarkBox}\advance\dimen0\wd2 \ifdim\dimen0>\TianB\TianB=\dimen0 \fi
 \ifx\TianCopy\@empty\else\edef\TianCopy{\TianCopy003B0020}\fi\ifTianNeg\edef\TianCopy{\TianCopy2212}\fi
 \TianEach\TianWhole{\edef\TianCopy{\TianCopy003\TianD}}\ifx\TianPart\@empty\else\edef\TianCopy{\TianCopy002E}\TianEach\TianPart{\edef\TianCopy{\TianCopy003\TianD}}\fi\ifx\TianSide\@empty\else\edef\TianCopy{\TianCopy\TianHex}\fi}
\newcommand{\TianSet}[1]{\TianRow{#1}\hbox to\dimexpr\TianA+\TianB\relax{\kern\dimexpr\TianA-.5\wd0\relax\box0 \TianMarkBox\hss}}
\newcommand{\Tian}[1]{\leavevmode\begingroup\TianA=\z@\TianB=\z@\let\TianCopy\@empty\let\TianDo\TianMeasure\TianRows#1;;%
 \setbox4\vbox{\baselineskip\z@skip\lineskiplimit\maxdimen\lineskip2.4\TU\let\TianDo\TianSet\TianRows#1;;}%
 \hskip.22em plus .08em\relax\pdfliteral direct{/Span<</ActualText<FEFF\TianCopy>>>BDC}\rlap{\pdfliteral direct{3 Tr}.\pdfliteral direct{0 Tr}}\raise1.6pt\hbox{\(\vcenter{\box4}\)}\pdfliteral direct{EMC}\endgroup\hskip.22em plus .08em\relax}
\makeatother
\GlyphFace{TC}
\begin{document}
\Drop{cover}{0}{Sea Mirror of Circle Measurements}
\noindent\Series{BILINGUAL READING EDITION}\hfill{\sffamily\small\color{Sea}1248}\par
\vspace*{15mm}
\noindent{\Large\color{Ink}\raggedright Li Ye (1192--1279)\par}
\vskip 7mm
\noindent{\fontsize{29}{35}\selectfont\color{Ink}\raggedright\hyphenpenalty=10000 Sea Mirror of Circle Measurements\par}
\vskip 6mm
\noindent{\fontsize{27}{34}\selectfont\color{Ink}\textbf{測圓海鏡}\quad{\Large\itshape Ceyuan haijing}\par}
\vskip 8mm\Rule\vskip 7mm
\noindent{\large\raggedright A circle inscribed in a right triangle, its diameter found from many different given lengths by the method of the celestial element, that is, by polynomial equations in one unknown.\par}
\vskip 14mm
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule\vskip 13pt
\noindent\Go{ch-1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont Chinese text and English translation}\kern 5pt\hbox{\large\color{Ink}The whole work, passage by passage}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{ch-1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 12pt\Rule
\vskip 14mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt\large\raggedright\Go{list}{All parts of the work}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt\large\raggedright
\Go{glossary}{Chinese--English Glossary}\par\smallskip
\Go{measures}{Triangles, Circles, and Rods}\par\smallskip
\Go{voice}{How the English Was Made}\par\smallskip
\Go{edition}{Text, Sources, and Credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.93\linewidth}\raggedright\small The Chinese is set in traditional characters with modern punctuation; the old commentaries are in smaller print. The translation gives them in square brackets with their author. The numbers in the margin are those of the edition's data files.\par\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list}{0}{Contents}
\Banner{CONTENTS}{Sea Mirror of Circle Measurements}
\THead
\TRow{1}{測圓海鏡}{Abstract of the Siku Editors and Preface}
\TRow{2}{卷一}{Volume 1. Names, Actual Numbers, and Identities}
\TRow{3}{卷二}{Volume 2. Standard Rates}
\TRow{4}{卷三}{Volume 3. The Side Altitude (\emph{biangu})}
\TRow{5}{卷四}{Volume 4. The Bottom Base (\emph{digou})}
\TRow{6}{卷五}{Volume 5. The Great Altitude (\emph{dagu})}
\TRow{7}{卷六}{Volume 6. The Great Base (\emph{dagou})}
\TRow{8}{卷七}{Volume 7. The Bright and Zhuan Triangles, the First 18 Questions}
\TRow{9}{卷八}{Volume 8. The Bright and Zhuan Triangles, the Last 16 Questions}
\TRow{10}{卷九}{Volume 9. The Great Hypotenuse and the Great Leg Sum}
\TRow{11}{卷十}{Volume 10. The Perimeter (\emph{sanshihe})}
\TRow{12}{卷十一}{Volume 11. Miscellaneous Questions (\emph{zarou})}
\TRow{13}{卷十二}{Volume 12. Fractions (\emph{zhifen})}
\ARow{glossary}{Chinese--English Glossary}
\ARow{measures}{Triangles, Circles, and Rods}
\ARow{voice}{How the English Was Made}
\ARow{edition}{Text, Sources, and Credits}
\ContentsFoot\clearpage

\pagestyle{reading}
\Chapter{1}{測圓海鏡}{Abstract of the Siku Editors and Preface}{Abstract of the Siku Editors and Preface}{Abstract of the Siku Editors and Preface}
\UnitHead{ceyuan-001.1}{1.1}{欽定四庫全書·子部六}{Imperially Commissioned Complete Library of the Four Treasuries. Masters Division 6}
\Unit{ceyuan-001.2}{1.2}{測圓海鏡·天文算法類二{\zhsmall 算書之屬}·提要}{Sea Mirror of Circle Measurements · Astronomy and Mathematical Methods, 2 (Mathematical Books) · Abstract}
\Unit{ceyuan-001.3}{1.3}{{\zhsmall 臣}等謹案：《測圓海鏡》十二卷，元李冶撰。冶字鏡齋，欒城人，金末登進士，入元官翰林學士，事蹟具《元史》本傳。其書以勾股容圓為題，自圓心、圓外縱横取之，得大小十五形，皆無竒零。次列識别雜記數百條，以窮其理；次設問一百七十則，以盡其用。探賾索隱，參伍錯綜，雖習其法者不能驟解。而其草多言立天元一。按：立天元一法見扵宋秦九韶《九章》大衍術中，厥後《授時草》及《四元玉鑑》等書皆屢見之，而此書言之獨詳，其法關乎數學者甚大。}{Your servants respectfully note: \emph{Sea Mirror of Circle Measurements}, in 12 books, was written by Li Ye of the Yuan dynasty. Ye, whose courtesy name was Jingzhai, came from Luancheng, passed the jinshi examination near the end of the Jin dynasty, and served as a Hanlin Academician under the Yuan. The record of his life is set out in his biography in \emph{History of the Yuan}. His book takes circles contained by base and altitude as its subject. Drawing lines lengthwise and crosswise from the center and from outside the circle, he gets 15 figures, large and small, all without fractional remainders. Next he lists several hundred entries of Miscellaneous Notes on Identification to fathom their principles. Then he poses 170 problems to carry their uses to the full. He probes what is deep and searches out what is hidden, weaving and combining them in every way, so that even those practiced in his rules cannot grasp it all at once. And in his workings he mostly speaks of setting up the celestial element. Note: The rule of setting up the celestial element appears in the Great Expansion method of \emph{Nine Chapters} by Qin Jiushao of the Song. Afterward it appears repeatedly in all such books as Workings for the Season-Granting Calendar and \emph{Jade Mirror of the Four Elements}, yet this book alone explains it in detail, and the rule matters greatly for mathematics.}
\Unit{ceyuan-001.4}{1.4}{然自元以來，疇人皆株守立成，習而不察，至遂無知其法者。故唐順之與頋應祥書稱「立天元一漫不省為何語」；頋應祥演是書為《分類釋術》，其自序亦云「立天元一無下手之術」，則是書雖存而其傳已泯矣。明萬厯中，利瑪竇與徐光啟、李之𧁑等譯為《同文算指》諸書，扵古《九章》皆有辨訂，獨於立天元一法闕而不言。徐光啟扵《勾股義》序中引此書，又謂「欲説其義而未遑」，是此書已為利瑪竇所見，而猶未得其解也。}{[Siku editors: Yet since the Yuan dynasty, mathematicians and astronomers all clung blindly to ready-made tables, working by habit without examining them, until in the end no one knew this rule. So Tang Shunzhi wrote in a letter to Gu Yingxiang, ``As for setting up the celestial element, I have no idea at all what those words mean.'' Gu Yingxiang, who reworked this book into Classified Explanations of the Methods, also wrote in his own preface, ``With setting up the celestial element there is no method for getting a hold on it.'' So although this book survived, its transmission had already died out. During the Wanli reign of the Ming dynasty, Matteo Ricci worked with Xu Guangqi, Li Zhizao, and others to translate Guide to Reckoning in the Common Script and other books. On the ancient \emph{Nine Chapters} they examined and corrected everything, yet on the rule of setting up the celestial element alone they left a gap and said nothing. Xu Guangqi cited this book in his preface to Principles of Base and Altitude, adding that he ``wished to explain its meaning, but had not yet found the time.'' So this book had already been seen by Matteo Ricci, yet its explanation had still not been found.]}
\Unit{ceyuan-001.5}{1.5}{迨我國朝醲化翔洽，梯航鱗萃，歐邏巴人始以借根方法進呈聖祖仁皇帝，授蒙養齋諸臣習之。梅㲄成乃悟即古立天元一法，扵《赤水遺珍》中詳解之，且載西名阿爾熱巴拉{\zhsmall 案：原本作阿爾熱巴逹，謹據西洋借根法改正。}，即華言東來法，知即冶之遺書流入西域，又轉而還入中原也。今用以勘騐西法，一一脗合，瑴成所説，信而有徴。特錄存之，以為算法之秘鑰，且以見中法西法互發益明，無容設畛域之見焉。乾隆四十六年二月恭校上。}{[Siku editors: When our dynasty's rich civilizing influence spread far and wide, and travelers over mountain and sea came thronging in, Europeans first presented the borrowed-root method to Emperor Shengzu the Benevolent, who entrusted it to the officials of Mengyangzhai to study. Mei Juecheng then realized that it was none other than the ancient rule of setting up the celestial element, and explained it in detail in Pearls Recovered from the Red River. He also recorded its Western name, A'errebala (the original edition had A'errebada, which we have respectfully corrected from the Western borrowed-root method), which in Chinese means ``the method come from the East.'' From this we know that Ye's surviving book flowed into the Western Regions and then turned back to enter the Central Plain again. Now when we use it to test the Western methods, they tally on every single point. What Juecheng said is trustworthy and borne out by evidence. We have specially copied and preserved it to serve as a secret key to mathematical rules, and also to show that Chinese and Western methods illuminate each other ever more clearly, leaving no room for drawing parochial boundaries between them. Respectfully collated and presented in the second month of the 46th year of the Qianlong reign.]}
\Unit{ceyuan-001.6}{1.6}{總纂官{\zhsmall 臣}紀昀、{\zhsmall 臣}陸錫熊、{\zhsmall 臣}孫士毅。總校官{\zhsmall 臣}陸費墀。}{[Siku editors: Chief Compilers: Your servant Ji Yun, Your servant Lu Xixiong, Your servant Sun Shiyi. Chief Collator: Your servant Lu Feichi.]}
\UnitHead{ceyuan-001.7}{1.7}{原序}{Original Preface}
\Unit{ceyuan-001.8}{1.8}{數本難窮，吾欲以力强窮之，彼其數不惟不能得其凡，而吾之力且憊矣。然則數果不可以窮耶？既已名之數矣，則又何為而不可窮也？故謂數為難窮，斯可；謂數為不可窮，斯不可。何則？彼其冥冥之中，固有昭昭者存。夫昭昭者，其自然之數也；非自然之數，其自然之理也。數一出於自然，吾欲以力强窮之，使隸首復生，亦末如之何也已。苟能推自然之理，以明自然之數，則雖逺而乾端坤倪，幽而神情鬼状，未有不合者矣。}{Numbers are hard to fathom to begin with. If I try to fathom them by sheer force, not only will I fail to get even the broad outline of them, I will wear myself out besides. Does that mean numbers really cannot be fathomed? Once they have been given the name of numbers, why should they be impossible to fathom? So to say that numbers are hard to fathom, that will do; to say that they cannot be fathomed, that will not do. Why? Because there in the deep darkness something shines clear all along. What shines clear is the numbers as they are by nature. No, not the numbers as they are by nature, but the principles as they are by nature. Numbers come wholly from nature. If I try to fathom them by sheer force, even Li Shou, brought back to life, could do nothing about it. But if I can follow the principles as they are by nature and so make clear the numbers as they are by nature, then, even at the far ends of heaven and the edges of earth, in the hidden ways of spirits and shapes of ghosts, there has never been anything that does not agree.}
\Unit{ceyuan-001.9}{1.9}{予自幼喜算數，恒病夫考圓之術，例出於牽强，殊乖于自然：如古率、徽率、密率之不同，截弧、截矢、截背之互見，内外諸角，析剖支條，莫不各自名家，與世作法。及反覆研究，卒無以當吾心焉。老大以來，得洞淵九容之說，日夕玩繹，而向之病我者，使爆然落去而無遺餘。山中多暇，客有從余求其說者，於是乎又為衍之，遂累一百七十問。既成編，客復目之《測圓海鏡》，蓋取夫天臨海鏡之義也。}{I have loved arithmetic since I was a child, but I have always been troubled by the way the procedures for investigating the circle, as a rule, force things and are altogether at odds with nature. Take the differences between the old rate, Liu Hui's rate, and the close rate; the arcs, sagittas, and backs of segments that show up in turn; the various angles inside and out, the splitting and subdividing into branches. There is not one that does not make a school of its own and lay down a rule for the world. Yet after going over them again and again, I found in the end that none could satisfy me. In my later years I came by Dongyuan's account of the nine contained circles. I turned it over with delight, night and day, and what had been troubling me burst and fell away without a trace. I had plenty of time to spare in the mountains, and a visitor came to me for an account of it. So I worked it out further for my visitor, and in the end it had grown to 170 questions. Once it was put together as a book, the visitor went on to call it \emph{Sea Mirror of Circle Measurements}, taking the name from the idea of heaven looking down on the mirror of the sea.}
\Unit{ceyuan-001.10}{1.10}{昔半山老人集《唐百家詩選》，自謂「廢日力于此，良可惜」。明道先生以上蔡謝君記誦為「玩物喪志」。夫文史尚矣，猶之為不足貴，況九九賤技能乎？嗜好酸鹹，平生每痛自戒勅，竟莫能已，類有物慿之者，吾亦不知其然而然也。故嘗私為之解曰：由技兼于事者言之，夷之禮、夔之樂，亦不免為一技；由技進乎道者言之，石之斤、扁之輪，非聖人之所與乎？覽吾之編，察吾苦心，其憫我者當百數，其笑我者當千數。乃若吾之所自得，則自得焉耳，寧復為人憫笑計哉！李冶序。}{Long ago, when the Old Man of Banshan was compiling \emph{Selected Poems of a Hundred Tang Poets}, he said of himself, ``To waste my days and my strength on this really is a pity.'' Master Mingdao called Mr. Xie of Shangcai's memorizing ``playing with things and losing sight of one's purpose.'' Literature and history rank high, yet even they are not worth prizing, let alone a lowly skill like the nine nines. It is like a taste for sour or salty things: all my life I have warned myself sharply against it time and again, and in the end I have never been able to stop. It is as if something had taken hold of me. I do not myself know why it is so, and yet it is. So I once explained it to myself like this: if we speak of skill as something that goes along with an undertaking, even Yi's rites and Kui's music cannot escape being a skill; if we speak of skill as going on to the Way, are not Shi's adze and Bian's wheel things the sages would approve of? Of those who look through my book and see the pains I took, those who pity me will be counted by the hundred and those who laugh at me by the thousand. As for what I have found for myself, I have found it for myself, and that is all. Why should I give another thought to whether people pity me or laugh at me? Preface by Li Ye.}
\Chapter{2}{卷一}{Volume 1. Names, Actual Numbers, and Identities}{Volume 1. Names, Actual Numbers, and Identities}{Volume 1. Names, Actual Numbers, and Identities}
\Diagram{\begin{tikzpicture}[x=-.0215cm,y=.0215cm,line join=round,
  every node/.style={inner sep=2.2pt,font=\normalsize}]
\draw[line width=.9pt] (0,600) -- (0,0) -- (320,0) -- cycle;
\draw[line width=.7pt] (120,120) circle[x radius=120,y radius=120];
\draw[line width=.45pt] (0,240) -- (240,240) -- (240,0);
\draw[line width=.45pt] (0,375) -- (120,375) -- (120,0);
\draw[line width=.45pt] (192,240) -- (192,0);
\draw[line width=.45pt] (0,150) -- (240,150);
\draw[line width=.45pt] (0,120) -- (256,120) -- (256,0);
\node[anchor=west] at (0,600) {天};
\node[anchor=south east] at (120,375) {日};
\node[anchor=south east] at (192,240) {月};
\node[anchor=south east,inner sep=1.2pt] at (240,150) {山};
\node[anchor=south east,inner sep=1.2pt] at (256,120) {川};
\node[anchor=north east,inner sep=1.5pt] at (320,0) {地};
\node[anchor=west] at (0,375) {旦};
\node[anchor=west] at (0,240) {坤};
\node[anchor=south west,inner sep=1.2pt] at (0,150) {金};
\node[anchor=north west,inner sep=1.2pt] at (0,120) {西};
\node[anchor=north west,inner sep=1.5pt] at (0,0) {乾};
\node[anchor=south west,inner sep=1.5pt] at (120,240) {南};
\node[anchor=south] at (240,240) {巽};
\node[anchor=south west,inner sep=1.2pt] at (120,150) {朱};
\node[anchor=south west,inner sep=1.2pt] at (192,150) {水};
\node[anchor=north west,inner sep=1.2pt] at (120,120) {心};
\node[anchor=north west,inner sep=1.2pt] at (192,120) {青};
\node[anchor=north west,inner sep=1.2pt] at (240,120) {東};
\node[anchor=north] at (120,0) {北};
\node[anchor=north] at (192,0) {泉};
\node[anchor=north west,inner sep=2.2pt,xshift=-5pt] at (240,0) {艮};
\node[anchor=north east,inner sep=2.2pt,xshift=4pt] at (256,0) {夕};
\end{tikzpicture}}{The diagram of the round city (\emph{yuancheng tushi} \mbox{圓城圖式),} drawn anew after the Siku print in exact proportion. South is at the top and west on the right. The great triangle has the base 乾地 of 320 \emph{bu}, the altitude 天乾 of 600 and the hypotenuse 天地 of 680; the city wall is the circle about \mbox{心,} 240 \emph{bu} across, with its gates at 南 (south), 西 (west), 北 (north) and 東 (east). The passage that follows names the triangles by these points.}
\UnitHead{ceyuan-002.1}{2.1}{總率名號}{Names of the General Rates}
\Unit{ceyuan-002.2}{2.2}{天之地為通弦，天之乾為通股，乾之地為通勾。天之川為邊弦，天之西為邊股，西之川為邊勾。日之地為底弦，日之北為底股，北之地為底勾。天之山為黄廣弦，天之金為股，金之山為勾。月之地為黄長弦，月之泉為股，泉之地為勾。天之日為上髙弦，天之旦為股，旦之日為勾。日之山為下髙弦，日之朱為股，朱之山為勾。月之川為上平弦，月之青為股，青之川為勾。川之地為下平弦，川之夕為股，夕之地為勾。天之月為大差弦，天之坤為股，坤之月為勾。山之地為小差弦，山之艮為股，艮之地為勾。日之川為皇極弦，日之心為股，心之川為勾。月之山為太虚弦，月之水為股，水之山為勾。日之月為明弦，日之南為股，南之月為勾。山之川為叀弦，山之東為股，東之川為勾。}{Heaven to Earth is the through hypotenuse, Heaven to point Qian the through altitude, and point Qian to Earth the through base. Heaven to River is the side hypotenuse, Heaven to West the side altitude, and West to River the side base. Sun to Earth is the bottom hypotenuse, Sun to North the bottom altitude, and North to Earth the bottom base. Heaven to Mountain is the yellow-breadth hypotenuse, Heaven to Metal the altitude, and Metal to Mountain the base. Moon to Earth is the yellow-length hypotenuse, Moon to Spring the altitude, and Spring to Earth the base. Heaven to Sun is the upper high hypotenuse, Heaven to Dawn the altitude, and Dawn to Sun the base. Sun to Mountain is the lower high hypotenuse, Sun to Vermilion the altitude, and Vermilion to Mountain the base. Moon to River is the upper level hypotenuse, Moon to Azure the altitude, and Azure to River the base. River to Earth is the lower level hypotenuse, River to Evening the altitude, and Evening to Earth the base. Heaven to Moon is the great-difference hypotenuse, Heaven to point Kun the altitude, and point Kun to Moon the base. Mountain to Earth is the small-difference hypotenuse, Mountain to point Gen the altitude, and point Gen to Earth the base. Sun to River is the imperial-pole hypotenuse, Sun to Heart the altitude, and Heart to River the base. Moon to Mountain is the great-void hypotenuse, Moon to Water the altitude, and Water to Mountain the base. Sun to Moon is the bright hypotenuse, Sun to South the altitude, and South to Moon the base. Mountain to River is the zhuan hypotenuse, Mountain to East the altitude, and East to River the base.}
\UnitHead{ceyuan-002.3}{2.3}{今問正數}{The Actual Numbers for This Question}
\Unit{ceyuan-002.4}{2.4}{通弦六百八十，勾三百二十，股六百。勾股和九百二十，較二百八十；勾弦和一千，較三百六十；股弦和一千二百八十，較八十；弦較和九百六十，較四百；弦和和一千六百，較二百四十。}{The through hypotenuse is 680, the base 320, and the altitude 600. The leg sum is 920 and the leg difference 280; the sum of base and hypotenuse is 1,000 and their difference 360; the sum of altitude and hypotenuse is 1,280 and their difference 80; the sum of hypotenuse and leg difference is 960 and their difference 400; the sum of hypotenuse and leg sum is 1,600 and their difference 240.}
\Unit{ceyuan-002.5}{2.5}{邊弦五百四十四，勾二百五十六，股四百八十。勾股和七百三十六，較二百二十四；勾弦和八百，較二百八十八；股弦和一千零二十四，較六十四；弦較和七百六十八，較三百二十；弦和和一千二百八十，較一百九十二。}{The side hypotenuse is 544, the base 256, and the altitude 480. The leg sum is 736 and the leg difference 224; the sum of base and hypotenuse is 800 and their difference 288; the sum of altitude and hypotenuse is 1,024 and their difference 64; the sum of hypotenuse and leg difference is 768 and their difference 320; the sum of hypotenuse and leg sum is 1,280 and their difference 192.}
\Unit{ceyuan-002.6}{2.6}{底弦四百二十五，勾二百，股三百七十五。勾股和五百七十五，較一百七十五；勾弦和六百二十五，較二百二十五；股弦和八百，較五十；弦較和六百，較二百五十；弦和和一千，較一百五十。}{The bottom hypotenuse is 425, the base 200, and the altitude 375. The leg sum is 575 and the leg difference 175; the sum of base and hypotenuse is 625 and their difference 225; the sum of altitude and hypotenuse is 800 and their difference 50; the sum of hypotenuse and leg difference is 600 and their difference 250; the sum of hypotenuse and leg sum is 1,000 and their difference 150.}
\Unit{ceyuan-002.7}{2.7}{黄廣弦五百一十，勾二百四十{\zhsmall 即城徑也}，股四百五十。勾股和六百九十，較二百一十；勾弦和七百五十，較二百七十；股弦和九百六十，較六十；弦較和七百二十，較三百；弦和和一千二百，較一百八十。}{The yellow-breadth hypotenuse is 510, the base 240 (which is the diameter of the city), and the altitude 450. The leg sum is 690 and the leg difference 210; the sum of base and hypotenuse is 750 and their difference 270; the sum of altitude and hypotenuse is 960 and their difference 60; the sum of hypotenuse and leg difference is 720 and their difference 300; the sum of hypotenuse and leg sum is 1,200 and their difference 180.}
\Unit{ceyuan-002.8}{2.8}{黄長弦二百七十二，勾一百二十八，股二百四十{\zhsmall 即城徑也}。勾股和三百六十八，較一百一十二；勾弦和四百，較一百四十四；股弦和五百一十二，較三十二；弦較和三百八十四，較一百六十；弦和和六百四十，較九十六。}{The yellow-length hypotenuse is 272, the base 128, and the altitude 240 (which is the diameter of the city). The leg sum is 368 and the leg difference 112; the sum of base and hypotenuse is 400 and their difference 144; the sum of altitude and hypotenuse is 512 and their difference 32; the sum of hypotenuse and leg difference is 384 and their difference 160; the sum of hypotenuse and leg sum is 640 and their difference 96.}
\Unit{ceyuan-002.9}{2.9}{髙弦二百五十五{\zhsmall 上下同}，勾一百二十{\zhsmall 即半徑}，股二百二十五。勾股和三百四十五，較一百零五；勾弦和三百七十五，較一百三十五；股弦和四百八十，較三十；弦較和三百六十，較一百五十；弦和和六百，較九十。}{The high hypotenuse is 255 (the same for upper and lower), the base 120 (which is the radius), and the altitude 225. The leg sum is 345 and the leg difference 105; the sum of base and hypotenuse is 375 and their difference 135; the sum of altitude and hypotenuse is 480 and their difference 30; the sum of hypotenuse and leg difference is 360 and their difference 150; the sum of hypotenuse and leg sum is 600 and their difference 90.}
\Unit{ceyuan-002.10}{2.10}{平弦一百三十六{\zhsmall 上下同}，勾六十四，股一百二十{\zhsmall 即半徑也}。勾股和一百八十四，較五十六；勾弦和二百，較七十二；股弦和二百五十六，較十六；弦較和一百九十二，較八十；弦和和三百二十，較四十八。}{The level hypotenuse is 136 (the same for upper and lower), the base 64, and the altitude 120 (which is the radius). The leg sum is 184 and the leg difference 56; the sum of base and hypotenuse is 200 and their difference 72; the sum of altitude and hypotenuse is 256 and their difference 16; the sum of hypotenuse and leg difference is 192 and their difference 80; the sum of hypotenuse and leg sum is 320 and their difference 48.}
\Unit{ceyuan-002.11}{2.11}{大差弦四百零八，勾一百九十二，股三百六十。勾股和五百五十二，較一百六十八；勾弦和六百，較二百一十六；股弦和七百六十八，較四十八；弦較和五百七十六，較二百四十；弦和和九百六十，較一百四十四。}{The great-difference hypotenuse is 408, the base 192, and the altitude 360. The leg sum is 552 and the leg difference 168; the sum of base and hypotenuse is 600 and their difference 216; the sum of altitude and hypotenuse is 768 and their difference 48; the sum of hypotenuse and leg difference is 576 and their difference 240; the sum of hypotenuse and leg sum is 960 and their difference 144.}
\Unit{ceyuan-002.12}{2.12}{小差弦一百七十，勾八十，股一百五十。勾股和二百三十，較七十；勾弦和二百五十，較九十；股弦和三百二十，較二十；弦較和二百四十，較一百；弦和和四百，較六十。}{The small-difference hypotenuse is 170, the base 80, and the altitude 150. The leg sum is 230 and the leg difference 70; the sum of base and hypotenuse is 250 and their difference 90; the sum of altitude and hypotenuse is 320 and their difference 20; the sum of hypotenuse and leg difference is 240 and their difference 100; the sum of hypotenuse and leg sum is 400 and their difference 60.}
\Unit{ceyuan-002.13}{2.13}{皇極弦二百八十九，勾一百三十六，股二百五十五。勾股和三百九十一，較一百一十九；勾弦和四百二十五，較一百五十三；股弦和五百四十四，較三十四；弦較和四百零八，較一百七十；弦和和六百八十，較一百零二。}{The imperial-pole hypotenuse is 289, the base 136, and the altitude 255. The leg sum is 391 and the leg difference 119; the sum of base and hypotenuse is 425 and their difference 153; the sum of altitude and hypotenuse is 544 and their difference 34; the sum of hypotenuse and leg difference is 408 and their difference 170; the sum of hypotenuse and leg sum is 680 and their difference 102.}
\Unit{ceyuan-002.14}{2.14}{太虚弦一百零二，勾四十八，股九十。勾股和一百三十八，較四十二；勾弦和一百五十，較五十四；股弦和一百九十二，較一十二；弦較和一百四十四，較六十；弦和和二百四十，較三十六。}{The great-void hypotenuse is 102, the base 48, and the altitude 90. The leg sum is 138 and the leg difference 42; the sum of base and hypotenuse is 150 and their difference 54; the sum of altitude and hypotenuse is 192 and their difference 12; the sum of hypotenuse and leg difference is 144 and their difference 60; the sum of hypotenuse and leg sum is 240 and their difference 36.}
\Unit{ceyuan-002.15}{2.15}{明弦一百五十三，勾七十二，股一百三十五。勾股和二百零七，較六十三；勾弦和二百二十五，較八十一；股弦和二百八十八，較一十八；弦較和二百一十六，較九十；弦和和三百六十，較五十四。}{The bright hypotenuse is 153, the base 72, and the altitude 135. The leg sum is 207 and the leg difference 63; the sum of base and hypotenuse is 225 and their difference 81; the sum of altitude and hypotenuse is 288 and their difference 18; the sum of hypotenuse and leg difference is 216 and their difference 90; the sum of hypotenuse and leg sum is 360 and their difference 54.}
\Unit{ceyuan-002.16}{2.16}{叀弦三十四，勾十六，股三十。勾股和四十六，較一十四；勾弦和五十，較一十八；股弦和六十四，較四；弦較和四十八，較二十；弦和和八十，較十二。}{The zhuan hypotenuse is 34, the base 16, and the altitude 30. The leg sum is 46 and the leg difference 14; the sum of base and hypotenuse is 50 and their difference 18; the sum of altitude and hypotenuse is 64 and their difference 4; the sum of hypotenuse and leg difference is 48 and their difference 20; the sum of hypotenuse and leg sum is 80 and their difference 12.}
\UnitHead{ceyuan-002.17}{2.17}{識别雜記}{Miscellaneous Notes on Identification}
\Unit{ceyuan-002.18}{2.18}{天之于日與日之於心同，心之于川與川之于地同，日之于心與日之于山同，故以山之川為小差。川之于心與川之于月同，故以月之日為大差。}{Heaven to Sun is the same as Sun to Heart, Heart to River is the same as River to Earth, and Sun to Heart is the same as Sun to Mountain; so we take Mountain to River as the small difference. River to Heart is the same as River to Moon; so we take Moon to Sun as the great difference.}
\Unit{ceyuan-002.19}{2.19}{明勾叀股相得，名為内率，求虚積；明股叀勾相得，名為外率，求虛積；虛勾虚股相得，名為虚率，求虚積。}{The bright base and the zhuan altitude taken together are called the inner rates, for finding the void product; the bright altitude and the zhuan base taken together are called the outer rates, for finding the void product; the void base and the void altitude taken together are called the void rates, for finding the void product.}
\Unit{ceyuan-002.20}{2.20}{凡勾股和即弦黄和；凡大差即股黄較；凡小差即勾黄較。}{In every case the leg sum is just the sum of the hypotenuse and the yellow side; in every case the great difference is just the difference of the altitude and the yellow side; in every case the small difference is just the difference of the base and the yellow side.}
\Unit{ceyuan-002.21}{2.21}{髙股平勾差名角差，{\zhsmall 又}名逺差。此數即髙平二差共也，又為明和叀和較也，{\zhsmall 又}為通差内去極差，{\zhsmall 又}為極差虚差共。明叀二差共名次差，{\zhsmall 又}名近差，{\zhsmall 又}名戾{\zhsmall 音列}和。此數{\zhsmall 又}為明大差叀小差較也。勾圓差之股、股圓差之勾相併，名混同和。此數{\zhsmall 又}為一徑一虛弦共也。}{The difference between the high altitude and the level base is called the corner difference. It is also called the far difference. This quantity is just the 2 leg differences, high and level, together, and is also the difference between the bright and zhuan leg sums. It is also the through leg difference less the pole leg difference, and also the pole and void leg differences together. The 2 leg differences, bright and zhuan, together are called the secondary difference. This is also called the near difference and also called the lie (pronounced like the word for ``row'') sum. This quantity is also the difference between the bright great difference and the zhuan small difference. The altitude of the base--circle difference and the base of the altitude--circle difference added together are called the merged sum. This quantity is also 1 diameter and 1 void hypotenuse together.}
\Unit{ceyuan-002.22}{2.22}{明叀二差較名傍差。此數又為髙平二差較，{\zhsmall 又}為極雙差内減虚和，{\zhsmall 又}為極和内減城徑也。虚差不及傍差名蓌差。此數又為大差差内去角差，{\zhsmall 又}為極差内去二之平差，{\zhsmall 又}為次差内去小差差，{\zhsmall 又}為明股叀勾共内去二之明勾也。虚差傍差共為蓌和{\zhsmall 蓌音剉}。}{The difference between the 2 leg differences, bright and zhuan, is called the adjacent difference. This quantity is also the difference between the 2 leg differences, high and level, also the pole double difference less the void leg sum, and also the pole leg sum {\zhsmall [this edition: the calculation gives the pole hypotenuse, \(289-240=49\)]} less the diameter of the city. The amount by which the void leg difference falls short of the adjacent difference is called the cuo difference. This quantity is also the great-difference leg difference less the corner difference, also the pole leg difference less double the level leg difference, also the secondary difference less the small-difference leg difference, and also the bright altitude and the zhuan base together, less double the bright base. The void leg difference and the adjacent difference together make the cuo sum (cuo is pronounced like the verb meaning ``to file'').}
\Unit{ceyuan-002.23}{2.23}{凡大差股小差勾相乘，為半段徑冪；大差勾小差股相乘，亦同上。虚勾乗大股，得半段徑冪；虚股乘大勾，亦同上。邊股叀股相乘，得半徑冪；明勾底勾相乘，亦同上。黄廣股黄長勾相乗，得徑冪。髙股平勾相乗，得半徑冪。明弦明股併，與叀弦叀勾併相乘，得半徑冪；明弦明勾併，與叀弦叀股併相乘，亦同上。髙弦平弦相乘，為一段皇極積。明勾叀股相乘，倍之，為一段太虚積；明股叀勾相乘，亦同。}{In every case, multiplying the great-difference altitude and the small-difference base together gives half the square of the diameter; multiplying the great-difference base and the small-difference altitude together gives the same as above. Multiply the void base by the great altitude, obtaining half the square of the diameter; multiplying the void altitude by the great base also gives the same as above. Multiply the side altitude and the zhuan altitude together, obtaining the square of the radius; multiplying the bright base and the bottom base together also gives the same as above. Multiply the yellow-breadth altitude and the yellow-length base together, obtaining the square of the diameter. Multiply the high altitude and the level base together, obtaining the square of the radius. Add together the bright hypotenuse and bright altitude, and multiply that sum by the zhuan hypotenuse and zhuan base added together, obtaining the square of the radius; the same holds for the bright hypotenuse and bright base added together and multiplied by the zhuan hypotenuse and zhuan altitude added together. Multiplying the high and level hypotenuses together gives 1 piece of the imperial-pole product. Multiply the bright base and the zhuan altitude together and double it, making 1 piece of the great-void product; the same holds for multiplying the bright altitude and the zhuan base together.}
\Unit{ceyuan-002.24}{2.24}{右諸雜名目。}{The foregoing are the various miscellaneous names.}
\Unit{ceyuan-002.25}{2.25}{通弦上勾股和即一城徑一通弦也，其較即勾圓差之勾、股圓差之股相較也。勾弦和即二勾一大差，其較則大差也。股弦和即二股一小差，其較則小差也。弦較和為一徑三差共，其較則大勾小差共也。三事和即邊弦三事和上帶大勾也，{\zhsmall 又}為底弦三事和上帶大股也，其較則城徑也。}{On the through hypotenuse, the leg sum is just 1 diameter of the city and 1 through hypotenuse; the leg difference is just the difference between the base of the base--circle difference and the altitude of the altitude--circle difference. The sum of base and hypotenuse is just 2 bases and 1 great difference; the difference is the great difference. The sum of altitude and hypotenuse is just 2 altitudes and 1 small difference; the difference is the small difference. The sum of hypotenuse and leg difference is 1 diameter and the three differences together; the difference is the great base and the small difference together. The perimeter is just the perimeter on the side hypotenuse with the great base added, and is also the perimeter on the bottom hypotenuse with the great altitude added. The difference of hypotenuse and leg sum is the diameter of the city.}
\Unit{ceyuan-002.26}{2.26}{邊弦上勾股和為通股平弦共，其較則大差股内去平弦也。勾弦和即通股底勾共，其較則明股明弦共也。股弦和即通股通弦和内少个邊勾也，其較則平勾也。弦較和為大差上股弦和，其較則大勾也。三事和即通弦上股弦和，{\zhsmall 又}為黄廣三事和上帶勾圓差也，其較則大差勾也，{\zhsmall 又}為平弦上弦較和，{\zhsmall 又}為太虛弦上股弦和也。}{On the side hypotenuse, the leg sum is the through altitude and the level hypotenuse together; the leg difference is the great-difference altitude less the level hypotenuse. The sum of base and hypotenuse is just the through altitude and the bottom base together; the difference is the bright altitude and bright hypotenuse together. The sum of altitude and hypotenuse is just the sum of the through altitude and through hypotenuse less a side base; the difference is the level base. The sum of hypotenuse and leg difference is the sum of altitude and hypotenuse in the great-difference triangle; the difference is the great base. The perimeter is just the sum of altitude and hypotenuse on the through hypotenuse and is also the yellow-breadth perimeter with the base--circle difference added. The difference of hypotenuse and leg sum is the great-difference base, also the sum of hypotenuse and leg difference on the level hypotenuse, and also the sum of altitude and hypotenuse on the great-void hypotenuse.}
\Unit{ceyuan-002.27}{2.27}{底弦上勾股和為通勾髙弦共，其較則髙弦内去小差勾也。勾弦和為通弦上弦較較與髙股共，其較則髙股也。股弦和為半个通弦上三事和，其較則叀弦上勾弦和也。弦較和為大差上勾弦和也，其較則小差上勾弦和也。三事和即通弦上勾弦和，{\zhsmall 又}為黄長三事和上帶股圓差，其較則小差股也，{\zhsmall 又}為髙弦上弦較較，{\zhsmall 又}為太虚弦上勾弦和。}{On the bottom hypotenuse, the leg sum is the through base and the high hypotenuse together; the leg difference is the high hypotenuse less the small-difference base. The sum of base and hypotenuse is the difference of hypotenuse and leg difference on the through hypotenuse together with the high altitude; the difference is the high altitude. The sum of altitude and hypotenuse is half the perimeter on the through hypotenuse; the difference is the sum of base and hypotenuse on the zhuan hypotenuse. The sum of hypotenuse and leg difference is the sum of base and hypotenuse in the great-difference triangle; the difference is the sum of base and hypotenuse in the small-difference triangle. The perimeter is just the sum of base and hypotenuse on the through hypotenuse and is also the yellow-length perimeter with the altitude--circle difference added. The difference of hypotenuse and leg sum is the small-difference altitude, also the difference of hypotenuse and leg difference on the high hypotenuse, and also the sum of base and hypotenuse on the great-void hypotenuse.}
\Unit{ceyuan-002.28}{2.28}{黄廣弦上勾股和為大股虚股共，{\zhsmall 又}為通勾通股共内少个小差上勾股和，其較則兩个髙差也。勾弦和為二髙弦一圓徑共，其較則二明股也。股弦和為通弦上弦較和，其較則二叀股也。弦較和即兩个大差股也，其較即兩个小差股也。三事和兩大股也，其較則兩虚股也。}{On the yellow-breadth hypotenuse, the leg sum is the great and void altitudes together, and is also the through base and through altitude together, less a leg sum of the small-difference triangle. The leg difference is 2 high leg differences. The sum of base and hypotenuse is 2 high hypotenuses and 1 diameter of the circle together; the difference is 2 bright altitudes. The sum of altitude and hypotenuse is the sum of hypotenuse and leg difference on the through hypotenuse; the difference is 2 zhuan altitudes. The sum of hypotenuse and leg difference is just 2 great-difference altitudes; the difference is just 2 small-difference altitudes. The perimeter is 2 great altitudes; the difference of hypotenuse and leg sum is 2 void altitudes.}
\Unit{ceyuan-002.29}{2.29}{黄長弦上勾股和為大勾虚勾共，{\zhsmall 又}為通和内少个大差上勾股和也，其較則兩个平差也。勾弦和為通弦上弦較較，其較則兩个明勾也。股弦和為二圓徑二叀勾，其較則二叀勾也。弦較和為兩个大差勾也，其較則兩个小差勾也。三事和為兩大勾，其較則兩虚勾也。}{On the yellow-length hypotenuse, the leg sum is the great and void bases together, and is also the through leg sum less a leg sum of the great-difference triangle. The leg difference is 2 level leg differences. The sum of base and hypotenuse is the difference of hypotenuse and leg difference on the through hypotenuse; the difference is 2 bright bases. The sum of altitude and hypotenuse is 2 diameters of the circle and 2 zhuan bases; the difference is 2 zhuan bases. The sum of hypotenuse and leg difference is 2 great-difference bases; the difference is 2 small-difference bases. The perimeter is 2 great bases; the difference of hypotenuse and leg sum is 2 void bases.}
\Unit{ceyuan-002.30}{2.30}{髙弦上勾股和為髙弦虚股共，{\zhsmall 又}為一徑及髙勾髙股差也，其較則底弦内減大勾也，{\zhsmall 又}為邊股内減底股也。勾弦共則底股，其較則明股也。股弦共即邊股，其差則叀股也。弦較共則大差股，其較則小差股也。三事和即大股，其較則虚股也，{\zhsmall 又}為小差上勾弦較，{\zhsmall 又}為明弦上弦較較。}{On the high hypotenuse, the leg sum is the high hypotenuse and the void altitude together, and is also 1 diameter together with the difference between the high base and high altitude. The leg difference is the bottom hypotenuse less the great base, and is also the side altitude less the bottom altitude. The sum of base and hypotenuse is the bottom altitude; the difference is the bright altitude. The sum of altitude and hypotenuse is just the side altitude; the difference is the zhuan altitude. The sum of hypotenuse and leg difference is the great-difference altitude; the difference is the small-difference altitude. The perimeter is just the great altitude. The difference of hypotenuse and leg sum is the void altitude, also the difference of base and hypotenuse in the small-difference triangle, and also the difference of hypotenuse and leg difference on the bright hypotenuse.}
\Unit{ceyuan-003.1}{3.1}{平弦上勾股共即平弦虚勾共也，其較則大股内減邊弦也。勾弦共即底勾，其差則明勾也。股弦共即邊勾，其較則叀勾也。弦較共即大差勾，其較則小差勾也。三事和即大勾，其較則虚勾也，{\zhsmall 又}為大差上股弦較，{\zhsmall 又}為叀弦上弦較和。}{On the level hypotenuse, the leg sum is just the level hypotenuse and the void base together; the leg difference is the great altitude less the side hypotenuse. The sum of base and hypotenuse is just the bottom base; the difference is the bright base. The sum of altitude and hypotenuse is just the side base; the difference is the zhuan base. The sum of hypotenuse and leg difference is just the great-difference base; the difference is the small-difference base. The perimeter is just the great base. The difference of hypotenuse and leg sum is the void base, also the difference of altitude and hypotenuse in the great-difference triangle, and also the sum of hypotenuse and leg difference on the zhuan hypotenuse.}
\Unit{ceyuan-003.2}{3.2}{大差上勾股和即大股内去虚勾，其差則大差弦内去圓徑也。弦勾共即大股，其差則大差股内去二之明勾也。股弦和為大股上加个大中差也{\zhsmall 按大中差乃明股弦和與半徑之較}，其較則虚勾也。弦較和為兩个邊弦上勾弦較，其較即城徑也。三事和即大股與股圓差共，{\zhsmall 又}為大弦大較共，{\zhsmall 又}為二邊股，其較則太虚上弦較和也。}{In the great-difference triangle, the leg sum is just the great altitude less the void base; the leg difference is the great-difference hypotenuse less the diameter of the circle. The sum of hypotenuse and base is just the great altitude; the difference is the great-difference altitude less double the bright base. The sum of altitude and hypotenuse is the great altitude with a great middle difference added [Siku editors: The great middle difference is the difference between the sum of the bright altitude and hypotenuse and the radius]; the difference is the void base. The sum of hypotenuse and leg difference is twice the difference of base and hypotenuse on the side hypotenuse; the difference is just the diameter of the city. The perimeter is just the great altitude and the altitude--circle difference together, also the great hypotenuse and the great leg difference together, and also 2 side altitudes. The difference of hypotenuse and leg sum is the sum of hypotenuse and leg difference in the great-void triangle.}
\Unit{ceyuan-003.3}{3.3}{小差上勾股和即大勾内去虚股也，其較則圓徑内去小差弦也。勾弦和為大勾上減个小中差也{\zhsmall 按小中差乃叀勾弦和與半徑之較}，其較則虚股也。股弦共即大勾，其較則小差勾内去兩个叀股也。弦較和為圓徑，其較則為兩个底弦上股弦較，{\zhsmall 又}為兩个叀弦上勾弦和也。三事和即大勾與勾圓差共也，又為大弦大較較{\zhsmall 按即通弦又上弦較較}，為二底勾，其較則太虚上弦較較也。}{In the small-difference triangle, the leg sum is just the great base less the void altitude; the leg difference is the diameter of the circle less the small-difference hypotenuse. The sum of base and hypotenuse is the great base less a small middle difference [Siku editors: The small middle difference is the difference between the sum of the zhuan base and hypotenuse and the radius]; the difference is the void altitude. The sum of altitude and hypotenuse is just the great base; the difference is the small-difference base less 2 zhuan altitudes. The sum of hypotenuse and leg difference is the diameter of the circle; the difference is twice the difference of altitude and hypotenuse on the bottom hypotenuse and is also twice the sum of base and hypotenuse on the zhuan hypotenuse. The perimeter is just the great base and the base--circle difference together. It is also the difference of the great hypotenuse and great leg difference [Siku editors: This is, again, the difference of hypotenuse and leg difference on the through hypotenuse], and is 2 bottom bases. The difference of hypotenuse and leg sum is the difference of hypotenuse and leg difference in the great-void triangle.}
\Unit{ceyuan-003.4}{3.4}{皇極勾股和即髙弦平弦共，其較則明股内去叀勾也。勾弦共即底弦，其較則明弦也。股弦共則邊弦，其較則叀弦也。弦較和為髙弦明弦共，{\zhsmall 又}為大股内減大差勾，{\zhsmall 又}為大差弦，其較則小差弦也。三事和即通弦，其較則太虛弦也，{\zhsmall 又}為明勾叀股共，{\zhsmall 又}為髙弦内減明弦，{\zhsmall 又}為平弦内減叀弦，{\zhsmall 又}為大差勾上減虚股，{\zhsmall 又}為小差股上減虚勾也。}{The imperial-pole leg sum is just the high and level hypotenuses together; the leg difference is the bright altitude less the zhuan base. The sum of base and hypotenuse is just the bottom hypotenuse; the difference is the bright hypotenuse. The sum of altitude and hypotenuse is the side hypotenuse; the difference is the zhuan hypotenuse. The sum of hypotenuse and leg difference is the high and bright hypotenuses together, also the great altitude less the great-difference base, and also the great-difference hypotenuse. The difference is the small-difference hypotenuse. The perimeter is just the through hypotenuse. The difference of hypotenuse and leg sum is the great-void hypotenuse, also the bright base and zhuan altitude together, also the high hypotenuse less the bright hypotenuse, also the level hypotenuse less the zhuan hypotenuse, also the great-difference base less the void altitude, and also the small-difference altitude less the void base.}
\Unit{ceyuan-003.5}{3.5}{太虚勾股和即圓徑内減虚弦，{\zhsmall 又}為虚弦虚黄方共，{\zhsmall 又}為皇極弦内去明股叀勾共，其差則大差勾内減个小差股也。勾弦共即小差股也，其較則虚股内減个小黄方也。股弦共即大差勾，其較則虚勾内減个小黄方也。弦較和為大差弦上弦和較，{\zhsmall 又}黄長弦上勾弦較，{\zhsmall 又}為兩个明勾，其較小差弦上黄方面也。三事和即大黄方，其較則為兩个明弦上股弦較，{\zhsmall 又}為叀弦上兩个勾弦較，{\zhsmall 又}為明弦上小差與叀弦上大差共也。}{The great-void leg sum is just the diameter of the circle less the void hypotenuse, also the void hypotenuse and void yellow square together, and also the imperial-pole hypotenuse less the bright altitude and zhuan base together. The leg difference is the great-difference base less a small-difference altitude. The sum of base and hypotenuse is just the small-difference altitude; the difference is the void altitude less a small yellow square. The sum of altitude and hypotenuse is just the great-difference base; the difference is the void base less a small yellow square. The sum of hypotenuse and leg difference is the difference of hypotenuse and leg sum on the great-difference hypotenuse, also the difference of base and hypotenuse on the yellow-length hypotenuse, and also 2 bright bases. The difference is the side of the yellow square on the small-difference hypotenuse. The perimeter is just the great yellow square. The difference of hypotenuse and leg sum is twice the difference of altitude and hypotenuse on the bright hypotenuse, also twice the difference of base and hypotenuse on the zhuan hypotenuse, and also the small difference on the bright hypotenuse and the great difference on the zhuan hypotenuse together.}
\Unit{ceyuan-003.6}{3.6}{明弦勾股和即大差股内減明弦，其較則明弦内減虚股也。勾弦併即髙股，其較則髙股内少二之明勾也。股弦和即邊股内減大差勾，{\zhsmall 又}為邊勾邊弦差，其較則半个虚黄方也。弦較和即大差上勾弦較，其較則虚股也。三事和即股圓差，其較則太虚上勾弦較，{\zhsmall 又}為虚股内減虛黄方也。}{The leg sum on the bright hypotenuse is just the great-difference altitude less the bright hypotenuse; the leg difference is the bright hypotenuse less the void altitude. The sum of base and hypotenuse is just the high altitude; the difference is the high altitude less double the bright base. The sum of altitude and hypotenuse is just the side altitude less the great-difference base, and is also the difference between the side base and side hypotenuse. The difference of altitude and hypotenuse is half the void yellow square. The sum of hypotenuse and leg difference is just the difference of base and hypotenuse in the great-difference triangle; the difference is the void altitude. The perimeter is just the altitude--circle difference. The difference of hypotenuse and leg sum is the difference of base and hypotenuse in the great-void triangle, and is also the void altitude less the void yellow square.}
\Unit{ceyuan-003.7}{3.7}{叀弦上勾股和即小差内減叀弦，其較則虚勾内減叀弦也。勾弦和即底勾内減小差股，{\zhsmall 又}為底股底弦差，其較則半个虚黄方也。股弦和即平勾，其較則平勾内少二个叀股也。弦較和即虛勾，其較則小差上股弦較也。三事和即勾圓差，其較則太虚上股弦較，{\zhsmall 又}為虚勾内減虚黄方也。}{On the zhuan hypotenuse, the leg sum is just the small difference less the zhuan hypotenuse; the leg difference is the void base less the zhuan hypotenuse. The sum of base and hypotenuse is just the bottom base less the small-difference altitude, and is also the difference between the bottom altitude and bottom hypotenuse. The difference of base and hypotenuse is half the void yellow square. The sum of altitude and hypotenuse is just the level base; the difference is the level base less 2 zhuan altitudes. The sum of hypotenuse and leg difference is just the void base; the difference is the difference of altitude and hypotenuse in the small-difference triangle. The perimeter is just the base--circle difference. The difference of hypotenuse and leg sum is the difference of altitude and hypotenuse in the great-void triangle, and is also the void base less the void yellow square.}
\Unit{ceyuan-003.8}{3.8}{前黄廣勾股下：其勾股較，{\zhsmall 又}為大差股上少个小差股，{\zhsmall 又}為中差{\zhsmall 按中差係通勾股較}内少个小差較，{\zhsmall 又}為黄廣股内少一徑。勾弦共，{\zhsmall 又}為兩个底股，{\zhsmall 又}為大股與小差股共。股弦和，{\zhsmall 又}為大弦中差共，{\zhsmall 又}為兩个邊股。股弦差，{\zhsmall 又}為小差上黄方面。}{For the yellow-breadth base and altitude above: the leg difference is also the great-difference altitude less a small-difference altitude, also the middle difference [Siku editors: The middle difference is the through leg difference] less a small-difference leg difference, and also the yellow-breadth altitude less 1 diameter. The sum of base and hypotenuse is also 2 bottom altitudes, and also the great altitude and the small-difference altitude together. The sum of altitude and hypotenuse is also the great hypotenuse and the middle difference together, and also 2 side altitudes. The difference of altitude and hypotenuse is also the side of the yellow square in the small-difference triangle.}
\Unit{ceyuan-003.9}{3.9}{前黄長勾股下：其勾股較，{\zhsmall 又}為大差勾上少个小差勾也，{\zhsmall 又}為圓徑内少个黄長勾。勾弦共，{\zhsmall 又}為兩个底勾，{\zhsmall 又}為大勾與小差勾共。勾弦較，{\zhsmall 又}為大差上黄方靣。股弦共，{\zhsmall 又}為兩个邊勾。}{For the yellow-length base and altitude above: the leg difference is also the great-difference base less a small-difference base, and also the diameter of the circle less a yellow-length base. The sum of base and hypotenuse is also 2 bottom bases, and also the great base and the small-difference base together. The difference of base and hypotenuse is also the side of the yellow square in the great-difference triangle. The sum of altitude and hypotenuse is also 2 side bases.}
\UnitHead{ceyuan-003.10}{3.10}{右五和五較}{The foregoing are the five sums and the five differences.}
\Unit{ceyuan-003.11}{3.11}{大弦為大勾與股圓差共，{\zhsmall 又}為大股與勾圓差共。邊弦乃邊股平勾共，{\zhsmall 又}為大股内減平弦上勾股較。底弦乃底勾髙股共，{\zhsmall 又}為大勾内加一个髙差。黄廣弦為大股内減虚股，{\zhsmall 又}為邊股叀股共。黄長弦乃大勾内減虚勾，{\zhsmall 又}為底勾明勾共。}{The great hypotenuse is the great base and the altitude--circle difference together, and is also the great altitude and the base--circle difference together. The side hypotenuse is the side altitude and the level base together, and is also the great altitude less the leg difference on the level hypotenuse. The bottom hypotenuse is the bottom base and the high altitude together, and is also the great base with 1 high leg difference added. The yellow-breadth hypotenuse is the great altitude less the void altitude, and is also the side and zhuan altitudes together. The yellow-length hypotenuse is the great base less the void base, and is also the bottom and bright bases together.}
\Unit{ceyuan-003.12}{3.12}{髙弦乃大差弦内減明弦，{\zhsmall 又}為明弦虚弦共。平弦乃小差弦内減叀弦，{\zhsmall 又}為叀弦虚弦共。大差弦乃大股内減大差勾，{\zhsmall 又}為髙弦明弦共，{\zhsmall 又}大弦内去黄長弦。小差弦為大勾内減小差股，{\zhsmall 又}為平弦叀弦共，{\zhsmall 又}為大弦内去黄廣弦。極弦乃髙股平勾共，{\zhsmall 又}為平弦明弦共，{\zhsmall 又}為髙弦叀弦共，{\zhsmall 又}為大差弦内減髙平二弦較，{\zhsmall 又}為小差弦内加髙平二弦較。虚弦乃皇極黄方靣，{\zhsmall 又}為明勾叀股共，{\zhsmall 又}為髙弦内減明弦，{\zhsmall 又}為平弦内減叀弦。明弦乃髙弦内減虚弦。叀弦乃平弦内減虚弦。}{The high hypotenuse is the great-difference hypotenuse less the bright hypotenuse, and is also the bright and void hypotenuses together. The level hypotenuse is the small-difference hypotenuse less the zhuan hypotenuse, and is also the zhuan and void hypotenuses together. The great-difference hypotenuse is the great altitude less the great-difference base, also the high and bright hypotenuses together, and also the great hypotenuse less the yellow-length hypotenuse. The small-difference hypotenuse is the great base less the small-difference altitude, also the level and zhuan hypotenuses together, and also the great hypotenuse less the yellow-breadth hypotenuse. The pole hypotenuse is the high altitude and level base together, also the level and bright hypotenuses together, also the high and zhuan hypotenuses together, also the great-difference hypotenuse less the difference between the 2 hypotenuses, high and level, and also the small-difference hypotenuse with the difference between the 2 hypotenuses, high and level, added. The void hypotenuse is the side of the imperial-pole yellow square, also the bright base and zhuan altitude together, also the high hypotenuse less the bright hypotenuse, and also the level hypotenuse less the zhuan hypotenuse. The bright hypotenuse is the high hypotenuse less the void hypotenuse. The zhuan hypotenuse is the level hypotenuse less the void hypotenuse.}
\Unit{ceyuan-003.13}{3.13}{黄廣弦、黄長弦相併為大弦虚弦共也。以此數減于大和，餘即虚和。若以二弦相減，餘即虚弦平弦共也{\zhsmall 按「虚弦平弦共」，此題數偶合，當云「二極差」}。黄廣弦{\zhsmall 又}為大差弦虚弦共。黄長弦{\zhsmall 又}為小差弦虚弦共。以黄長弦減于大勾，餘即虚勾。以黄廣弦減于大股，餘即虚股。}{Adding together the yellow-breadth and yellow-length hypotenuses gives the great and void hypotenuses together. Subtract this quantity from the great leg sum, and the remainder is just the void leg sum. If instead you take the difference of the 2 hypotenuses, the remainder is just the void and level hypotenuses together [Siku editors: ``The void and level hypotenuses together'' agrees by chance with the numbers in this problem; it should read ``twice the pole leg difference'']. The yellow-breadth hypotenuse is also the great-difference and void hypotenuses together. The yellow-length hypotenuse is also the small-difference and void hypotenuses together. Subtract the yellow-length hypotenuse from the great base, and the remainder is just the void base. Subtract the yellow-breadth hypotenuse from the great altitude, and the remainder is just the void altitude.}
\Unit{ceyuan-003.14}{3.14}{邊弦、底弦相併為大弦皇極弦共也。于此併數内減大和，餘為皇極弦内減圓徑也。若以二弦相減，餘即皇極差也。此數同者最多，故{\zhsmall 又}為皇極弦内少个小差弦，{\zhsmall 又}為髙弦平弦較，{\zhsmall 又}為明股内少叀勾，{\zhsmall 又}為大差弦内少皇極弦，{\zhsmall 又}為次差虚差共也。邊弦{\zhsmall 又}為皇極股弦共，{\zhsmall 又}為黄廣弦叀弦共。}{Adding together the side and bottom hypotenuses gives the great and imperial-pole hypotenuses together. Subtract the great leg sum from this sum, and the remainder is the imperial-pole hypotenuse less the diameter of the circle. If instead you take the difference of the 2 hypotenuses, the remainder is just the imperial-pole leg difference. There are more quantities equal to this one than to any other, so it is also the imperial-pole hypotenuse less a small-difference hypotenuse, also the difference of the high and level hypotenuses, also the bright altitude less the zhuan base, also the great-difference hypotenuse less the imperial-pole hypotenuse, and also the secondary difference and void leg difference together. The side hypotenuse is also the imperial-pole altitude and hypotenuse together, and also the yellow-breadth and zhuan hypotenuses together.}
\Unit{ceyuan-003.15}{3.15}{底弦{\zhsmall 又}為皇極勾弦共，{\zhsmall 又}為黄長弦明弦共也。以邊弦減大股，餘為半徑内減平勾，{\zhsmall 又}為平弦内減小差勾也。底弦内減大勾，餘為髙股内減半徑，{\zhsmall 又}為大差股内減髙弦也。}{The bottom hypotenuse is also the imperial-pole base and hypotenuse together, and also the yellow-length and bright hypotenuses together. Subtract the side hypotenuse from the great altitude, and the remainder is the radius less the level base, and is also the level hypotenuse less the small-difference base. Subtract the great base from the bottom hypotenuse, and the remainder is the high altitude less the radius, and is also the great-difference altitude less the high hypotenuse.}
\Unit{ceyuan-003.16}{3.16}{黄廣弦内減邊股即叀股，黄長弦内減底勾即明勾也。}{Subtract the side altitude from the yellow-breadth hypotenuse, and you have just the zhuan altitude; subtract the bottom base from the yellow-length hypotenuse, and you have just the bright base.}
\Unit{ceyuan-003.17}{3.17}{髙弦髙股共即邊股，平弦平勾共即底勾，髙弦髙勾共即底股，平弦平股共即邊勾。}{The high hypotenuse and high altitude together are just the side altitude, the level hypotenuse and level base together are just the bottom base, the high hypotenuse and high base together are just the bottom altitude, and the level hypotenuse and level altitude together are just the side base.}
\Unit{ceyuan-003.18}{3.18}{上髙弦減于通股，餘即邊股内減叀股也。下平弦減于通勾，餘即邊勾内減明勾也。髙弦、平弦相併，即大弦内少个皇極弦也；若以相併數減於大和，餘為皇極弦圓徑共也。髙弦、平弦相減，餘即皇極差也，{\zhsmall 又}為皇極弦上減小差弦也；若以相減數却加于相併數，即黄廣弦也。}{Subtract the upper high hypotenuse from the through altitude, and the remainder is just the side altitude less the zhuan altitude {\zhsmall [this edition: the calculation gives the bright altitude, \(600-255=480-135\)]}. Subtract the lower level hypotenuse from the through base, and the remainder is just the side base less the bright base. Add together the high and level hypotenuses, and you have just the great hypotenuse less an imperial-pole hypotenuse; if instead you subtract their sum from the great leg sum, the remainder is the imperial-pole hypotenuse and the diameter of the circle together. Take the difference of the high and level hypotenuses, and you have just the imperial-pole leg difference, which is also the imperial-pole hypotenuse less the small-difference hypotenuse. If you then add their difference to their sum, you have just the yellow-breadth hypotenuse.}
\Unit{ceyuan-003.19}{3.19}{髙弦内減明股得半徑，平弦内減叀勾亦同上。皇極勾上加明弦為皇極弦，皇極股上加叀弦亦同上。}{Subtract the bright altitude from the high hypotenuse, obtaining the radius; subtracting the zhuan base from the level hypotenuse gives the same as above. Adding the bright hypotenuse to the imperial-pole base gives the imperial-pole hypotenuse; adding the zhuan hypotenuse to the imperial-pole altitude likewise gives the same.}
\Unit{ceyuan-003.20}{3.20}{皇極弦：得極勾即底弦；得極股即邊弦；内去極勾即明弦；去極股即叀弦；減于通弦即極和；得虚弦亦同上；内去虚弦即明弦叀弦共；去虚黄即明和叀和共也；去城徑即傍差；内加極差即大差弦；去極差即小差弦；加角差即兩个髙股；減角差即二平勾。}{The imperial-pole hypotenuse: add the pole base for the bottom hypotenuse; add the pole altitude for the side hypotenuse; subtract the pole base from it for the bright hypotenuse; subtract the pole altitude for the zhuan hypotenuse; subtract it from the through hypotenuse for the pole leg sum; adding the void hypotenuse gives the same; subtract the void hypotenuse from it for the bright and zhuan hypotenuses together; subtract the void yellow side for the bright and zhuan leg sums together; subtract the diameter of the city for the adjacent difference; add the pole leg difference for the great-difference hypotenuse; subtract the pole leg difference for the small-difference hypotenuse; add the corner difference for 2 high altitudes; subtract the corner difference for 2 level bases.}
\Unit{ceyuan-003.21}{3.21}{太虛弦：加入極弦為極和；極弦内去之即明叀二弦共；再去之則明大差叀小差併也；加于大差弦即黄廣弦；加于小差弦即黄長弦；内去明勾則叀勾；加明勾為圓徑内少虛黄叀股共；加入明股為明和叀股共；減于明股即明較内去叀股；加入明弦為極股；減于明弦為明大差叀小差内少个叀弦；加于明和即兩个虚弦一个髙差共也；減于明和即髙差也。}{The great-void hypotenuse: add it to the pole hypotenuse for the pole leg sum; subtract it from the pole hypotenuse for the 2 hypotenuses, bright and zhuan, together; subtract it again for the bright great difference and the zhuan small difference added together; add it to the great-difference hypotenuse for the yellow-breadth hypotenuse; add it to the small-difference hypotenuse for the yellow-length hypotenuse; subtract the bright base from it for the zhuan base {\zhsmall [this edition: the calculation gives the zhuan altitude, \(102-72=30\)]}; add the bright base and you have the diameter of the circle less the void yellow side and the zhuan altitude together; add it to the bright altitude for the bright leg sum and zhuan altitude together; subtract it from the bright altitude and you have the bright leg difference less the zhuan altitude; add it to the bright hypotenuse for the pole altitude; subtract it from the bright hypotenuse and you have the bright great difference and zhuan small difference less a zhuan hypotenuse; add it to the bright leg sum for 2 void hypotenuses and 1 high leg difference together; subtract it from the bright leg sum for the high leg difference.}
\Unit{ceyuan-003.22}{3.22}{内去叀勾即明勾叀較共，{\zhsmall 又}為叀股平差共；加于叀勾即叀和明勾共；加于叀股為二虚弦内少明勾，{\zhsmall 又}為圓徑内少虚黄明勾共；内減叀股即明勾；内加叀弦即極勾；減于叀弦為明勾内少个叀小差；加入叀和即兩个虚弦内少个平差也；内減叀和即平差也；加入明叀二和共即極和内少个虚黄也；若減於明叀二和共即明股叀勾共也；減于髙弦即明弦；減于平弦即叀弦；加于角差即二明勾一極差也；減于角差即一極差二叀股較也；得傍差即明股叀勾共；内減傍差即太虚三事和内去了極雙差也{\zhsmall 按雙差係勾弦差股弦差}；内加虚差即二明勾；内減虚差即二叀股；内加虚黄方即虚和；内減虚黄方即太虚大小差併也。}{Subtract the zhuan base from it for the bright base and zhuan leg difference together, which is also the zhuan altitude and level leg difference together; add it to the zhuan base for the zhuan leg sum and bright base together; add it to the zhuan altitude for 2 void hypotenuses less the bright base, which is also the diameter of the circle less the void yellow side and bright base together; subtract the zhuan altitude from it for the bright base; add the zhuan hypotenuse to it for the pole base; subtract it from the zhuan hypotenuse {\zhsmall [this edition: the other way round: \(102-34=68=72-4\)]} for the bright base less a zhuan small difference; add it to the zhuan leg sum for 2 void hypotenuses less a level leg difference; subtract the zhuan leg sum from it for the level leg difference; add it to the 2 leg sums, bright and zhuan, together for the pole leg sum less a void yellow side; if instead you subtract it from the 2 leg sums, bright and zhuan, together, you have the bright altitude and zhuan base together; subtract it from the high hypotenuse for the bright hypotenuse; subtract it from the level hypotenuse for the zhuan hypotenuse; add it to the corner difference for 2 bright bases and 1 pole leg difference; subtract it from the corner difference for the difference between 1 pole leg difference and 2 zhuan altitudes; add the adjacent difference for the bright altitude and zhuan base together; subtract the adjacent difference from it for the great-void perimeter less the pole double difference [Siku editors: The double difference is the difference of base and hypotenuse and the difference of altitude and hypotenuse together]; add the void leg difference to it for 2 bright bases; subtract the void leg difference from it for 2 zhuan altitudes; add the void yellow square to it for the void leg sum; subtract the void yellow square from it for the great and small differences of the great-void triangle added together.}
\UnitHead{ceyuan-003.23}{3.23}{右諸弦}{The foregoing are the various hypotenuses.}
\Unit{ceyuan-003.24}{3.24}{大差弦、小差弦共即兩个極弦也，以兩个極差為之較。大差差、小差差共即兩个極差也，以兩个傍差為之較。大差上大差、小差上大差共即兩个明弦也，以兩个明差為之較。大差上小差、小差上小差共即兩个叀弦也，以兩个叀差為之較。大差黄{\zhsmall 按即二明勾}、小差黄{\zhsmall 按即二叀股}數共即兩个極黄{\zhsmall 按即二虚弦}也，以兩个虚差為之較。大差勾、小差勾共即兩个極勾也，以兩个平差為之較。大差股、小差股共即兩个極股也，以兩个髙差為之較。二和共為二極和，以二角差為之較。}{The great-difference and small-difference hypotenuses together are 2 times the pole hypotenuse; their difference is 2 times the pole leg difference. The great-difference and small-difference leg differences together are 2 times the pole leg difference; their difference is 2 times the adjacent difference. The great differences in the great-difference and small-difference triangles together are 2 times the bright hypotenuse; their difference is 2 times the bright leg difference. The small differences in the great-difference and small-difference triangles together are 2 times the zhuan hypotenuse; their difference is 2 times the zhuan leg difference. The great-difference yellow [Siku editors: That is, 2 times the bright base] and the small-difference yellow [Siku editors: That is, 2 times the zhuan altitude] together are 2 times the pole yellow [Siku editors: That is, 2 times the void hypotenuse]; their difference is 2 times the void leg difference. The great-difference and small-difference bases together are 2 times the pole base; their difference is 2 times the level leg difference. The great-difference and small-difference altitudes together are 2 times the pole altitude; their difference is 2 times the high leg difference. The 2 leg sums together are 2 times the pole leg sum; their difference is 2 times the corner difference.}
\Unit{ceyuan-004.1}{4.1}{大差上弦較較即圓徑，小差上弦較和亦同上。大差上小差即虚勾，小差上大差即虚股也。大差弦與明勾共即邊股，小差弦與叀股共即底勾也。大差弦内減中差即黄長勾{\zhsmall 按：「勾」應作「股」}；小差弦内加中差即黄廣股也{\zhsmall 按：「股」應作「勾」}。大股内減小差股即黄廣股，大勾内減大差勾即黄長勾也。虚弦得虛股即大差勾，虚弦得虚勾即小差股也。明段弦較和即大差上勾弦較，明段弦較較即小差上勾弦較也；叀段弦較和即大差上股弦較，叀段弦較較即小差上股弦較也。}{In the great-difference triangle the difference of the hypotenuse and the leg difference is the diameter of the circle; in the small-difference triangle the sum of the hypotenuse and the leg difference is the same. The small difference in the great-difference triangle is the void base; the great difference in the small-difference triangle is the void altitude. The great-difference hypotenuse and bright base together are the side altitude; the small-difference hypotenuse and zhuan altitude together are the bottom base. Subtract the middle difference from the great-difference hypotenuse for the yellow-length base [Siku editors: ``Base'' should read ``altitude''] {\zhsmall [this edition: the text is right: \(408-280=128\), the yellow-length base]}; add the middle difference to the small-difference hypotenuse for the yellow-breadth altitude [Siku editors: ``Altitude'' should read ``base''] {\zhsmall [this edition: the text is right: \(170+280=450\), the yellow-breadth altitude]}. The great altitude less the small-difference altitude is the yellow-breadth altitude; the great base less the great-difference base is the yellow-length base. The void hypotenuse plus the void altitude is the great-difference base; the void hypotenuse plus the void base is the small-difference altitude. In the bright piece, the sum of the hypotenuse and the leg difference is the difference of the base and the hypotenuse in the great-difference triangle, and the difference of the hypotenuse and the leg difference is the difference of the base and the hypotenuse in the small-difference triangle. In the zhuan piece, the sum of the hypotenuse and the leg difference is the difference of the altitude and the hypotenuse in the great-difference triangle, and the difference of the hypotenuse and the leg difference is the difference of the altitude and the hypotenuse in the small-difference triangle.}
\Unit{ceyuan-004.2}{4.2}{大差勾内減虚弦，餘即虚股；小差股内減虚弦，餘即虚勾也。以大差和減大股，即虚勾；以小差和減大勾，即虚股也。以大差差減圓徑，即明勾；此差若多於圓徑，則内減圓徑，餘即虚勾也{\zhsmall 按：此條因題數偶合而誤，若勾股差甚大甚小者，皆不能合}。以小差差減圓徑，即小差弦也。大差弦上加一徑，即大股上加虚勾也；小差弦上加一徑，即大勾上加虚股也。大差股内減髙弦，餘即髙股内減半徑；平弦内減小差勾，餘即半徑内減平勾也。大差内減虚差，即二明差；小差内減虚差，即二叀差也。}{Subtract the void hypotenuse from the great-difference base, and the remainder is the void altitude; subtract the void hypotenuse from the small-difference altitude, and the remainder is the void base. Subtract the great-difference leg sum from the great altitude for the void base; subtract the small-difference leg sum from the great base for the void altitude. Subtract the great-difference leg difference from the diameter of the circle for the bright base. If this leg difference is greater than the diameter of the circle, subtract the diameter of the circle from it instead, and the remainder is the void base [Siku editors: This entry is wrong because the numbers in the problem happen to fit. If the difference of the base and altitude is very large or very small, neither case fits]. Subtract the small-difference leg difference from the diameter of the circle for the small-difference hypotenuse. Add 1 diameter to the great-difference hypotenuse, and you have the great altitude plus the void base; add 1 diameter to the small-difference hypotenuse, and you have the great base plus the void altitude. The great-difference altitude less the high hypotenuse leaves the high altitude less the radius; the level hypotenuse less the small-difference base leaves the radius less the level base. Subtract the void leg difference from the great-difference leg difference for 2 times the bright leg difference; subtract it from the small-difference leg difference for 2 times the zhuan leg difference.}
\Unit{ceyuan-004.3}{4.3}{大弦内減大差股、小差勾共，即圓徑；三事和内減二之大差股、小差勾共，即三个圓徑也。}{Subtract the great-difference altitude and small-difference base together from the great hypotenuse, and you have the diameter of the circle. Subtract double their sum from the perimeter, and you have 3 diameters of the circle.}
\Unit{ceyuan-004.4}{4.4}{大差勾、小差股相併，名「混同」，即一圓徑、一虚弦也；若以相減，即虚差也。}{When you add the great-difference base and the small-difference altitude together, it is called ``the mingled sum,'' which is one diameter of the circle and one void hypotenuse. If you subtract one from the other, that is the void leg difference.}
\Unit{ceyuan-004.5}{4.5}{大差和、小差和二數相併，即大弦、虚弦共也；二數相減，即中差、虚差共也。{\zhsmall 又}半之併數，即為極弦、虚弦共也；{\zhsmall 又}為髙弦、平弦共；{\zhsmall 又}為皇極勾股共也。}{Add the 2 quantities, the great-difference and small-difference leg sums, and you have the great and void hypotenuses together. Subtract one from the other, and you have the middle difference and void leg difference together. Also half their sum is the pole and void hypotenuses together; also the high and level hypotenuses together; also the imperial-pole base and altitude together.}
\Unit{ceyuan-004.6}{4.6}{大差差、小差差二數相併，即兩个皇極差，{\zhsmall 又}為大差弦内減小差弦也；二數相減而半之，即是皇極弦上減圓徑也{\zhsmall 即傍差}。}{Add the 2 quantities, the great-difference and small-difference leg differences, and you have 2 times the imperial-pole leg difference, also the great-difference hypotenuse less the small-difference hypotenuse. Subtract one quantity from the other and halve the result, and you have the imperial-pole hypotenuse less the diameter of the circle (that is, the adjacent difference).}
\UnitHead{ceyuan-004.7}{4.7}{右大小差}{This covers the great and small differences.}
\Unit{ceyuan-004.8}{4.8}{大差差、小差差、虚差共為一个通差；髙、平、極三差共，亦同上；明、叀、虚三差共為一个極差也。諸黄方面亦倣此。}{The great-difference, small-difference, and void leg differences together make 1 through leg difference. The 3 leg differences, high, level, and pole, together give the same. The 3 leg differences, bright, zhuan, and void, together make 1 pole leg difference. The sides of the various yellow squares follow the same pattern.}
\Unit{ceyuan-004.9}{4.9}{邊黄内減底黄，即虚差；黄廣黄内減黄長黄，即二虚差；髙黄内減平黄，即虚差，蓋髙黄即虚股，平黄即虚勾也；大差黄内減小差黄，即二虚差，蓋大差黄即二明勾，小差黄即二叀股也；明黄内減叀黄，餘即虚差。叀弦上三差合成一个虚黄方。}{The side yellow less the bottom yellow is the void leg difference. The yellow-breadth yellow less the yellow-length yellow is 2 times the void leg difference. The high yellow less the level yellow is the void leg difference, since the high yellow is the void altitude and the level yellow is the void base. The great-difference yellow less the small-difference yellow is 2 times the void leg difference, since the great-difference yellow is 2 times the bright base and the small-difference yellow is 2 times the zhuan altitude. Subtract the zhuan yellow from the bright yellow, and what remains is the void leg difference. The 3 differences on the zhuan hypotenuse make up 1 void yellow square.}
\Unit{ceyuan-004.10}{4.10}{髙差内減平差為傍差，邊差内減底差亦同上，明差内減叀差亦同上；大差差内減小差差為二旁差，黄廣差内減黄長差亦同上。}{Subtract the level leg difference from the high leg difference for the adjacent difference. Subtracting the bottom leg difference from the side leg difference gives the same, as does subtracting the zhuan leg difference from the bright leg difference. Subtracting the small-difference leg difference from the great-difference leg difference gives 2 times the adjacent difference, as does subtracting the yellow-length leg difference from the yellow-breadth leg difference.}
\Unit{ceyuan-004.11}{4.11}{極雙差即明、叀二弦共。内加虚雙差，即明、叀二和共；内減虚雙差，即明雙差、叀雙差共也；内加旁差，即極弦内少个虚弦旁差差；内減旁差，即虚和也；内加虚差，即極弦内少二叀股；内減虚差，則極弦内少二明勾也。}{The pole double difference is the 2 hypotenuses, bright and zhuan, together. Add the void double difference to it for the sum of the 2 leg sums, bright and zhuan; subtract the void double difference for the bright and zhuan double differences together. Add the adjacent difference, and you have the pole hypotenuse less 1 difference between the void hypotenuse and the adjacent difference; subtract the adjacent difference, and you have the void leg sum. Add the void leg difference, and you have the pole hypotenuse less 2 times the zhuan altitude; subtract the void leg difference, and you have the pole hypotenuse less 2 times the bright base.}
\Unit{ceyuan-004.12}{4.12}{極差内加旁差為大差差，内減旁差為小差差也；内加虚差即角差，内減虚差即次差也。倍極差為大差差、小差差共，則倍旁差為之較；倍極弦為大差弦、小差弦共，倍極差為之較。以極差為明差、平差共，則以蓌差為之較；以極差為髙差、叀差共，則以蓌和為之較。副置蓌和，上加蓌差而半之，即旁差也；減蓌差而半之，則虛差也。極差内減二之平差，得蓌差。}{Add the adjacent difference to the pole leg difference for the great-difference leg difference; subtract it for the small-difference leg difference. Add the void leg difference for the corner difference; subtract it for the secondary difference. Double the pole leg difference and you have the great-difference and small-difference leg differences together, with double the adjacent difference as their difference. Double the pole hypotenuse and you have the great-difference and small-difference hypotenuses together, with double the pole leg difference as their difference. Take the pole leg difference as the bright and level leg differences together, and the cuo difference is their difference. Take it as the high and zhuan leg differences together, and the cuo sum is their difference. Set out the cuo sum in duplicate. Add the cuo difference to one copy and halve for the adjacent difference; subtract the cuo difference from the other and halve for the void leg difference. Subtract double the level leg difference from the pole leg difference, and you have the cuo difference.}
\Unit{ceyuan-004.13}{4.13}{角差内加旁差為二髙差，内減旁差即二平差也；内加明、叀二差併而半之得極差，内減明、叀二差而半之則虚差也；内加極差則通差，内減極差則虚差也。}{Add the adjacent difference to the corner difference for 2 times the high leg difference; subtract it for 2 times the level leg difference. Add the sum of the 2 leg differences, bright and zhuan, and halve for the pole leg difference; subtract the 2 leg differences, bright and zhuan, and halve for the void leg difference. Add the pole leg difference for the through leg difference; subtract it for the void leg difference.}
\Unit{ceyuan-004.14}{4.14}{以虚差減於明和，為明、叀二股共；以虚差加於叀和，為明、叀二勾共也。又副置二和共，上加次差而半之，即明、叀二股共；減次差而半之，即明、叀二勾共也。明、叀二股共，以髙差為之較；明、叀二勾共，以平差為之較。}{Subtract the void leg difference from the bright leg sum for the sum of the 2 altitudes, bright and zhuan; add the void leg difference to the zhuan leg sum for the sum of the 2 bases, bright and zhuan. Again, set out the sum of the 2 leg sums in duplicate. Add the secondary difference to one copy and halve for the sum of the 2 altitudes, bright and zhuan; subtract the secondary difference from the other and halve for the sum of the 2 bases, bright and zhuan. The 2 altitudes, bright and zhuan, have the high leg difference as their difference; the 2 bases, bright and zhuan, have the level leg difference as theirs.}
\Unit{ceyuan-004.15}{4.15}{以髙差減明和即虚弦，以平差加叀和亦同上；以髙差減髙股即半徑，以平差加平勾亦同上；以髙差減大差差即明差，以平差減小差差即叀差也；以髙差減大差即髙弦，以平差加小差即平弦也。二之平差内去虚差，餘即小差差；去二虚差，即兩个叀差。}{Subtract the high leg difference from the bright leg sum for the void hypotenuse; adding the level leg difference to the zhuan leg sum gives the same. Subtract the high leg difference from the high altitude for the radius; adding the level leg difference to the level base gives the same. Subtract the high leg difference from the great-difference leg difference for the bright leg difference; subtract the level leg difference from the small-difference leg difference for the zhuan leg difference. Subtract the high leg difference from the great difference for the high hypotenuse; add the level leg difference to the small difference for the level hypotenuse. From double the level leg difference, take away the void leg difference and what remains is the small-difference leg difference; take away 2 times the void leg difference and what remains is 2 times the zhuan leg difference.}
\Unit{ceyuan-004.16}{4.16}{髙股即半徑上股方差，平勾即半徑上勾方差，故髙勾、平股共為全徑也。黄廣股即全徑上股方差，黄長勾即全徑上勾方差，故黄廣勾、黄長股共數為兩个全徑也。}{The high altitude is the altitude--square difference on the radius, and the level base is the base--square difference on the radius, so the high base and level altitude together make the full diameter. The yellow-breadth altitude is the altitude--square difference on the full diameter, and the yellow-length base is the base--square difference on the full diameter, so the yellow-breadth base and yellow-length altitude together make 2 full diameters.}
\Unit{ceyuan-004.17}{4.17}{邊弦内減底弦，即皇極差。邊股内減底股，即髙差，{\zhsmall 又}為底弦内減大勾。邊勾内減底勾，即平差，{\zhsmall 又}為大股内減邊弦也。}{The side hypotenuse less the bottom hypotenuse is the imperial-pole leg difference. The side altitude less the bottom altitude is the high leg difference, also the bottom hypotenuse less the great base. The side base less the bottom base is the level leg difference, also the great altitude less the side hypotenuse.}
\Unit{ceyuan-004.18}{4.18}{大勾減底弦，餘即半徑，為勾之中差也；大股内減邊弦，餘即半徑，為股之中差也。邊股、底勾相併，即大弦；若以相減，即通中差也。}{Subtract the bottom hypotenuse {\zhsmall [this edition: the calculation gives the bottom base, \(320-200=120\)]} from the great base. What remains is the radius, the middle difference for the base. Subtract the side hypotenuse {\zhsmall [this edition: the calculation gives the side altitude, \(600-480=120\)]} from the great altitude. What remains is the radius, the middle difference for the altitude. Add the side altitude and bottom base together, and you have the great hypotenuse; subtract one from the other instead, and you have the through middle difference.}
\Unit{ceyuan-004.19}{4.19}{二髙股、一虚差合成一个股圓差，二平勾、一虚差合成一个勾圓差{\zhsmall 按：此二條誤，當云「二明股、一虚股合成一个股圓差；二叀勾、一虚勾合成一个勾圓差」也}。}{2 high altitudes and 1 void leg difference make up 1 altitude--circle difference; 2 level bases and 1 void leg difference make up 1 base--circle difference [Siku editors: Both entries are wrong. They should read: ``2 bright altitudes and 1 void altitude make up 1 altitude--circle difference; 2 zhuan bases and 1 void base make up 1 base--circle difference.'']}
\Unit{ceyuan-004.20}{4.20}{明雙差亦為明、叀二大差，其較則明差也；叀雙差亦為明、叀二小差，其較則叀差也。明雙差内減明差，即虚黄；叀雙差上加叀差，亦同上。以明雙差加明和，即兩明弦；以叀雙差加叀和，則兩叀弦也。以明雙差減明和而半之，即明黄，{\zhsmall 又}為虚大差；以叀雙差減於叀和而半之，即叀黄，{\zhsmall 又}為虚小差也。以虚大差減明和，即為明弦；以虚小差減叀和，即叀弦也。明雙差、叀雙差相較，則次差也。明雙差、叀雙差相併，加於明、叀二和共，則為兩个極雙差；若以減於明、叀二和共，則為兩个虚雙差也。明雙差上加虚雙差，即明、叀二股共；叀雙差上加虚雙，即明、叀二勾共也。}{The bright double difference is also the sum of the 2 great differences, bright and zhuan, with the bright leg difference as their difference. The zhuan double difference is also the sum of the 2 small differences, bright and zhuan, with the zhuan leg difference as their difference. Subtract the bright leg difference from the bright double difference for the void yellow; adding the zhuan leg difference to the zhuan double difference gives the same. Add the bright double difference to the bright leg sum for 2 times the bright hypotenuse; add the zhuan double difference to the zhuan leg sum for 2 times the zhuan hypotenuse. Subtract the bright double difference from the bright leg sum and halve, and you have the bright yellow, also the void great difference. Subtract the zhuan double difference from the zhuan leg sum and halve, and you have the zhuan yellow, also the void small difference. Subtract the void great difference from the bright leg sum for the bright hypotenuse, and the void small difference from the zhuan leg sum for the zhuan hypotenuse. The difference between the bright and zhuan double differences is the secondary difference. Add the bright and zhuan double differences together and add them to the sum of the 2 leg sums, bright and zhuan, for 2 times the pole double difference. Subtract them from the sum of the 2 leg sums, bright and zhuan, instead, and you have 2 times the void double difference. Add the void double difference to the bright double difference for the sum of the 2 altitudes, bright and zhuan; add the void double difference to the zhuan double difference for the sum of the 2 bases, bright and zhuan.}
\Unit{ceyuan-004.21}{4.21}{以明、叀二股共為明弦、叀黄共，則髙差、虚黄共為之較{\zhsmall 按：明弦又叀黄較}；為明大小差、虚大小差共，則明、叀二股共内去兩个虚雙差為之較也{\zhsmall 按：明大小差、虚大小差之較}。以明、叀二勾共為叀弦、明黄共，則以平差、虚黄較為之較；{\zhsmall 又}為叀大小差、虚大小差共，則明、叀二勾共内減兩个虚大小差為之較也{\zhsmall 按：虚大小差、叀大小差之較}。}{Take the sum of the 2 altitudes, bright and zhuan, as the bright hypotenuse and zhuan yellow together, and their difference is the high leg difference and void yellow together [Siku editors: The difference between the bright hypotenuse and the zhuan yellow]. Take it as the bright great and small differences together with the void great and small differences, and their difference is the sum of the 2 altitudes, bright and zhuan, less 2 times the void double difference [Siku editors: The difference between the bright great and small differences together and the void great and small differences together]. Take the sum of the 2 bases, bright and zhuan, as the zhuan hypotenuse and bright yellow together, and their difference is the difference between the level leg difference and the void yellow. Also take it as the zhuan great and small differences together with the void great and small differences, and their difference is the sum of the 2 bases, bright and zhuan, less 2 times the sum of the void great and small differences {\zhsmall [this edition: the other way round: \(132-88=44=66-22\)]} [Siku editors: The difference between the void great and small differences together and the zhuan great and small differences together].}
\Unit{ceyuan-004.22}{4.22}{明、叀二和共内減旁差，即二虚弦；虚弦内加旁差，明股、叀勾共也。}{Subtract the adjacent difference from the sum of the 2 leg sums, bright and zhuan, for 2 times the void hypotenuse. Add the adjacent difference to the void hypotenuse, and you have the bright altitude and zhuan base together.}
\Unit{ceyuan-004.23}{4.23}{明和内去平差，即明股、叀勾共；叀和上加髙差，亦同上也。明和内去髙差，即虚弦；叀和上加平差，亦同上。明弦内去髙差，即虚勾；叀弦上加平差，即虚股也。明股内去叀股，即髙差；去叀勾，則極差也。明勾内去叀股，即虚差；去叀勾，則平差也。}{The bright leg sum less the level leg difference is the bright altitude and zhuan base together; the zhuan leg sum plus the high leg difference gives the same. The bright leg sum less the high leg difference is the void hypotenuse; the zhuan leg sum plus the level leg difference gives the same. The bright hypotenuse less the high leg difference is the void base; the zhuan hypotenuse plus the level leg difference is the void altitude. Subtract the zhuan altitude from the bright altitude for the high leg difference; subtract the zhuan base from it for the pole leg difference. Subtract the zhuan altitude from the bright base for the void leg difference; subtract the zhuan base from it for the level leg difference.}
\Unit{ceyuan-004.24}{4.24}{明、叀二股併内減虚弦，即明差；明、叀二勾併減於虚弦，即叀差。}{Subtract the void hypotenuse from the sum of the 2 altitudes, bright and zhuan, and you have the bright leg difference. Subtract the sum of the 2 bases, bright and zhuan, from the void hypotenuse, and you have the zhuan leg difference.}
\Unit{ceyuan-004.25}{4.25}{明、叀二和共，{\zhsmall 又}為明、叀二弦共與明、叀二黄共數也，其較則明雙差、叀雙差共數也。其明、叀二和共數内減旁差，即二虚弦也；若内減虚雙差，即明、叀二弦共也。}{The sum of the 2 leg sums, bright and zhuan, is also the sum of the 2 hypotenuses, bright and zhuan, and the 2 yellows, bright and zhuan. The difference between those totals is the bright and zhuan double differences together. From the sum of the 2 leg sums, bright and zhuan, subtract the adjacent difference, and you have 2 times the void hypotenuse; subtract the void double difference instead, and you have the 2 hypotenuses, bright and zhuan, together.}
\Unit{ceyuan-004.26}{4.26}{極弦得極差為大差弦，大差弦内減明和，則髙弦内減虚大差也；内減極差則為小差弦，小差弦内減叀和，則是平弦内減虚小差也。又大差弦内減明和與髙股共，餘則為虚勾不及明勾數；小差弦内減叀和與平勾共，餘則為叀股不及虚股數也。}{Add the pole leg difference to the pole hypotenuse for the great-difference hypotenuse. Subtract the bright leg sum from the great-difference hypotenuse, and you have the high hypotenuse less the void great difference. Subtract the pole leg difference from the pole hypotenuse for the small-difference hypotenuse. Subtract the zhuan leg sum from the small-difference hypotenuse, and you have the level hypotenuse less the void small difference. Again, subtract the bright leg sum and high altitude together from the great-difference hypotenuse, and what remains is how much the void base falls short of the bright base. Subtract the zhuan leg sum and level base together from the small-difference hypotenuse, and what remains is how much the zhuan altitude falls short of the void altitude.}
\UnitHead{ceyuan-004.27}{4.27}{右諸差}{This covers the various differences.}
\Unit{ceyuan-004.28}{4.28}{邊勾邊股差，{\zhsmall 又}為皇極差與髙差共也，{\zhsmall 又}為邊弦内去大勾也。邊勾邊弦共，{\zhsmall 又}為大勾邊股共。邊勾邊弦較，{\zhsmall 又}為大差弦内減半徑也。邊股邊弦較，{\zhsmall 又}為叀股弦和。}{The difference between the side base and side altitude is also the imperial-pole leg difference and the high leg difference together, and also the side hypotenuse less the great base. The sum of the side base and side hypotenuse is also the great base and side altitude together. The difference of the side base and side hypotenuse is also the great-difference hypotenuse less the radius. The difference of the side altitude and side hypotenuse is also the sum of the altitude and hypotenuse in the zhuan triangle.}
\Unit{ceyuan-004.29}{4.29}{底勾底股差，{\zhsmall 又}為皇極差、平差共，{\zhsmall 又}為大股内去底弦，{\zhsmall 又}為髙股内去底小差。底勾底弦共，為大弦内少个底股大勾差。底勾底弦較，{\zhsmall 又}為明弦上勾弦和。底股底弦共，與邊勾邊弦共同。底股底弦較，{\zhsmall 又}為底勾内少小差股也。}{The difference between the bottom base and bottom altitude is also the imperial-pole and level leg differences together, also the great altitude less the bottom hypotenuse, and also the high altitude less the bottom small difference. The sum of the bottom base and bottom hypotenuse is the great hypotenuse less 1 difference between the bottom altitude and great base. The difference of the bottom base and bottom hypotenuse is also the sum of the base and hypotenuse in the bright triangle. The sum of the bottom altitude and bottom hypotenuse is the same as the sum of the side base and side hypotenuse. The difference of the bottom altitude and bottom hypotenuse is also the bottom base less the small-difference altitude.}
\Unit{ceyuan-004.30}{4.30}{邊股内減髙弦，餘則髙股；内減大差弦，餘則明勾；内減底弦，即底股内減大勾也，{\zhsmall 又}為髙弦内減底勾也。}{Subtract the high hypotenuse from the side altitude, and the remainder is the high altitude. Subtract the great-difference hypotenuse, and the remainder is the bright base. Subtract the bottom hypotenuse, and you have the bottom altitude less the great base, also the high hypotenuse less the bottom base.}
\Unit{ceyuan-004.31}{4.31}{底勾内減平弦，餘即平勾；内減小差弦，餘即叀股。以底勾減於邊弦，餘即大股内減邊勾也，{\zhsmall 又}為邊股内減平弦也。}{Subtract the level hypotenuse from the bottom base, and the remainder is the level base. Subtract the small-difference hypotenuse, and the remainder is the zhuan altitude. Subtract the bottom base from the side hypotenuse, and what remains is the great altitude less the side base, also the side altitude less the level hypotenuse.}
\Unit{ceyuan-004.32}{4.32}{邊弦内減底股與底弦内減邊勾，同為皇極弦内減半徑也。}{The side hypotenuse less the bottom altitude and the bottom hypotenuse less the side base both give the imperial-pole hypotenuse less the radius.}
\Unit{ceyuan-004.33}{4.33}{皇極勾内減明勾，餘即平勾也；若減叀勾，即半徑也，倍之則為底勾、明勾共。皇極股内減叀股，餘即髙股也；若減明股，餘即半徑也，倍之則為邊股、叀股共也。}{Subtract the bright base from the imperial-pole base, and the remainder is the level base. Subtract the zhuan base instead, and you have the radius. Double the imperial-pole base, and you have the bottom and bright bases together. Subtract the zhuan altitude from the imperial-pole altitude, and the remainder is the high altitude. Subtract the bright altitude instead, and the remainder is the radius. Double the imperial-pole altitude, and you have the side and zhuan altitudes together.}
\Unit{ceyuan-004.34}{4.34}{明股得虚股即髙股，明勾得虚勾即半徑，叀股得虚股即半徑，叀勾得虚勾即平勾也。髙弦内減髙股，即叀股；平弦内減平勾，即明勾也。明弦内減明差，即虚股；叀弦内加叀差，即虚勾也。髙股即虚、明二股共，平勾即虚、叀二勾共也。明弦、明勾併數與髙股同，叀弦、叀股併數與平勾同也。}{The bright altitude plus the void altitude is the high altitude; the bright base plus the void base is the radius. The zhuan altitude plus the void altitude is the radius; the zhuan base plus the void base is the level base. The high hypotenuse less the high altitude is the zhuan altitude; the level hypotenuse less the level base is the bright base. The bright hypotenuse less the bright leg difference is the void altitude; the zhuan hypotenuse plus the zhuan leg difference is the void base. The high altitude is the 2 altitudes, void and bright, together; the level base is the 2 bases, void and zhuan, together. The bright hypotenuse and bright base added together give the high altitude; the zhuan hypotenuse and zhuan altitude added together give the level base.}
\Unit{ceyuan-004.35}{4.35}{明股、叀勾相倂減於極弦，即虚和，{\zhsmall 又}為極黄、虚黄共數也。}{Add the bright altitude and zhuan base together and subtract them from the pole hypotenuse. This gives the void leg sum, also the pole and void yellows together.}
\Unit{ceyuan-005.1}{5.1}{明叀二弦併，内減叀雙差，即明叀二股併；内減明雙差，即明叀二勾併；内加虚弦，即極弦；内減虚弦，即明大差、叀小差併也。}{Add the 2 hypotenuses, bright and zhuan, together. Subtract the zhuan double difference for the sum of the 2 altitudes, bright and zhuan; subtract the bright double difference for the sum of the 2 bases, bright and zhuan. Add the void hypotenuse for the pole hypotenuse; subtract the void hypotenuse for the bright great difference and zhuan small difference together.}
\Unit{ceyuan-005.2}{5.2}{以明和為明弦、明黄共，則明雙差為之較；以叀和為叀弦、叀黄共，則叀雙差為之較也。明和{\zhsmall 又}為髙差、虚弦共，{\zhsmall 又}為極差與明叀二勾共數。叀和{\zhsmall 又}為平差少於虚弦數，{\zhsmall 又}為極差少於明叀二股數。}{Take the bright leg sum as the bright hypotenuse and bright yellow together, and the bright double difference is their difference. Take the zhuan leg sum as the zhuan hypotenuse and zhuan yellow together, and the zhuan double difference is their difference. The bright leg sum is also the high leg difference and void hypotenuse together, and also the pole leg difference and the 2 bases, bright and zhuan, together. The zhuan leg sum is also how much the level leg difference falls short of the void hypotenuse, and also how much the pole leg difference falls short of the sum of the 2 altitudes, bright and zhuan.}
\Unit{ceyuan-005.3}{5.3}{半之三事和，内加半黄方，即勾股共；若減之，則弦也。半圓徑内加半虚黄，即虚和；減半虚黄，即虚弦也。{\zhsmall 又}以半虚黄加明和，即髙股；以半虚黄加叀和，即平勾也。加明股，則明弦；加叀股，則叀弦也。減明勾，則明黄；減叀股，則叀黄也。以虚黄加明黄，則為虚股；以加叀黄，則虚勾也。}{Halve the perimeter and add half the yellow square, and you have the base and altitude together; subtract half the yellow square instead, and you have the hypotenuse. Add half the void yellow to half the diameter of the circle for the void leg sum; subtract half the void yellow for the void hypotenuse. Also add half the void yellow to the bright leg sum for the high altitude; add half the void yellow to the zhuan leg sum for the level base. Add it to the bright altitude for the bright hypotenuse, and to the zhuan altitude {\zhsmall [this edition: the calculation gives the zhuan base, \(18+16=34\)]} for the zhuan hypotenuse. Subtract it from the bright base for the bright yellow, and from the zhuan altitude for the zhuan yellow. Add the void yellow to the bright yellow for the void altitude, and to the zhuan yellow for the void base.}
\Unit{ceyuan-005.4}{5.4}{右諸率弦見。}{These are the various rates as seen through the hypotenuses {\zhsmall [this edition: the print has \mbox{弦,} hypotenuse, for \mbox{互,} one another]}.}
\Unit{ceyuan-005.5}{5.5}{髙弦、叀弦共為極弦，其差即虚弦、極差共也。髙股、叀股共為髙弦，其差即虚股、髙差共也。髙勾、叀勾共為平弦，其差即半徑内減叀勾也。髙和、叀和共為極和，其差即極和内少二叀和也。髙差、叀差共為極差，其差即虚差、旁差共也。髙黄、叀黄共為虚弦，其差即叀黄不及虚股數也。{\zhsmall 髙黄即虚股。}髙大差、叀大差共即明弦，其差即半虚黄不及明股數也。此髙大差即明股，此叀大差即半虚黄也。髙小差{\zhsmall 即叀股}、叀小差共即叀弦，其差即叀小差不及叀股數也。}{The high and zhuan hypotenuses together make the pole hypotenuse; their difference is the void hypotenuse and pole leg difference together. The high and zhuan altitudes together make the high hypotenuse; their difference is the void altitude and high leg difference together. The high and zhuan bases together make the level hypotenuse; their difference is the radius less the zhuan base. The high and zhuan leg sums together make the pole leg sum; their difference is the pole leg sum less 2 times the zhuan leg sum. The high and zhuan leg differences together make the pole leg difference; their difference is the void leg difference and adjacent difference together. The high and zhuan yellows together make the void hypotenuse; their difference is how much the zhuan yellow falls short of the void altitude. (The high yellow is the void altitude.) The high and zhuan great differences together make the bright hypotenuse; their difference is how much half the void yellow falls short of the bright altitude. The high great difference here is the bright altitude, and the zhuan great difference here is half the void yellow. The high small difference (that is, the zhuan altitude) and the zhuan small difference together make the zhuan hypotenuse; their difference is how much the zhuan small difference falls short of the zhuan altitude.}
\Unit{ceyuan-005.6}{5.6}{明平二弦共亦為極弦，其較即虚弦不及極差數也。明平二股共亦為髙弦，其較即明股内減半徑也。明平二勾共亦為平弦，其較即平差内去虚勾也。明平二和共亦為極和，其較即極和内少二之平和也。明平二差共亦為極差，其較即虚差不及旁差數也。明平二黄共亦為虚弦，其較則虚勾{\zhsmall 按：虚勾即平黄。}不及明黄數也。明平二大差共亦為明弦，其較即明勾不及明大差數。{\zhsmall 平大差即明勾。}明平二小差共亦為叀弦，其較則叀勾不及半虚黄數也。此明小差即半虚黄，此平小差即叀勾。}{The 2 hypotenuses, bright and level, together also make the pole hypotenuse; their difference is how much the void hypotenuse falls short of the pole leg difference. The 2 altitudes, bright and level, together also make the high hypotenuse; their difference is the bright altitude less the radius. The 2 bases, bright and level, together also make the level hypotenuse; their difference is the level leg difference less the void base. The 2 leg sums, bright and level, together also make the pole leg sum; their difference is the pole leg sum less double the level leg sum. The 2 leg differences, bright and level, together also make the pole leg difference; their difference is how much the void leg difference falls short of the adjacent difference. The 2 yellows, bright and level, together also make the void hypotenuse; their difference is how much the void base [Siku editors: The void base is the level yellow.] falls short of the bright yellow. The 2 great differences, bright and level, together also make the bright hypotenuse; their difference is how much the bright base falls short of the bright great difference. (The level great difference is the bright base.) The 2 small differences, bright and level, together also make the zhuan hypotenuse; their difference is how much the zhuan base falls short of half the void yellow. The bright small difference here is half the void yellow, and the level small difference here is the zhuan base.}
\Unit{ceyuan-005.7}{5.7}{右四位相套。}{This is how the four positions fit together.}
\Unit{ceyuan-005.8}{5.8}{邊弦：自減其股，為平勾；自減其勾，為明股、明弦併；減於通弦，餘平弦；減於通股，餘平差；内減通勾，餘邊差；内減底弦，餘極差；内減底股，為半徑、旁差共，{\zhsmall 又}為極弦内少半徑；内減底勾，即大股内去邊勾也；内減黄廣弦，餘叀弦；内減黄廣股，即小差股内去平差；内減黄廣勾，即大差股内去平差；内減黄長弦，{\zhsmall 又}得黄長弦{\zhsmall 按：此條誤}；内減黄長股，與内減黄廣勾同；内減黄長勾，即大股内去極勾、虚勾共；内減皇極弦，餘髙弦。}{The side hypotenuse: Subtract its own altitude for the level base; subtract its own base for the bright altitude and bright hypotenuse added together. Subtract it from the through hypotenuse, and what remains is the level hypotenuse; subtract it from the through altitude, and what remains is the level leg difference. Subtract the through base from it, and what remains is the side leg difference; subtract the bottom hypotenuse, and what remains is the pole leg difference. Subtract the bottom altitude, and you have the radius and adjacent difference together, also the pole hypotenuse less the radius. Subtract the bottom base, and you have the great altitude less the side base. Subtract the yellow-breadth hypotenuse, and what remains is the zhuan hypotenuse; subtract the yellow-breadth altitude, and you have the small-difference altitude less the level leg difference; subtract the yellow-breadth base, and you have the great-difference altitude less the level leg difference. Subtract the yellow-length hypotenuse, and you also get the yellow-length hypotenuse [Siku editors: This entry is wrong]. Subtracting the yellow-length altitude gives the same result as subtracting the yellow-breadth base. Subtract the yellow-length base, and you have the great altitude less the pole and void bases together. Subtract the imperial-pole hypotenuse, and what remains is the high hypotenuse.}
\Unit{ceyuan-005.9}{5.9}{底弦：自減其股，為叀勾、叀弦併；自減其勾，為髙股；減於通弦，餘髙弦；減於通股，餘底差；内減通勾，餘髙差；減於邊弦，餘極差；減於邊股，即底差内去半徑；内減邊勾，即髙差、平勾共；減於黄廣弦，餘為明大差、叀小差併{\zhsmall 按：此條亦係數偶合}；減於黄廣股，即底差内去小差股；内減黄廣勾，即一个明弦、一个黄長股弦較；内減去黄長弦，餘明弦；内減黄長股，與内減黄廣勾同；内減黄長勾，餘為髙股、明勾共；内減極弦，為平弦；減於邊股，{\zhsmall 又}為底股内去大勾。}{The bottom hypotenuse: Subtract its own altitude for the zhuan base and zhuan hypotenuse added together; subtract its own base for the high altitude. Subtract it from the through hypotenuse, and what remains is the high hypotenuse; subtract it from the through altitude, and what remains is the bottom leg difference. Subtract the through base from it, and what remains is the high leg difference. Subtract it from the side hypotenuse, and what remains is the pole leg difference; subtract it from the side altitude, and you have the bottom leg difference less the radius. Subtract the side base from it for the high leg difference and level base together. Subtract it from the yellow-breadth hypotenuse, and what remains is the bright great difference and zhuan small difference added together [Siku editors: This entry, too, relies on the numbers happening to fit]. Subtract it from the yellow-breadth altitude for the bottom leg difference less the small-difference altitude. Subtract the yellow-breadth base from it for 1 bright hypotenuse and 1 difference of the altitude and hypotenuse in the yellow-length triangle. Subtract the yellow-length hypotenuse from it, and what remains is the bright hypotenuse. Subtracting the yellow-length altitude gives the same result as subtracting the yellow-breadth base. Subtract the yellow-length base, and what remains is the high altitude and bright base together. Subtract the pole hypotenuse for the level hypotenuse. Subtract the bottom hypotenuse from the side altitude, and this is also the bottom altitude less the great base.}
\Unit{ceyuan-005.10}{5.10}{髙差、平差共，{\zhsmall 又}為平勾髙股差。以半徑減髙股，即髙差；半徑内減平勾，即平差。明勾内減叀勾，與平差同；明股内減叀股，與髙差同。股圓差内減極股，即髙差也；勾圓差減於極勾，即平差。正股内去邊弦，即平差也；底弦内去正勾，即髙差也。大差勾内去極勾，即平差也；極股内去小差股，即髙差也。極差内去叀差，即髙差也；内去明差，即平差也。}{The high and level leg differences together are also the difference between the level base and high altitude. Subtract the radius from the high altitude for the high leg difference; subtract the level base from the radius for the level leg difference. The bright base less the zhuan base is the same as the level leg difference; the bright altitude less the zhuan altitude is the same as the high leg difference. Subtract the pole altitude from the altitude--circle difference for the high leg difference; subtract the base--circle difference from the pole base for the level leg difference. The standard altitude less the side hypotenuse is the level leg difference; the bottom hypotenuse less the standard base is the high leg difference. The great-difference base less the pole base is the level leg difference; the pole altitude less the small-difference altitude is the high leg difference. Subtract the zhuan leg difference from the pole leg difference for the high leg difference; subtract the bright leg difference for the level leg difference.}
\Unit{ceyuan-005.11}{5.11}{旁差即城徑極弦較也，{\zhsmall 又}為明差叀差較，{\zhsmall 又}為髙差平差較。極差得之為大差差也，去之則為小差差也。}{The adjacent difference is the difference between the diameter of the city and the pole hypotenuse. It is also the difference between the bright and zhuan leg differences, and also the difference between the high and level leg differences. Add it to the pole leg difference for the great-difference leg difference; take it away for the small-difference leg difference.}
\Unit{ceyuan-005.12}{5.12}{又髙差平差下：明和内去虚弦，即髙差；虚弦内去叀和，即平差。}{Another entry under the high and level leg differences: Subtract the void hypotenuse from the bright leg sum for the high leg difference; subtract the zhuan leg sum from the void hypotenuse for the level leg difference.}
\Unit{ceyuan-005.13}{5.13}{大差弦内加虚差，即黄廣股；小差股内減虚差，即黄長勾。}{Add the void leg difference to the great-difference hypotenuse for the yellow-breadth altitude; subtract the void leg difference from the small-difference altitude {\zhsmall [this edition: the calculation gives the small-difference hypotenuse, \(170-42=128\)]} for the yellow-length base.}
\Unit{ceyuan-005.14}{5.14}{通差内去髙差，即底差；内去平差，即邊差也。虚大差得二虚勾，即勾圓差之股；虚小差得二虚股，即股圓差之勾也。}{Subtract the high leg difference from the through leg difference for the bottom leg difference; subtract the level leg difference for the side leg difference. Add 2 times the void base to the void great difference for the altitude of the triangle for the base--circle difference; add 2 times the void altitude to the void small difference for the base of the triangle for the altitude--circle difference.}
\Unit{ceyuan-005.15}{5.15}{明股弦較與勾共，即虚股也；叀勾弦較與股共，即虚勾也。}{The difference of the bright altitude and hypotenuse, together with the bright base, is the void altitude; the difference of the zhuan base and hypotenuse, together with the zhuan altitude, is the void base.}
\Unit{ceyuan-005.16}{5.16}{半虚黄：叀勾得之，即叀弦也；減於此數，即虚黄内去叀弦也。叀股得之，虚勾也；去之，即叀黄方也。叀弦得之，即平勾内去叀黄也；去之，則叀勾也。明勾内得之，即虚股也；去之，則明黄方也。明股得之，即明弦也；去之，則明弦内去个虚黄方也。明弦得之，即髙股内去明黄也；去之，則明股也。}{Half the void yellow: Add it to the zhuan base for the zhuan hypotenuse; subtract the zhuan base from this half instead, and you have the void yellow less the zhuan hypotenuse. Add it to the zhuan altitude for the void base; take it away for the zhuan yellow square. Add it to the zhuan hypotenuse for the level base less the zhuan yellow; take it away for the zhuan base. Add it to the bright base for the void altitude; take it away for the bright yellow square. Add it to the bright altitude for the bright hypotenuse; take it away for the bright hypotenuse less 1 void yellow square. Add it to the bright hypotenuse for the high altitude less the bright yellow; take it away for the bright altitude.}
\Unit{ceyuan-005.17}{5.17}{右拾遺。}{This covers the supplementary entries.}
\Unit{ceyuan-005.18}{5.18}{按：「識别雜記」約五百條，皆隨時録其所得未經審定者，故難易淺深不拘先後，要皆精思妙義，足以開示數理之蘊奥者。徐光啟亟𫝊新法，而於《勾股義》中獨推是書，其必有所見矣。}{[Siku editors: ``Miscellaneous Notes on Identification'' has about 500 entries, all jotted down as he came upon them without being reviewed and settled, so easy and hard, shallow and deep follow no fixed order. Yet taken together, all of them are sharp insights and subtle principles, enough to open up the hidden depths of mathematical reason. Xu Guangqi eagerly spread the new methods, yet in Principles of Base and Altitude he singled out this book for praise. He must surely have seen what was in it.]}
\UnitEnd{ceyuan-005.19}{5.19}{測圓海鏡卷一}{Sea Mirror of Circle Measurements, Volume 1}
\Chapter{3}{卷二}{Volume 2. Standard Rates}{Volume 2. Standard Rates}{Volume 2. Standard Rates}
\UnitHead{ceyuan-006.1}{6.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{ceyuan-006.2}{6.2}{測圓海鏡卷二}{Sea Mirror of Circle Measurements, Volume 2}
\UnitHead{ceyuan-006.3}{6.3}{元·李冶撰}{Written by Li Ye of the Yuan}
\UnitHead{ceyuan-006.4}{6.4}{正率一十四問}{14 Questions on the Standard Rates}
\Unit{ceyuan-006.5}{6.5}{假令有圓城一所，不知周徑。四面開門，門外縱横各有十字大道。其西北十字道頭定為乾地，其東北十字道頭定為艮地，其東南十字道頭定為㢲地，其西南十字道頭定為坤地。所有測望雜法，一一設問如後。}{Suppose there is a round city whose circumference and diameter are unknown. A gate opens on each of its four sides. Outside the gates are broad roads running both north--south and east--west, crossing one another. Take the northwest crossing as point Qian, the northeast crossing as point Gen, the southeast crossing as point Xun, and the southwest crossing as point Kun. The various ways of measuring by sight are set out one by one in the questions below.}
\Unit{ceyuan-006.6}{6.6}{或問：甲乙二人俱在乾地，乙東行三百二十步而立，甲南行六百步望見乙。問徑幾里？答曰：城徑二百四十步。}{Someone asks: A and B are both at point Qian. B walks 320 bu east and stands there. A walks 600 bu south and sights B. How many li is the diameter? Answer: The diameter of the city is 240 bu.}
\Unit{ceyuan-006.7}{6.7}{法曰：此為勾股容圓也。以勾股相乗倍之為實，併勾股冪以求弦，復加入勾股共以為法。}{Rule: This is a circle contained by the base and altitude. Multiply the base and altitude together and double the product for the dividend. Add together the squares of the base and altitude to find the hypotenuse, then add the sum of the base and altitude to it for the divisor.}
\Unit{ceyuan-006.8}{6.8}{草曰：置甲南行六百步在地，以乙東行三百二十步乘之，得一十九萬二千步，倍之，得三十八萬四千步為實。以乙東行步自之，得一十萬零二千四百步為勾冪；以甲南行步自之，得三十六萬步為股冪。二冪相併，得四十六萬二千四百步為弦方實，以平方開之，得六百八十步，則弦也。以弦加勾股共，共得一千六百步，以為法。如法而一，得二百四十步，則城徑也。合問。}{Working: Set out A's southward walk of 600 bu on the counting surface. Multiply it by B's eastward walk of 320 bu, obtaining 192,000 bu. Double it, obtaining 384,000 bu as the dividend. Multiply B's eastward walk by itself, obtaining 102,400 bu as the square of the base; multiply A's southward walk by itself, obtaining 360,000 bu as the square of the altitude. Add the 2 squares together, obtaining 462,400 bu as the hypotenuse's dividend for square-root extraction. Extract the square root, obtaining 680 bu, which is the hypotenuse. Add the hypotenuse to the base and altitude together, obtaining 1,600 bu in all, and take this as the divisor. Divide by the divisor, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-006.9}{6.9}{或問：甲乙二人俱在西門，乙東行二百五十六步，甲南行四百八十步望見乙。問答同前。}{Someone asks: A and B are both at the west gate. B walks 256 bu east. A walks 480 bu south and sights B. The question and answer are the same as before.}
\Unit{ceyuan-006.10}{6.10}{法曰：此為勾上容圓也。以勾股相乘倍之為實，併勾股冪以求弦，加入股以為法。}{Rule: This is a circle contained on the base. Multiply the base and altitude together and double the product for the dividend. Add together the squares of the base and altitude to find the hypotenuse, then add the altitude for the divisor.}
\Unit{ceyuan-006.11}{6.11}{草曰：置甲南行四百八十步在地，以乙東行二百五十六步乘之，得一十二萬二千八百八十步，倍之，得二十四萬五千七百六十步為實。以乙東行步自之，得六萬五千五百三十六步為勾冪；以甲南行步自之，得二十三萬零四百步為股冪。勾股冪相併，得二十九萬五千九百三十六步為弦方實，以平方開之，得五百四十四步為弦也。以加入南行步，共得一千零二十四步，以為法而一，得二百四十步，則城徑。合問。}{Working: Set out A's southward walk of 480 bu on the counting surface and multiply it by B's eastward walk of 256 bu, obtaining 122,880 bu. Double it, obtaining 245,760 bu as the dividend. Multiply B's eastward walk by itself, obtaining 65,536 bu as the square of the base; multiply A's southward walk by itself, obtaining 230,400 bu as the square of the altitude. Add together the squares of the base and altitude, obtaining 295,936 bu as the hypotenuse's dividend for square-root extraction. Extract the square root, obtaining 544 bu as the hypotenuse. Add it to the southward walk, obtaining 1,024 bu in all. Take this as the divisor and divide by it, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-006.12}{6.12}{或問：甲乙二人俱在北門，乙東行二百步而止，甲南行三百七十五步望見乙。問答同前。}{Someone asks: A and B are both at the north gate. B walks 200 bu east and stops. A walks 375 bu south and sights B. The question and answer are the same as before.}
\Unit{ceyuan-006.13}{6.13}{法曰：此為股上容圓也。以勾股相乘倍之為實，以勾股冪求弦，加入勾以為法。}{Rule: This is a circle contained on the altitude. Multiply the base and altitude together and double it as the dividend. Find the hypotenuse from the square areas of the base and altitude, and add the base to it as the divisor.}
\Unit{ceyuan-006.14}{6.14}{草曰：置甲南行三百七十五步，以乙東行二百步乘之，得七萬五千步，倍之，得一十五萬步為實。以乙東行自之，得四萬步為勾冪；以甲南行自之，得一十四萬零六百二十五步為股冪。勾股冪相併，得一十八萬零六百二十五步為弦方實，如平方而一，得四百二十五步，則弦也。加入乙東行二百步，共得六百二十五步，以為法，以法除之，得二百四十步，則城徑也。合問。}{Working: Set out A's southward walk of 375 bu and multiply it by B's eastward walk of 200 bu, obtaining 75,000 bu. Double it, obtaining 150,000 bu as the dividend. Multiply B's eastward walk by itself, obtaining 40,000 bu as the square of the base; multiply A's southward walk by itself, obtaining 140,625 bu as the square of the altitude. Add together the squares of the base and altitude, obtaining 180,625 bu as the hypotenuse's dividend for square-root extraction. Extract the square root, obtaining 425 bu, which is the hypotenuse. Add B's eastward walk of 200 bu, obtaining 625 bu in all, and take this as the divisor. Divide by the divisor, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-006.15}{6.15}{或問：甲乙二人俱在圓城中心而立，乙穿城向東行一百三十六步而止，甲穿城南行二百五十五步望見乙。問答同前。}{Someone asks: A and B are both standing at the center of the round city. B walks 136 bu east through the city and stops. A walks 255 bu south through the city and sights B. The question and answer are the same as before.}
\Unit{ceyuan-006.16}{6.16}{法曰：此為勾股上容圓也。以勾股相乘倍之為實，併勾股冪，如法求弦，以為法。}{Rule: This is a circle contained on the base and altitude. Multiply the base and altitude together and double it as the dividend. Add together the square areas of the base and altitude, and find the hypotenuse by the rule as the divisor.}
\Unit{ceyuan-006.17}{6.17}{草曰：以二行步相乘，得三萬四千六百八十步，倍之，得六萬九千三百六十步為實。置乙東行自之，得一萬八千四百九十六步為勾冪；又以甲南行自之，得六萬五千零二十五步為股冪。二冪相併，得八萬三千五百二十一步為弦方實，以平方開之，得二百八十九步，即弦也。便以為法，如法除實，得二百四十步，即圓城之徑也。合問。}{Working: Multiply the 2 walks together, obtaining 34,680 bu. Double it, obtaining 69,360 bu as the dividend. Set out B's eastward walk and multiply it by itself, obtaining 18,496 bu as the square of the base. Then multiply A's southward walk by itself, obtaining 65,025 bu as the square of the altitude. Add the 2 squares together, obtaining 83,521 bu as the hypotenuse's dividend for square-root extraction. Extract the square root, obtaining 289 bu, which is the hypotenuse. Simply take this as the divisor. Divide the dividend by the divisor, obtaining 240 bu, which is the diameter of the round city. This agrees with the question.}
\Unit{ceyuan-006.18}{6.18}{或問：甲乙二人同立於乾地，乙東行一百八十步遇塔而止，甲南行三百六十步，回望其塔，正居城徑之半。問答同前。}{Someone asks: A and B are standing together at point Qian. B walks 180 bu east, comes to a tower, and stops. A walks 360 bu south and looks back at the tower, which lines up exactly with the midpoint of the city's diameter. The question and answer are the same as before.}
\Unit{ceyuan-006.19}{6.19}{法曰：此為弦上容圓也。以勾股相乘倍之為實，以勾股和為法。}{Rule: This is a circle contained on the hypotenuse. Multiply the base and altitude together and double the product for the dividend. Take the sum of the base and altitude as the divisor.}
\Unit{ceyuan-006.20}{6.20}{草曰：以二行步相乘，得六萬四千八百步，倍之，得一十二萬九千六百步為實。併二行步，得五百四十步，以為法除實，得二百四十步，即城徑也。合問。}{Working: Multiply the 2 walks together, obtaining 64,800 bu. Double it, obtaining 129,600 bu as the dividend. Add the 2 walks together, obtaining 540 bu. Take this as the divisor and divide the dividend, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-006.21}{6.21}{或問：甲乙二人俱在坤地，乙東行一百九十二步而止，甲南行三百六十步，望乙與城㕘相直。問答同前。}{Someone asks: A and B are both at point Kun. B walks 192 bu east and stops. A walks 360 bu south and sights B in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-006.22}{6.22}{法曰：此為勾外容圓也。以勾股相乘倍之為實，以弦較和為法。}{Rule: This is a circle contained outside the base. Multiply the base and altitude together and double the product for the dividend. Take the sum of the hypotenuse and the leg difference as the divisor.}
\Unit{ceyuan-006.23}{6.23}{草曰：以二行步相乘，得六萬九千一百二十步，倍之，得一十三萬八千二百四十步為實。置乙東行自之，得三萬六千八百六十四步為勾冪；又置甲南行自之，得一十二萬九千六百步為股冪。二冪相併，得一十六萬六千四百六十四步為弦方實，以平方開之，得四百零八，即弦也。又置甲南行步，内減乙東行步，餘一百六十八步，即較也。以較加弦，共得五百七十六步，以為法。實如法而一，得二百四十步，為城徑也。合問。}{Working: Multiply the 2 walks together, obtaining 69,120 bu. Double it, obtaining 138,240 bu as the dividend. Set out B's eastward walk and multiply it by itself, obtaining 36,864 bu as the square of the base. Then set out A's southward walk and multiply it by itself, obtaining 129,600 bu as the square of the altitude. Add the 2 squares together, obtaining 166,464 bu as the hypotenuse's dividend for square-root extraction. Extract the square root, obtaining 408, which is the hypotenuse. Then set out A's southward walk and subtract B's eastward walk. The remainder, 168 bu, is the leg difference. Add the leg difference to the hypotenuse, obtaining 576 bu in all, and take this as the divisor. Divide the dividend by the divisor, obtaining 240 bu as the diameter of the city. This agrees with the question.}
\Unit{ceyuan-006.24}{6.24}{按：此題用勾股求得弦，即可加減得弦較較為城徑。今必以勾股相乘倍積為實，求得弦，加減得弦較和為法，而後始得弦較較為城徑者，蓋欲因此並明勾股相乘之倍積為弦較較、弦較和相乘之積，非故為紆廻也。}{[Siku editors: In this problem, once you find the hypotenuse from the base and altitude, you can add and subtract right away to get the difference of the hypotenuse and leg difference as the diameter of the city. Yet here he insists on this: he takes twice the product of the base and altitude as the dividend, finds the hypotenuse, adds and subtracts to get the sum of the hypotenuse and leg difference as the divisor, and only then gets the difference of the hypotenuse and leg difference as the diameter of the city. He does this because he also wants to make clear that twice the product of the base and altitude equals the product of the difference of the hypotenuse and leg difference multiplied by the sum of the hypotenuse and leg difference. He is not being roundabout on purpose.]}
\Unit{ceyuan-006.25}{6.25}{或問：甲乙二人同立於艮地，甲南行一百五十步而止，乙東行八十步，望乙與城㕘相直。問答同前。}{Someone asks: A and B are standing together at point Gen. A walks 150 bu south and stops. B walks 80 bu east, and A sights B in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-006.26}{6.26}{法曰：此為股外容圓也。以勾股相乘倍之為實，以弦較較為法。}{Rule: This is a circle contained outside the altitude. Multiply the base and altitude together and double the product for the dividend. Take the difference of the hypotenuse and the leg difference as the divisor.}
\Unit{ceyuan-006.27}{6.27}{草曰：二行步相乘，得一萬二千，倍之，得二萬四千步為實。以甲南行自之，得二萬二千五百步為股冪；又以乙東行步自之，得六千四百步為勾冪。勾股冪相併，得二萬八千九百步為弦方實，以平方開之，得一百七十步，即弦也。以二行步相減，餘七十步，為勾股較也。以此較又減弦，餘一百步，即弦較較也。便以為法，實如法而一，得二百四十步，即城徑也。合問。}{Working: Multiply the 2 walks together, obtaining 12,000. Double it, obtaining 24,000 bu as the dividend. Multiply A's southward walk by itself, obtaining 22,500 bu as the square of the altitude. Then multiply B's eastward walk by itself, obtaining 6,400 bu as the square of the base. Add together the squares of the base and altitude, obtaining 28,900 bu as the hypotenuse's dividend for square-root extraction. Extract the square root, obtaining 170 bu, which is the hypotenuse. Subtract one walk from the other. The remainder, 70 bu, is the difference of the base and altitude. Subtract this difference in turn from the hypotenuse. The remainder, 100 bu, is the difference of the hypotenuse and the leg difference. Simply take this as the divisor. Divide the dividend by the divisor, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-006.28}{6.28}{按：此題係弦較和為城徑，其用法實以較取和之意，與上題同。}{[Siku editors: In this problem the sum of the hypotenuse and leg difference is the diameter of the city. His use of the rule is really the idea of getting the sum from the difference, just as in the preceding problem.]}
\Unit{ceyuan-006.29}{6.29}{或問：甲乙二人同立於㢲地，乙西行四十八步而止，甲北行九十步，望乙與城㕘相直。問答同前。}{Someone asks: A and B are standing together at point Xun. B walks 48 bu west and stops. A walks 90 bu north and sights B in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-006.30}{6.30}{法曰：此為弦外容圓也。勾股相乘倍之為實，以弦和較為法。}{Rule: This is a circle contained outside the hypotenuse. Multiply the base and altitude together and double the product for the dividend. Take the difference of the hypotenuse and the leg sum as the divisor.}
\Unit{ceyuan-006.31}{6.31}{草曰：以二行步相乘，得四千三百二十步，倍之，得八千六百四十步為實。以甲北行自之，得八千一百步為股冪；又以乙西行自之，得二千三百零四步為勾冪。併二冪，得一萬零四百零四步為弦方實，以平方開之，得一百零二步，為弦也。又併二行步，得一百三十八步，為和。以弦減和，餘三十六步，得黄方，以為法。實如法而一，得二百四十步，即城徑也。合問。}{Working: Multiply the 2 walks together, obtaining 4,320 bu. Double it, obtaining 8,640 bu as the dividend. Multiply A's northward walk by itself, obtaining 8,100 bu as the square of the altitude. Then multiply B's westward walk by itself, obtaining 2,304 bu as the square of the base. Add the 2 squares together, obtaining 10,404 bu as the hypotenuse's dividend for square-root extraction. Extract the square root, obtaining 102 bu as the hypotenuse. Add the 2 walks together as well, obtaining 138 bu as the leg sum. Subtract the hypotenuse from the leg sum. The remainder, 36 bu, gives the yellow square; take it as the divisor. Divide the dividend by the divisor, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-006.32}{6.32}{按：此題弦和和即城徑。其以勾股相乘倍積為實、黄方為法者，亦以明弦和和、黄方相乘之積，與勾股相乘之倍積為相等也。}{[Siku editors: In this problem the sum of the hypotenuse and leg sum is the diameter of the city. Here too he takes twice the product of the base and altitude as the dividend and the yellow square as the divisor, to make clear that the product of the sum of the hypotenuse and leg sum multiplied by the yellow square equals twice the product of the base and altitude.]}
\Unit{ceyuan-006.33}{6.33}{或問：甲乙二人俱在南門，乙東行七十二步而止，甲南行一百三十五步，望乙與城㕘相直。問答同前。}{Someone asks: A and B are both at the south gate. B walks 72 bu east and stops. A walks 135 bu south and sights B in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-006.34}{6.34}{法曰：此為勾外容圓半也。以勾股相乘倍之為實，以大差為法。}{Rule: This is the half case for a circle contained outside the base. Multiply the base and altitude together and double the product for the dividend. Take the great difference as the divisor.}
\Unit{ceyuan-006.35}{6.35}{草曰：以二行步相乘，得九千七百二十步，倍之，得一萬九千四百四十步為實。又以乙東行自之，得五千一百八十四步為勾冪；又以南行自之，得一萬八千二百二十五步為股冪。二冪相併，得二萬三千四百零九步為弦方實，以平方開之，得一百五十三步，即弦也。以乙東行七十二步為勾，以減弦，餘八十一步，即勾弦差也。便以為法，實如法而一，得二百四十步，即城徑也。合問。}{Working: Multiply the 2 walks together, obtaining 9,720 bu. Double it, obtaining 19,440 bu for the dividend. Again, multiply B's eastward walk by itself, obtaining 5,184 bu for the square of the base, and multiply the southward walk by itself, obtaining 18,225 bu for the square of the altitude. Add the 2 squares together, obtaining 23,409 bu for the dividend for square-root extraction of the hypotenuse. Extract the square root, obtaining 153 bu, which is the hypotenuse. Take B's eastward walk of 72 bu as the base and subtract it from the hypotenuse, leaving 81 bu, the difference of base and hypotenuse. Simply take this as the divisor. Divide the dividend by the divisor, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-006.36}{6.36}{或問：甲乙二人俱在東門，甲南行三十步而止，乙東行一十六步，回望甲與城㕘相直。問答同前。}{Someone asks: A and B are both at the east gate. A walks 30 bu south and stops. B walks 16 bu east and looks back and sees A in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-006.37}{6.37}{法曰：此為股外容圓半也。以勾股相乘倍之為實，以小差為法。}{Rule: This is the half case for a circle contained outside the altitude. Multiply the base and altitude together and double the product for the dividend. Take the small difference as the divisor.}
\Unit{ceyuan-006.38}{6.38}{草曰：以二行步相乘，得四百八十步，倍之，得九百六十步為實。又以乙東行自之，得二百五十六步為勾冪；又以甲南行自之，得九百步為股冪。二冪相併，得一千一百五十六步為弦方實，以平方開之，得三十四步，即弦也。以甲南行三十步為股，以減弦，餘四步，以為法。以法除實，得二百四十步，即城徑也。合問。}{Working: Multiply the 2 walks together, obtaining 480 bu. Double it, obtaining 960 bu for the dividend. Again, multiply B's eastward walk by itself, obtaining 256 bu for the square of the base, and multiply A's southward walk by itself, obtaining 900 bu for the square of the altitude. Add the 2 squares together, obtaining 1,156 bu for the dividend for square-root extraction of the hypotenuse. Extract the square root, obtaining 34 bu, which is the hypotenuse. Take A's southward walk of 30 bu as the altitude and subtract it from the hypotenuse, leaving 4 bu for the divisor. Divide the dividend by the divisor, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-006.39}{6.39}{或問：甲出西門南行四百八十步而止，乙出東門南行三十步望見甲。問答同前。}{Someone asks: A goes out the west gate, walks 480 bu south, and stops. B goes out the east gate, walks 30 bu south, and sights A. The question and answer are the same as before.}
\Unit{ceyuan-006.40}{6.40}{法曰：此為半矮梯也。以二行步相乘為實，如平方而一，得半徑。}{Rule: This is half a low trapezoid. Multiply the 2 walks together for the dividend. Extract the square root, obtaining the radius.}
\Unit{ceyuan-006.41}{6.41}{草曰：以二行步相乘，得一萬四千四百步為實，以平方開之，得一百二十步，倍之即城徑也。合問。}{Working: Multiply the 2 walks together, obtaining 14,400 bu for the dividend. Extract the square root, obtaining 120 bu. Double it, and that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-006.42}{6.42}{又問：甲乙二人，乙出南門折而東行七十二步而止，甲出北門折而東行二百，望見乙。問答同前。}{Another question: There are two people, A and B. B goes out the south gate, turns east, walks 72 bu, and stops. A goes out the north gate, turns east, walks 200, and sights B. The question and answer are the same as before.}
\Unit{ceyuan-007.1}{7.1}{法曰：以二行步相乘，得數四之為實，如平方而一，得城徑。}{Rule: Multiply the 2 walks together and quadruple the result for the dividend. Extract the square root, obtaining the diameter of the city.}
\Unit{ceyuan-007.2}{7.2}{草曰：二行步相乘，得一萬四千四百步，又四之，得五萬七千六百步為實，以平方開之，得二百四十步，即城徑也。合問。}{Working: Multiply the 2 walks together, obtaining 14,400 bu. Quadruple it, obtaining 57,600 bu for the dividend. Extract the square root, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-007.3}{7.3}{又假令乙出南門折東行二十步，甲出北門折東行七百二十步，如此之類，亦同上法。{\zhsmall 以上三問是以半矮梯求之。}按：右三題通為一問。}{Or suppose B goes out the south gate, turns east, and walks 20 bu, while A goes out the north gate, turns east, and walks 720 bu. Cases like this follow the same rule as above. (The 3 questions above are solved by means of half a low trapezoid.) [Siku editors: The 3 problems above count together as 1 question.]}
\Unit{ceyuan-007.4}{7.4}{或問：甲乙二人，乙在艮地東行八十步而立，甲在坤地南行三百六十步望見乙。問答同前。}{Someone asks: There are two people, A and B. B walks 80 bu east from point Gen and stands there. A walks 360 bu south from point Kun and sights B. The question and answer are the same as before.}
\Unit{ceyuan-007.5}{7.5}{法曰：此為兩差求黄方也。以二行步相乘，倍之為實，以平方開，得城徑。}{Rule: Here the 2 differences are used to find the yellow square. Multiply the 2 walks together and double the product for the dividend. Extract the square root, obtaining the diameter of the city.}
\Unit{ceyuan-007.6}{7.6}{草曰：二行步相乘，得二萬八千八百步，倍之，得五萬七千六百步為實，以平方開之，得二百四十步，即城徑也。合問。别得甲南行即股圓差也，乙東行即勾圓差也。}{Working: Multiply the 2 walks together, obtaining 28,800 bu. Double it, obtaining 57,600 bu for the dividend. Extract the square root, obtaining 240 bu, which is the diameter of the city. This agrees with the question. Separately one obtains A's southward walk as the altitude--circle difference and B's eastward walk as the base--circle difference.}
\Unit{ceyuan-007.7}{7.7}{或問：甲出東門四十八步而立，乙出南門四十八步見之。問答同前。}{Someone asks: A goes out the east gate, walks 48 bu, and stands there. B goes out the south gate, walks 48 bu, and sees A. The question and answer are the same as before.}
\Unit{ceyuan-007.8}{7.8}{法曰：此當以方五斜七求之，每出門二步管徑十步。}{Rule: Use square side 5, diagonal 7 to solve this. For every 2 bu walked out of a gate, count 10 bu of diameter.}
\Unit{ceyuan-007.9}{7.9}{草曰：置出門步在地，以五之，得二百四十步，即城徑也。據此法，合置出門步在地，以十之，二而一，以二數相折，故五因便是。合問。}{Working: Set out the walk out of the gate on the counting surface and multiply it by 5, obtaining 240 bu, which is the diameter of the city. Under this rule, one should set out the walk out of the gate on the counting surface, multiply it by 10, and divide by 2. The 2 numbers reduce against each other, so multiplying by 5 does it. This agrees with the question.}
\Unit{ceyuan-007.10}{7.10}{按：方五斜七，古率，非密率也。設問以盡此題之變，故率之踈密勿論。}{[Siku editors: Square side 5, diagonal 7 is an ancient rate, not a precise rate. He posed the problem to bring out every variation of this topic, so whether the rate is rough or precise is left aside.]}
\Unit{ceyuan-007.11}{7.11}{或問：出西門南行四百八十步有樹，出北門東行二百步見之。問答同前。}{Someone asks: Go out the west gate and walk 480 bu south, and there is a tree. Go out the north gate and walk 200 bu east, and you see it. The question and answer are the same as before.}
\Unit{ceyuan-007.12}{7.12}{法曰：以二行步相乗為實，二行步相併為從，二步常法，得半徑。}{Rule: Multiply the 2 walks together for the dividend and add the 2 walks together for the appended coefficient. With 2 bu {\zhsmall [this edition: the calculation gives 1: \(x^{2}+680x=96{,}000\)]} as the constant divisor, this gives the radius.}
\Unit{ceyuan-007.13}{7.13}{草曰：立天元一為半徑，置南行步在地，内減天元半徑，得\Tian{-1元;480}為股圓差。{\zhsmall 按：斜畫者，少之記也。\Tian{-1元;480}是為四百八十步少一元也。下倣此。}又置乙東行步在地，内減天元，得下式\Tian{-1元;200}為勾圓差。以勾圓差乘股圓差，得\Tian{1;-680元;96000}{\zhsmall 按：\Tian{1;-680元;96000}為一平方少六百八十元多九萬六千步。}為半段黄方冪，即城冪之半也。{\zhsmall 寄左。}又置天元冪，以倍之，得\Tian{2;0元}，亦為半段黄方冪。與左相消，得\Tian{1;680元;96000}，如帶縱法之，得半徑。合問。{\zhsmall 按：相消者，取上兩相等之數，同加減相等之數，使一為步數，一為方元數，仍相等也。如寄數内減一平方，加六百八十元，則得九萬六千步；又數内亦減一平方，加六百八十元，則得一平方六百八十元。是為一平方六百八十元與九萬六千步等，故其式為\Tian{1;680元;96000}。舊稿方元數皆作斜畫以别之，然遇方元數有多少異號者，殊混人目，今不用。}}{Working: Set up the celestial element as the radius. Set out the southward walk on the counting surface and subtract the celestial-element radius from it, obtaining \(-x+480\) for the altitude--circle difference. [Siku editors: A slanting stroke marks a deficiency. \(-x+480\) means 480 bu less 1 yuan. Follow this below.] Again set out B's eastward walk on the counting surface and subtract the celestial element from it, obtaining the following expression \(-x+200\) for the base--circle difference. Multiply the altitude--circle difference by the base--circle difference, obtaining \(x^{2}-680x+96{,}000\) [Siku editors: \(x^{2}-680x+96{,}000\) is 1 square less 680 yuan, plus 96,000 bu.] for half the square of the yellow square, which is half the square of the city's diameter. (Set this aside on the left.) Again set out the square of the celestial element and double it, obtaining \(2x^{2}\), also half the square of the yellow square. Cancel it against the left, obtaining \(x^{2}+680x=96{,}000\). Apply the rule with appended terms, obtaining the radius. This agrees with the question. [Siku editors: To cancel is to take the 2 equal quantities above and add and subtract equal amounts on both sides, so that one is a number in bu and the other a quantity in powers and yuan, while they are still equal. For instance, subtract 1 square from the quantity set aside and add 680 yuan, and you get 96,000 bu. From the other quantity also subtract 1 square and add 680 yuan, and you get 1 square and 680 yuan. So 1 square and 680 yuan are equal to 96,000 bu, and the expression is therefore \(x^{2}+680x=96{,}000\). In the old draft the quantities in powers and yuan were all distinguished by slanting strokes. But when excess and deficiency give the powers and yuan different signs, it badly confuses the eye. We do not use the strokes here.]}
\Unit{ceyuan-007.14}{7.14}{又法：識别得二行併即大弦也。立天元一為半徑，置甲南行步，加天元一，得\Tian{1元;480}為大股；又置乙東行步，加天元，得\Tian{1元;200}為大勾也。勾股相乘，得\Tian{1;680元;96000}為一个大直積，以天元除之，得下式\Tian{1元;680;96000}為三事和。{\zhsmall 寄左。黄方除倍積得三事和，今以半黄方除直積，亦為三事和也。}然後併二行步，又併入勾股，共得\Tian{2元;1360}為同數，與左相消，得\Tian{1元;680;96000}，以帶縱平方開之，得一百二十步，倍之得全徑也。合問。}{Another rule: By identification one obtains the sum of the 2 walks as the great hypotenuse. Set up the celestial element as the radius. Set out A's southward walk and add 1 celestial element, obtaining \(x+480\) for the great altitude. Again set out B's eastward walk and add the celestial element, obtaining \(x+200\) for the great base. Multiply the base and altitude together, obtaining \(x^{2}+680x+96{,}000\) for a great rectangular product. Divide it by the celestial element, obtaining the following expression \(x+680+96{,}000x^{-1}\) for the perimeter. [Note: Set this aside on the left. Dividing the doubled product by the yellow square gives the perimeter. Here, dividing the rectangular product by half the yellow square also gives the perimeter.] Then add the 2 walks together and add in the base and altitude, obtaining \(2x+1{,}360\) in all for the equal quantity. Cancel it against the left, obtaining \(x+680=96{,}000x^{-1}\). Extract the square root with appended terms, obtaining 120 bu. Double it, obtaining the full diameter. This agrees with the question.}
\Unit{ceyuan-007.15}{7.15}{按：是書皆先法後草。草者，以立天元一推衍而得其方元積數者也；法者，又取推衍中之支節條目，融㑹而歸於簡約者也。草者，法之本；法者，草之用。法使人易於推步，而草則存其義以俟知者。二者相須，不可偏廢。顧應祥僅演其開方乘除之數，而去其細草，蓋亦不得其理矣。}{[Siku editors: Throughout this book the rule always comes first and the working after. The working sets up the celestial element to derive the power, yuan, and dividend numbers. The rule then takes the separate steps and details of that derivation, blends them together, and brings them down to a concise form. The working is the root of the rule, and the rule is the application of the working. The rule makes it easy for people to carry out the calculation, while the working preserves its meaning to await those who understand. The two need each other, and neither can be neglected. Gu Yingxiang worked out only the numbers for root extraction, multiplication, and division while cutting out the detailed workings, no doubt because he too failed to grasp their principles.]}
\Unit{ceyuan-007.16}{7.16}{按：元時未有筆算，故加減乘除之式不能詳載，觀者遂以為無下手處。今借根方法既明，視此則渙如氷釋矣。}{[Siku editors: In Yuan times there was no written calculation, so the expressions for addition, subtraction, multiplication, and division could not be written out in detail, and readers came to think there was no place to get a hold on it. Now that the borrowed-root method is clear, when you look at this it all dissolves like thawing ice.]}
\UnitEnd{ceyuan-007.17}{7.17}{《測圓海鏡》卷二}{Sea Mirror of Circle Measurements, Volume 2}
\Chapter{4}{卷三}{Volume 3. The Side Altitude (\emph{biangu})}{Volume 3. The Side Altitude (biangu)}{Volume 3. The Side Altitude (\emph{biangu})}
\UnitHead{ceyuan-008.1}{8.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{ceyuan-008.2}{8.2}{測圓海鏡卷三}{Sea Mirror of Circle Measurements, Volume 3}
\UnitHead{ceyuan-008.3}{8.3}{元 李冶 撰}{Written by Li Ye of the Yuan}
\UnitHead{ceyuan-008.4}{8.4}{邊股一十七問}{17 Questions on the Side Altitude}
\Unit{ceyuan-008.5}{8.5}{或問：乙出東門南行，不知歩數而止。甲出西門南行四百八十歩，望見乙，復就乙行五百一十步，與乙相㑹。問答同前。}{Someone asks: B goes out the east gate, walks south an unknown number of bu, and stops. A goes out the west gate, walks 480 bu south, and sights B. A then walks 510 bu toward B, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-008.6}{8.6}{法曰：倍相減步，以乘二之甲南行步，為平方實，得城徑。}{Rule: Double the difference of the walks in bu and multiply it by twice A's southward walk for the dividend for square-root extraction, obtaining the diameter of the city.}
\Unit{ceyuan-008.7}{8.7}{草曰：識别得二行相減餘三十步，即乙出東門南行步也。倍相減步，得六十步，以乘二之甲南行步九百六十步，得五萬七千六百步，為平方實。如法開之，得二百四十步，即城徑也。合問。}{Working: By identification one obtains 30 bu as the remainder on subtracting the 2 walks. This is B's southward walk out of the east gate. Double the difference, obtaining 60 bu, and multiply it by twice A's southward walk, 960 bu, obtaining 57,600 bu for the dividend for square-root extraction. Extract the root by the rule, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-008.8}{8.8}{或問：甲出西門南行四百八十步而止，乙從艮隅東行八十步，望見甲。問答同前。}{Someone asks: A goes out the west gate, walks 480 bu south, and stops. B walks 80 bu east from the corner at point Gen and sights A. The question and answer are the same as before.}
\Unit{ceyuan-008.9}{8.9}{法曰：倍南行步，以東行步乘之，為實；東行歩為從方；一步常法；得全徑。}{Rule: Double the southward walk and multiply it by the eastward walk for the dividend. The eastward walk is the appended coefficient, and 1 bu is the constant divisor. This gives the full diameter.}
\Unit{ceyuan-008.10}{8.10}{草曰：立天元一為全徑，以減於二之甲南行步，得\Tian{-1元;960}，為兩个大差也。以乙東行步乘之，得\Tian{-80元;76800}，為圓徑冪{\zhsmall 寄左}。然後以天元冪與左相消，得\Tian{1;80元;76800}，以帶縱平方開之，得二百四十步，即城徑也。合問。}{Working: Set up the celestial element as the full diameter. Subtract it from twice A's southward walk, obtaining \(-x+960\) for 2 great differences. Multiply this by B's eastward walk, obtaining \(-80x+76{,}800\) for the square of the diameter of the circle (set this aside on the left). Then cancel the square of the celestial element against the left, obtaining \(x^{2}+80x=76{,}800\). Extract the square root with appended terms, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-008.11}{8.11}{又法：半之乙東行步乘南行步，為實；半之乙東行步為從；一步常法；得半徑。}{Another rule: Multiply half of B's eastward walk by the southward walk for the dividend. Take half of B's eastward walk as the appended coefficient and 1 bu as the constant divisor. This gives the radius.}
\Unit{ceyuan-008.12}{8.12}{草曰：立天元一為半城徑，減甲南行步，得\Tian{-1元;480}，為大差也。以半之東行步乘之，得\Tian{-40元;19200}，即半徑冪{\zhsmall 寄左}。然後以天元冪為同數，與左相消，得\Tian{1;40元;19200}，開帶縱平方，得一百二十步，倍之，即城徑也。合問。}{Working: Set up the celestial element as half the diameter of the city. Subtract it from A's southward walk, obtaining \(-x+480\) for the great difference. Multiply this by half the eastward walk, obtaining \(-40x+19{,}200\), which is the square of the radius (set this aside on the left). Then take the square of the celestial element as the equal quantity and cancel it against the left, obtaining \(x^{2}+40x=19{,}200\). Extract the square root with appended terms, obtaining 120 bu. Double it, and that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-008.13}{8.13}{或問：甲出西門南行四百八十步而止，乙從艮隅亦南行一百五十步，望見甲。問答同前。}{Someone asks: A goes out the west gate, walks 480 bu south, and stops. B also walks south, going 150 bu from the corner at point Gen, and sights A. The question and answer are the same as before.}
\Unit{ceyuan-008.14}{8.14}{法曰：兩行步相乘為實，南行步為從方，一為隅，得半徑。}{Rule: Multiply the 2 walks together for the dividend. Take the southward walk {\zhsmall [this edition: A's]} as the appended coefficient and 1 as the corner coefficient. This gives the radius.}
\Unit{ceyuan-008.15}{8.15}{草曰：立天元一為半城徑，以減乙南行步，得\Tian{-1元;150}，為半梯頭。以甲行步為梯底，以乘之，得\Tian{-480元;72000}，為半徑冪{\zhsmall 寄左}。然後以天元冪與左相消，得\Tian{1;480元;72000}，開帶縱平方，得一百二十步，倍之，即城徑也。合問。}{Working: Set up the celestial element as half the diameter of the city. Subtract it from B's southward walk, obtaining \(-x+150\) for half the trapezoid top. Take A's walk as the trapezoid bottom and multiply by it, obtaining \(-480x+72{,}000\) for the square of the radius (set this aside on the left). Then cancel the square of the celestial element against the left, obtaining \(x^{2}+480x=72{,}000\). Extract the square root with appended terms, obtaining 120 bu. Double it, and that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-008.16}{8.16}{或問：甲出西門南行四百八十步，乙出東門直行一十六步，望見甲。問答同前。}{Someone asks: A goes out the west gate and walks 480 bu south. B goes out the east gate, walks 16 bu straight ahead, and sights A. The question and answer are the same as before.}
\Unit{ceyuan-008.17}{8.17}{法曰：以四之東行步乗南行冪為實，從空，東行為亷，一步為隅法，得全徑。}{Rule: Multiply 4 times the eastward walk by the square of the southward walk for the dividend. The appended coefficient is empty, the eastward walk is the edge coefficient, and 1 bu is the corner coefficient. This gives the full diameter.}
\Unit{ceyuan-008.18}{8.18}{草曰：立天元一為圓徑，加乙東行步，得\Tian{1元;16}，為中勾；其甲南行即中股也。置東行步為小勾，以中股乘之，得\Tian{7680太}，合以中勾除；今不受除，便以為小股也{\zhsmall 内寄中勾分母}。乃復以中股乗之，得三百六十八萬六千四百；又四之，得一千四百七十四萬五千六百，為一段圓徑冪{\zhsmall 寄中勾分母，寄左}。然後以天元徑自之，又以中勾乘之，得\Tian{1;16;0元}，為同數，與左相消，得\Tian{1;16;0元;14745600}，以𢃄縱立方開之，得二百四十步，為城徑也。合問。}{Working: Set up the celestial element as the diameter of the circle and add B's eastward walk to it, obtaining \(x+16\) for the middle base. A's southward walk is the middle altitude. Set out the eastward walk as the small base and multiply it by the middle altitude, obtaining \(7{,}680\). It should be divided by the middle base. Here it does not admit of division, so simply take this as the small altitude (with the middle base denominator retained within). Multiply it again by the middle altitude, obtaining 3,686,400. Quadruple it, obtaining 14,745,600 for 1 piece of the square of the diameter of the circle (retain the middle base as denominator and set this aside on the left). Then multiply the celestial-element diameter by itself and multiply it by the middle base, obtaining \(x^{3}+16x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(x^{3}+16x^{2}=14{,}745{,}600\). Extract the cube root with appended terms, obtaining 240 bu for the diameter of the city. This agrees with the question.}
\Unit{ceyuan-008.19}{8.19}{按：不受除者，無可除之理也。凡二數，此數於彼數有可除之理則受除，無可除之理則不受除也。蓋除有法有實，實可二，法不可二。此題以中勾為法，而中勾内有一元，又有十六步，其為數已二矣，又何以均分不一之數乎？故曰不受也。寄分者，姑寄其應除之數也。俟求得兩相等數，而此數内尚少一除，不除此而轉乘彼，則兩數仍相等，猶之受除者也。此所謂以乘代除也。}{[Siku editors: Not accepting division means there is no basis on which division can be carried out. In every case of two numbers, if this number has a basis for being divided by that number, it accepts division. If it has no basis for being divided, it does not accept division. For in division there is a divisor and a dividend. The dividend may be two numbers, but the divisor cannot be two numbers. In this problem the middle base is the divisor, yet inside the middle base there is one yuan and also 16 bu. Its numbers are already two, so how could you divide evenly by a number that is not one? That is why he says it does not accept it. Retaining a denominator means setting aside for the time being the number that ought to be divided by. Once you find two equal quantities, and this quantity is still short of one division, rather than dividing this one you multiply the other by it instead. Then the two quantities are still equal, just as if it had accepted division. This is what is called replacing division with multiplication.]}
\Unit{ceyuan-008.20}{8.20}{或問：乙出南門東行七十二步而止，甲出西門南行四百八十步，望乙與城㕘相直。問答同前。}{Someone asks: B goes out the south gate, walks 72 bu east, and stops. A goes out the west gate, walks 480 bu south, and sights B in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-008.21}{8.21}{法曰：以乙東行冪乗甲南行為實，乙東行冪為從方，甲南行步内減二之東行步為益亷，一步常法，得半徑。}{Rule: Multiply the square of B's eastward walk by A's southward walk for the dividend. Take the square of B's eastward walk as the appended coefficient. Subtract twice the eastward walk from A's southward walk for the augmenting edge coefficient. With 1 bu as the constant divisor, this gives the radius.}
\Unit{ceyuan-008.22}{8.22}{草曰：立天元一為半城徑，以減南行步，得\Tian{-1元;480}，為小股；又以天元加乙東行步，得\Tian{1元;72}，為小勾；又以天元加南行步，得\Tian{1元;480}，為大股。乃置大股在地，以小勾乘之，得下式\Tian{1;552元;34560}，合以小股除之；今不受除，便以為大勾{\zhsmall 内寄小股分母}。又置天元半徑，以分母小股乘之，得\Tian{-1;480元}，以減大勾，得\Tian{2;72元;34560}，為半个梯底，於上。以乙東行七十二步為半个梯頭，以乘上位，得\Tian{144;5184元;2488320}，為半徑冪{\zhsmall 内寄小股分母}，寄左。然後置天元冪，又以分母小股乘之，得\Tian{-1;480;0元}，為同數，與左相消，得\Tian{-1;336;5184元;2488320}，以立方開之，得一百二十步，倍之，即城徑也。合問。}{Working: Set up the celestial element as half the diameter of the city and subtract it from the southward walk, obtaining \(-x+480\) for the small altitude. Again add the celestial element to B's eastward walk, obtaining \(x+72\) for the small base, and add the celestial element to the southward walk, obtaining \(x+480\) for the great altitude. Now set out the great altitude on the counting surface and multiply it by the small base, obtaining the following expression \(x^{2}+552x+34{,}560\). It should be divided by the small altitude. Here it does not admit of division, so simply take this as the great base (with the small altitude denominator retained within). Again set out the celestial-element radius and multiply it by the denominator, the small altitude, obtaining \(-x^{2}+480x\). Subtract this from the great base, obtaining \(2x^{2}+72x+34{,}560\) for half a trapezoid bottom, placed above. Take B's eastward walk of 72 bu as half a trapezoid top and multiply the upper position by it, obtaining \(144x^{2}+5{,}184x+2{,}488{,}320\) for the square of the radius (with the small altitude denominator retained within). Set this aside on the left. Then set out the square of the celestial element and multiply it in turn by the denominator, the small altitude, obtaining \(-x^{3}+480x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(-x^{3}+336x^{2}+5{,}184x=2{,}488{,}320\) {\zhsmall [this edition: 5{,}184 needs a slash: \(-x^{3}+336x^{2}-5{,}184x=2{,}488{,}320\)]}. Extract the cube root, obtaining 120 bu. Double it, and that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-008.23}{8.23}{又法曰：以二數相乘為實，相減為從，一虚法，平開，得半徑。}{Another rule: Multiply the 2 numbers together for the dividend, take their difference for the appended coefficient, and use 1 as the empty divisor. Extract the square root, obtaining the radius.}
\Unit{ceyuan-008.24}{8.24}{草曰：别得二數相併為大股内少一虚勾，其二數相減為大差弦也。立天元一為半徑，副置之：上位減於四百八十，得\Tian{-1元;480}，為股圓差{\zhsmall 即大差股也}；下位加七十二，得\Tian{1元;72}，與股圓差相乘，得下式\Tian{-1;408元;34560}，為一大差積{\zhsmall 寄左}。再以大差勾減於大差股，餘\Tian{-2元;408}，為較；又加入大差弦四百單八，共得\Tian{-2元;816}，為弦較共也。以天元乘之，得\Tian{-2;816元}，為同數，與左相消，得\Tian{-1;408元;34560}，以平方開之，得一百二十步，即半徑。合問。前法太煩，故又立此法以就簡也。}{Working: Separately one obtains the sum of the 2 numbers as the great altitude less 1 void base, while their difference is the great-difference hypotenuse. Set up the celestial element as the radius and set it out in duplicate. In the upper position subtract it from 480, obtaining \(-x+480\) for the altitude--circle difference (which is the great-difference altitude). In the lower position add 72 to it, obtaining \(x+72\). Multiply this by the altitude--circle difference, obtaining the following expression \(-x^{2}+408x+34{,}560\) for 1 great-difference product (set this aside on the left). Next subtract the great-difference base from the great-difference altitude, leaving \(-2x+408\) for the leg difference. Add in the great-difference hypotenuse, 408, obtaining \(-2x+816\) in all for the sum of hypotenuse and difference. Multiply this by the celestial element, obtaining \(-2x^{2}+816x\) for the equal quantity. Cancel it against the left, obtaining \(-x^{2}+408x=34{,}560\). Extract the square root, obtaining 120 bu, which is the radius. This agrees with the question. The preceding rule is too cumbersome, so I set up this one too, to keep it simple.}
\Unit{ceyuan-008.25}{8.25}{或問：乙出南門東行，不知步數而立。甲出西門南行四百八十步，望見乙與城㕘相直，又就乙行四百零八步，與乙相㑹。問答同前。}{Someone asks: B goes out the south gate, walks an unknown number of bu east, and stands there. A goes out the west gate, walks 480 bu south, and sights B in one line with the city. A then walks 408 bu toward B, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-008.26}{8.26}{法曰：二行步相減，以乘甲南行步，為實；甲東行步内減相減步，為益方；一步常法；得半徑。}{Rule: Subtract the 2 walks from one another and multiply the difference by A's southward walk for the dividend. Subtract the difference in bu from A's eastward walk {\zhsmall [this edition: the calculation gives the southward walk, \(480-72=408\)]} for the augmenting appended coefficient. With 1 bu as the constant divisor, this gives the radius.}
\Unit{ceyuan-008.27}{8.27}{草曰：識别得二行相減餘七十二步，即是乙出南門東行數也，更不湏用弦。遂立天元一為半城徑，加乙東行，得\Tian{1元;72}，為小勾也。副置南行步：上減天乙，得\Tian{-1元;480}，為小股；下加天元，得\Tian{1元;480}，為大股。乃置大股，以小勾乘之，得下式\Tian{1;552元;34560}，合以小股除之；今不受除，便以此為大勾也{\zhsmall 内帶小股分母}。又倍天元，以小股乘之，得下式\Tian{-2;960元}，以減於大勾，得\Tian{3;-408元;34560}，為勾圓差也。合以股圓差乘之，縁此勾圓差内已帶小股分母{\zhsmall 小股即股圓差也}，更不湏乘，便以此為半段黄方冪{\zhsmall 更無分母也}，寄左。乃以天元自之，又倍之，得\Tian{2;0元}，為同數，與左相消，得\Tian{-1;408元;34560}，以平方開之，得一百二十步，倍之，即城徑也。合問。}{Working: By identification one obtains 72 bu as the remainder on subtracting the 2 walks, which is exactly the number for B's eastward walk out of the south gate. There is no further need to use the hypotenuse. So set up the celestial element as half the diameter of the city and add B's eastward walk to it, obtaining \(x+72\) for the small base. Set out the southward walk in duplicate. In the upper position subtract the celestial element from it, obtaining \(-x+480\) for the small altitude. In the lower position add the celestial element, obtaining \(x+480\) for the great altitude. Now set out the great altitude and multiply it by the small base, obtaining the following expression \(x^{2}+552x+34{,}560\). It should be divided by the small altitude. Here it does not admit of division, so simply take this as the great base (carrying the small altitude denominator within). Again double the celestial element and multiply it by the small altitude, obtaining the following expression \(-2x^{2}+960x\). Subtract it from the great base, obtaining \(3x^{2}-408x+34{,}560\) for the base--circle difference. It should be multiplied by the altitude--circle difference, but this base--circle difference already carries the small altitude denominator within (the small altitude is the altitude--circle difference), so there is no need to multiply after all. Simply take this as half the square of the yellow square (there is no denominator left) and set this aside on the left. Then multiply the celestial element by itself and double it, obtaining \(2x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(-x^{2}+408x=34{,}560\). Extract the square root, obtaining 120 bu. Double it, and that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-008.28}{8.28}{或問：乙出東門直行，不知歩數而止。甲出西門南行四百八十步，望見乙，復就乙斜行五百四十四步，與乙相會。問答同前。}{Someone asks: B goes out the east gate, walks straight ahead an unknown number of bu, and stops. A goes out the west gate, walks 480 bu south, and sights B. A then walks 544 bu obliquely toward B, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-008.29}{8.29}{法曰：半南行步減半斜行步，以乘南行步，為實；從方空；半斜行、半南行相減得數，加入南行步，為隅法；得半徑。}{Rule: Subtract half the southward walk from half the oblique walk and multiply by the southward walk {\zhsmall [this edition: the calculation gives the square of the southward walk, \(32\times 480^{2}=7{,}372{,}800\)]} for the dividend. The appended coefficient is empty. Find the difference between half the oblique walk and half the southward walk, and add the result to the southward walk for the corner coefficient. This gives the radius.}
\Unit{ceyuan-008.30}{8.30}{草曰：識别得二行相減餘六十四步，即半徑為股之勾也。立天元為半徑，就以為小股；其二行相減餘六十四步，即小勾也。乃置甲南行步，加天元，得下式\Tian{1元;480}，為大股；以小勾乘之，得\Tian{64元;30720}；又以小股除之，得\Tian{64太;30720}，為大勾。又倍天元一減之，得下式\Tian{-2元;64太;30720}，為勾圓差也。半之，得\Tian{-1元;32太;15360}，於上。乃以天元減甲南行步，得\Tian{-1元;480}，為股圓差，以乘上位，得\Tian{1;-512元;0;7372800}，為半徑冪{\zhsmall 寄左}。然後以天元冪與左相消，得下式\Tian{-512元;0太;7372800}，以平方開之，得一百二十步，倍之，即城徑也。合問。}{Working: By identification one obtains 64 bu as the remainder on subtracting the 2 walks. This is the base for which the radius is the altitude. Set up the celestial element as the radius and take it straightaway as the small altitude. The 64 bu left on subtracting the 2 walks is the small base. Now set out A's southward walk and add the celestial element, obtaining the following expression \(x+480\) for the great altitude. Multiply it by the small base, obtaining \(64x+30{,}720\), and then divide by the small altitude, obtaining \(64+30{,}720x^{-1}\) for the great base. Again double 1 celestial element and subtract it, obtaining the following expression \(-2x+64+30{,}720x^{-1}\) for the base--circle difference. Halve it, obtaining \(-x+32+15{,}360x^{-1}\), placed above. Then subtract the celestial element from A's southward walk, obtaining \(-x+480\) for the altitude--circle difference. Multiply the upper position by it, obtaining \(x^{2}-512x+7{,}372{,}800x^{-1}\) for the square of the radius (set this aside on the left). Then cancel the square of the celestial element against the left, obtaining the following expression \(-512x+7{,}372{,}800x^{-1}=0\). Extract the square root, obtaining 120 bu. Double it, and that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-008.31}{8.31}{按：此問以小股為除法，蓋因小股只一天元，其數不二，猶有可除之理也。然得數降於實數之下者，皆不可以命名，至開方時，仍湏各升一位以計之，是兩邊各加一乘，猶是寄分之理也。}{[Siku editors: This problem takes the small altitude as the divisor, because the small altitude is only one celestial element, so its numbers are not two and there is still a basis on which it can divide. Yet none of the resulting numbers that fall below the dividend can be given a name. When it comes to extracting the root, you must still raise each by one position to compute it. That adds one multiplication to each of the two sides, which is still the principle of retaining a denominator.]}
\Unit{ceyuan-008.32}{8.32}{又法：以二數差乘二數併，開方，得邊勾；復以邊股乘之，為實；併二數而半之，為法；實如法，得二百四十步，即城徑{\zhsmall 此蓋用前勾上容圓法也}。}{Another rule: Multiply the difference of the 2 numbers by their sum and extract the square root, obtaining the side base. Multiply this in turn by the side altitude for the dividend. Add the 2 numbers together and halve the sum for the divisor. Divide the dividend by the divisor, obtaining 240 bu, which is the diameter of the city (this is just the earlier rule for a circle contained on the base).}
\Unit{ceyuan-008.33}{8.33}{或問：乙從乾地東行，不知幾步而止。甲出西門南行四百八十步，望見乙，復就乙斜行六百八十步，與乙相㑹。問答同前。}{Someone asks: B walks east from point Qian and stops after an unknown number of bu. A goes out the west gate, walks 480 bu south, and sights B. A then walks 680 bu obliquely toward B, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-008.34}{8.34}{法曰：併二行數，以二行差乘之，内減二行差冪，為實；併二行步及二行差，為從方；二步常法；得半徑。}{Rule: Add the 2 walks together and multiply the sum by their difference. Subtract the square of the difference of the 2 walks from it for the dividend. Add together the 2 walks and their difference for the appended coefficient. With 2 bu as the constant divisor, this gives the radius.}
\Unit{ceyuan-008.35}{8.35}{草曰：識别得二行相減餘二百步，即半圓徑與小差勾之共數也。立天元一為半城徑，加於二百步，得\Tian{1元;200}，為大勾也。又以天元加於甲南行步四百八十，得\Tian{1元;480}，即大股也。乃以大勾自之，得\Tian{1;400元;40000}，為勾冪{\zhsmall 寄左}。乃置乙斜行六百八十步為大弦，加入大股，共得\Tian{1元;1160}，於上。再置二行差，内減天元，得\Tian{-1元;200}，為小差勾，即股弦較，以乘上位，得\Tian{-1;-960元;232000}，為同數，與左相消，得\Tian{2;1360元;192000}，以平方開之，得一百二十步，倍之，即城徑也。合問。}{Working: By identification one obtains 200 bu as the remainder on subtracting the 2 walks. This is exactly half the diameter of the circle and the small-difference base together. Set up the celestial element as half the diameter of the city and add it to 200 bu, obtaining \(x+200\) for the great base. Again add the celestial element to A's southward walk of 480, obtaining \(x+480\), which is the great altitude. Now multiply the great base by itself, obtaining \(x^{2}+400x+40{,}000\) for the square of the base (set this aside on the left). Then set out B's oblique walk of 680 bu as the great hypotenuse. Add in the great altitude, obtaining \(x+1{,}160\) in all, placed above. Again set out the difference of the 2 walks and subtract the celestial element from it, obtaining \(-x+200\) for the small-difference base, which is the difference of altitude and hypotenuse. Multiply the upper position by this, obtaining \(-x^{2}-960x+232{,}000\) for the equal quantity. Cancel it against the left, obtaining \(2x^{2}+1{,}360x=192{,}000\). Extract the square root, obtaining 120 bu. Double it, and that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-008.36}{8.36}{又法求小差：二行相減，以自之，又四之，為實；二行相減，八之，於上；二之南行步内減二之二行相減數，又以加上位，為益方；二步常法。}{Another rule for finding the small difference: Subtract the 2 walks from one another. Multiply the difference by itself and quadruple it for the dividend. Subtract the 2 walks from one another, multiply the difference by 8, and place it above. Subtract twice the difference of the 2 walks from twice the southward walk, and add the result to the upper position for the augmenting appended coefficient. The constant divisor is 2 bu.}
\Unit{ceyuan-008.37}{8.37}{草曰：立天元一為小差，減二行差，得\Tian{-1元;200}，為半城徑；以自之，得\Tian{1;-400元;40000}；又四之，得\Tian{4;-1600元;160000}，為圓徑冪{\zhsmall 寄左}。然後以半城徑減於甲南行，得\Tian{1元;280}；又倍之，得\Tian{2元;560}，為兩个大差也；又以天元乘之，得\Tian{2;560元;0}，為同數，與左相消，得下式\Tian{-2;2160元;160000}，以平方開之，得八十步，為小差也。}{Working: Set up the celestial element as the small difference and subtract it from the difference of the 2 walks, obtaining \(-x+200\) for half the diameter of the city. Multiply it by itself, obtaining \(x^{2}-400x+40{,}000\), then quadruple it, obtaining \(4x^{2}-1{,}600x+160{,}000\) for the square of the diameter of the circle (set this aside on the left). Then subtract half the diameter of the city from A's southward walk, obtaining \(x+280\). Double it, obtaining \(2x+560\) for 2 great differences. Multiply it in turn by the celestial element, obtaining \(2x^{2}+560x\) for the equal quantity. Cancel it against the left, obtaining the following expression \(-2x^{2}+2{,}160x=160{,}000\). Extract the square root, obtaining 80 bu for the small difference.}
\Unit{ceyuan-008.38}{8.38}{或問：乙出南門南行，不知步數而立。甲出西門南行四百八十步，望乙與城㕘相直，復就乙斜行二百五十五步，與乙相㑹。問答同前。}{Someone asks: B goes out the south gate, walks an unknown number of bu south, and stands there. A goes out the west gate, walks 480 bu south, and sights B in one line with the city. A then walks 255 bu obliquely toward B, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-008.39}{8.39}{法曰：甲南行内減二之兩行差，餘以乘甲南行，又倍之，為實；二步為隅；得半徑。}{Rule: Subtract twice the difference of the 2 walks from A's southward walk. Multiply the remainder by A's southward walk and double the result for the dividend. Take 2 bu as the corner coefficient. This gives the radius.}
\Unit{ceyuan-009.1}{9.1}{草曰：别得二行步相減，餘二百二十五步，乃是半徑為勾之股也。立天元一為半城徑，就以為小勾率；其二行差二百二十五步，即為小股率。乃置甲南行步，加入天元，得\Tian{1元;480}，為大股。以天元小勾乘之，得\Tian{1;480元}，合以小股除，今不受除，{\zhsmall 按：此所謂不受除，乃其數竒零不能盡，非無可除之理也，與前辭同而意異。}便以此為大勾。{\zhsmall 内寄小股分母。}乃倍天元，以小股乘之，得\Tian{450元}，以減大勾，餘\Tian{1;30元}，為一个小差，於上。{\zhsmall 内寄小股分母。}乃以天元減甲南行步，得\Tian{-1元;480}，為大差也。以乘上位，得\Tian{-1;450;14400元}，又倍之，得\Tian{-2;900;28800元}，為圓徑冪，{\zhsmall 内寄小股分母。}寄左。然後倍天元以自之，又以小股乘之，得\Tian{900;0元}，為同數。與左相消，得\Tian{-2;0;28800}。以平方開之，得一百二十步，倍之即城徑也。合問。}{Working: Separately one obtains 225 bu as the remainder on subtracting the 2 walks. This is the altitude for which the radius is the base. Set up the celestial element as half the diameter of the city and take it straightaway as the small base rate. The difference of the 2 walks, 225 bu, is the small altitude rate. Now set out A's southward walk and add in the celestial element, obtaining \(x+480\) for the great altitude. Multiply it by the celestial-element small base, obtaining \(x^{2}+480x\). It should be divided by the small altitude. Here it does not admit of division, [Siku editors: ``Does not admit of division'' here means that the number leaves a remainder and cannot be divided exactly, not that there is no way to divide. The words are the same as before, but the meaning is different.] so simply take this as the great base. (With the small altitude denominator retained within.) Then double the celestial element and multiply it by the small altitude, obtaining \(450x\). Subtract it from the great base, leaving \(x^{2}+30x\) for 1 small difference, placed above. (With the small altitude denominator retained within.) Then subtract the celestial element from A's southward walk, obtaining \(-x+480\) for the great difference. Multiply the upper position by it, obtaining \(-x^{3}+450x^{2}+14{,}400x\), and double it, obtaining \(-2x^{3}+900x^{2}+28{,}800x\) for the square of the diameter of the circle, (with the small altitude denominator retained within) and set this aside on the left. Then double the celestial element, multiply it by itself, and multiply it by the small altitude, obtaining \(900x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(-2x^{3}+28{,}800x=0\). Extract the square root, obtaining 120 bu. Double it, and that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-009.2}{9.2}{按：此題止用股弦求勾法，即得城半徑。其必展轉數次而後始得者，益見其為發明立天元一之術，使人易曉也。後多有倣此者。}{[Siku editors: In this problem, using only the rule for finding the base from the altitude and hypotenuse gives the radius of the city right away. He insists on going through several turns before finally getting it, which shows all the more clearly that he means to illuminate the method of setting up the celestial element and make it easy to understand. Many later problems follow this same pattern.]}
\Unit{ceyuan-009.3}{9.3}{或問：乙出南門直行一百三十五步而止，甲出西門南行四百八十步，望乙與城㕘相直。問答同前。}{Someone asks: B goes out the south gate, walks 135 bu straight ahead, and stops. A goes out the west gate, walks 480 bu south, and sights B in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-009.4}{9.4}{法曰：二行步相減，餘以自乘，内減乙行冪，為實；二之甲南行，為益從；一步常法。得半徑。}{Rule: Subtract the 2 walks from one another. Multiply the remainder by itself and subtract the square of B's walk from it for the dividend. Take twice A's southward walk as the augmenting appended coefficient and 1 bu as the constant divisor. This gives the radius.}
\Unit{ceyuan-009.5}{9.5}{草曰：立天元一以為半徑，便以為勾率。又以天元加乙行步，併以減於甲行步，得\Tian{-1元;345}，為股率。乃置乙南行步一百三十五步為小股，以勾率乘之，得\Tian{135元}，合以股率除之，今不受除，乃便以此為小勾。{\zhsmall 内寄股率分母。}又置乙南行步，加二天元，得\Tian{2元;135}，為大股，以勾率乘之，得\Tian{2;135元}，合以股率除之，今不受除，便以此為大勾。{\zhsmall 内寄股率分母。}以小勾、大勾相乘，得\Tian{270;18225;0元}，為半徑冪，{\zhsmall 内帶股率冪為分母。}寄左。然後置天元，以自乘，又以股率冪乘之，得\Tian{1;-690;119025;0元}，為同數。與左相消，得\Tian{-1;960;100800}。以平方開之，得一百二十步，倍之即城徑也。合問。}{Working: Set up the celestial element as the radius and simply take it as the base rate. Again add the celestial element to B's walk and subtract them together from A's walk, obtaining \(-x+345\) for the altitude rate. Now set out B's southward walk of 135 bu as the small altitude and multiply it by the base rate, obtaining \(135x\). It should be divided by the altitude rate. Here it does not admit of division, so simply take this as the small base. (With the altitude rate denominator retained within.) Again set out B's southward walk and add 2 celestial elements to it, obtaining \(2x+135\) for the great altitude. Multiply this by the base rate, obtaining \(2x^{2}+135x\). It should be divided by the altitude rate. Here it does not admit of division, so simply take this as the great base. (With the altitude rate denominator retained within.) Multiply the small base and great base together, obtaining \(270x^{3}+18{,}225x^{2}\) for the square of the radius, (carrying the square of the altitude rate as denominator within) and set this aside on the left. Then set out the celestial element, multiply it by itself, and multiply it by the square of the altitude rate, obtaining \(x^{4}-690x^{3}+119{,}025x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(-x^{4}+960x^{3}=100{,}800x^{2}\). Extract the square root, obtaining 120 bu. Double it, and that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-009.6}{9.6}{按：此草得數為九百六十立方少一三乘方，與十萬零八百平方等，皆虚數也。各降二位，即如各以平方除之，乃為九百六十元少一平方，與十萬零八百步等。兩數等，所降之位又等，則兩數仍相等，而實積步數乃出矣，故可以帶縱平方開之也。此係降位而得實數者，與前升位而得實數者，其理互相發明。草中不言，蓋以為不待於言也。}{[Siku editors: This working gives 960 cubes less 1 third-multiplication power equal to 100,800 squares. These are all formal quantities. Lower each by 2 positions, which is just like dividing each by the square. Then 960 yuan less 1 square is equal to 100,800 bu. The 2 quantities are equal and are lowered by an equal number of positions, so the 2 quantities are still equal, and only then does the number of bu in the dividend appear. This is why one can extract the square root with appended terms. Here the dividend comes out by lowering the positions, whereas earlier it came out by raising the positions. Each sheds light on the other. The working does not say so, no doubt because he thought it went without saying.]}
\Unit{ceyuan-009.7}{9.7}{或問：甲乙二人同出西門，向南行，至西南十字道口分路。乙折東行一百九十二步而立；甲又南行，甲通行四百八十步，望乙與城㕘相直。問答同前。}{Someone asks: A and B go out the west gate together and walk south, parting ways at the southwest crossroads. B turns east, walks 192 bu, and stands there. A continues south and, after walking 480 bu in all, sights B in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-009.8}{9.8}{法曰：兩行相乘得數，又以乙東行乘之，為實。二行相乘，於上位；又置乙東行，以二行相減數乘之，得數，加上位，為法。}{Rule: Multiply the 2 walks together, then multiply the result by B's eastward walk for the dividend. Multiply the 2 walks together and place the product in the upper position. Again set out B's eastward walk and multiply it by the difference of the 2 walks. Add the result to the upper position for the divisor.}
\Unit{ceyuan-009.9}{9.9}{草曰：立天元一為半城徑，副置。上位加南行步，得\Tian{1元;480}，為大股也；下位減於甲行步，得\Tian{-1元;480}，為小股也。其乙東行即小勾也。置大股，以小勾乘之，得\Tian{192元;92160}，内寄小股\Tian{-1元;480}為母，便以為大勾也。置天元，以母通之，得\Tian{-1;480元}，減於大勾，得\Tian{1;-288元;92160}，為半个矮梯底，於上。再置乙東行，内減天元，得下式\Tian{-1元;192}，為半个矮梯頭，以乘上位，得下式\Tian{-1;480;-147456元;17694720}，為半徑冪，寄左。再置天元，以自之為冪，又以分母乘之，得\Tian{-1;480;0元}，為如積。與左相消，得\Tian{147456元;17694720}，上法下實，得一百二十步，即城之半徑也。合問。}{Working: Set up the celestial element as half the diameter of the city and set it out in duplicate. In the upper position add the southward walk to it, obtaining \(x+480\) for the great altitude. In the lower position subtract it from A's walk, obtaining \(-x+480\) for the small altitude. B's eastward walk is the small base. Set out the great altitude and multiply it by the small base, obtaining \(192x+92{,}160\), with the small altitude \(-x+480\) retained within as denominator. Simply take this as the great base. Set out the celestial element and multiply through by the denominator, obtaining \(-x^{2}+480x\). Subtract it from the great base, obtaining \(x^{2}-288x+92{,}160\) for half the bottom of the low trapezoid, placed above. Again set out B's eastward walk and subtract the celestial element from it, obtaining the following expression \(-x+192\) for half the top of the low trapezoid. Multiply the upper position by this, obtaining the following expression \(-x^{3}+480x^{2}-147{,}456x+17{,}694{,}720\) for the square of the radius. Set this aside on the left. Again set out the celestial element, multiply it by itself for the square, and multiply it by the denominator, obtaining \(-x^{3}+480x^{2}\) for an expression equal to the stored product. Cancel it against the left, obtaining \(147{,}456x=17{,}694{,}720\). The upper is the divisor, the lower the dividend. This gives 120 bu, which is the radius of the city. This agrees with the question.}
\Unit{ceyuan-009.10}{9.10}{按：草中相消法皆得兩邊數，此獨得一邊二數。蓋此條共數比彼條共數少一數，又多一數，為相等，則多少二數其必為相等無疑矣。多少數多者亦倣此。此又相消法中之一變也。}{[Siku editors: In the workings, the rule of cancellation always leaves numbers on both sides. Here alone it leaves two numbers on one side. For if the total of this expression is less than the total of that expression by one number and also greater by another number, while still being equal, then those two numbers, the shortfall and the excess, must beyond doubt be equal to each other. Cases with more shortfall and excess numbers follow this same pattern. This is one more variation in the rule of cancellation.]}
\Unit{ceyuan-009.11}{9.11}{又法：二行步相乘，為實；倍甲南行，内減乙東行，為法。}{Another rule: Multiply the 2 walks together for the dividend. Double A's southward walk and subtract B's eastward walk from it for the divisor.}
\Unit{ceyuan-009.12}{9.12}{草曰：立天元一為半城徑，副置。上位加甲南行，得\Tian{1元;480}，為大股；下位減甲行步，得\Tian{-1元;480}，為小股，便是股圓差也。其乙東行即小勾也。置大股，以小勾乘之，得\Tian{192元;92160}，内寄小股\Tian{-1元;480}為母，便以為大勾也。再置天元，以二之，又以分母乘之，得\Tian{-2;960元}，為全徑，以減於大勾，餘\Tian{2;-768元;92160}，為勾圓差也。合以股圓差乘之，縁内已有小股分母，不湏乘，便以此為兩段之半徑冪也，更無分母。{\zhsmall 寄左。}然後置天元冪，以二之，得\Tian{2;0元}，為如積。以左相消，得\Tian{768元;92160}，上法下實，得一百二十步，即半城徑也。合問。}{Working: Set up the celestial element as half the diameter of the city and set it out in duplicate. In the upper position add A's southward walk to it, obtaining \(x+480\) for the great altitude. In the lower position subtract it from A's walk, obtaining \(-x+480\) for the small altitude, which is simply the altitude--circle difference. B's eastward walk is the small base. Set out the great altitude and multiply it by the small base, obtaining \(192x+92{,}160\), with the small altitude \(-x+480\) retained within as denominator. Simply take this as the great base. Again set out the celestial element, double it, and multiply it by the denominator, obtaining \(-2x^{2}+960x\) for the full diameter. Subtract this from the great base, leaving \(2x^{2}-768x+92{,}160\) for the base--circle difference. It should be multiplied by the altitude--circle difference, but it already has the small altitude denominator within, so there is no need to multiply. Simply take this as twice the square of the radius. There is no denominator left. (Set this aside on the left.) Then set out the square of the celestial element and double it, obtaining \(2x^{2}\) for an expression equal to the stored product. Cancel it against the left, obtaining \(768x=92{,}160\). The upper is the divisor, the lower the dividend. This gives 120 bu, which is half the diameter of the city. This agrees with the question.}
\Unit{ceyuan-009.13}{9.13}{或問：見邊股四百八十步，叀弦三十四步。問答同前。{\zhsmall 此題在「甲乙二人同出西門南行至十字道，乙折東行一百九十二步而立，甲又南行，甲通行四百八十步，望見乙與城㕘相直」之後。}}{Someone asks: Given a side altitude of 480 bu and a zhuan hypotenuse of 34 bu. The question and answer are the same as before. [Note: This problem comes after ``A and B go out the west gate together and walk south as far as the crossroads. B turns east, walks 192 bu, and stands there. A continues south, walking 480 bu in all, and sights B in one line with the city.'']}
\Unit{ceyuan-009.14}{9.14}{法曰：叀弦乘邊股，半之，為實；半叀弦、半邊股相併，為從；半步隅法。平方得叀股。}{Rule: Multiply the side altitude by the zhuan hypotenuse and halve the product for the dividend. Add half the zhuan hypotenuse and half the side altitude together for the appended coefficient. Take \(\tfrac{1}{2}\) bu as the corner coefficient. Extract the square root, obtaining the zhuan altitude.}
\Unit{ceyuan-009.15}{9.15}{草曰：立天元一為叀股，加叀弦，得\Tian{1元;34}，為平勾也。又以天元減邊股而半之，得\Tian{-0.5元;240}，為髙股也。平勾、髙股相乘，得\Tian{-0.5;223;8160}，為半徑冪，{\zhsmall 寄左。}然後以天元乘邊股，得\Tian{480元}，為同數。與左相消，得下式\Tian{0.5;257;8160}，開平方，得叀股三十步，以乘邊股，開平方，倍之，即圓城徑也。合問。}{Working: Set up the celestial element as the zhuan altitude. Add it to the zhuan hypotenuse, obtaining \(x+34\) for the level base. Again subtract the celestial element from the side altitude and halve the result, obtaining \(-0.5x+240\) for the high altitude. Multiply the level base and high altitude together, obtaining \(-0.5x^{2}+223x+8{,}160\) for the square of the radius. (Set this aside on the left.) Then multiply the celestial element by the side altitude, obtaining \(480x\) for the equal quantity. Cancel it against the left, obtaining the following expression \(0.5x^{2}+257x=8{,}160\). Extract the square root, obtaining a zhuan altitude of 30 bu. Multiply it by the side altitude, extract the square root, and double it. That is the diameter of the round city. This agrees with the question.}
\Unit{ceyuan-009.16}{9.16}{按：此問原稿在三卷末。}{[Siku editors: In the original draft this question was at the end of Volume 3.]}
\Unit{ceyuan-009.17}{9.17}{或問：見邊股四百八十，明弦一百五十三。問答同前。}{Someone asks: Given a side altitude of 480 and a bright hypotenuse of 153. The question and answer are the same as before.}
\Unit{ceyuan-009.18}{9.18}{法曰：二云數相減，復倍之，内減邊股，復以邊股乘之，於上；又以明弦冪乘上位，為實。以邊股乘明弦冪，又二之，為從。二云數相減，餘以自之，為第一亷。二云數相減，又倍之，為第二益亷。一常法。開三乘方，得明勾。}{Rule: Subtract the 2 stated numbers from one another. Double the difference, subtract the side altitude from it, and multiply it in turn by the side altitude, placing the result above. Multiply the upper position by the square of the bright hypotenuse for the dividend. Multiply the square of the bright hypotenuse by the side altitude and double it for the appended coefficient. Subtract the 2 stated numbers from one another and multiply the remainder by itself for the first edge coefficient. Subtract the 2 stated numbers from one another and double the difference for the second edge coefficient, which is augmenting. Take 1 as the constant divisor. Extract the root of the third-multiplication power, obtaining the bright base.}
\Unit{ceyuan-009.19}{9.19}{草曰：立天元一為明勾，加明弦，得\Tian{1元;153}，為髙股也。以髙股減邊股，餘\Tian{-1元;327}，為髙弦。以倍之，得\Tian{-2元;654}，為黄廣弦也。内減邊股，得\Tian{-2元;174}，為叀股。復以邊股乘之，得\Tian{-960元;83520}，於上。又以明弦自乘，得二萬三千四百零九，為分母，以乘上位，得\Tian{-22472640元;1955119680}，為𢃄分半徑冪，{\zhsmall 寄左。}然後置黄廣弦，以天元乘之，得\Tian{-2;654元}，復合以明弦除之，不除，寄為母，便以此為全徑。又半之，得\Tian{-1;327元}，為半徑，以自之，得\Tian{1;-654;106929}，為同數。與左相消，得下式\Tian{1;-654;106929;-22472640;1955119680}，開三乘方，得七十二步，即明勾也。餘各依法求之。合問。}{Working: Set up the celestial element as the bright base and add it to the bright hypotenuse, obtaining \(x+153\) for the high altitude. Subtract the high altitude from the side altitude, leaving \(-x+327\) for the high hypotenuse. Double it, obtaining \(-2x+654\) for the yellow-breadth hypotenuse. Subtract the side altitude from it, obtaining \(-2x+174\) for the zhuan altitude. Multiply it in turn by the side altitude, obtaining \(-960x+83{,}520\), placed above. Again multiply the bright hypotenuse by itself, obtaining 23,409 for the denominator. Multiply the upper position by it, obtaining \(-22{,}472{,}640x+1{,}955{,}119{,}680\) for the square of the radius carrying the denominator. (Set this aside on the left.) Then set out the yellow-breadth hypotenuse and multiply it by the celestial element, obtaining \(-2x^{2}+654x\). It should in turn be divided by the bright hypotenuse. Without dividing, retain it as denominator and simply take this as the full diameter. Halve it, obtaining \(-x^{2}+327x\) for the radius. Multiply it by itself, obtaining \(x^{4}-654x^{3}+106{,}929x^{2}\) for the equal quantity. Cancel it against the left, obtaining the following expression \(x^{4}-654x^{3}+106{,}929x^{2}-22{,}472{,}640x=1{,}955{,}119{,}680\) {\zhsmall [this edition: the slash through 22{,}472{,}640 is wrong: \(x^{4}-654x^{3}+106{,}929x^{2}+22{,}472{,}640x=1{,}955{,}119{,}680\)]}. Extract the root of the third-multiplication power, obtaining 72 bu, which is the bright base. Find each of the rest according to the rules. This agrees with the question.}
\Unit{ceyuan-009.20}{9.20}{又法：邊股内減二明弦，以邊股乘之，復以明弦冪乘之，為三乘方實；亷、從並同前。}{Another rule: Subtract twice the bright hypotenuse from the side altitude. Multiply the result by the side altitude, then by the square of the bright hypotenuse, for the dividend for extracting the root of the third-multiplication power. The edge coefficients and the appended coefficient are all as before.}
\Unit{ceyuan-009.21}{9.21}{草曰：識别得二數相減，餘為髙股、虚弦共，又為髙弦、明勾共。此餘數内又去半徑，即明和也。明和、明弦相併，即股圓差；相減，則明黄方也。又倍明弦，加明黄，亦得股圓差也。邊股内減明勾，餘即大差弦也。立天元一為明勾，減於云數相減數，得\Tian{-1元;327}，即髙弦也。以髙弦減邊股，得\Tian{1元;153}，即髙股也。以髙股減於云數相減數，得\Tian{-1元;174}，即虚弦也。以天元又減虚弦，得\Tian{-2元;174}，即叀股也。乃置髙弦，以天元乘之，得\Tian{-1;327元}，合明弦除之，不受除，便以此為髙勾也。{\zhsmall 即半徑。}髙勾自之，得\Tian{1;-654;106929;0元}，為半徑冪，{\zhsmall 内帶明弦冪分母。}寄左。然後置邊股，以叀股乘之，得\Tian{-960元;83520}，為半徑冪，又以明弦冪二萬三千四百零九分母通之，得\Tian{-22472640元;1955119680}，為同數。與左相消，得實、從、亷、隅五層，如前式。}{Working: By identification one obtains the difference of the 2 numbers as the high altitude and the void hypotenuse together, and also as the high hypotenuse and the bright base together. Subtract the radius as well from this difference, and that is the bright leg sum. Add the bright leg sum and the bright hypotenuse together, and that is the altitude--circle difference. Subtract one from the other, and that is the bright yellow square. Again double the bright hypotenuse and add the bright yellow, and this too gives the altitude--circle difference. Subtract the bright base from the side altitude, and the remainder is the great-difference hypotenuse. Set up the celestial element as the bright base and subtract it from the difference of the stated numbers, obtaining \(-x+327\), which is the high hypotenuse. Subtract the high hypotenuse from the side altitude, obtaining \(x+153\), which is the high altitude. Subtract the high altitude from the difference of the stated numbers, obtaining \(-x+174\), which is the void hypotenuse. Again subtract the celestial element from the void hypotenuse, obtaining \(-2x+174\), which is the zhuan altitude. Then set out the high hypotenuse and multiply it by the celestial element, obtaining \(-x^{2}+327x\). It should be divided by the bright hypotenuse. It does not admit of division, so simply take this as the high base. (That is, the radius.) Multiply the high base by itself, obtaining \(x^{4}-654x^{3}+106{,}929x^{2}\) for the square of the radius, (carrying the square of the bright hypotenuse as denominator within) and set this aside on the left. Then set out the side altitude and multiply it by the zhuan altitude, obtaining \(-960x+83{,}520\) for the square of the radius. Then multiply through by the denominator, 23,409, the square of the bright hypotenuse, obtaining \(-22{,}472{,}640x+1{,}955{,}119{,}680\) for the equal quantity. Cancel it against the left, obtaining 5 rows for the dividend, appended coefficient, edge coefficients, and corner coefficient, as in the preceding expression.}
\Unit{ceyuan-009.22}{9.22}{或問：邊股四百八十步，髙弦二百五十五步。問答同前。}{Someone asks: The side altitude is 480 bu and the high hypotenuse is 255 bu. The question and answer are the same as before.}
\Unit{ceyuan-009.23}{9.23}{法曰：以邊股減於二之髙弦，復以邊股乘之，開平方，得半徑。}{Rule: Subtract the side altitude from twice the high hypotenuse, then multiply by the side altitude. Extract the square root to get the radius.}
\Unit{ceyuan-009.24}{9.24}{草曰：立天元一為半徑。先倍髙弦，内減邊股，餘\Tian{30}，復以邊股乘之，得\Tian{0;14400}，寄左。以天元冪與左相消，得\Tian{1;0元;14400}，開平方，得數，倍之，即城徑也。合問。}{Working: Set up the celestial element as the radius. First double the high hypotenuse and subtract the side altitude from it, leaving \(30\). Multiply by the side altitude, obtaining \(14{,}400\), and set this aside on the left. Cancel the square of the celestial element against the left, obtaining \(x^{2}=14{,}400\). Extract the square root and double the number you get: this is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-009.25}{9.25}{或問：邊股四百八十步，平弦一百三十六步。答問同前。}{Someone asks: The side altitude is 480 bu and the level hypotenuse is 136 bu. The answer and question are the same as before.}
\Unit{ceyuan-009.26}{9.26}{法曰：置平弦，以邊股再乘之，為實；以邊股自之，為益從；平弦為益亷；一虚隅。開立方，得半徑。}{Rule: Set out the level hypotenuse and multiply it twice by the side altitude for the dividend. Multiply the side altitude by itself for the augmenting appended coefficient. The level hypotenuse is the augmenting edge coefficient; 1 is the empty corner coefficient. Extract the cube root to get the radius.}
\Unit{ceyuan-009.27}{9.27}{草曰：别得平弦即皇極勾也。立天元一為半徑，副之。上位加平弦，得\Tian{1元;136}，即邊勾也；下位減於平弦，得\Tian{-1元;136}，即叀勾也。置叀勾，以邊股乘之，得\Tian{-480元;65280}，合邊勾除，今不受除，寄為母，便以此為叀股。乃以此邊股乘之，得\Tian{-230400;31334400}，為半徑冪，{\zhsmall 内𢃄邊勾分母。}寄左。然後以天元為冪，以分母邊勾乘之，得\Tian{1;136;0元}，為同數。與左相消，得\Tian{1;136;230400;31334400}，開立方，得一百二十步，倍之，即城徑也。合問。}{Working: Separately one obtains that the level hypotenuse is just the imperial-pole base. Set up the celestial element as the radius and set it out in duplicate. In the upper position add the level hypotenuse, obtaining \(x+136\), which is the side base. Subtract the lower position from the level hypotenuse, obtaining \(-x+136\), which is the zhuan base. Set out the zhuan base and multiply it by the side altitude, obtaining \(-480x+65{,}280\). It should be divided by the side base. Here the division does not go through; retain it as denominator and simply take this as the zhuan altitude. Then multiply this by the side altitude, obtaining \(-230{,}400x+31{,}334{,}400\) for the square of the radius, (carrying the side-base denominator within) Set this aside on the left. Then square the celestial element and multiply it by the denominator, the side base, obtaining \(x^{3}+136x^{2}\) as the equal quantity. Cancel it against the left, obtaining \(x^{3}+136x^{2}+230{,}400x=31{,}334{,}400\). Extract the cube root, obtaining 120 bu. Double it: this is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-009.28}{9.28}{或問：邊股四百八十步，明股明弦和二百八十八步。問答同前。}{Someone asks: The side altitude is 480 bu and the sum of the bright altitude and hypotenuse is 288 bu. The question and answer are the same as before.}
\Unit{ceyuan-009.29}{9.29}{法曰：以云之云數相減，餘加邊股，復以減餘乘之，訖，又折半，於上；又以減餘自之，減上位，為實。併云數，半之，為法。得明勾。}{Rule: Subtract one stated number from the other. Add the remainder to the side altitude, multiply by the remainder from the subtraction, then halve the product and place it above. Multiply the remainder from the subtraction by itself and subtract it from the upper position for the dividend. Add the stated numbers together and halve the sum for the divisor. This gives the bright base.}
\Unit{ceyuan-009.30}{9.30}{草曰：别得二數相減，餘為大差勾。立天元一為明勾，減於大差勾，得\Tian{-1元;192}，即半徑也。又以天元減半徑，得\Tian{-2元;192}，為虚勾，於上。又以半徑加邊股，得\Tian{-1元;672}，為通股，於下。上下相乘，得\Tian{2;-1536元;129024}，折半，得\Tian{1;-768元;64512}，為半徑冪，{\zhsmall 寄左。}然後以半徑冪\Tian{1;-384元;36864}為同數。與左相消，得\Tian{384元;27648}，上法下實，得七十二步，即明勾也。合問。}{Working: Separately one obtains that the remainder when the two numbers are subtracted is the great-difference base. Set up the celestial element as the bright base and subtract it from the great-difference base, obtaining \(-x+192\), which is the radius. Then subtract the celestial element from the radius, obtaining \(-2x+192\) for the void base, and place it above. Add the radius to the side altitude, obtaining \(-x+672\) for the through altitude, and place it below. Multiply the upper and lower positions together, obtaining \(2x^{2}-1{,}536x+129{,}024\), and halve it, obtaining \(x^{2}-768x+64{,}512\) for the square of the radius. (Set this aside on the left.) Then take the square of the radius, \(x^{2}-384x+36{,}864\), as the equal quantity. Cancel it against the left, obtaining \(384x=27{,}648\). The upper is the divisor, the lower the dividend. This gives 72 bu, which is the bright base. This agrees with the question.}
\Unit{ceyuan-009.31}{9.31}{或問：見邊股四百八十步，叀勾叀弦和五十步。問答同前。}{Someone asks: The side altitude is given as 480 bu and the sum of the zhuan base and hypotenuse as 50 bu. The question and answer are the same as before.}
\Unit{ceyuan-010.1}{10.1}{法曰：半邊股、半和步相併，得為泛率。以汎半減邊股，以自之，又二之於上；以和步乘泛率，減上位，為實。以汎率減邊股，六之於上，内又加半个邊股、三个和步，為益從。三步常法。得叀股。}{Rule: Add half the side altitude and half the sum in bu {\zhsmall [this edition: the calculation gives one and a half times the sum: \(240+75=315\), and the dividend \(2\times 165^{2}-50\times 315=38{,}700\) of the working]} for the provisional rate. Subtract the provisional rate from the side altitude, multiply the remainder by itself, double it, and place it above. Multiply the provisional rate by the sum in bu and subtract the product from the upper position for the dividend. Subtract the provisional rate from the side altitude and place 6 times the remainder above. Add to it half the side altitude and 3 times the sum in bu for the augmenting appended coefficient. Use 3 bu as the constant divisor. This gives the zhuan altitude.}
\Unit{ceyuan-010.2}{10.2}{草曰：别得和步得叀股，即小差也；小差、邊股共，即二中差{\zhsmall 按此句誤}。立天元一為叀股，加和步，得\Tian{1元;50}，即小差也。以小差加邊股而半之，得\Tian{0.5元;265}，即中差也。中、小差相併，得\Tian{1.5元;315}，即大差也。以小差乘之，得\Tian{1.5;390元;15750}，為半段徑冪{\zhsmall 寄左}。然後置邊股，内減大差，得\Tian{-1.5元;165}，為半徑。以自之，得\Tian{2.25;-495元;27225}；又倍之，得下式\Tian{4.5;-990元;54450}，與左相消，得下式\Tian{-3;1380元;38700}。開平方，得三十步，即叀股也。合問。}{Working: Separately one obtains that the sum in bu with the zhuan altitude added is just the small difference. The small difference and the side altitude together are twice the middle difference [Siku editors: This sentence is wrong]. Set up the celestial element as the zhuan altitude and add the sum in bu, obtaining \(x+50\), which is the small difference. Add the small difference to the side altitude and halve the sum, obtaining \(0.5x+265\), which is the middle difference. Add the middle and small differences together, obtaining \(1.5x+315\), which is the great difference. Multiply it by the small difference, obtaining \(1.5x^{2}+390x+15{,}750\) for half the square of the diameter (set this aside on the left). Then set out the side altitude and subtract the great difference from it, obtaining \(-1.5x+165\) for the radius. Multiply it by itself, obtaining \(2.25x^{2}-495x+27{,}225\), and double it, obtaining the following expression, \(4.5x^{2}-990x+54{,}450\). Cancel it against the left, obtaining the following expression, \(-3x^{2}+1{,}380x=38{,}700\). Extract the square root, obtaining 30 bu, which is the zhuan altitude. This agrees with the question.}
\Unit{ceyuan-010.3}{10.3}{按：草云「以小差、邊股共，即二中差」，有誤。蓋中差即勾股較，小差即股弦較，邊股即勾弦較與容圓半徑和。若設勾二十、股二十一、弦二十九，則勾弦較九，容圓半徑六，併之得十五，為邊股；股弦較八，為小差；小差、邊股共得二十三；勾股較一，為中差，倍之僅得二，則相差二十一矣。是知細草乃因題數之偶合而誤，非正法也。今依其術，另設法、草於後，以補其闕。}{[Siku editors: Where the working says, ``The small difference and the side altitude together are twice the middle difference,'' there is an error. For the middle difference is the difference of base and altitude, the small difference is the difference of altitude and hypotenuse, and the side altitude is the sum of the difference of base and hypotenuse and the radius of the contained circle. Suppose we take base 20, altitude 21, and hypotenuse 29. Then the difference of base and hypotenuse is 9, and the radius of the contained circle is 6. Adding them together gives 15 as the side altitude. The difference of altitude and hypotenuse is 8 as the small difference. The small difference and side altitude together give 23. Meanwhile the difference of base and altitude is 1 as the middle difference, and doubling it gives only 2, so they differ by 21. From this we know that the detailed working went wrong through a chance coincidence in the numbers of the problem, and is not a true rule. Following his method, we have now set out a separate rule and working below to make up for this gap.]}
\Unit{ceyuan-010.4}{10.4}{法曰：以叀勾弦和自之，邊股再乘，為實。倍邊股，加叀勾弦和，再以叀勾弦和乘之，為從。又倍叀勾弦和，減邊股，餘為益亷。一為隅。𢃄縱立方開之，得叀股。}{[Siku editors: Rule: Multiply the sum of the zhuan base and hypotenuse by itself, then multiply the product by the side altitude for the dividend. Double the side altitude, add the sum of the zhuan base and hypotenuse, and multiply by that sum for the appended coefficient. Then double the sum of the zhuan base and hypotenuse and subtract it from the side altitude. Use the remainder for the augmenting edge coefficient. Use 1 as the corner coefficient. Extract the cube root with an appended coefficient to get the zhuan altitude.]}
\Unit{ceyuan-010.5}{10.5}{草曰：别得邊股即髙股弦和，叀股即髙股弦差，叀股弦和即平勾也。立天天一為叀股，自之，得\Tian{1;0元}，應以叀勾弦和除之；不除，便以為叀勾弦較{\zhsmall 内寄叀勾弦和分母}。轉以叀勾弦和自之，得\Tian{2500}，為叀勾弦和；加叀勾弦較，得\Tian{1;0元;2500}，為倍叀弦。又以叀勾弦和分母乘倍叀股，得\Tian{100元}，為倍叀股；與倍叀弦相加，得\Tian{1;100;2500}，為倍叀股弦和，即倍平勾。又於邊股内減叀股，得\Tian{-1元;480}，為倍髙股。倍髙股、倍平勾相乘，得\Tian{-1;380;45500;1200000}，為圓徑冪，寄左。又以邊股、叀股相乘，得\Tian{480元}，為半徑冪；四因之，得\Tian{1920元}，為圓徑冪；又以叀勾弦和分母乘之，得\Tian{96000元}，為同數。與左相消，得\Tian{1;-380;50500;1200000}，開帶縱立方，得叀股三十步。合問。}{[Siku editors: Working: Separately one obtains that the side altitude is just the sum of the high altitude and hypotenuse, the zhuan altitude is just the difference of the high altitude and hypotenuse, and the sum of the zhuan altitude and hypotenuse is just the level base. Set up the celestial element as the zhuan altitude and multiply it by itself, obtaining \(x^{2}\). It should be divided by the sum of the zhuan base and hypotenuse; without dividing, simply take this as the difference of the zhuan base and hypotenuse (with the sum of the zhuan base and hypotenuse retained within as denominator). Then multiply the sum of the zhuan base and hypotenuse by itself, obtaining \(2{,}500\) for the sum of the zhuan base and hypotenuse. Add the difference of the zhuan base and hypotenuse, obtaining \(x^{2}+2{,}500\) for twice the zhuan hypotenuse. Then multiply twice the zhuan altitude by the denominator, the sum of the zhuan base and hypotenuse, obtaining \(100x\) for twice the zhuan altitude. Add this to twice the zhuan hypotenuse, obtaining \(x^{2}+100x+2{,}500\) for twice the sum of the zhuan altitude and hypotenuse, which is twice the level base. Now subtract the zhuan altitude from the side altitude, obtaining \(-x+480\) for twice the high altitude. Multiply twice the high altitude by twice the level base, obtaining \(-x^{3}+380x^{2}+45{,}500x+1{,}200{,}000\) for the square of the diameter of the circle, and set this aside on the left. Then multiply the side altitude and zhuan altitude together, obtaining \(480x\) for the square of the radius. Quadruple it, obtaining \(1{,}920x\) for the square of the diameter of the circle, then multiply it by the denominator, the sum of the zhuan base and hypotenuse, obtaining \(96{,}000x\) as the equal quantity. Cancel it against the left, obtaining \(x^{3}-380x^{2}+50{,}500x=1{,}200{,}000\). Extract the cube root with an appended coefficient, obtaining 30 bu for the zhuan altitude. This agrees with the question.]}
\UnitEnd{ceyuan-010.6}{10.6}{《測圓海鏡》卷三}{Sea Mirror of Circle Measurements, Volume 3}
\Chapter{5}{卷四}{Volume 4. The Bottom Base (\emph{digou})}{Volume 4. The Bottom Base (digou)}{Volume 4. The Bottom Base (\emph{digou})}
\UnitHead{ceyuan-011.1}{11.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{ceyuan-011.2}{11.2}{測圓海鏡卷四}{Sea Mirror of Circle Measurements, Volume 4}
\UnitHead{ceyuan-011.3}{11.3}{元 李冶 撰}{Written by Li Ye of the Yuan}
\UnitHead{ceyuan-011.4}{11.4}{底勾一十七問}{17 Questions on the Bottom Base}
\Unit{ceyuan-011.5}{11.5}{或問：乙出南門東行，不知步數而立；甲出北門東行二百步見之，就乙斜行二百七十二步，與乙相㑹。問答同前。}{Someone asks: B goes out the south gate, walks east an unknown number of bu, and stands still. A goes out the north gate, walks 200 bu east, and sees B. A takes an oblique walk of 272 bu toward B, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-011.6}{11.6}{法曰：二行差數乘甲東行，又四之，為平方實，得全徑。}{Rule: Multiply the difference of the two walks by A's eastward walk, then quadruple it for the dividend for square-root extraction. This gives the full diameter.}
\Unit{ceyuan-011.7}{11.7}{草曰：識别得二行相減餘，即乙出南門東行數也。以甲東行減於就乙斜行，餘七十二步，以乘甲東行歩，得一萬四千四百步，又四之，得五萬七千六百步，為實。以平方開之，得二百四十步，即城徑也。合問。}{Working: By identification one obtains that the remainder when the two walks are subtracted is just the number of bu B walks east on leaving the south gate. Subtract A's eastward walk from the oblique walk toward B, leaving 72 bu. Multiply it by A's eastward walk, obtaining 14,400 bu, and quadruple it, obtaining 57,600 bu for the dividend. Extract the square root, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-011.8}{11.8}{或問：乙從坤隅南行三百六十步，甲出北門東行二百步見之。問答同前。}{Someone asks: B walks 360 bu south from the corner at point Kun. A goes out the north gate, walks 200 bu east, and sees B. The question and answer are the same as before.}
\Unit{ceyuan-011.9}{11.9}{法曰：二行步相乘，倍之為實；乙南行為從；一步常法；得城徑。}{Rule: Multiply the two walks together and double the product for the dividend. Use B's southward walk for the appended coefficient and 1 bu as the constant divisor. This gives the diameter of the city.}
\Unit{ceyuan-011.10}{11.10}{草曰：立天元一為城徑，以減於二之甲東行步，得\Tian{-1元;400}，為兩个小差。以乙南行步乘之，得\Tian{-360元;144000}，為城徑冪。{\zhsmall 寄左}然後以天元冪\Tian{1;0元}與左相消，得\Tian{1;360元;144000}。以平方開之，得二百四十步，即城徑也。合問。}{Working: Set up the celestial element as the diameter of the city and subtract it from twice A's eastward walk, obtaining \(-x+400\) for twice the small difference. Multiply this by B's southward walk, obtaining \(-360x+144{,}000\) for the square of the diameter of the city. (Set this aside on the left.) Then cancel the square of the celestial element, \(x^{2}\), against the left, obtaining \(x^{2}+360x=144{,}000\). Extract the square root, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-011.11}{11.11}{又法：半之乙南行步乘甲東行為實；半乙南行為從；一步常法；得半徑。}{Another rule: Multiply half of B's southward walk by A's eastward walk for the dividend. Use half of B's southward walk for the appended coefficient and 1 bu as the constant divisor. This gives the radius.}
\Unit{ceyuan-011.12}{11.12}{草曰：立天元一為半城徑，減甲東行，得\Tian{-1元;200}，為小差。半乙南行步，得一百八十步，以乘小差，得\Tian{-180元;36000}，為半徑冪。{\zhsmall 寄左}然後以天元冪\Tian{1;0元}與左相消，得下式\Tian{1;180元;36000}。以平方開之，得一百二十步，倍之，即城徑也。合問。}{Working: Set up the celestial element as half the diameter of the city and subtract it from A's eastward walk, obtaining \(-x+200\) for the small difference. Halve B's southward walk, obtaining 180 bu, and multiply it by the small difference, obtaining \(-180x+36{,}000\) for the square of the radius. (Set this aside on the left.) Then cancel the square of the celestial element, \(x^{2}\), against the left, obtaining the following expression, \(x^{2}+180x=36{,}000\). Extract the square root, obtaining 120 bu. Double it: this is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-011.13}{11.13}{或問：乙從坤隅東行一百九十二歩而止，甲出北門東行二百步見乙。問答同前。}{Someone asks: B walks 192 bu east from the corner at point Kun and stops. A goes out the north gate, walks 200 bu east, and sees B. The question and answer are the same as before.}
\Unit{ceyuan-011.14}{11.14}{法曰：兩行步相乘為實；甲東行為從；乙為隅；得半徑。}{Rule: Multiply the two walks together for the dividend. A's eastward walk is the appended coefficient; B {\zhsmall [this edition: the calculation gives 1; the print has 乙 for \mbox{一]}} is the corner coefficient. This gives the radius.}
\Unit{ceyuan-011.15}{11.15}{草曰：立天元一為半徑，減於乙東行，得\Tian{-1元;192}。以甲行步乘之，得\Tian{-200元;38400}，為半徑冪。{\zhsmall 寄左}然後以天元冪\Tian{1;0元}與左相消，得\Tian{1;200;38400}。以平方開之，得一百二十步，倍之，即城徑也。合問。}{Working: Set up the celestial element as the radius and subtract it from B's eastward walk, obtaining \(-x+192\). Multiply this by A's walk, obtaining \(-200x+38{,}400\) for the square of the radius. (Set this aside on the left.) Then cancel the square of the celestial element, \(x^{2}\), against the left, obtaining \(x^{2}+200x=38{,}400\). Extract the square root, obtaining 120 bu. Double it: this is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-011.16}{11.16}{或問：乙出南門直行一百三十五步，甲出北門東行二百步見乙。問答同前。}{Someone asks: B goes out the south gate and walks straight on for 135 bu. A goes out the north gate, walks 200 bu east, and sees B. The question and answer are the same as before.}
\Unit{ceyuan-011.17}{11.17}{法曰：以乙南行步乘甲東行冪，又四之，為實；從空；乙行為亷；一步常法；得城徑。}{Rule: Multiply B's southward walk by the square of A's eastward walk and quadruple the product for the dividend. The appended coefficient is empty. B's walk is the edge coefficient, and 1 bu is the constant divisor. This gives the diameter of the city.}
\Unit{ceyuan-011.18}{11.18}{草曰：立天元一為城徑，加乙南行，得\Tian{1元;135}，為股率；其甲東行即勾率也；其乙南行\Tian{135}為小股。以勾率乘之，得\Tian{27000}，合以股率除，今不除受，便以此為小勾。{\zhsmall 寄股率為母}乃以甲東行步乘之，得\Tian{5400000}，又四之，得\Tian{21600000}，為一段城徑冪。{\zhsmall 寄左}然後以天元城徑自之，又以股率分母通之，得\Tian{1;135;0元}，為同數，與左相消，得下式\Tian{1;135;0元;21600000}。以立方開之，得二百四十步，即城徑也。合問。}{Working: Set up the celestial element as the diameter of the city and add B's southward walk, obtaining \(x+135\) for the altitude rate. A's eastward walk is just the base rate, and B's southward walk, \(135\), is the small altitude. Multiply it by the base rate, obtaining \(27{,}000\). It should be divided by the altitude rate. Here the division does not go through; simply take this as the small base. (Retain the altitude rate as denominator.) Then multiply it by A's eastward walk, obtaining \(5{,}400{,}000\), and quadruple it, obtaining \(21{,}600{,}000\) for 1 piece of the square of the diameter of the city. (Set this aside on the left.) Then multiply the celestial element, the diameter of the city, by itself and multiply through by the altitude-rate denominator, obtaining \(x^{3}+135x^{2}\) as the equal quantity. Cancel it against the left, obtaining the following expression, \(x^{3}+135x^{2}=21{,}600{,}000\). Extract the cube root, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-011.19}{11.19}{又法：二行相乘，又以自乘，為實；以二行相乘倍之，為益方；南行冪為亷；八步益隅；立方開，得小勾七十二。}{Another rule: Multiply the two walks together, then multiply the product by itself for the dividend. Double the product of the two walks for the augmenting appended coefficient {\zhsmall [this edition: the calculation gives this times the southward walk, \(54{,}000\times 135=7{,}290{,}000\)]}. The square of the southward walk is the edge coefficient; use 8 bu {\zhsmall [this edition: the calculation gives 800, four times the eastward walk]} for the augmenting corner coefficient. Extract the cube root, obtaining 72 for the small base.}
\Unit{ceyuan-011.20}{11.20}{草曰：立天元一為小勾，以南行為小股，以東行二百步為大勾也。置大勾，内減天元，得\Tian{-1元;200}，為中勾也。以小股乗之，得\Tian{-135元;27000}；以天元小勾除之，得\Tian{-135太;27000}，為中股，即城徑也。以自之，得\Tian{18225太;-7290000;729000000}，為城徑冪也。{\zhsmall 寄左}又以天元小勾乘通勾二百步，得\Tian{200元}；又四之，得\Tian{800元}，為同數，與左相消，得\Tian{800;-18225太;7290000;729000000}。開立方，得七十二步，即小勾也。以乘通勾二百步為實，平方開，得一百二十步，倍之，即城徑也。合問。}{Working: Set up the celestial element as the small base. Take the southward walk as the small altitude and the eastward walk of 200 bu as the great base. Set out the great base and subtract the celestial element from it, obtaining \(-x+200\) for the middle base. Multiply it by the small altitude, obtaining \(-135x+27{,}000\). Divide this by the celestial element, the small base, obtaining \(-135+27{,}000x^{-1}\) for the middle altitude, which is the diameter of the city. Multiply it by itself, obtaining \(18{,}225-7{,}290{,}000x^{-1}+729{,}000{,}000x^{-2}\) for the square of the diameter of the city. (Set this aside on the left.) Now multiply the celestial element, the small base, by the through base of 200 bu, obtaining \(200x\). Quadruple it, obtaining \(800x\) as the equal quantity. Cancel it against the left, obtaining \(800x-18{,}225+7{,}290{,}000x^{-1}=729{,}000{,}000x^{-2}\). Extract the cube root, obtaining 72 bu, which is the small base. Multiply it by the through base of 200 bu for the dividend. Extract the square root, obtaining 120 bu, and double it: this is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-011.21}{11.21}{又法求半徑：以南行步乘東行冪為實；從空；東行步為亷；二步常法；得半徑。}{Another rule for finding the radius: Multiply the southward walk by the square of the eastward walk for the dividend. The appended coefficient is empty. The eastward walk {\zhsmall [this edition: the calculation gives the southward walk, 135]} is the edge coefficient, and 2 bu is the constant divisor. This gives the radius.}
\Unit{ceyuan-011.22}{11.22}{草曰：立天元一為半徑，以二之，加南行步，得\Tian{2元;135}，為股率；以東行\Tian{200太}為勾率；以南行為小股也。置小股，以勾率乘之，得\Tian{27000太}；以股率除之，不受除，只寄股率分母，便以此為小勾也。又以勾率乘之，得下式\Tian{5400000}，為半徑冪。{\zhsmall 寄左}再立天元半徑，以自之，又以分母股率乘之，得\Tian{2;135;0元}，為同數，與左相消，得\Tian{2;135;0元;5400000}。開立方，得一百二十步，倍之，即城徑也。合問。}{Working: Set up the celestial element as the radius, double it, and add the southward walk, obtaining \(2x+135\) for the altitude rate. Take the eastward walk, \(200\), as the base rate, and the southward walk as the small altitude. Set out the small altitude and multiply it by the base rate, obtaining \(27{,}000\). It should be divided by the altitude rate; the division does not go through. Just retain the altitude rate as denominator and simply take this as the small base. Multiply it by the base rate, obtaining the following expression, \(5{,}400{,}000\), for the square of the radius. (Set this aside on the left.) Set up the celestial element again as the radius. Multiply it by itself and then by the altitude-rate denominator, obtaining \(2x^{3}+135x^{2}\) as the equal quantity. Cancel it against the left, obtaining the following expression, \(2x^{3}+135x^{2}=5{,}400{,}000\). Extract the cube root, obtaining 120 bu. Double it: this is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-011.23}{11.23}{或問：乙出東門南行三十步而止，甲出北門東行二百步，望乙與城㕘相直。問答同前。}{Someone asks: B goes out the east gate, walks 30 bu south, and stops. A goes out the north gate, walks 200 bu east, and sees B in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-011.24}{11.24}{法曰：以甲東行步乗乙南行冪為實；以乙南行冪為從；甲東行内減二之乙南行，為益亷；一步隅；得半徑。}{Rule: Multiply A's eastward walk by the square of B's southward walk for the dividend. The square of B's southward walk is the appended coefficient. Subtract twice B's southward walk from A's eastward walk for the augmenting edge coefficient. Use 1 bu as the corner coefficient. This gives the radius.}
\Unit{ceyuan-011.25}{11.25}{草曰：立天元一為半城徑，減於甲東行步，得\Tian{-1元;200}，為小勾。以天元加於乙南行步，得\Tian{1元;30}，為小股。乃以天元加東行步，得\Tian{1元;200}，為大勾。置大勾，以小股乗之，得\Tian{1;230元;6000}，合以小勾除之，今不受除，便以此為大股。{\zhsmall 内帶小勾分母}又置天元半徑，以分母小勾乘之，得\Tian{-1;200元}，減於大股，餘\Tian{2;30元;6000}。以乙南行步乗之，得\Tian{60;900;180000}，為半徑冪，{\zhsmall 内有小勾分母}寄左。然後以天元為冪，又以小勾通之，得\Tian{-1;200;0元}，為同數，與左相消，得下式\Tian{-1;140;-900元;180000}。以立方開之，得一百二十步，倍之，即城徑也。合問。{\zhsmall 翻法在記}}{Working: Set up the celestial element as half the diameter of the city and subtract it from A's eastward walk, obtaining \(-x+200\) for the small base. Add the celestial element to B's southward walk, obtaining \(x+30\) for the small altitude. Then add the celestial element to the eastward walk, obtaining \(x+200\) for the great base. Set out the great base and multiply it by the small altitude, obtaining \(x^{2}+230x+6{,}000\). It should be divided by the small base. Here the division does not go through; simply take this as the great altitude. (Carrying the small-base denominator within.) Then set out the celestial element, the radius, and multiply it by the denominator, the small base, obtaining \(-x^{2}+200x\). Subtract this from the great altitude, leaving \(2x^{2}+30x+6{,}000\). Multiply it by B's southward walk, obtaining \(60x^{2}+900x+180{,}000\) for the square of the radius (with the small-base denominator within), and set this aside on the left. Then square the celestial element and multiply through by the small base, obtaining \(-x^{3}+200x^{2}\) as the equal quantity. Cancel it against the left, obtaining the following expression, \(-x^{3}+140x^{2}-900x=180{,}000\). Extract the cube root, obtaining 120 bu. Double it: this is the diameter of the city. This agrees with the question. (The reversal method is given in the record.)}
\Unit{ceyuan-011.26}{11.26}{又法：乙南行乘甲東行為平實；二數相減為法；一隅；翻開，得半徑。}{Another rule: Multiply B's southward walk by A's eastward walk for the dividend for square-root extraction. Take the difference of the two numbers for the divisor. Use 1 as the corner coefficient. Extract by reversal to get the radius.}
\Unit{ceyuan-011.27}{11.27}{草曰：别得二數相併，為大勾内少一虚股；其二數相減，為小差弦也。立天元一為半徑，副置之：上位減於二百步，得\Tian{-1元;200}，為勾圓差；{\zhsmall 即小差勾也}下位加三十步，得\Tian{1元;30}，為小差股。勾股相乘，得\Tian{-1;170元;6000}，為一段小差積。{\zhsmall 寄左}再以小差勾減小差股，餘\Tian{2元;-170}，為一較也。又以此較減於小差弦，得下式\Tian{-2元;340}，為一个弦較較。以天元一乘之，得下式\Tian{-2;340元}，為同數，與左相消，得\Tian{-1;170元;6000}。開平方，得一百二十步，即半城徑也。合問。{\zhsmall 翻法在記}再立此法者，蓋從簡也。}{Working: Separately one obtains that the two numbers added together are the great base less 1 void altitude, and that their difference is the small-difference hypotenuse. Set up the celestial element as the radius and set it out in duplicate. Subtract the upper position from 200 bu, obtaining \(-x+200\) for the base--circle difference; (this is just the small-difference base) In the lower position add 30 bu, obtaining \(x+30\) for the small-difference altitude. Multiply the base and altitude together, obtaining \(-x^{2}+170x+6{,}000\) for 1 piece of the small-difference product. (Set this aside on the left.) Next subtract the small-difference base from the small-difference altitude, leaving \(2x-170\) for 1 leg difference. Subtract this leg difference from the small-difference hypotenuse, obtaining the following expression, \(-2x+340\), for 1 difference of hypotenuse and leg difference. Multiply it by the celestial element, obtaining the following expression, \(-2x^{2}+340x\), as the equal quantity. Cancel it against the left, obtaining \(-x^{2}+170x=6{,}000\). Extract the square root, obtaining 120 bu, which is half the diameter of the city. This agrees with the question. (The reversal method is given in the record.) I give this other rule to keep it simple.}
\Unit{ceyuan-011.28}{11.28}{按：此乃以小差勾為平弦上弦較較，半徑為平股，故以小差弦上弦較較與半徑相乘，等於平弦上弦較較與小差股相乘，為一段小差積也。}{[Siku editors: Here the small-difference base serves as the difference of hypotenuse and leg difference on the level hypotenuse, and the radius serves as the level altitude. So the difference of hypotenuse and leg difference on the small-difference hypotenuse multiplied by the radius equals the difference of hypotenuse and leg difference on the level hypotenuse multiplied by the small-difference altitude. This is 1 piece of the small-difference product.]}
\Unit{ceyuan-011.29}{11.29}{或問：乙出東門南行，不知步數而立；甲出北門東行二百步，望乙與城㕘相直，復就乙斜行一百七十步，與乙相㑹。問答同前。}{Someone asks: B goes out the east gate, walks south an unknown number of bu, and stands still. A goes out the north gate, walks 200 bu east, and sees B in one line with the city. A then takes an oblique walk of 170 bu toward B, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-011.30}{11.30}{法曰：以二行差乘甲東行為實；甲就乙斜行為方；一步常法；得半徑。}{Rule: Multiply the difference of the two walks by A's eastward walk for the dividend. A's oblique walk toward B is the appended coefficient. Use 1 bu as the constant divisor. This gives the radius.}
\Unit{ceyuan-011.31}{11.31}{草曰：識别得二行相減，餘三十步，即乙出東門南行步也。{\zhsmall 更不湏用弦}立天元一以為半城徑，加乙南行，得\Tian{1元;30}，為小股。副置甲東行步：上位減天元，得下式\Tian{-1元;200}，為小勾；下位加天元，得\Tian{1元;200}，為大勾也。乃置大勾，以小股乘之，得下式\Tian{1;230元;6000}，合以小勾除，不受除，便以此為大股。{\zhsmall 内𢃄小勾分母}又倍天元，以小勾乘之，得\Tian{-2;400元}，以減於大股，得\Tian{3;-170元;6000}；又倍之，得下\Tian{6;-340元;12000}，為兩个股圓差。合以勾圓差乘之，縁為其中已帶小勾分母，更不須乘，便以此為黄方冪，{\zhsmall 更無分母}寄左。然後倍天元以自之，得\Tian{4;0元}，為同數，與左相消，得\Tian{-2;340元;12000}。上下俱半之，{\zhsmall 俱半之者蓋從簡也}得\Tian{-1;170元;6000}。以平方開之，得一百二十步，倍之，即半徑也。合問。}{Working: By identification one obtains that the remainder when the two walks are subtracted, 30 bu, is just B's southward walk out of the east gate. (There is no need now to use the hypotenuse.) Set up the celestial element as half the diameter of the city and add B's southward walk, obtaining \(x+30\) for the small altitude. Set out A's eastward walk in duplicate. In the upper position subtract the celestial element, obtaining the following expression, \(-x+200\), for the small base. In the lower position add the celestial element, obtaining \(x+200\) for the great base. Then set out the great base and multiply it by the small altitude, obtaining the following expression, \(x^{2}+230x+6{,}000\). It should be divided by the small base; the division does not go through, so simply take this as the great altitude. (Carrying the small-base denominator within.) Then double the celestial element and multiply it by the small base, obtaining \(-2x^{2}+400x\). Subtract this from the great altitude, obtaining \(3x^{2}-170x+6{,}000\), and double it, obtaining the expression \(6x^{2}-340x+12{,}000\) for twice the altitude--circle difference. It should be multiplied by the base--circle difference, but since it already carries the small-base denominator within, there is no need to multiply again. Simply take this as the square of the side of the yellow square, (with no denominator left) and set this aside on the left. Then double the celestial element and multiply it by itself, obtaining \(4x^{2}\) as the equal quantity. Cancel it against the left, obtaining the following expression, \(-2x^{2}+340x=12{,}000\). Halve both the upper and the lower positions (both are halved just to keep it simple), obtaining \(-x^{2}+170x=6{,}000\). Extract the square root, obtaining 120 bu. Double it: this is the radius {\zhsmall [this edition: 120 is the radius; doubled it is the diameter of the city]}. This agrees with the question.}
\Unit{ceyuan-011.32}{11.32}{或問：乙出南門直行，不知步數而止；甲出北門東行二百步見之，復就乙斜行四百二十五步，與乙相㑹。問答同前。}{Someone asks: B goes out the south gate, walks straight on an unknown number of bu, and stops. A goes out the north gate, walks 200 bu east, and sees B. A then takes an oblique walk of 425 bu toward B, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-011.33}{11.33}{法曰：倍兩行差，以乘二之甲東行，為實；從空；四之甲東行於上，倍兩行差，加上位，為隅；得半徑。}{Rule: Double the difference of the two walks and multiply it by twice A's eastward walk {\zhsmall [this edition: the calculation gives the square of the eastward walk, \(450\times 200^{2}=18{,}000{,}000\)]} for the dividend. The appended coefficient is empty. Place 4 times A's eastward walk above, then double the difference of the two walks and add it to the upper position for the corner coefficient. This gives the radius.}
\Unit{ceyuan-011.34}{11.34}{草曰：識别得二行差二百二十五步，即半徑為勾之股也。立天元一以為半徑，便是小勾；其二行差，便是小股。乃置甲東行步，加天元，得\Tian{1元;200}，為大勾。以小股乗之，得下式\Tian{225元;45000}；又以小勾除之，得\Tian{225太;45000}，為大股。又倍天元以減之，得\Tian{-2元;225太;45000}，為股圓差。又倍之，得\Tian{-4元;450太;90000}，為兩个股圓差，於上。乃以天元減甲東行，得\Tian{-1元;200}，為勾圓差，以乘上位，得下式\Tian{4;-1250元;0;18000000}，為城徑冪。{\zhsmall 寄左}然後倍天元一以自之，得\Tian{4;0元}，為同數，與左相消，得\Tian{1250元;0太;18000000}。開平方，得一百二十步，倍之，即城徑也。合問。{\zhsmall 按此係得數各升一位然後開平方}}{Working: By identification one obtains that the difference of the two walks, 225 bu, is just the altitude whose base is the radius. Set up the celestial element as the radius, which is also the small base. The difference of the two walks is just the small altitude. Then set out A's eastward walk and add the celestial element, obtaining \(x+200\) for the great base. Multiply it by the small altitude, obtaining the following expression, \(225x+45{,}000\). Divide it by the small base, obtaining \(225+45{,}000x^{-1}\) for the great altitude. Then double the celestial element and subtract it from this, obtaining \(-2x+225+45{,}000x^{-1}\) for the altitude--circle difference. Double it, obtaining \(-4x+450+90{,}000x^{-1}\) for twice the altitude--circle difference, and place it above. Then subtract the celestial element from A's eastward walk, obtaining \(-x+200\) for the base--circle difference. Multiply it by the upper position, obtaining the following expression, \(4x^{2}-1{,}250x+18{,}000{,}000x^{-1}\), for the square of the diameter of the city. (Set this aside on the left.) Then double the celestial element and multiply it by itself, obtaining \(4x^{2}\) as the equal quantity. Cancel it against the left, obtaining \(1{,}250x=18{,}000{,}000x^{-1}\). Extract the square root, obtaining 120 bu. Double it: this is the diameter of the city. This agrees with the question. [Siku editors: Here each of the resulting numbers is moved up 1 place before extracting the square root.]}
\Unit{ceyuan-011.35}{11.35}{又法：併二數，以二數差乗之，開方，得底股。復以甲東行二百步乘之，為實；併二數而半之，以為法；如法，得二百四十步，即城徑也。合問。{\zhsmall 此用股上容圓求之，比前法極為簡易}}{Another rule: Add the two numbers together and multiply by their difference. Extract the root to get the bottom altitude. Multiply it by A's eastward walk of 200 bu for the dividend. Add the two numbers together and halve the sum for the divisor. Divide by the divisor, obtaining 240 bu, which is the diameter of the city. This agrees with the question. [Note: This uses a circle contained on the altitude to find it, and is far simpler than the preceding rule.]}
\Unit{ceyuan-011.36}{11.36}{或問：乙從乾隅南行，不知步數而止；甲出北門東行二百步，望見之，復就乙斜行六百八十步，與乙相會。問答同前。}{Someone asks: B walks south from the corner at point Qian an unknown number of bu and stops. A goes out the north gate, walks 200 bu east, and sights B. A then takes an oblique walk of 680 bu toward B, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-011.37}{11.37}{法曰：併二行，以二行差乘之，内減二行差冪，為實；併二行步及二行相減數{\zhsmall 按即倍乙斜行}，為從；二步常法；得半徑。}{Rule: Add the two walks and multiply by their difference. Subtract the square of their difference from the product for the dividend. Add the two walks and their difference [Siku editors: This is just twice B's oblique walk {\zhsmall [this edition: it is A who walks obliquely, to join B]}] for the appended coefficient. Use 2 bu as the constant divisor. This gives the radius.}
\Unit{ceyuan-011.38}{11.38}{草曰：識别得斜行六百八十步，即大弦也；其二行相減，餘四百八十步，即乙南行步内減半徑也。立天元一為半城徑，副置之：上位加二行相減數，得\Tian{1元;480}，為大股也；下位加甲東行步，得\Tian{1元;200}，為大勾也。乃以大股自增乘，得\Tian{1;960元;230400}，為大股冪。{\zhsmall 寄左}乃併大勾、大弦，得\Tian{1元;880}，於上；又以大勾減大弦，得\Tian{-1元;480}，為大差，以乘上位，得\Tian{-1;-400元;422400}，為同數，與左相消，得\Tian{2;1360元;192000}。開平方，得一百二十步，倍之，即城徑也。合問。}{Working: By identification one obtains that the oblique walk of 680 bu is just the great hypotenuse, and that the difference of the two walks, 480 bu, is just B's southward walk less the radius. Set up the celestial element as half the diameter of the city and set it out in duplicate. In the upper position add the difference of the two walks, obtaining \(x+480\) for the great altitude. In the lower position add A's eastward walk, obtaining \(x+200\) for the great base. Then multiply the great altitude by itself, obtaining \(x^{2}+960x+230{,}400\) for the square of the great altitude. (Set this aside on the left.) Add the great base and great hypotenuse together, obtaining \(x+880\), and place it above. Then subtract the great base from the great hypotenuse, obtaining \(-x+480\) for the great difference, and multiply it by the upper position, obtaining \(-x^{2}-400x+422{,}400\) as the equal quantity. Cancel it against the left, obtaining \(2x^{2}+1{,}360x=192{,}000\). Extract the square root, obtaining 120 bu. Double it: this is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-011.39}{11.39}{又法求大差。法曰：二行差自乘為實；置二之二行差於上，乃以甲東行步減二行差，又半之，以減於上，為益方；{\zhsmall 按三因斜行步二因東行步相減折半亦同}半步常法}{Another rule, to find the great difference. Rule: Multiply the difference of the two walks by itself as the dividend. Set out twice the difference of the two walks above, then subtract A's eastward walk from the difference of the two walks, halve it, and subtract it from the upper position as the augmenting appended coefficient. [Siku editors: Multiplying the oblique walk by 3 and the eastward walk by 2, subtracting, and halving is the same.] \(\tfrac{1}{2}\) bu is the constant divisor.}
\Unit{ceyuan-012.1}{12.1}{草曰：立天元一為大差，減於二行差，得\Tian{-1元;480}為半城徑。以自之，得\Tian{1;-960元;230400}為半徑冪{\zhsmall 寄左}。乃以半城徑減於甲東行，得下式\Tian{1元;-280}為小差。又以天元乘之，得\Tian{1;-280元}。又以半之，得\Tian{0.5;-140元}為同數，與左相消，得下式\Tian{-0.5;820;230400}。以平方開之，得三百六十步，即大差也。合問。}{Working: Set up the celestial element as the great difference and subtract it from the difference of the two walks, obtaining \(-x+480\) for half the diameter of the city. Multiply it by itself, obtaining \(x^{2}-960x+230{,}400\) for the square of the radius (set this aside on the left). Then subtract half the diameter of the city from A's eastward walk, obtaining the following expression, \(x-280\), for the small difference. Multiply it by the celestial element, obtaining \(x^{2}-280x\). Halve it, obtaining \(0.5x^{2}-140x\) as the equal quantity. Cancel it against the left, obtaining the following expression, \(-0.5x^{2}+820x=230{,}400\). Extract the square root, obtaining 360 bu, which is the great difference. This agrees with the question.}
\Unit{ceyuan-012.2}{12.2}{或問：乙出東門，不知步數而立；甲出北門東行二百步，望乙與城叅相直；復就乙斜行一百三十六步，與乙相㑹。問答同前。}{Someone asks: B goes out the east gate, walks an unknown number of bu, and stands still. A goes out the north gate, walks 200 bu east, and sees B in one line with the city. A then takes an oblique walk of 136 bu toward B, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-012.3}{12.3}{法曰：甲東行步内減二之二行差{\zhsmall 按：倍斜行步内減東行步，亦同。}，餘以乘甲東行為實，一步常法，得半徑。}{Rule: Subtract twice the difference of the two walks from A's eastward walk [Siku editors: Subtracting the eastward walk from twice the oblique walk is the same.] and multiply the remainder by A's eastward walk for the dividend. Use 1 bu as the constant divisor. This gives the radius.}
\Unit{ceyuan-012.4}{12.4}{草曰：别得二行相減餘六十四步，即半徑為股之勾。立天元一為半城徑，就以為股率，其二行差即勾率也。乃置甲東行步，加天元，得\Tian{1元;200}為大勾；以天元股率乘之，得\Tian{1;200元}，合以勾率除之，不受，便以此為大股{\zhsmall 内𢃄勾率分母}。乃倍天元，以勾率乘之，得\Tian{128元}，以減大股，得\Tian{1;72元}為一个大差，於上{\zhsmall 内𢃄勾率分母}。乃以天元減甲東行，得\Tian{-1元;200}為小差，以乘上位，\Tian{-1;128;14400元}為半段黄方冪{\zhsmall 内寄勾率為母}，寄左。然後以天元自之，又以勾率乘之，又倍之，得\Tian{128;0元}為同數，與左相消，得下式\Tian{1;0元;14400}。以平方開之，得一百二十步，倍之，即城徑也。合問。}{Working: Separately one obtains that the difference of the two walks, 64 bu, is just the base whose altitude is the radius. Set up the celestial element as half the diameter of the city and take it at once as the altitude rate. The difference of the two walks is just the base rate. Then set out A's eastward walk and add the celestial element, obtaining \(x+200\) for the great base. Multiply it by the celestial element, the altitude rate, obtaining \(x^{2}+200x\). It should be divided by the base rate; the division does not go through, so simply take this as the great altitude (carrying the base-rate denominator within). Then double the celestial element and multiply it by the base rate, obtaining \(128x\). Subtract this from the great altitude, obtaining \(x^{2}+72x\) for 1 great difference, and place it above (carrying the base-rate denominator within). Subtract the celestial element from A's eastward walk, obtaining \(-x+200\) for the small difference. Multiply it by the upper position, giving \(-x^{3}+128x^{2}+14{,}400x\) for half the square of the side of the yellow square (with the base rate retained within as denominator), and set this aside on the left. Then multiply the celestial element by itself, multiply by the base rate, and double it, obtaining \(128x^{2}\) as the equal quantity. Cancel it against the left, obtaining the following expression, \(x^{2}=14{,}400\). Extract the square root, obtaining 120 bu. Double it: this is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-012.5}{12.5}{或問：乙出東門直行一十六步而止，甲出北門東行二百步，望見乙與城叅相直。問答同前。}{Someone asks: B goes out the east gate, walks straight on for 16 bu, and stops. A goes out the north gate, walks 200 bu east, and sights B in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-012.6}{12.6}{法曰：二行步相減，餘以自乘，内減乙東行冪，為實；二之甲東行，為益從；一步隅法；得半徑。}{Rule: Subtract one walk from the other and multiply the remainder by itself. Subtract the square of B's eastward walk from it for the dividend. Twice A's eastward walk is the augmenting appended coefficient; 1 bu is the corner coefficient. This gives the radius.}
\Unit{ceyuan-012.7}{12.7}{草曰：立天元一以為半城徑，加乙行步，併以減於甲行步，得\Tian{-1元;184}為平勾率，其天元半徑即平股率也。乃置乙東行一十六步為小勾，以股率乘之，得\Tian{16元}，合以勾率除之，今不受除，便以此為小股{\zhsmall 内帶勾率分母}。又置乙東行，加二天元，得\Tian{2元;16}為大勾，以股率乘之，得\Tian{2;16元}，合以勾率除之，今不受除，便以此為大股{\zhsmall 内寄勾率為母}。以此小股、大股相乘，得\Tian{32;256;0元}為半徑冪{\zhsmall 内寄勾率冪為母}，寄左。然後以勾率冪乘天元冪，得\Tian{1;-368;33856;0元}為相同數，相消，得\Tian{-1;400;33600;0元}。開平方，得一百二十步，倍之，即城徑也。合問。{\zhsmall 按：此係得數各降二位，然後開平方。}}{Working: Set up the celestial element as half the diameter of the city and add B's walk. Subtract their sum from A's walk, obtaining \(-x+184\) for the level base rate. The celestial element, the radius, is just the level altitude rate. Set out B's eastward walk of 16 bu as the small base and multiply it by the altitude rate, obtaining \(16x\). It should be divided by the base rate. Here the division does not go through; simply take this as the small altitude (carrying the base-rate denominator within). Then set out B's eastward walk and add twice the celestial element, obtaining \(2x+16\) for the great base. Multiply it by the altitude rate, obtaining \(2x^{2}+16x\). It should be divided by the base rate. Here the division does not go through; simply take this as the great altitude (with the base rate retained within as denominator). Multiply the small and great altitudes together, obtaining \(32x^{3}+256x^{2}\) for the square of the radius (with the square of the base rate retained within as denominator), and set this aside on the left. Then multiply the square of the celestial element by the square of the base rate, obtaining \(x^{4}-368x^{3}+33{,}856x^{2}\) as the equal quantity. Cancel, obtaining \(-x^{4}+400x^{3}=33{,}600x^{2}\). Extract the square root, obtaining 120 bu. Double it: this is the diameter of the city. This agrees with the question. [Siku editors: Here each of the resulting numbers is moved down 2 places before extracting the square root.]}
\Unit{ceyuan-012.8}{12.8}{或問：甲乙二人同出北門，向東行，至東北十字道口分路，乙折南行一百五十步而立，甲又向東行，甲前後通行了二百步，廻望乙，恰與城相直。問答同前。}{Someone asks: A and B go out the north gate together, heading east. At the crossroads to the northeast they part ways. B turns south, walks 150 bu, and stands still. A goes on east, walking 200 bu in all before and after they part. Looking back at B, A finds B exactly in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-012.9}{12.9}{法曰：以二行步相乘於上，又以南行步乗之，為實；二行步相乘於上，又以乙南行減於甲東行，得數，復以乙南行乘之，加上位，共為法；得半徑。}{Rule: Multiply the two walks together and place the product above. Multiply it by the southward walk for the dividend. Again multiply the two walks together and place the product above. Subtract B's southward walk from A's eastward walk, multiply the result by B's southward walk, and add it to the upper position. The sum is the divisor. This gives the radius.}
\Unit{ceyuan-012.10}{12.10}{草曰：立天元一為半城徑，副之：上位加甲行步，得\Tian{1元;200}為大勾也；下位減於甲行步，餘\Tian{-1元;200}為小勾也；其乙折南行即小股也。置大勾，以小股乘之，得\Tian{-150元;30000}，内寄小勾\Tian{-1元;200}為母，便以為大股也。再置天元，以母乘之，得\Tian{-1;200元}，減於大股，餘\Tian{1;-50元;30000}為半个矮梯底，於上{\zhsmall 内寄小勾為母}。再置乙折行步，内減天元，得\Tian{-1元;150}為半个矮梯頭，以乘上位，得\Tian{-1;200;-37500元;4500000}為半徑冪{\zhsmall 寄左}。乃以小勾分母乘天元冪，得下式\Tian{-1;200;0元}為同數，與左相消，得\Tian{-37500;4500000}，上法下實，如法而一，得一百二十步，即城之半徑也。合問。}{Working: Set up the celestial element as half the diameter of the city and set it out in duplicate. In the upper position add A's walk, obtaining \(x+200\) for the great base. Subtract the lower position from A's walk, leaving \(-x+200\) for the small base. B's southward walk after the turn is just the small altitude. Set out the great base and multiply it by the small altitude, obtaining \(-150x+30{,}000\) {\zhsmall [this edition: the slash through 150 is wrong: \(150x+30{,}000\)]}. With the small base, \(-x+200\), retained within as denominator, simply take this as the great altitude. Again set out the celestial element and multiply it by the denominator, obtaining \(-x^{2}+200x\). Subtract it from the great altitude, leaving \(x^{2}-50x+30{,}000\) for half the bottom of the low trapezoid, and place it above (with the small base retained within as denominator). Again set out B's walk after the turn and subtract the celestial element from it, obtaining \(-x+150\) for half the top of the low trapezoid. Multiply it by the upper position, obtaining \(-x^{3}+200x^{2}-37{,}500x+4{,}500{,}000\) for the square of the radius (set this aside on the left). Then multiply the square of the celestial element by the small-base denominator, obtaining the following expression, \(-x^{3}+200x^{2}\), as the equal quantity. Cancel it against the left, obtaining \(-37{,}500x+4{,}500{,}000=0\). The upper is the divisor, the lower the dividend. Divide by the divisor, obtaining 120 bu, which is the radius of the city. This agrees with the question.}
\UnitHead{ceyuan-012.11}{12.11}{又法}{Another rule:}
\Unit{ceyuan-012.12}{12.12}{法曰：二行步相乘為實；倍甲東行，内減乙南行，為法。}{Rule: Multiply the two walks together for the dividend. Double A's eastward walk and subtract B's southward walk from it for the divisor.}
\Unit{ceyuan-012.13}{12.13}{草曰：立天元一為半圓徑，副之：上位加甲東行，得\Tian{1元;200}為大勾；下位減甲東行，得\Tian{-1元;200}為小勾，此小勾便是勾圓差也；其乙南行即小股也。置大勾，以小股乘之，得下式\Tian{150元;30000}，内寄小勾\Tian{-1元;200}為母，便以為大股也。再置天元，以二之，又以分母乘之，得\Tian{-2;400元}為全徑，以減於大股，餘得\Tian{2;-250元;30000}為股圓差也。合以勾圓差乘之，縁内已有小勾分母，故不湏再乘，便以此為兩段之半徑冪也，更無分母{\zhsmall 寄左}。再置天元，以自之，又二之，得\Tian{2;0元}為同數，與左相消，得\Tian{-250元;30000}，上法下實，一百二十步，即半城徑也。合問。}{Working: Set up the celestial element as half the diameter of the circle and set it out in duplicate. In the upper position add A's eastward walk, obtaining \(x+200\) for the great base. Subtract the lower position from A's eastward walk, obtaining \(-x+200\) for the small base. This small base is just the base--circle difference. B's southward walk is just the small altitude. Set out the great base and multiply it by the small altitude, obtaining the following expression, \(150x+30{,}000\). With the small base, \(-x+200\), retained within as denominator, simply take this as the great altitude. Again set out the celestial element, double it, and multiply it by the denominator, obtaining \(-2x^{2}+400x\) for the full diameter. Subtract it from the great altitude, leaving \(2x^{2}-250x+30{,}000\) for the altitude--circle difference. It should be multiplied by the base--circle difference, but it already has the small-base denominator within, so there is no need to multiply again. Simply take this as twice the square of the radius, with no denominator left (set this aside on the left). Again set out the celestial element, multiply it by itself, and double it, obtaining \(2x^{2}\) as the equal quantity. Cancel it against the left, obtaining \(-250x+30{,}000=0\). The upper is the divisor, the lower the dividend, giving 120 bu, which is half the diameter of the city. This agrees with the question.}
\Unit{ceyuan-012.14}{12.14}{或問：見底勾二百步，明弦一百五十三步。問答同前。}{Someone asks: The bottom base is given as 200 bu and the bright hypotenuse as 153 bu. The question and answer are the same as before.}
\Unit{ceyuan-012.15}{12.15}{法曰：半底勾乘明弦，為平實；併二云數而半之，為從；五分常法；得明勾。}{Rule: Multiply half the bottom base by the bright hypotenuse for the dividend for square-root extraction. Add the two stated numbers together and halve the sum for the appended coefficient. Use 0.5 as the constant divisor. This gives the bright base.}
\Unit{ceyuan-012.16}{12.16}{草曰：立天元一為明勾，加明弦，得\Tian{1元;153}為髙股也。又以天元減底勾而半之，得下式\Tian{-0.5元;100}為平勾也。勾股相乘，得\Tian{-0.5;23.5元;15300}為半徑冪{\zhsmall 寄左}。然後以天元乘底勾，得下式\Tian{200元}為同數，與左相消，得\Tian{-0.5;176.5;15300}。開平方，得七十二步，即明弦也。以明弦乗底勾，為平方實，如法開之，得一百二十步，倍之，即城徑也。合問。}{Working: Set up the celestial element as the bright base and add the bright hypotenuse, obtaining \(x+153\) for the high altitude. Then subtract the celestial element from the bottom base and halve the remainder, obtaining the following expression, \(-0.5x+100\), for the level base. Multiply the base and altitude together, obtaining \(-0.5x^{2}+23.5x+15{,}300\) for the square of the radius (set this aside on the left). Then multiply the celestial element by the bottom base, obtaining the following expression, \(200x\), as the equal quantity. Cancel it against the left, obtaining \(-0.5x^{2}+176.5x=15{,}300\) {\zhsmall [this edition: the slash through 0.5 is wrong: \(0.5x^{2}+176.5x=15{,}300\)]}. Extract the square root, obtaining 72 bu, which is the bright hypotenuse {\zhsmall [this edition: the calculation gives the bright base, here and in the next sentence; the bright hypotenuse is 153]}. Multiply the bright hypotenuse by the bottom base for the dividend for square-root extraction. Extract the root as prescribed, obtaining 120 bu. Double it: this is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-012.17}{12.17}{或問：見底勾二百步，叀弦三十四步。問答同前。}{Someone asks: The bottom base is given as 200 bu and the zhuan hypotenuse as 34 bu. The question and answer are the same as before.}
\Unit{ceyuan-012.18}{12.18}{法曰：底勾、叀弦相減，餘倍之，内減去底勾{\zhsmall 按：倍叀弦減底勾，亦同。}，復以底勾乗之，於上；又以叀弦冪乘上位，為三乗方實；倍底勾，以叀弦冪乗之，為從；二云數相減，餘以自之，為第一亷；二云數相減，餘又倍之，為第二益亷；一步隅法；得叀股。}{Rule: Take the difference of the bottom base and the zhuan hypotenuse, double it, then subtract the bottom base from it [Siku editors: Subtracting twice the zhuan hypotenuse from the bottom base gives the same result.] Multiply it by the bottom base and place the product above. Multiply the upper position by the square of the zhuan hypotenuse for the dividend for extracting the root of the third-multiplication power. Double the bottom base and multiply it by the square of the zhuan hypotenuse for the appended coefficient. Subtract one of the two stated numbers from the other and multiply the remainder by itself for the first edge coefficient. Subtract one of the two stated numbers from the other and double the remainder for the second augmenting edge coefficient. Use 1 bu as the corner coefficient. This gives the zhuan altitude.}
\Unit{ceyuan-012.19}{12.19}{草曰：立天元一為叀股，加叀弦，得\Tian{1元;34}為平勾。以平勾減底勾，餘\Tian{-1元;166}為平弦。以倍之，得\Tian{-2元;332}為黄長弦也。此弦内却減底勾，餘得下式\Tian{-2元;132}為明勾也。復以底勾乘之，得\Tian{-400元;26400}，於上。又叀弦自乘，得一千一百五十六為分母，以乗上位，得\Tian{-462400元;30518400}為帶分半徑冪{\zhsmall 寄左}。然後置黄長弦，以天元乗之，得\Tian{-2;332元}，合以叀弦除之，不除，寄為母，便以此為全徑也。以半之，得\Tian{-1;166元}為半徑{\zhsmall 内帶叀弦分母}，以自之，得\Tian{1;-332;27556;0元}為同數，與左相消，得\Tian{1;-332;27556;462400;30518400}。開三乗方，得三十步，即叀股也。餘各依數求之。合問。}{Working: Set up the celestial element as the zhuan altitude and add the zhuan hypotenuse, obtaining \(x+34\) for the level base. Subtract the level base from the bottom base, leaving \(-x+166\) for the level hypotenuse. Double it, obtaining \(-2x+332\) for the yellow-length hypotenuse. Subtract the bottom base from this hypotenuse in turn, obtaining the following expression, \(-2x+132\), for the bright base. Multiply it by the bottom base, obtaining \(-400x+26{,}400\), and place it above. Then multiply the zhuan hypotenuse by itself, obtaining 1,156 for the denominator. Multiply the upper position by it, obtaining \(-462{,}400x+30{,}518{,}400\) for the square of the radius carrying the denominator (set this aside on the left). Then set out the yellow-length hypotenuse and multiply it by the celestial element, obtaining \(-2x^{2}+332x\). It should be divided by the zhuan hypotenuse; without dividing, retain it as denominator and simply take this as the full diameter. Halve it, obtaining \(-x^{2}+166x\) for the radius (carrying the zhuan-hypotenuse denominator within), then multiply it by itself, obtaining \(x^{4}-332x^{3}+27{,}556x^{2}\) as the equal quantity. Cancel it against the left, obtaining \(x^{4}-332x^{3}+27{,}556x^{2}+462{,}400x=30{,}518{,}400\). Extract the root of the third-multiplication power, obtaining 30 bu, which is the zhuan altitude. Find each of the others from the numbers. This agrees with the question.}
\Unit{ceyuan-012.20}{12.20}{又法：底勾内減二叀弦，復以底勾乘之，復以叀弦冪乘之，為三乗方實；餘亷、從並與前同。}{Another rule: Subtract twice the zhuan hypotenuse from the bottom base, multiply by the bottom base, then multiply by the square of the zhuan hypotenuse for the dividend for extracting the root of the third-multiplication power. The remaining coefficients, edge and appended, are all as before.}
\Unit{ceyuan-012.21}{12.21}{草曰：識别得二數相減餘一百六十六，為平勾、虚弦共，又為平弦、叀股共。於此餘數内又去半徑，即叀和也。叀和、叀弦相併，即勾圓差也；相減，則叀黄方也。又倍叀弦，加叀黄，亦得勾圓差也。底勾内減叀股，餘即小差弦也。}{Working: By identification one obtains that the remainder when the two numbers are subtracted, 166, is the level base and the void hypotenuse together, and also the level hypotenuse and the zhuan altitude together. Take the radius out of this remainder as well, and what is left is just the zhuan leg sum. The zhuan leg sum and the zhuan hypotenuse added together give the base--circle difference; subtract one from the other and the result is the zhuan yellow square. Double the zhuan hypotenuse and add the zhuan yellow square, and this too gives the base--circle difference. Subtract the zhuan altitude from the bottom base, and the remainder is just the small-difference hypotenuse.}
\Unit{ceyuan-012.22}{12.22}{立天元一為叀股，減於云數相減數，得\Tian{-1元;166}為平弦。以平弦減底勾，得\Tian{1元;34}即平勾。以平勾減於云數相減數，得\Tian{-1元;132}即虚弦。以天元又減虚弦，得\Tian{-2元;132}即明勾也。乃置平弦，以天元乘之，得\Tian{-1;166元}，合叀弦除，不除，寄為母，便以此為平股也{\zhsmall 即半徑}。平股自之，得\Tian{1;-332;27556;0元;0}為半徑冪{\zhsmall 内帶叀弦冪分母}，寄左。然後置底勾，以明勾乗之，得\Tian{-400元;26400}，又以叀弦冪一千一百五十六通之，得下式\Tian{-462400元;30518400}為同數，與左相消，得\Tian{1;-332;27556;462400;30518400}。亷、從一一如上。}{Set up the celestial element as the zhuan altitude and subtract it from the difference of the stated numbers, obtaining \(-x+166\) for the level hypotenuse. Subtract the level hypotenuse from the bottom base, obtaining \(x+34\), which is the level base. Subtract the level base from the difference of the stated numbers, obtaining \(-x+132\), which is the void hypotenuse. In turn subtract the celestial element from the void hypotenuse, obtaining \(-2x+132\), which is the bright base. Then set out the level hypotenuse and multiply it by the celestial element, obtaining \(-x^{2}+166x\). It should be divided by the zhuan hypotenuse; without dividing, retain it as denominator and simply take this as the level altitude (which is just the radius). Multiply the level altitude by itself, obtaining \(x^{4}-332x^{3}+27{,}556x^{2}\) for the square of the radius (carrying the square of the zhuan hypotenuse within as denominator), and set this aside on the left. Then set out the bottom base and multiply it by the bright base, obtaining \(-400x+26{,}400\). Multiply through by the square of the zhuan hypotenuse, 1,156, obtaining the following expression, \(-462{,}400x+30{,}518{,}400\), as the equal quantity. Cancel it against the left, obtaining \(x^{4}-332x^{3}+27{,}556x^{2}+462{,}400x=30{,}518{,}400\). The edge coefficients and the appended coefficient are each as above.}
\Unit{ceyuan-012.23}{12.23}{或問：見底勾二百步，平弦一百三十六步。問答同前。}{Someone asks: The bottom base is given as 200 bu and the level hypotenuse as 136 bu. The question and answer are the same as before.}
\Unit{ceyuan-012.24}{12.24}{法曰：倍平弦，内減底勾，復以底勾乗之，開平方，得半徑。}{Rule: Double the level hypotenuse and subtract the bottom base from it, then multiply by the bottom base. Extract the square root to get the radius.}
\Unit{ceyuan-012.25}{12.25}{草曰：立天元為半徑。先倍平弦，内減底勾，餘\Tian{72}為明勾。復以底勾乗之，得\Tian{14400}為半徑冪{\zhsmall 寄左}。然後以天元冪為同數，與左相消，得\Tian{1;0元;14400}。開平方，得一百二十步，又倍之，即城徑也。合問。}{Working: Set up the celestial element as the radius. First double the level hypotenuse and subtract the bottom base from it, leaving \(72\) for the bright base. Multiply it by the bottom base, obtaining \(14{,}400\) for the square of the radius (set this aside on the left). Then take the square of the celestial element as the equal quantity and cancel it against the left, obtaining \(x^{2}=14{,}400\). Extract the square root, obtaining 120 bu, and double it: this is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-012.26}{12.26}{或問：底勾二百步，髙弦二百五十五步。問答同前。}{Someone asks: The bottom base is 200 bu and the high hypotenuse is 255 bu. The question and answer are the same as before.}
\Unit{ceyuan-012.27}{12.27}{法曰：底勾冪乗髙弦，為立實；底勾冪為從；髙弦為亷；一為隅；得半徑。}{Rule: Multiply the square of the bottom base by the high hypotenuse for the dividend for cube-root extraction. The square of the bottom base is the appended coefficient, the high hypotenuse is the edge coefficient, and 1 is the corner coefficient. This gives the radius.}
\Unit{ceyuan-012.28}{12.28}{草曰：識别得髙弦即皇極股也。立天元一為半徑，副之：上位加髙弦，得\Tian{1元;255}即底股也；下位減於髙弦，得\Tian{-1元;255}即明股也。置明股，以底勾乗之，得\Tian{-200元;51000}，合以底股除，不除，寄為母，便以此為明勾。又以底勾乗之，得\Tian{-40000元;10200000}為半徑冪{\zhsmall 内帶底股分母}，寄左。然後以天元冪乗底股，得\Tian{1;255;0元}，與左相消，得\Tian{1;255;40000;10200000}。開立方，得一百二十步，倍之，即城徑也。合問。}{Working: By identification one obtains that the high hypotenuse is just the imperial-pole altitude. Set up the celestial element as the radius and set it out in duplicate. In the upper position add the high hypotenuse, obtaining \(x+255\), which is the bottom altitude. Subtract the lower position from the high hypotenuse, obtaining \(-x+255\), which is the bright altitude. Set out the bright altitude and multiply it by the bottom base, obtaining \(-200x+51{,}000\). It should be divided by the bottom altitude; without dividing, retain it as denominator and simply take this as the bright base. Multiply it by the bottom base, obtaining \(-40{,}000x+10{,}200{,}000\) for the square of the radius (carrying the bottom-altitude denominator within), and set this aside on the left. Then multiply the square of the celestial element by the bottom altitude, obtaining \(x^{3}+255x^{2}\). Cancel it against the left, obtaining \(x^{3}+255x^{2}+40{,}000x=10{,}200{,}000\). Extract the cube root, obtaining 120 bu. Double it: this is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-012.29}{12.29}{或問：底勾二百步，叀勾、叀弦和五十步。問答同前。}{Someone asks: The bottom base is 200 bu and the sum of the zhuan base and hypotenuse is 50 bu. The question and answer are the same as before.}
\Unit{ceyuan-012.30}{12.30}{法曰：以二云數相減，餘加底勾，復以減餘乗之，半之，於上；以減餘自之，減上位，為實；併云數，半之，為法；得叀股。}{Rule: Subtract one of the two stated numbers from the other. Add the remainder to the bottom base, multiply by the remainder from the subtraction, then halve the product and place it above. Multiply the remainder from the subtraction by itself and subtract it from the upper position for the dividend. Add the stated numbers together and halve the sum for the divisor. This gives the zhuan altitude.}
\Unit{ceyuan-012.31}{12.31}{草曰：别得二數相減餘為小差股。立天元一為叀股，減於小差股，得\Tian{-1元;150}即半徑也。又以天元減半徑，得\Tian{-2元;150}為虚股，於上。又以半徑加底勾，得\Tian{-1元;350}為通勾，於下。上下相乗，得\Tian{2;-850元;52500}，折半，得\Tian{1;-425元;26250}為半徑冪{\zhsmall 寄左}。然後以半徑自之，得下式\Tian{1;-300元;22500}為同數，與左相消，得\Tian{125元;3750}，上法下實，得三十步，即叀股也。合問。}{Working: Separately one obtains that the remainder when the two numbers are subtracted is the small-difference altitude. Set up the celestial element as the zhuan altitude and subtract it from the small-difference altitude, obtaining \(-x+150\), which is the radius. Then subtract the celestial element from the radius, obtaining \(-2x+150\) for the void altitude, and place it above. Add the radius to the bottom base, obtaining \(-x+350\) for the through base, and place it below. Multiply the upper and lower positions together, obtaining \(2x^{2}-850x+52{,}500\). Halve it, obtaining \(x^{2}-425x+26{,}250\) for the square of the radius (set this aside on the left). Then multiply the radius by itself, obtaining the following expression, \(x^{2}-300x+22{,}500\), as the equal quantity. Cancel it against the left, obtaining \(125x=3{,}750\). The upper is the divisor, the lower the dividend. This gives 30 bu, which is the zhuan altitude. This agrees with the question.}
\Unit{ceyuan-012.32}{12.32}{或問：見底勾二百步，明股、明弦和二百八十八步。問答同前。}{Someone asks: The bottom base is given as 200 bu and the sum of the bright altitude and hypotenuse as 288 bu. The question and answer are the same as before.}
\Unit{ceyuan-012.33}{12.33}{法曰：二數相減，又半之，得數又減於底勾，餘為泛率。以泛率自之，又倍之，於上位；又二數相減而半之，以乗和步，所得減於上倍，為實。倍泛率於上位，又半底勾減和步，加上位，為法。得明勾。}{Rule: Subtract one of the two numbers from the other, halve the difference, and subtract the result from the bottom base. The remainder is the provisional rate. Multiply the provisional rate by itself, double it, and place it in the upper position. Again take the difference of the two numbers, halve it, and multiply by the sum in bu. Subtract the result from the doubled quantity above for the dividend. Double the provisional rate and place it in the upper position. Then subtract half the bottom base from the sum in bu and add the result to the upper position. This is the divisor. This gives the bright base.}
\Unit{ceyuan-013.1}{13.1}{草曰：别得和步得明勾為大差也，大差得底勾為二中差。立天元一為明勾，加和步，得\Tian{1元;288}，為股圓差也{\zhsmall 即大差}；内又加底勾，得\Tian{1元}，折半，得\Tian{0.5元;244}，即通勾通股差也{\zhsmall 此即中差}。置大差，減中差，得下\Tian{0.5元;44}，即小差也。大小差相乘，得\Tian{0.5;188元;12672}，為半段圓徑冪{\zhsmall 寄左}。乃置底勾，内減小差，得\Tian{-0.5元;156}，為半徑，以自之，得\Tian{0.25;-156元;24336}，倍之，得下式\Tian{-0.5;-312;48672}，為同數，與左相消，得\Tian{500元;36000}，上法下實，得七十二步，即明勾也。合問。}{Working: Separately one obtains that the sum in bu with the bright base added is the great difference, and that the great difference with the bottom base added is twice the middle difference. Set up the celestial element as the bright base and add the sum in bu, obtaining \(x+288\) for the altitude--circle difference (which is just the great difference). Add the bottom base to it, obtaining \(x\) {\zhsmall [this edition: the second row, 488, is missing: \(x+488\)]}, and halve it, obtaining \(0.5x+244\), which is the difference of the through base and through altitude (this is just the middle difference). Set out the great difference and subtract the middle difference, obtaining the expression \(0.5x+44\), which is the small difference. Multiply the great and small differences together, obtaining \(0.5x^{2}+188x+12{,}672\) for half the square of the diameter of the circle (set this aside on the left). Then set out the bottom base and subtract the small difference from it, obtaining \(-0.5x+156\) for the radius. Multiply it by itself, obtaining \(0.25x^{2}-156x+24{,}336\), and double it, obtaining the following expression, \(-0.5x^{2}-312x+48{,}672\) {\zhsmall [this edition: the slash through 0.5 is wrong: \(0.5x^{2}-312x+48{,}672\)]}, as the equal quantity. Cancel it against the left, obtaining \(500x=36{,}000\). The upper is the divisor, the lower the dividend. This gives 72 bu, which is the bright base. This agrees with the question.}
\Unit{ceyuan-013.2}{13.2}{按：此條法草與三卷末以小差邊股共為二中差者同誤，依問另設於後。}{[Siku editors: The rule and working here make the same mistake as the end of Volume 3, where the small difference and the side altitude together were taken for twice the middle difference. We set out another rule and working below for this question.]}
\Unit{ceyuan-013.3}{13.3}{法曰：以底勾乘明股弦和冪為實。倍底勾，以明股和乗之，加入明股弦和冪，為從。倍明股弦和，内減底勾，為亷。一為隅。開帶縱立方，得明勾。}{[Siku editors: Rule: Multiply the bottom base by the square of the sum of the bright altitude and hypotenuse for the dividend. Double the bottom base, multiply it by the bright-altitude sum {\zhsmall [this edition: and hypotenuse, 288; the print leaves out \mbox{弦]}}, and add in the square of the sum of the bright altitude and hypotenuse for the appended coefficient. Double the sum of the bright altitude and hypotenuse and subtract the bottom base from it for the edge coefficient. Use 1 as the corner coefficient. Extract the cube root with an appended coefficient to get the bright base.]}
\Unit{ceyuan-013.4}{13.4}{草曰：别得明弦得明勾為髙股，髙勾即半徑也；底勾為平勾弦和，明勾為平勾弦較，平股即半徑也。立天元一為明勾，自之，得\Tian{1;0元}，應以明股弦和除之，不除，便以為明股弦較{\zhsmall 内寄明股弦和分母}。明股弦和自之，得\Tian{82944}，為股弦和，以加股弦較，得\Tian{1;0元;82944}，為倍明弦。以分母乗倍天元，得\Tian{576元}，為倍明勾，與倍明弦相加，得\Tian{1;576元;82944}，為倍髙股。置底勾，減天元，得\Tian{-1元;200}，為倍平勾，與倍髙股相乘，得\Tian{-1;-376;32256;16588800}，為城徑冪{\zhsmall 内寄明股弦和分母}，寄左。又倍天元與倍底勾相乘，得\Tian{800元}，以寄分母乘之，得\Tian{230400元}，為相同數，與左相消，得\Tian{1;376;198144;16588800}，開立方，得明勾。合問。}{[Siku editors: Working: Separately one obtains that the bright hypotenuse with the bright base added is the high altitude, and that the high base is just the radius. The bottom base is the sum of the level base and hypotenuse, the bright base is the difference of the level base and hypotenuse, and the level altitude is just the radius. Set up the celestial element as the bright base and multiply it by itself, obtaining \(x^{2}\). It should be divided by the sum of the bright altitude and hypotenuse; without dividing, simply take this as the difference of the bright altitude and hypotenuse (with the sum of the bright altitude and hypotenuse retained within as denominator). Multiply the sum of the bright altitude and hypotenuse by itself, obtaining \(82{,}944\) for the sum of altitude and hypotenuse. Add it to the difference of altitude and hypotenuse, obtaining \(x^{2}+82{,}944\) for twice the bright hypotenuse. Multiply twice the celestial element by the denominator, obtaining \(576x\) for twice the bright base. Add this to twice the bright hypotenuse, obtaining \(x^{2}+576x+82{,}944\) for twice the high altitude. Set out the bottom base and subtract the celestial element, obtaining \(-x+200\) for twice the level base. Multiply it by twice the high altitude, obtaining \(-x^{3}-376x^{2}+32{,}256x+16{,}588{,}800\) for the square of the diameter of the city (with the sum of the bright altitude and hypotenuse retained within as denominator), and set this aside on the left. Then multiply twice the celestial element by twice the bottom base, obtaining \(800x\). Multiply it by the retained denominator, obtaining \(230{,}400x\) as the equal quantity. Cancel it against the left, obtaining \(x^{3}+376x^{2}+198{,}144x=16{,}588{,}800\). Extract the cube root to get the bright base. This agrees with the question.]}
\UnitEnd{ceyuan-013.5}{13.5}{測圓海鏡卷四}{Sea Mirror of Circle Measurements, Volume 4}
\Chapter{6}{卷五}{Volume 5. The Great Altitude (\emph{dagu})}{Volume 5. The Great Altitude (dagu)}{Volume 5. The Great Altitude (\emph{dagu})}
\UnitHead{ceyuan-014.1}{14.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{ceyuan-014.2}{14.2}{測圓海鏡卷五}{Sea Mirror of Circle Measurements, Volume 5}
\UnitHead{ceyuan-014.3}{14.3}{元 李冶 撰}{Written by Li Ye of the Yuan}
\UnitHead{ceyuan-014.4}{14.4}{大股一十八問}{18 Questions on the Great Altitude}
\Unit{ceyuan-014.5}{14.5}{或問：乙出南門直行一百三十五步而立，甲從乾隅南行六百步，望乙與城叅相直。問答同前。}{Someone asks: B goes out the south gate, walks straight ahead for 135 bu, and stands still. A walks south for 600 bu from the corner at point Qian and sees B in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-014.6}{14.6}{法曰：倍二行差，内減甲南行步，復以乗甲南行步為實。{\zhsmall 倍二行差減甲南行步，即是甲南行步内減二之乙南行也。}四之甲南行步内減二之乙南行為從方，四為益隅，開平方得半徑。}{Rule: Double the difference between the 2 walks and subtract A's southward walk from it. Then multiply A's southward walk by the result for the dividend. [Note: Twice the difference between the 2 walks less A's southward walk is just A's southward walk less twice B's southward walk.] Take 4 times A's southward walk less twice B's southward walk for the appended coefficient, and 4 for the augmenting corner coefficient. Extract the square root to obtain the radius.}
\Unit{ceyuan-014.7}{14.7}{草曰：立天元一為半徑，以二之加乙南行步，得\Tian{2元;135}為中股。以中股又減於甲南行步，得\Tian{-2元;465}為股率。其天元半徑即勾率也。置甲南行為大股，以勾率乗之，得\Tian{600元}，合以股率除之；不受除，便以此為大勾。{\zhsmall 内𢃄股率分母。}再置天元，以二之，以股率乘之，得\Tian{-4;930元}，減於大勾，餘\Tian{4;-330元}為勾圓差，於上。{\zhsmall 内有股率分母。}又以二之天元減甲南行，得\Tian{-2元;600}為大差，以乘上位，得\Tian{-8;3060元;-198000}為半段黄方冪。{\zhsmall 内寄股率分母。}然後以天元自之，又以股率乘之，又倍之，得\Tian{-4;930;0元}為同數，與左相消，得下式\Tian{-4;2130元;198000}。開平方得一百二十步，倍之即城徑也。合問。}{Working: Set up the celestial element as the radius. Double it and add it to B's southward walk, obtaining \(2x+135\) for the middle altitude. Then subtract the middle altitude from A's southward walk, obtaining \(-2x+465\) for the altitude rate. The radius given by the celestial element is just the base rate. Set out A's southward walk as the great altitude and multiply it by the base rate, obtaining \(600x\). It should be divided by the altitude rate. It does not divide out, so simply take this as the great base. (It carries the altitude rate denominator within.) Again set out the celestial element, double it, and multiply it by the altitude rate, obtaining \(-4x^{2}+930x\). Subtract it from the great base, leaving \(4x^{2}-330x\) for the base--circle difference, placed above. (It has the altitude rate denominator within.) Then subtract twice the celestial element from A's southward walk, obtaining \(-2x+600\) for the great difference. Multiply the upper position by it, obtaining \(-8x^{3}+3{,}060x^{2}-198{,}000x\) {\zhsmall [this edition: in the print the mark 元 stands one row too high here]} for half the square of the yellow square. (It has the altitude rate denominator retained within.) Then multiply the celestial element by itself, multiply by the altitude rate, and double it, obtaining \(-4x^{3}+930x^{2}\) for the equal quantity. Cancel it against the left, obtaining the following expression, \(-4x^{2}+2{,}130x=198{,}000\). Extract the square root, obtaining 120 bu. Double it, and that is just the diameter of the city. This agrees with the question.}
\Unit{ceyuan-014.8}{14.8}{或問：乙出南門東行七十二步而止，甲從乾隅南行六百步，望乙與城叅相直。問答同前。}{Someone asks: B goes out the south gate, walks east for 72 bu, and stops. A walks south for 600 bu from the corner at point Qian and sees B in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-014.9}{14.9}{法曰：云數相乘為平實，甲南行為從，二益隅，得半徑。}{Rule: Multiply the stated numbers together for the dividend for square-root extraction. A's southward walk is the appended coefficient and 2 is the augmenting corner coefficient. This gives the radius.}
\Unit{ceyuan-014.10}{14.10}{草曰：别得虛勾乗通股，得半段圓徑冪，此與虚股乗通勾同。立天元一為半徑，内減乙東行，得\Tian{1元;-72}為虚勾，以乘甲南行，得\Tian{600元;-43200}為半段徑冪。{\zhsmall 寄左。}再以天元為冪，又倍之，得\Tian{2;0元}為同數，與左相消，得\Tian{-2;600元;43200}。開平方得一百二十步，即城徑也。合問。}{Working: Separately one obtains half the square of the diameter of the circle by multiplying the void base by the through altitude. This is the same as multiplying the void altitude by the through base. Set up the celestial element as the radius and subtract B's eastward walk from it, obtaining \(x-72\) for the void base. Multiply A's southward walk by it, obtaining \(600x-43{,}200\) for half the square of the diameter. (Set this aside on the left.) Then square the celestial element and double it, obtaining \(2x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(-2x^{2}+600x=43{,}200\). Extract the square root, obtaining 120 bu, just the diameter of the city {\zhsmall [this edition: it is the radius; the diameter is twice 120]}. This agrees with the question.}
\Unit{ceyuan-014.11}{14.11}{或問：乙出東門直行一十六步，甲從乾隅南行六百步，望見乙。問答同前。}{Someone asks: B goes out the east gate and walks straight ahead for 16 bu. A walks south for 600 bu from the corner at point Qian and sights B. The question and answer are the same as before.}
\Unit{ceyuan-014.12}{14.12}{法曰：以乙東行乘甲南行冪為實，二之乙東行乘甲行為從方，亷空，二步隅法，得半徑。}{Rule: Multiply the square of A's southward walk by B's eastward walk for the dividend. Multiply A's walk by twice B's eastward walk for the appended coefficient. The edge coefficient is empty, and 2 bu is the corner coefficient. This gives the radius.}
\Unit{ceyuan-014.13}{14.13}{草曰：立天元一以為半城徑，以二之加於乙東行，得\Tian{2元;16}為勾率。又以天元減甲南行，得\Tian{-1元;600}為股率。乃置乙東行，以股率乗之，得\Tian{-16元;9600}，合以勾率除；不除，便以此為小股。此小股即半梯之頭也。{\zhsmall 内帶勾率分母。}又以股率乗之，{\zhsmall 此股率即半梯之底也。}得\Tian{16;-19200元;5760000}為半徑冪，{\zhsmall 内帶勾率分母。}寄左。然後置天元冪，以勾率通之，得\Tian{2;16;0元}為同數，與左相消，得\Tian{2;0;19200;5760000}。開立方得一百二十步，倍之即城徑也。合問。}{Working: Set up the celestial element as half the diameter of the city. Double it and add it to B's eastward walk, obtaining \(2x+16\) for the base rate. Then subtract the celestial element from A's southward walk, obtaining \(-x+600\) for the altitude rate. Now set out B's eastward walk and multiply it by the altitude rate, obtaining \(-16x+9{,}600\). It should be divided by the base rate; without dividing, simply take this as the small altitude. This small altitude is just half the trapezoid top. (It carries the base rate denominator within.) Multiply it again by the altitude rate, (this altitude rate is just half the trapezoid bottom) obtaining \(16x^{2}-19{,}200x+5{,}760{,}000\) for the square of the radius, (carrying the base rate denominator within) Set this aside on the left. Then set out the square of the celestial element and multiply through by the base rate, obtaining \(2x^{3}+16x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(2x^{3}+19{,}200x=5{,}760{,}000\). Extract the cube root, obtaining 120 bu. Double it, and that is just the diameter of the city. This agrees with the question.}
\Unit{ceyuan-014.14}{14.14}{或問：乙出東門南行三十步而立，甲從乾隅南行六百步，望見乙。問答同前。}{Someone asks: B goes out the east gate, walks south for 30 bu, and stands still. A walks south for 600 bu from the corner at point Qian and sights B. The question and answer are the same as before.}
\Unit{ceyuan-014.15}{14.15}{法曰：二行步相乗為寳，以南行為從，一步常法，得半徑。}{Rule: Multiply the 2 walks together for the dividend. Take the southward walk {\zhsmall [this edition: B's]} as the appended coefficient and 1 bu as the constant divisor to obtain the radius.}
\Unit{ceyuan-014.16}{14.16}{草曰：立天元一為半徑，以減於甲南行，得\Tian{-1元;600}為半梯底。以乙南行三十步為半梯頭，以乗之，得\Tian{-30元;18000}為半徑冪。{\zhsmall 寄左。}乃以天元冪與左相消，得\Tian{1;30元;18000}。開平方得一百二十步，即半城徑也。合問。}{Working: Set up the celestial element as the radius and subtract it from A's southward walk, obtaining \(-x+600\) for half the trapezoid bottom. Take B's southward walk of 30 bu as half the trapezoid top and multiply by it, obtaining \(-30x+18{,}000\) for the square of the radius. (Set this aside on the left.) Now cancel the square of the celestial element against the left, obtaining \(x^{2}+30x=18{,}000\). Extract the square root, obtaining 120 bu, just half the diameter of the city. This agrees with the question.}
\Unit{ceyuan-014.17}{14.17}{或問：乙從艮隅南行一百五十步而立，甲從乾隅南行六百步，望見乙。問答同前。}{Someone asks: B walks south for 150 bu from the corner at point Gen and stands still. A walks south for 600 bu from the corner at point Qian and sights B. The question and answer are the same as before.}
\Unit{ceyuan-014.18}{14.18}{法曰：二行步相乗為實，并二行步為法，得半徑。}{Rule: Multiply the 2 walks together for the dividend and add the 2 walks together for the divisor. This gives the radius.}
\Unit{ceyuan-014.19}{14.19}{草曰：立天元一為半徑，副置之：上以減於乙南行，得\Tian{-1元;16}為半梯頭；下以減於甲南行，得\Tian{-1元;600}為半梯底。上下相乗，得\Tian{1;-616元;9600}為半徑冪。{\zhsmall 寄左。}乃以天元冪與左相消，得下式\Tian{616元;9600}，上法下實，如法而一，得一百二十步，倍之即城徑也。合問。}{Working: Set up the celestial element as the radius and set it out in duplicate. In the upper position, subtract it from B's southward walk, obtaining \(-x+16\) {\zhsmall [this edition: the print has 16 for 150, here and in what follows; the calculation gives \(-x+150\), then \(x^{2}-750x+90{,}000\) and \(750x=90{,}000\)]} for half the trapezoid top. In the lower position, subtract it from A's southward walk, obtaining \(-x+600\) for half the trapezoid bottom. Multiply the upper and lower positions together, obtaining \(x^{2}-616x+9{,}600\) for the square of the radius. (Set this aside on the left.) Now cancel the square of the celestial element against the left, obtaining the following expression, \(616x=9{,}600\). The upper is the divisor, the lower the dividend. Divide by the divisor, obtaining 120 bu. Double it, and that is just the diameter of the city. This agrees with the question.}
\Unit{ceyuan-014.20}{14.20}{或問：乙從艮隅東行八十步而立，甲從乾隅南行六百步，望見乙。問答同前。}{Someone asks: B walks east for 80 bu from the corner at point Gen and stands still. A walks south for 600 bu from the corner at point Qian and sights B. The question and answer are the same as before.}
\Unit{ceyuan-014.21}{14.21}{法曰：二行步相乘，又倍之，為實；二之乙東行為從；一步常法；得全徑。}{Rule: Multiply the 2 walks together and double the product for the dividend. Twice B's eastward walk is the appended coefficient, and 1 bu is the constant divisor. This gives the full diameter.}
\Unit{ceyuan-014.22}{14.22}{草曰：别得乙東行八十步即小差也。立天元一為城徑，減於甲南行步，得\Tian{-1元;600}為大差。以乙東行步乘之，得\Tian{80元;48000}，又倍之，得\Tian{-160元;96000}為城徑冪。{\zhsmall 寄左。}然後以天元冪與左相消，得\Tian{1;160元;96000}。開平方得二百四十步，即城徑也。合問。}{Working: Separately one obtains the small difference: it is just B's eastward walk of 80 bu. Set up the celestial element as the diameter of the city and subtract it from A's southward walk, obtaining \(-x+600\) for the great difference. Multiply it by B's eastward walk, obtaining \(80x+48{,}000\) {\zhsmall [this edition: 80 needs a slash: \(-80x+48{,}000\)]}. Double it, obtaining \(-160x+96{,}000\) for the square of the diameter of the city. (Set this aside on the left.) Then cancel the square of the celestial element against the left, obtaining \(x^{2}+160x=96{,}000\). Extract the square root, obtaining 240 bu, just the diameter of the city. This agrees with the question.}
\Unit{ceyuan-014.23}{14.23}{或問：南門東不知逺近有樹，甲從乾隅南行六百步，望樹與城㕘相直，復就樹斜行四百八步至樹。問答同前。}{Someone asks: There is a tree an unknown distance east of the south gate. A walks south for 600 bu from the corner at point Qian and sees the tree in one line with the city. A then walks obliquely toward the tree for 408 bu and reaches it. The question and answer are the same as before.}
\Unit{ceyuan-014.24}{14.24}{法曰：南行步冪内減兩段兩行相乘數為實，二之南行步為從，一步益隅，得城徑。}{Rule: Subtract twice the product of the 2 walks from the square of the southward walk {\zhsmall [this edition: the calculation gives twice the square: \(720{,}000-489{,}600=230{,}400\)]} for the dividend. Twice the southward walk is the appended coefficient and 1 bu is the augmenting corner coefficient. This gives the diameter of the city.}
\Unit{ceyuan-014.25}{14.25}{草曰：别得南行步内減城徑，即小股也；其斜行步，即小弦也；又二行相減，即大差為股之勾也。立天元一為圓徑，以減南行步，得\Tian{-1元;600}為股圓差也。{\zhsmall 合為小股。}置南行步，以斜行步乘之，得\Tian{244800}，合以小股除之；不受除，便以此為大弦。{\zhsmall 内帶小股分母。}再置南行步，以小股乗之，得\Tian{-600元;360000}為大股。{\zhsmall 亦帶小股分母。}以大股減大弦，得\Tian{600元;-115200}為小差也。合以大差乘之，縁於内帶大差分母，更不湏乘，便以為半段黄方冪。{\zhsmall 更無分母。}又二之，得\Tian{1200元;-230400}為一段黄方冪。{\zhsmall 寄左。}然後以天元冪為同數，與左相消，得\Tian{-1;1200;230400}。開平方得二百四十步，即城徑也。合問。}{Working: Separately one obtains the small altitude by subtracting the diameter of the city from the southward walk. The oblique walk is just the small hypotenuse. Also, the difference between the 2 walks is just the base whose altitude is the great difference. Set up the celestial element as the diameter of the circle and subtract it from the southward walk, obtaining \(-x+600\) for the altitude--circle difference. (It should serve as the small altitude.) Set out the southward walk and multiply it by the oblique walk, obtaining \(244{,}800\). It should be divided by the small altitude. It does not divide out, so simply take this as the great hypotenuse. (It carries the small altitude denominator within.) Again set out the southward walk and multiply it by the small altitude, obtaining \(-600x+360{,}000\) for the great altitude. (It too carries the small altitude denominator within.) Subtract the great altitude from the great hypotenuse, leaving \(600x-115{,}200\) for the small difference. It should be multiplied by the great difference, but since it carries the great difference as denominator within, there is no need to multiply again. Simply take it as half the square of the yellow square. (There is no longer a denominator.) Double it, obtaining \(1{,}200x-230{,}400\) for 1 whole square of the yellow square. (Set this aside on the left.) Then take the square of the celestial element as the equal quantity and cancel it against the left, obtaining \(-x^{2}+1{,}200x=230{,}400\). Extract the square root, obtaining 240 bu, just the diameter of the city. This agrees with the question.}
\Unit{ceyuan-014.26}{14.26}{依前問，假令乙出南門東行，不知步數而立，甲從乾南行六百步，望乙與城相直，復就乙斜行四百八步。{\zhsmall 按：此即前問，以明又法。}}{Following the preceding question, suppose B goes out the south gate, walks east an unknown number of bu, and stands still. A walks south for 600 bu from point Qian, sees B in one line with the city, and then walks obliquely toward B for 408 bu. [Siku editors: This is the preceding question itself, to show another rule.]}
\Unit{ceyuan-014.27}{14.27}{法曰：二行差冪乗甲南行為實，二之二行差以乗南行步為益方，二之二行差為隅，得半徑。}{Rule: Multiply A's southward walk by the square of the difference between the 2 walks for the dividend. Multiply the southward walk by twice the difference between the 2 walks for the augmenting appended coefficient. Twice the difference between the 2 walks is the corner coefficient. This gives the radius.}
\Unit{ceyuan-014.28}{14.28}{草曰：識别得二行相減，即半城徑與乙東行共也。得此數，更不須用斜。立天元為半徑，減於二行差一百九十二，得\Tian{-1元;192}，即半梯頭也。又以二天元減甲南行步，得\Tian{-2元;600}為股率；又以一百九十二為勾率。乃置甲南行，以勾率乘之，得\Tian{115200}，合股率除；不除，便以此為大勾。{\zhsmall 内寄股率分母。}再置天元，以股率乘之，得\Tian{-2;600元}，以減於大勾，得\Tian{2;-600元;115200}為半梯底也。頭底相乘，得下\Tian{-2;984;-230400;22118400}為半城徑冪，{\zhsmall 内寄股率分母。}寄左。然後以股率乘天元冪，得\Tian{-2;600;0元}為同數，與左相消，得\Tian{-384;230400;22118400}。開平方得一百二十步，倍之即城徑也。合問。}{Working: By identification one obtains this: the difference between the 2 walks is just half the diameter of the city and B's eastward walk together. Once one has this number, there is no further need for the oblique walk. Set up the celestial element as the radius and subtract it from 192, the difference between the 2 walks, obtaining \(-x+192\), just half the trapezoid top. Then subtract twice the celestial element from A's southward walk, obtaining \(-2x+600\) for the altitude rate, and take 192 as the base rate. Now set out A's southward walk and multiply it by the base rate, obtaining \(115{,}200\). It should be divided by the altitude rate; without dividing, simply take this as the great base. (It has the altitude rate denominator retained within.) Again set out the celestial element and multiply it by the altitude rate, obtaining \(-2x^{2}+600x\). Subtract it from the great base, obtaining \(2x^{2}-600x+115{,}200\) for half the trapezoid bottom. Multiply the top and bottom together, obtaining the following expression, \(-2x^{3}+984x^{2}-230{,}400x+22{,}118{,}400\), for the square of half the diameter of the city, (with the altitude rate denominator retained within) Set this aside on the left. Then multiply the square of the celestial element by the altitude rate, obtaining \(-2x^{3}+600x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(-384x^{2}+230{,}400x=22{,}118{,}400\). Extract the square root, obtaining 120 bu. Double it, and that is just the diameter of the city. This agrees with the question.}
\Unit{ceyuan-014.29}{14.29}{或問：東門南不知逺近有樹，甲從乾隅南行六百步見樹，復向樹斜行五百一十步至樹。問答同前。}{Someone asks: There is a tree an unknown distance south of the east gate. A walks south for 600 bu from the corner at point Qian and sees the tree, then walks obliquely toward it for 510 bu and reaches it. The question and answer are the same as before.}
\Unit{ceyuan-014.30}{14.30}{法曰：二行差步乘甲南行步為實，二行之差步併甲南行步為從，二益隅。{\zhsmall 若欲從簡，上下俱折半。}}{Rule: Multiply A's southward walk by the difference in bu between the 2 walks for the dividend. Add the difference in bu between the 2 walks and A's southward walk together for the appended coefficient. 2 is the augmenting corner coefficient. (If a shorter reckoning is wanted, halve what is above and what is below alike.)}
\Unit{ceyuan-014.31}{14.31}{草曰：别得二行相減數，即虚積之股也。立天元一為半徑，内減二行之差步，得\Tian{1元;-90}為梯頭，於上。又以天元減於甲之南行步，得\Tian{-1元;600}為梯底。上下相乗，得\Tian{-1;690元;-54000}為圓徑冪。{\zhsmall 寄左。}然後以天元冪與左相消，得\Tian{-2;690元;54000}。開平方得一百二十步，即城徑也。合問。}{Working: Separately one obtains the altitude of the void area by subtracting the 2 walks. Set up the celestial element as the radius and subtract the difference in bu between the 2 walks from it, obtaining \(x-90\) for the trapezoid top, placed above. Then subtract the celestial element from A's southward walk, obtaining \(-x+600\) for the trapezoid bottom. Multiply the upper and lower positions together, obtaining \(-x^{2}+690x-54{,}000\) for the square of the diameter of the circle {\zhsmall [this edition: it is the square of the radius]}. (Set this aside on the left.) Then cancel the square of the celestial element against the left, obtaining \(-2x^{2}+690x=54{,}000\). Extract the square root, obtaining 120 bu, just the diameter of the city {\zhsmall [this edition: it is the radius; the diameter is twice 120]}. This agrees with the question.}
\Unit{ceyuan-014.32}{14.32}{或問：乙出東門直行，不知步數而立，甲從乾隅南行六百步，望見乙，復就乙斜行五百四十四步，與乙相㑹。問答同前。}{Someone asks: B goes out the east gate, walks straight ahead an unknown number of bu, and stands still. A walks south for 600 bu from the corner at point Qian and sights B. A then walks obliquely toward B for 544 bu and meets B. The question and answer are the same as before.}
\Unit{ceyuan-014.33}{14.33}{法曰：以二行步相減，乘甲南行步得數，又半之南行步以乘之，為實；以二行差乘南行步於上，又以半之南行步乘南行步，加於上，為從方；二之南行步為益亷；一步常法；得半徑。}{Rule: Subtract one walk from the other and multiply the difference by A's southward walk. Then multiply the result by half the southward walk for the dividend. Multiply the southward walk by the difference between the 2 walks and place the product above. Then multiply the southward walk by half the southward walk and add the result to what is above for the appended coefficient. Twice the southward walk is the augmenting edge coefficient, and 1 bu is the constant divisor. This gives the radius.}
\Unit{ceyuan-014.34}{14.34}{草曰：别得二行相減，即半徑上勾股較。{\zhsmall 此股即半徑也。}又别得是大勾圓差不及平弦數。立天元一以為半城徑，以減南行步，得\Tian{-1元;600}為中股，其斜行步即中弦也。乃立半城徑，以斜步乘之，得\Tian{544元}，合以中股除；今不受除，便以此為平弦。{\zhsmall 内帶中股分母。}又以二行步相減，餘五十六步，為勾圓差不及平弦數。置此數，以中股乗之，得\Tian{-56元;33600}，復以減平弦，餘得\Tian{600元;-33600}為小差。{\zhsmall 内帶中股分母。}乃以二天元減甲南行步，得\Tian{-2元;600}為大差，又半之，得\Tian{-1元;300}，以乘小差，得\Tian{-600;213600元;-10080000}為半徑冪。{\zhsmall 寄左。}然後以天元自乗，又以中股通之，得\Tian{-1;600;0元}為同數，與左相消，得\Tian{1;-1200;213600元;10080000}。開立方得一百二十歩，倍之即城徑也。合問。{\zhsmall 翻法在記。}}{Working: Separately one obtains the leg difference on the radius by subtracting the 2 walks. (This altitude is just the radius.) Separately one also obtains this: it is the amount by which the great base--circle difference falls short of the level hypotenuse. Set up the celestial element as half the diameter of the city and subtract it from the southward walk, obtaining \(-x+600\) for the middle altitude. The oblique walk is just the middle hypotenuse. Then set up half the diameter of the city and multiply it by the oblique walk, obtaining \(544x\). It should be divided by the middle altitude. It does not divide out now, so simply take this as the level hypotenuse. (It carries the middle altitude denominator within.) Again subtract the 2 walks, leaving 56 bu for the amount by which the base--circle difference falls short of the level hypotenuse. Set out this number and multiply it by the middle altitude, obtaining \(-56x+33{,}600\). Then subtract it from the level hypotenuse, leaving \(600x-33{,}600\) for the small difference. (It carries the middle altitude denominator within.) Now subtract twice the celestial element from A's southward walk, obtaining \(-2x+600\) for the great difference. Halve it, obtaining \(-x+300\), and multiply the small difference by it, obtaining \(-600x^{2}+213{,}600x-10{,}080{,}000\) for the square of the radius. (Set this aside on the left.) Then multiply the celestial element by itself and multiply through by the middle altitude, obtaining \(-x^{3}+600x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(x^{3}-1{,}200x^{2}+213{,}600x=10{,}080{,}000\). Extract the cube root, obtaining 120 bu. Double it, and that is just the diameter of the city. This agrees with the question. (The reversal method is given in the record.)}
\Unit{ceyuan-014.35}{14.35}{或問：甲乙二人俱在乾隅，乙東行，不知步數而立，甲南行六百步，望見乙，復就乙斜行六百八十步，與乙相會。問答同前。}{Someone asks: Two people, A and B, are both at the corner at point Qian. B walks east an unknown number of bu and stands still. A walks south for 600 bu and sights B, then walks obliquely toward B for 680 bu and meets B. The question and answer are the same as before.}
\Unit{ceyuan-014.36}{14.36}{法曰：以二行差乘二行併，開平方，得數内復減二行差，得全徑。}{Rule: Multiply the difference between the 2 walks by their sum and extract the square root. Subtract the difference between the 2 walks from the result to obtain the full diameter.}
\Unit{ceyuan-014.37}{14.37}{草曰：别得二行相減，即勾圓差也。先求大勾：立天元一為大勾，以二行相減餘八十步，以乘二行相併數一千二百八十步，得\Tian{102400}為勾冪。開平方得三百二十步，即大勾也。大勾内減去勾圓差，餘二百四十步，即城徑也。合問。}{Working: Separately one obtains the base--circle difference by subtracting the 2 walks. First find the great base. Set up the celestial element as the great base. Subtract the 2 walks, leaving 80 bu, and multiply this by their sum, 1,280 bu, obtaining \(102{,}400\) for the square of the base. Extract the square root, obtaining 320 bu, just the great base. Subtract the base--circle difference from the great base. The remaining 240 bu is just the diameter of the city. This agrees with the question.}
\Unit{ceyuan-014.38}{14.38}{或問：南門外不知逺近有樹，甲從乾隅南行六百步，望樹與城㕘相直，復就樹斜行二百五十五步至樹。問答同前。}{Someone asks: There is a tree an unknown distance outside the south gate. A walks south for 600 bu from the corner at point Qian and sees the tree in one line with the city. A then walks obliquely toward the tree for 255 bu and reaches it. The question and answer are the same as before.}
\Unit{ceyuan-015.1}{15.1}{法曰：倍二行相減數，内減甲南行，得數，復以乘甲南行，為實；倍二行相減數，為從；二步，益隅。得半徑。}{Rule: Double the difference between the 2 walks and subtract A's southward walk from it. Then multiply A's southward walk by the result for the dividend. Twice the difference between the 2 walks is the appended coefficient, and 2 bu is the augmenting corner coefficient. This gives the radius.}
\Unit{ceyuan-015.2}{15.2}{草曰：識别得斜行步乃是樹至城心之數也。立天元一為半徑，加斜行步，得\Tian{1元;255}，為樹至城北門之步也。乃以減於甲南行，得\Tian{-1元;345}，為小股率。其天元半徑即小勾率，其斜步即小弦數也。再置甲南行步，内減天元，得\Tian{-1元;600}，為梯底，於上。又置梯底，内減二之小股率，得\Tian{1元;-90}，即梯頭也。復以乘上位，得\Tian{-1;690;-54000}，為半徑冪{\zhsmall 寄左}。然後以天元冪與左相消，得下式\Tian{-2;690;54000}。開平方，得一百二十歩，倍之，即城徑也。合問。}{Working: By identification one obtains the distance from the tree to the center of the city: it is the oblique walk. Set up the celestial element as the radius and add the oblique walk, obtaining \(x+255\) for the distance in bu from the tree to the north gate of the city. Now subtract it from A's southward walk, obtaining \(-x+345\) for the small altitude rate. The radius given by the celestial element is just the small base rate, and the oblique walk is just the length of the small hypotenuse. Again set out A's southward walk and subtract the celestial element from it, obtaining \(-x+600\) for the trapezoid bottom, placed above. Then set out the trapezoid bottom and subtract twice the small altitude rate from it, obtaining \(x-90\), just the trapezoid top. In turn, multiply the upper position by it, obtaining \(-x^{2}+690x-54{,}000\) for the square of the radius (set this aside on the left). Then cancel the square of the celestial element against the left, obtaining the following expression, \(-2x^{2}+690x=54{,}000\). Extract the square root, obtaining 120 bu. Double it, and that is just the diameter of the city. This agrees with the question.}
\Unit{ceyuan-015.3}{15.3}{或問：東門外不知步數有槐樹一株。甲從乾隅南行，至柳樹下，望見槐樹，復斜行至槐樹下。甲自云：「我共行了一千一百四十四步。」乙從艮隅東行，望見槐樹與城相直，復斜行至槐樹下。乙自云：「我東行少，不及斜行五十六步。」問答同前。}{Someone asks: Outside the east gate, an unknown number of bu away, there is a pagoda tree. A walks south from the corner at point Qian to the foot of a willow, sights the pagoda tree, and then walks obliquely to the foot of the pagoda tree. A's own account is, ``I walked 1,144 bu in all.'' B walks east from the corner at point Gen, sees the pagoda tree in one line with the city, and then walks obliquely to the foot of the pagoda tree. B's own account is, ``I walked less going east, 56 bu short of my oblique walk.'' The question and answer are the same as before.}
\Unit{ceyuan-015.4}{15.4}{法曰：甲斜行減於甲南行，以乘甲南行，得數，復以乘二之甲南行，為實。半之甲南行，以乘二之甲南行，於上；甲斜行減於甲南行，餘，復以乘甲南行，又倍之，加上位，為從方。二之甲南行，為益亷。五分，隅法{\zhsmall 按：五分隅法即半箇立方}。}{Rule: Subtract A's oblique walk from A's southward walk and multiply the difference by A's southward walk. Then multiply the result by twice A's southward walk for the dividend. Take half A's southward walk, multiply it by twice A's southward walk, and place the result above. Subtract A's oblique walk from A's southward walk and multiply the remainder by A's southward walk. Double it and add it to the upper position for the appended coefficient. Twice A's southward walk is the augmenting edge coefficient. 0.5 is the corner coefficient [Siku editors: A corner coefficient of 0.5 is just half a cube].}
\Unit{ceyuan-015.5}{15.5}{草曰：識别得五十六步是小差不及平弦數{\zhsmall 此小差即勾圓差也}，又為平弦上勾股差，又為甲斜行不及大股。乃副置甲共行在地，其上位加五十六步而半之，得六百步，即大股也；其下位減五十六步而半之，得五百四十四步，即今弦也。}{Working: By identification one obtains the amount by which the small difference falls short of the level hypotenuse: 56 bu (this small difference is just the base--circle difference). This is also the leg difference on the level hypotenuse, and also the amount by which A's oblique walk falls short of the great altitude. Now set out A's total walk in duplicate on the counting surface. In the upper position add 56 bu and halve, obtaining 600 bu, just the great altitude. In the lower position subtract 56 bu and halve, obtaining 544 bu, just the hypotenuse here.}
\Unit{ceyuan-015.6}{15.6}{立天元一為圓徑，以半之減於甲南行步，得\Tian{-0.5元;600}，為中股；其斜行五百四十四步即中弦也。乃立半天元，以斜步乘之，得\Tian{272元}，合以中股除之，今不受除，便以此為平弦{\zhsmall 内寄中股分母}。又置勾圓差不及平弦數，以中股乘之，得\Tian{-28元;33600}，復以減於平弦\Tian{300元;-33600}，為小差{\zhsmall 内帶小股分母}。又以天元減甲南行，倍之，得\Tian{-2元;1200}，為兩个大差，以乘小差，得\Tian{-600;427200元;-40320000}，為圓徑冪{\zhsmall 寄左}。然後以中股乘天元冪，得下式\Tian{-0.5;600;0元}，為同數，與左相消，得\Tian{0.5;-1200;427200元;40320000}。開立方，得二百四十步，即城徑也。合問{\zhsmall 翻法在記}。}{Set up the celestial element as the diameter of the circle and subtract half of it from A's southward walk, obtaining \(-0.5x+600\) for the middle altitude. A's oblique walk of 544 bu is just the middle hypotenuse. Then set up half the celestial element and multiply it by the oblique walk, obtaining \(272x\). It should be divided by the middle altitude. It does not divide out now, so simply take this as the level hypotenuse (with the middle altitude denominator retained within). Then set out the amount by which the base--circle difference falls short of the level hypotenuse and multiply it by the middle altitude, obtaining \(-28x+33{,}600\). Subtract it from the level hypotenuse, leaving \(300x-33{,}600\) for the small difference (carrying the small altitude {\zhsmall [this edition: the denominator is the middle altitude]} denominator within). Then subtract the celestial element from A's southward walk and double it, obtaining \(-2x+1{,}200\) for twice the great difference. Multiply the small difference by it, obtaining \(-600x^{2}+427{,}200x-40{,}320{,}000\) for the square of the diameter of the circle (set this aside on the left). Then multiply the square of the celestial element by the middle altitude, obtaining the following expression, \(-0.5x^{3}+600x^{2}\), for the equal quantity. Cancel it against the left, obtaining \(0.5x^{3}-1{,}200x^{2}+427{,}200x=40{,}320{,}000\). Extract the cube root, obtaining 240 bu, just the diameter of the city. This agrees with the question (the reversal method is given in the record).}
\Unit{ceyuan-015.7}{15.7}{或問：出東門向南行，不知步數，有柳樹一株。甲從乾隅南行六百步，望見柳樹而止。乙出東門直行，不知步數，望柳樹與甲相直，却斜行三十四步，至柳樹下。問答同前。}{Someone asks: Going out the east gate and walking south, one comes to a willow after an unknown number of bu. A walks south for 600 bu from the corner at point Qian, sights the willow, and stops. B goes out the east gate, walks straight ahead an unknown number of bu, and sees the willow in one line with A. B then walks obliquely for 34 bu to the foot of the willow. The question and answer are the same as before.}
\Unit{ceyuan-015.8}{15.8}{法曰：乙斜行乘甲南行數，以乗甲南行冪，為實。斜行乗甲南行冪，又三之，為從方。甲行冪内減兩段斜行南行相乘數{\zhsmall 按：甲南行内減二之乙斜行，以甲南行乘之}，為第一亷。二之南行步，為第二益亷。二步，常法。得半徑。}{Rule: Multiply A's southward walk by B's oblique walk, then multiply the square of A's southward walk by the result for the dividend. Multiply the square of A's walk by the oblique walk and triple it for the appended coefficient. From the square of A's walk subtract twice the product of the oblique walk and the southward walk [Siku editors: Subtract twice B's oblique walk from A's southward walk, then multiply by A's southward walk] for the first edge coefficient. Twice the southward walk is the second augmenting edge coefficient. 2 bu is the constant divisor. This gives the radius.}
\Unit{ceyuan-015.9}{15.9}{草曰：立天元一為半徑，以二之減甲南行，得\Tian{-2元;600}，為大差。以自之，得\Tian{4;-2400元;360000}，為大差冪。加於南行冪，得\Tian{4;-2400元;720000}，又半之，得\Tian{2;-1200元;360000}，為大弦也，内帶大差\Tian{-2元;600}分母，别寄。又置乙斜行，以大股六百步乘之，得\Tian{20400太}，合大弦除，不除，便以此為小股也{\zhsmall 内帶大弦分母}。}{Working: Set up the celestial element as the radius, double it, and subtract it from A's southward walk, obtaining \(-2x+600\) for the great difference. Multiply it by itself, obtaining \(4x^{2}-2{,}400x+360{,}000\) for the square of the great difference. Add it to the square of the southward walk, obtaining \(4x^{2}-2{,}400x+720{,}000\), and then halve it, obtaining \(2x^{2}-1{,}200x+360{,}000\) for the great hypotenuse, carrying the great difference \(-2x+600\) as denominator within. Set it aside separately. Then set out B's oblique walk and multiply it by the great altitude of 600 bu, obtaining \(20{,}400\). It should be divided by the great hypotenuse; without dividing, simply take this as the small altitude (carrying the great hypotenuse denominator within).}
\Unit{ceyuan-015.10}{15.10}{乃以天元減甲南行，得\Tian{-1元;600}，即半梯底也。以乗小股半梯頭，得\Tian{-20400元;12240000}，為半徑冪，於上。此半徑冪内有大弦分母，縁别寄大弦分母元帶大差分母，故又用大差分母\Tian{-2元;600}乘上半徑冪，得\Tian{40800;-36720000;7344000000}，為帶分半徑冪也。所帶之分，謂只帶大弦分母也{\zhsmall 寄左}。然後以大弦乘天元冪，得\Tian{2;-1200;360000;0元}，為同數，與左相消，得\Tian{2;-1200;319200;36720000;7344000000}。開三乘方，得一百二十步，即半城徑也。合問。}{Now subtract the celestial element from A's southward walk, obtaining \(-x+600\), just half the trapezoid bottom. Multiply the small altitude, half the trapezoid top, by it, obtaining \(-20{,}400x+12{,}240{,}000\) for the square of the radius, placed above. This square of the radius has the great hypotenuse denominator within. Since the great hypotenuse denominator set aside separately originally carries the great difference denominator, also multiply the square of the radius above by the great difference denominator \(-2x+600\), obtaining \(40{,}800x^{2}-36{,}720{,}000x+7{,}344{,}000{,}000\) for the square of the radius with a denominator. The denominator it carries is just the great hypotenuse denominator (set this aside on the left). Then multiply the square of the celestial element by the great hypotenuse, obtaining \(2x^{4}-1{,}200x^{3}+360{,}000x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(2x^{4}-1{,}200x^{3}+319{,}200x^{2}+36{,}720{,}000x=7{,}344{,}000{,}000\). Extract the root of the third-multiplication power, obtaining 120 bu, just half the diameter of the city. This agrees with the question.}
\Unit{ceyuan-015.11}{15.11}{按：此條寄分内又帶寄分，則以所帶之分乘本條，仍以寄分乘次條者，蓋寄分為應除本條之數，而寄分内所帶之分又為應除寄分之數，今不除寄分而乘本條，則猶是寄分乘次條之理也。乗除之變，至斯而極矣。}{[Siku editors: In this entry, inside the retained denominator there is yet another retained denominator carried along. Here you multiply this expression by the carried denominator while still multiplying the next expression by the retained denominator. That works because the retained denominator is the number that ought to divide this expression, and the denominator carried inside it is the number that ought to divide the retained denominator. Instead of dividing the retained denominator by that carried denominator, you multiply this expression by it, which follows the very same principle as multiplying the next expression by the retained denominator. The transformations of multiplication and division reach their utmost limit here.]}
\Unit{ceyuan-015.12}{15.12}{又法：置甲南行冪於上，又置甲行冪，半之，以乗上位，為實。以斜行乗甲行冪，倍之，於上位；又以甲行再自乗，加上位，為益方。置甲行冪於上，以斜行乗甲南行，倍之，以減上位，為第一亷。甲南行步，為第二亷。半步，常法。得股圓差。}{Another rule: Set out the square of A's southward walk above. Again set out the square of A's walk, halve it, and multiply the upper position by it for the dividend. Multiply the square of A's walk by the oblique walk, double it, and place it in the upper position. Then multiply A's walk by itself twice and add the result to the upper position for the augmenting appended coefficient. Set out the square of A's walk above. Multiply A's southward walk by the oblique walk, double the product, and subtract it from the upper position for the first edge coefficient. A's southward walk is the second edge coefficient. \(\tfrac{1}{2}\) bu is the constant divisor. This gives the altitude--circle difference.}
\Unit{ceyuan-015.13}{15.13}{草曰：立天元一為股圓差{\zhsmall 即大差}，以自之為冪，以加甲南行冪，得\Tian{1;0元;360000}，半之，又以天元除之，得\Tian{0.5元;0太;180000}，為大弦。其甲南行即大股也。别置乙斜行三十四步，以大股乗之，得\Tian{20400}，合大弦除，不除，便以為小股{\zhsmall 内寄大弦分母}。乃以天元加甲南行步，得\Tian{1元;600}，為全梯底也。以乗小股半梯頭，得\Tian{20400元;12240000}，又倍之，得\Tian{40800元;24480000}，為城徑冪{\zhsmall 内寄大弦為母}，寄左。置天元大差，減甲南行，餘\Tian{-1元;600}，為圓徑，以自之，得\Tian{1;-1200元;360000}，又以大弦分母乗之，得\Tian{0.5;-600;360000;-216000000;64800000000}，為同數，與左相消，得\Tian{-0.5;600;-319200;240480000;64800000000}。開三乘方，得三百六十步，即股圓差也。以股圓差減甲南行，餘二百四十步，即城徑也。合問。}{Working: Set up the celestial element as the altitude--circle difference (just the great difference). Multiply it by itself for its square and add it to the square of A's southward walk, obtaining \(x^{2}+360{,}000\). Halve it and then divide it by the celestial element, obtaining \(0.5x+180{,}000x^{-1}\) for the great hypotenuse. A's southward walk is just the great altitude. Separately set out B's oblique walk of 34 bu and multiply it by the great altitude, obtaining \(20{,}400\). It should be divided by the great hypotenuse; without dividing, simply take it as the small altitude (with the great hypotenuse denominator retained within). Now add the celestial element to A's southward walk, obtaining \(x+600\) for the full trapezoid bottom. Multiply the small altitude, half the trapezoid top, by it, obtaining \(20{,}400x+12{,}240{,}000\). Double it, obtaining \(40{,}800x+24{,}480{,}000\) for the square of the diameter of the city (with the great hypotenuse retained as denominator within). Set this aside on the left. Set out the great difference given by the celestial element and subtract it from A's southward walk, leaving \(-x+600\) for the diameter of the circle. Multiply it by itself, obtaining \(x^{2}-1{,}200x+360{,}000\), and then multiply it by the great hypotenuse denominator, obtaining \(0.5x^{3}-600x^{2}+360{,}000x-216{,}000{,}000+64{,}800{,}000{,}000x^{-1}\) for the equal quantity. Cancel it against the left, obtaining \(-0.5x^{3}+600x^{2}-319{,}200x+240{,}480{,}000=64{,}800{,}000{,}000x^{-1}\). Extract the root of the third-multiplication power, obtaining 360 bu, just the altitude--circle difference. Subtract the altitude--circle difference from A's southward walk. The remaining 240 bu is just the diameter of the city. This agrees with the question.}
\Unit{ceyuan-015.14}{15.14}{或問：甲從乾隅南行六百步而止。丙出南門直行，乙出南門東行，各不知步數而立。甲望乙、丙，悉與城㕘相直。既而乙就丙斜行一百五十三步相㑹。問答同前。}{Someone asks: A walks south for 600 bu from the corner at point Qian and stops. C goes out the south gate and walks straight ahead, and B goes out the south gate and walks east. Each walks an unknown number of bu and stands still. A sees B and C, both in one line with the city. Then B walks obliquely toward C for 153 bu, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-015.15}{15.15}{法曰：以甲南行步再自之，於上；以斜行步乘甲南行冪，又倍之，減上位，為立方實。南行步自之，又四之，於上；以斜步乗甲南行，又倍之，減上位，為益從。六之甲行步，為從亷。四步，虚常法。得半徑。}{Rule: Multiply A's southward walk by itself twice and place the result above. Multiply the square of A's southward walk by the oblique walk, double it, and subtract it from the upper position for the dividend for cube-root extraction. Multiply the southward walk by itself, take 4 times the result, and place it above. Multiply A's southward walk by the oblique walk, double the product, and subtract it from the upper position for the augmenting appended coefficient. 6 times A's walk is the appended edge coefficient. 4 bu is the empty constant divisor. This gives the radius.}
\Unit{ceyuan-015.16}{15.16}{草曰：立天元一為半徑，以二之減於甲南行，得\Tian{-2元;600}，為大差也。以自之，得\Tian{4;-2400元;360000}，為大差冪也。乃置甲南行冪，内加大差冪而半之，得\Tian{2;-1200元;360000}，為大弦也{\zhsmall 内寄大差分母}。又置甲南行冪，内減大差冪而半之，得\Tian{-2;1200元}，為大勾也{\zhsmall 亦帶大差分母}。}{Working: Set up the celestial element as the radius, double it, and subtract it from A's southward walk, obtaining \(-2x+600\) for the great difference. Multiply it by itself, obtaining \(4x^{2}-2{,}400x+360{,}000\) for the square of the great difference. Now set out the square of A's southward walk, add the square of the great difference to it, and halve, obtaining \(2x^{2}-1{,}200x+360{,}000\) for the great hypotenuse (with the great difference denominator retained within). Again set out the square of A's southward walk, subtract the square of the great difference from it, and halve, obtaining \(-2x^{2}+1{,}200x\) for the great base (also carrying the great difference denominator within).}
\Unit{ceyuan-015.17}{15.17}{乃置斜行步在地，以大勾乗之，得\Tian{-306;183600元}，合以大弦除，不除，便以此為小勾，内帶大弦為母{\zhsmall 其大勾内元有大差分母不用}，即半梯頭也{\zhsmall 寄上位}。再寄天元半徑，以大差乘之，得\Tian{-2;600元}，以減於大勾，得\Tian{600元}，為半梯底也。以乘上位，得\Tian{-183600;110160000;0元}，為半徑冪也{\zhsmall 内帶大差及大弦為母}，寄左。然後置天元冪，以大差通之，又以大弦通之，得\Tian{-4;3600;-1440000;216000000;0元}，為同數，與左相消，得\Tian{4;-3600;1256400;105840000}。開立方，得一百二十步，即半城徑也。合問。}{Now set out the oblique walk on the counting surface and multiply it by the great base, obtaining the following expression, \(-306x^{2}+183{,}600x\). It should be divided by the great hypotenuse; without dividing, simply take it as the small base, carrying the great hypotenuse as denominator within (the great base originally carries the great difference denominator within; it is not used). This is just half the trapezoid top (set it aside in the upper position). Again set aside the radius given by the celestial element and multiply it by the great difference, obtaining \(-2x^{2}+600x\). Subtract it from the great base, obtaining \(600x\) for half the trapezoid bottom. Multiply the upper position by it, obtaining \(-183{,}600x^{3}+110{,}160{,}000x^{2}\) for the square of the radius (carrying the great difference and the great hypotenuse as denominators within). Set this aside on the left. Then set out the square of the celestial element, multiply through by the great difference, and then multiply through by the great hypotenuse, obtaining \(-4x^{5}+3{,}600x^{4}-1{,}440{,}000x^{3}+216{,}000{,}000x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(4x^{3}-3{,}600x^{2}+1{,}256{,}400x=105{,}840{,}000\). Extract the cube root, obtaining 120 bu, just half the diameter of the city. This agrees with the question.}
\Unit{ceyuan-015.18}{15.18}{依前問，假令南門外有樹，乙出南門東行，不知步數而立{\zhsmall 只云乙東行步少於樹去城步}。甲從乾隅向南行六百步，望樹與乙，悉與城㕘相直。乙就樹斜行一百五十三步至。問答同前。}{Following the preceding question, suppose there is a tree outside the south gate. B goes out the south gate, walks east an unknown number of bu, and stands still (it is said only that B's eastward walk is less than the distance from the tree to the city). A walks south for 600 bu from the corner at point Qian and sees the tree and B, both in one line with the city. B walks obliquely toward the tree for 153 bu and reaches it. The question and answer are the same as before.}
\Unit{ceyuan-015.19}{15.19}{法曰：以斜行步乗甲行冪，為立方實。以甲行冪半之，於上；以斜行步乘甲行步，減上位，為益從。亷空。五分，隅。得大勾大弦差。}{Rule: Multiply the square of A's walk by the oblique walk for the dividend for cube-root extraction. Halve the square of A's walk and place it above. Multiply A's walk by the oblique walk and subtract the product from the upper position for the augmenting appended coefficient. The edge coefficient is empty. 0.5 is the corner coefficient. This gives the difference between the great base and the great hypotenuse.}
\Unit{ceyuan-015.20}{15.20}{草曰：别得斜步即小弦，小弦得小和，即勾弦差也。立天元一為股圓差，以自之為冪，副之。上以加甲南行冪而半之，得\Tian{0.5;0元;180000}，為大弦也{\zhsmall 寄大差分母}；下以減於甲南行冪而半之，得下式\Tian{-0.5;0元;180000}，為大勾也{\zhsmall 寄大差分母}。}{Working: Separately one obtains this: the oblique walk is just the small hypotenuse, and the small hypotenuse plus the small leg sum is just the difference between the base and the hypotenuse. Set up the celestial element as the altitude--circle difference, multiply it by itself for its square, and set it out in duplicate. In the upper position add it to the square of A's southward walk and halve, obtaining \(0.5x^{2}+180{,}000\) for the great hypotenuse (retain the great difference denominator). In the lower position subtract it from the square of A's southward walk and halve, obtaining the following expression, \(-0.5x^{2}+180{,}000\), for the great base (retain the great difference denominator).}
\Unit{ceyuan-015.21}{15.21}{乃置斜步，以大勾乗之，得下\Tian{-76.5;0元;27540000}，合以大弦除，不除，便以此為小勾{\zhsmall 寄大弦分母}。又置斜步，以甲南行乗之，得\Tian{91800}，合以大弦除為小股，不除，而又以同母分通之，得\Tian{91800元;0}，為同分小股也{\zhsmall 内只寄大弦分母}。注：{\zhsmall 大股乘時無大差分母，故今通之，以齊大勾上所有大差分母也。}又置斜步，以大弦通之，得\Tian{76.5;0元;27540000}，為通分小弦也。三位相併，得\Tian{91800元;55080000}，為股圓差{\zhsmall 寄左}。然後置天元大差，以大弦分母通之，得\Tian{0.5;0;180000}，為同數，與左相消，得\Tian{0.5;0;88200元;55080000}。開立方，得三百六十步，即股圓差也。以股圓差減於甲南行步，即城徑也。合問。}{Now set out the oblique walk and multiply it by the great base, obtaining the following expression, \(-76.5x^{2}+27{,}540{,}000\). It should be divided by the great hypotenuse; without dividing, simply take it as the small base (retain the great hypotenuse denominator). Again set out the oblique walk and multiply it by A's southward walk, obtaining \(91{,}800\). It should be divided by the great hypotenuse to give the small altitude. Without dividing, multiply through also by the denominator that makes the denominators agree, obtaining \(91{,}800x\) for the small altitude brought to the common denominator (only the great hypotenuse denominator is retained within). Comment: [Note: When multiplying by the great altitude there is no great difference denominator, so now multiply through to match the great difference denominator on the great base.] Again set out the oblique walk and multiply through by the great hypotenuse, obtaining \(76.5x^{2}+27{,}540{,}000\) for the small hypotenuse brought to the common denominator. Add the 3 positions together, obtaining \(91{,}800x+55{,}080{,}000\) for the altitude--circle difference (set this aside on the left). Then set out the great difference given by the celestial element and multiply through by the great hypotenuse denominator, obtaining \(0.5x^{3}+180{,}000x\) for the equal quantity. Cancel it against the left, obtaining \(0.5x^{3}+88{,}200x=55{,}080{,}000\). Extract the cube root, obtaining 360 bu, just the altitude--circle difference. Subtract the altitude--circle difference from A's southward walk, and that is just the diameter of the city. This agrees with the question.}
\Unit{ceyuan-015.22}{15.22}{或問：東門外不知步數有樹。甲從乾南行六百步而止。乙出北門東行，斜望樹及甲，與城㕘相直，却就樹斜行一百三十六步。問答同前。}{Someone asks: There is a tree an unknown number of bu outside the east gate. A walks south for 600 bu from point Qian and stops. B goes out the north gate and walks east. Looking obliquely, B sees the tree and A in one line with the city, then walks obliquely toward the tree for 136 bu. The question and answer are the same as before.}
\Unit{ceyuan-015.23}{15.23}{法曰：二行步相乘，於上；又半甲南行乘之，為實。二行相乗，於上；又半甲南行，以乘甲南行，加上位，為益從。甲南行，為從亷。一步，益隅。開立方，得半徑。}{Rule: Multiply the 2 walks together and place the product above. Then multiply it by half A's southward walk for the dividend. Multiply the 2 walks together and place the product above. Then halve A's southward walk, multiply A's southward walk by it, and add the result to the upper position for the augmenting appended coefficient. A's southward walk is the appended edge coefficient. 1 bu is the augmenting corner coefficient. Extract the cube root to obtain the radius.}
\Unit{ceyuan-015.24}{15.24}{草曰：立天元一為半徑，便以為小股，其斜行步即小弦也。乃以甲南行為大股，以小弦乘之，復以天元除之，得\Tian{0太;81600}，即大弦也。又倍天元，減甲南行，餘\Tian{-2元;600}，為大差；以減大弦，餘\Tian{2元;-600;81600}，為大勾也。又倍天元以減勾，得\Tian{0元;-600;81600}，為小差也。却以半大差\Tian{-1元;300}乘之，得\Tian{600元;-261600;24480000}，為半徑冪{\zhsmall 寄左}。乃以天元冪相消，得下式\Tian{1;-600;261600;24480000}。開立方，得一百二十步，即半徑。合問。}{Working: Set up the celestial element as the radius and simply take it as the small altitude. The oblique walk is just the small hypotenuse. Now take A's southward walk as the great altitude, multiply it by the small hypotenuse, and divide by the celestial element, obtaining \(81{,}600x^{-1}\), just the great hypotenuse. Then double the celestial element and subtract it from A's southward walk, leaving \(-2x+600\) for the great difference. Subtract it from the great hypotenuse, leaving \(2x-600+81{,}600x^{-1}\) for the great base. Then double the celestial element and subtract it from the base, obtaining \(-600+81{,}600x^{-1}\) for the small difference. Now multiply it by half the great difference, \(-x+300\), obtaining \(600x-261{,}600+24{,}480{,}000x^{-1}\) for the square of the radius (set this aside on the left). Then cancel it against the square of the celestial element, obtaining the following expression, \(x^{2}-600x+261{,}600=24{,}480{,}000x^{-1}\). Extract the cube root, obtaining 120 bu, just the radius. This agrees with the question.}
\Unit{ceyuan-015.25}{15.25}{或問：南門外不知步數有槐樹一株，東門外不知步數有柳樹一株，槐、柳二樹相去二百八十九步。有人從乾南行六百步而止，斜望槐、柳，與城㕘相直。問答同前。}{Someone asks: There is a pagoda tree an unknown number of bu outside the south gate, and a willow an unknown number of bu outside the east gate. The two trees, the pagoda tree and the willow, are 289 bu apart. Someone walks south for 600 bu from point Qian and stops. Looking obliquely, they see the pagoda tree and the willow in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-015.26}{15.26}{法曰：云數相乘得，又自增乗，為三乗方實。斜步冪乘南行步，又云之，為益從。二云數相乘，又倍之{\zhsmall 按：此下脫「内減斜步冪」五字}，為益亷。二之斜步，為第二從亷。二法，常法。得槐至城心步。}{Rule: Multiply the stated numbers together, then multiply the result by itself for the dividend for extracting the root of the third-multiplication power. Multiply the southward walk by the square of the oblique distance, then double it, for the augmenting appended coefficient. Multiply the 2 stated numbers together and double the product [Siku editors: After this the five characters ``subtract the square of the oblique distance from it'' are missing] {\zhsmall [this edition: nothing is missing: the working has \(2\times 173{,}400=346{,}800\)]} for the augmenting edge coefficient. Twice the oblique distance is the second appended edge coefficient. 2 is the constant divisor. This gives the distance in bu from the pagoda tree to the center of the city.}
\Unit{ceyuan-016.1}{16.1}{草曰：别得槐樹至城心步，即人所止至槐樹步也。乃立天元一為槐樹至城心步{\zhsmall 即人至槐處}，加於斜步，得\Tian{1元;289}，為邊弦也。以天元乗之，得\Tian{1;289元}，合斜步除，不除，便以此為邊股{\zhsmall 寄斜步分母}。又以斜步乗南行步，得\Tian{173400}，為大股；以邊股減之，餘\Tian{-1;-289;173400}，為半城徑{\zhsmall 寄斜步分母}。以自之，得\Tian{1;578;-263279;-100225200;30067560000}，為半徑冪{\zhsmall 内帶斜步為母}，寄左。又以天元減斜歩，得\Tian{-1元;289}，為叀弦；以天元乘之，得\Tian{-1;289元;0}，合斜步除，不除，寄為母，便以此為半梯頭；以邊股半梯底乗之，得\Tian{-1;0;83521;0元}，為同數。與左相消，得\Tian{-2;-578;346800;100225200;30067560000}，開三乘方，得二百五十五步，即槐樹至城心之步也，亦為皇極正股。又自之，得數以減斜冪，餘如平方而一，得城心至柳樹步，又為皇極正勾也。勾股相乘，倍之為實，如斜步而一，即城徑也。合問。}{Working: Separately one obtains the distance in bu from the pagoda tree to the center of the city: it is just the distance from where the person stops to the pagoda tree. Now set up the celestial element as the distance in bu from the pagoda tree to the center of the city (just the distance from the person to the pagoda tree), and add it to the oblique distance, obtaining \(x+289\) for the side hypotenuse. Multiply it by the celestial element, obtaining \(x^{2}+289x\). It should be divided by the oblique distance; without dividing, simply take it as the side altitude (retain the oblique distance denominator). Then multiply the southward walk by the oblique distance, obtaining \(173{,}400\) for the great altitude. Subtract the side altitude from it, leaving \(-x^{2}-289x+173{,}400\) for half the diameter of the city (retain the oblique distance denominator). Multiply it by itself, obtaining \(x^{4}+578x^{3}-263{,}279x^{2}-100{,}225{,}200x+30{,}067{,}560{,}000\) for the square of the radius (carrying the oblique distance as denominator within). Set this aside on the left. Then subtract the celestial element from the oblique distance, obtaining \(-x+289\) for the zhuan hypotenuse. Multiply it by the celestial element, obtaining \(-x^{2}+289x\). It should be divided by the oblique distance; without dividing, retain it as denominator and simply take this as half the trapezoid top. Multiply it by the side altitude, half the trapezoid bottom, obtaining \(-x^{4}+83{,}521x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(-2x^{4}-578x^{3}+346{,}800x^{2}+100{,}225{,}200x=30{,}067{,}560{,}000\). Extract the root of the third-multiplication power, obtaining 255 bu, just the distance from the pagoda tree to the center of the city, which is also the proper imperial-pole altitude. Then multiply it by itself and subtract the result from the square of the oblique distance. Extract the square root of the remainder, obtaining the distance in bu from the center of the city to the willow, which is also the proper imperial-pole base. Multiply the base and the altitude together, double the product for the dividend, and divide by the oblique distance. This is just the diameter of the city. This agrees with the question.}
\Unit{ceyuan-016.2}{16.2}{或問：甲從乾南行六百步而立，乙出南門直行，丙出東門直行，三人相望，俱與城相直，而乙丙共行了一百五十一步。問答同前。}{Someone asks: A walks south for 600 bu from point Qian and stands still. B goes out the south gate and walks straight ahead, and C goes out the east gate and walks straight ahead. The three look at each other, all in one line with the city, and B and C have a total walk of 151 bu. The question and answer are the same as before.}
\Unit{ceyuan-016.3}{16.3}{法曰：甲南行為冪，折半，又以自之，為實；倍共步，加甲南行，以乘半段甲行冪，為從方；甲行乘共數，為從亷；一个半甲南行，為第二益亷；二分五釐，為三乘方隅。}{Rule: Square A's southward walk, halve it, and multiply the result by itself for the dividend. Double the total walk, add A's southward walk, and multiply half the square of A's walk by the result for the appended coefficient. Multiply the total walk by A's walk for the appended edge coefficient. \(1\tfrac{1}{2}\) times A's southward walk is the second augmenting edge coefficient. 0.25 is the corner coefficient for the third-multiplication power.}
\Unit{ceyuan-016.4}{16.4}{草曰：識别得共步加城徑，即皇極和也，又是半徑為勾之弦與半徑為股之弦相和步也。二之此數，内減去大弦，即皇極勾股内黄方面也，亦為太虚弦。乃立天元一為大差，以自之，副置二位：上位減於甲行冪，以天元除之，又折半，得\Tian{-0.5元;0太;180000}，為大勾也；下位加甲南行，以天元除之，又折半，得\Tian{0.5元;0太;180000}，為大弦也。其甲南行即大股也。併勾大股，得下式\Tian{-0.5元;600;180000}，即大和也。再以天元減甲南行，得\Tian{-1元;600}，即圓徑也；加共步，得\Tian{-1元;751}，即皇極和，又是半徑為勾之弦及半徑為股之弦共數也；又倍之，得\Tian{-2元;1502}，即全徑為勾之弦及全徑為股之弦共數也；内減大弦，得\Tian{-2.5元;1502;-180000}，即小和内黄方面也。}{Working: By identification one obtains the imperial-pole leg sum by adding the total walk to the diameter of the city. It is also the sum in bu of the hypotenuse with the radius as base and the hypotenuse with the radius as altitude. Double this number and subtract the great hypotenuse from it. This is just the side of the yellow square within the imperial-pole base and altitude, and is also the great-void hypotenuse. Now set up the celestial element as the great difference, multiply it by itself, and set it out in duplicate in 2 positions. Subtract the upper position from the square of A's walk, divide by the celestial element, and halve, obtaining \(-0.5x+180{,}000x^{-1}\) for the great base. In the lower position add A's southward walk, divide by the celestial element, and halve, obtaining \(0.5x+180{,}000x^{-1}\) for the great hypotenuse. A's southward walk is just the great altitude. Add the base and the great altitude together, obtaining the following expression, \(-0.5x+600+180{,}000x^{-1}\), just the great leg sum. Then subtract the celestial element from A's southward walk, obtaining \(-x+600\), just the diameter of the circle. Add the total walk, obtaining \(-x+751\), just the imperial-pole leg sum, which is also the total of the hypotenuse with the radius as base and the hypotenuse with the radius as altitude. Double it, obtaining \(-2x+1{,}502\), just the total of the hypotenuse with the full diameter as base and the hypotenuse with the full diameter as altitude. Subtract the great hypotenuse from it, obtaining \(-2.5x+1{,}502-180{,}000x^{-1}\), just the side of the yellow square within the small leg sum.}
\Unit{ceyuan-016.5}{16.5}{乃置大和\Tian{-0.5元;600;180000}，以小黄方面乘之，得\Tian{1.25;-2251元;541200;162360000;32400000000}，合以小和除之，不除，便以此為大黄方也{\zhsmall 内寄小和為母}，寄左。然後以天元減甲南行，得\Tian{-1元;600}，為大黄方；以小和乗之，得\Tian{1;-1351元;450600}，為同數；與左相消，得\Tian{0.25;-900;90600;162360000;32400000000}，開三乗方，得三百六十步，即股圓差也。以股圓差減於甲南行，餘二百四十步，即城徑也。合問。}{Now set out the great leg sum \(-0.5x+600+180{,}000x^{-1}\) and multiply it by the side of the small yellow square, obtaining \(1.25x^{2}-2{,}251x+541{,}200+162{,}360{,}000x^{-1}+32{,}400{,}000{,}000x^{-2}\) {\zhsmall [this edition: the last row needs a slash: \(-32{,}400{,}000{,}000x^{-2}\)]}. It should be divided by the small leg sum; without dividing, simply take this as the great yellow square (with the small leg sum retained as denominator within). Set this aside on the left. Then subtract the celestial element from A's southward walk, obtaining \(-x+600\) for the great yellow square. Multiply it by the small leg sum, obtaining \(x^{2}-1{,}351x+450{,}600\) for the equal quantity. Cancel it against the left, obtaining \(0.25x^{2}-900x+90{,}600+162{,}360{,}000x^{-1}=32{,}400{,}000{,}000x^{-2}\). Extract the root of the third-multiplication power, obtaining 360 bu, just the altitude--circle difference. Subtract the altitude--circle difference from A's southward walk. The remaining 240 bu is just the diameter of the city. This agrees with the question.}
\Unit{ceyuan-016.6}{16.6}{或問：丙出南門東行，乙出東門南行，各不知步數而立。甲從乾隅南行六百步，斜望乙丙，悉與城叅相直。乙就丙斜行一百二步相㑹。問答同前。}{Someone asks: C goes out the south gate and walks east, and B goes out the east gate and walks south. Each walks an unknown number of bu and stands still. A walks south for 600 bu from the corner at point Qian and looks obliquely toward B and C, both in one line with the city. B walks obliquely toward C for 102 bu, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-016.7}{16.7}{法曰：以斜步乘甲南行冪，又倍之，為實；倍甲行冪於上，又以斜步乘二之甲南行，加於上，為從方；四之甲南行，為益亷；四步，常法。開立方，得半徑。}{Rule: Multiply the square of A's southward walk by the oblique walk and double the product for the dividend. Double the square of A's walk and place it above. Then multiply twice A's southward walk by the oblique walk and add it to what is above for the appended coefficient. 4 times A's southward walk is the augmenting edge coefficient. 4 bu is the constant divisor. Extract the cube root to obtain the radius.}
\Unit{ceyuan-016.8}{16.8}{草曰：别得斜步為小弦也，以斜步減圓徑，餘為小和也。乃立天元為半徑，以二之減於甲南行，得\Tian{-2元;600}，為大差也；以自之，得\Tian{4;-2400元;360000}，為大差冪也。置甲南行冪\Tian{360000}，内加大差冪而半之，得\Tian{2;-1200元;360000}，為大弦也{\zhsmall 内帶大差為分母}；又置甲南行冪，内減大差冪而半之，得\Tian{-2;1200元;0}，為大勾也{\zhsmall 帶大差分母}。又以大差乘股六百步，得\Tian{-1200元;360000}，併入大勾，得\Tian{-2;0元;360000}，為大和也{\zhsmall 帶大差分母}。乃先以小弦乘大和，得下式\Tian{-204;0元;36720000}，寄左。又以倍天元減斜步，得\Tian{2元;-102}，為小和；以乘大弦，得\Tian{4;-2604;842400元;-36720000}，為同數；與左相消，得\Tian{4;-2400;842400;73440000}，開立方，得一百二十步，即半徑也。合問。}{Working: Separately one obtains the small hypotenuse: it is the oblique walk. Subtract the oblique walk from the diameter of the circle, and the remainder is the small leg sum. Now set up the celestial element as the radius, double it, and subtract it from A's southward walk, obtaining \(-2x+600\) for the great difference. Multiply it by itself, obtaining \(4x^{2}-2{,}400x+360{,}000\) for the square of the great difference. Set out the square of A's southward walk, \(360{,}000\), add the square of the great difference to it, and halve, obtaining \(2x^{2}-1{,}200x+360{,}000\) for the great hypotenuse (carrying the great difference as denominator within). Again set out the square of A's southward walk, subtract the square of the great difference from it, and halve, obtaining \(-2x^{2}+1{,}200x\) for the great base (carrying the great difference denominator). Then multiply the altitude of 600 bu by the great difference, obtaining \(-1{,}200x+360{,}000\), and add it to the great base, obtaining \(-2x^{2}+360{,}000\) for the great leg sum (carrying the great difference denominator). Now first multiply the great leg sum by the small hypotenuse, obtaining the following expression, \(-204x^{2}+36{,}720{,}000\), and set this aside on the left. Then subtract twice the celestial element from the oblique walk, obtaining \(2x-102\) {\zhsmall [this edition: the other way round: \(2x-102\)]} for the small leg sum. Multiply the great hypotenuse by it, obtaining \(4x^{3}-2{,}604x^{2}+842{,}400x-36{,}720{,}000\) for the equal quantity. Cancel it against the left, obtaining \(4x^{3}-2{,}400x^{2}+842{,}400x=73{,}440{,}000\). Extract the cube root, obtaining 120 bu, just the radius. This agrees with the question.}
\Unit{ceyuan-016.9}{16.9}{依前問，假令乙出東門南行，丙出南門東行，各不知步數而立{\zhsmall 只云丙行步多於乙行步}。甲從乾隅南行六百步，望乙丙與城叅相直。乙復斜行就丙，行了一百二步，與丙相㑹。問答同前。}{Following the preceding question, suppose B goes out the east gate and walks south, and C goes out the south gate and walks east. Each walks an unknown number of bu and stands still (it is said only that C's walk is longer than B's). A walks south for 600 bu from the corner at point Qian and sees B and C in one line with the city. B then walks obliquely toward C; after walking 102 bu, B meets C. The question and answer are the same as before.}
\Unit{ceyuan-016.10}{16.10}{法曰：以斜步乘甲行冪，又倍之，為立方實；甲行冪内加斜行南行相乗數，為從方；甲南行，為益亷；半步，為隅。得全徑。}{Rule: Multiply the square of A's walk by the oblique walk and double the product for the dividend for cube-root extraction. Add to the square of A's walk the product of the oblique walk and the southward walk for the appended coefficient. A's southward walk is the augmenting edge coefficient, and \(\tfrac{1}{2}\) bu is the corner coefficient. This gives the full diameter.}
\Unit{ceyuan-016.11}{16.11}{草曰：别得相就步即小弦也，小弦得小和為直徑也。立天元一為城徑，以減於甲南行步，得\Tian{-1元;600}，為大差；以自之，得\Tian{1;-1200元;360000}，為太差冪也。置甲南行步，以自之為冪，副之：上以加大差冪而半之，得\Tian{0.5;-600元;360000}，為大弦也{\zhsmall 内寄大差分母}；下以減大差冪而半之，得\Tian{-0.5;600元;0}，為大勾也{\zhsmall 内寄大差分母}。}{Working: Separately one obtains this: the walk in approaching each other is just the small hypotenuse, and the small hypotenuse plus the small leg sum is the diameter. Set up the celestial element as the diameter of the city and subtract it from A's southward walk, obtaining \(-x+600\) for the great difference. Multiply it by itself, obtaining \(x^{2}-1{,}200x+360{,}000\) for the square of the great difference. Set out A's southward walk, multiply it by itself for its square, and set it out in duplicate. In the upper position add the square of the great difference and halve, obtaining \(0.5x^{2}-600x+360{,}000\) for the great hypotenuse (with the great difference denominator retained within). In the lower position subtract the square of the great difference and halve, obtaining \(-0.5x^{2}+600x\) for the great base (with the great difference denominator retained within).}
\Unit{ceyuan-016.12}{16.12}{乃置相就步在地，以大勾乗之，得\Tian{-51;61200元}，合大弦除，不除，寄為母，便以此為小勾也，寄大弦母。又置斜步{\zhsmall 即相就步也}，以甲南行乘之，得\Tian{61200}，合以大弦除之，不除，寄為母，便以此為小股；而又以元分母大差乗之，得\Tian{-61200元;36720000}，為同分小股也，只寄大弦為母{\zhsmall 其大勾内元有大差分母，其大股内却無分母，故今乘過，復以大差通之，齊分母也}。又置斜行步，以大弦通之，得\Tian{51;-61200元;36720000}，為小弦也。上三位相併，得\Tian{-61200元;73440000}，為城徑也{\zhsmall 内寄大弦分母}，寄左。然後置天元，以大弦通之，得\Tian{0.5;-600;360000元}，為同數；與左相消，得\Tian{0.5;-600;421200元;73440000}，開立方，得二百四十步，即城徑也。合問。}{Now set out the walk in approaching each other on the counting surface and multiply it by the great base, obtaining \(-51x^{2}+61{,}200x\). It should be divided by the great hypotenuse; without dividing, retain it as denominator and simply take this as the small base, retaining the great hypotenuse denominator. Again set out the oblique walk (just the walk in approaching each other) and multiply it by A's southward walk, obtaining \(61{,}200\). It should be divided by the great hypotenuse; without dividing, retain it as denominator and simply take this as the small altitude. Multiply it also by the original denominator, the great difference, obtaining \(-61{,}200x+36{,}720{,}000\) for the small altitude brought to the common denominator, retaining only the great hypotenuse as denominator [Note: the great base originally has the great difference denominator within, while the great altitude has no denominator. So now, after multiplying, multiply through again by the great difference to bring them to the common denominator]. Again set out the oblique walk and multiply through by the great hypotenuse, obtaining \(51x^{2}-61{,}200x+36{,}720{,}000\) for the small hypotenuse. Add the 3 positions above together, obtaining \(-61{,}200x+73{,}440{,}000\) for the diameter of the city (with the great hypotenuse denominator retained within). Set this aside on the left. Then set out the celestial element and multiply through by the great hypotenuse, obtaining \(0.5x^{3}-600x^{2}+360{,}000x\) for the equal quantity. Cancel it against the left, obtaining \(0.5x^{3}-600x^{2}+421{,}200x=73{,}440{,}000\). Extract the cube root, obtaining 240 bu, just the diameter of the city. This agrees with the question.}
\UnitEnd{ceyuan-016.13}{16.13}{測圓海鏡卷五}{Sea Mirror of Circle Measurements, Volume 5}
\Chapter{7}{卷六}{Volume 6. The Great Base (\emph{dagou})}{Volume 6. The Great Base (dagou)}{Volume 6. The Great Base (\emph{dagou})}
\UnitHead{ceyuan-017.1}{17.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{ceyuan-017.2}{17.2}{測圓海鏡卷六}{Sea Mirror of Circle Measurements, Volume 6}
\UnitHead{ceyuan-017.3}{17.3}{元 李冶 撰}{Written by Li Ye of the Yuan}
\UnitHead{ceyuan-017.4}{17.4}{大勾一十八問}{18 Questions on the Great Base}
\Unit{ceyuan-017.5}{17.5}{或問：乙從東門直行一十六步，甲從乾隅東行三百二十步，望乙與城叅相直。問答同前。}{Someone asks: B walks straight out from the east gate for 16 bu. A walks east for 320 bu from the corner at point Qian and sees B in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-017.6}{17.6}{法曰：甲東行内減二之乙南行，復以乘甲東行，為實；四之東行内減二之乙東行，為從；四益隅；得半徑。}{Rule: Subtract twice B's southward walk {\zhsmall [this edition: the calculation gives B's eastward walk, \(320-2\times 16=288\)]} from A's eastward walk, then multiply A's eastward walk by the remainder for the dividend. From 4 times the eastward walk subtract twice B's eastward walk for the appended coefficient. Take 4 as the augmenting corner coefficient. This gives the radius.}
\Unit{ceyuan-017.7}{17.7}{草曰：立天元一為半徑，以二之加乙東行，得\Tian{2元;16}，為中勾。以中勾減於甲東行，得\Tian{-2元;304}，為勾率也。其天元半徑即股率也。置甲東行為大勾，以股率乗之，得\Tian{320元}，合以勾率除之，不受除，便以此為大股{\zhsmall 内帶勾率分母}。再置天元，以二之，以勾率乗之，得\Tian{-4;608元}，減於大股，餘\Tian{4;-288元}，為股圓差，於上{\zhsmall 内有勾率分母}。又以二之天元減甲東行，得\Tian{-2元;320}，為小差，以乗上位，得\Tian{-8;1856;-92160元}，為半段黄方冪{\zhsmall 内有勾率分母}，寄左。然後以天元自之，又以勾率乘之，又就分倍之，得\Tian{-4;608;0元}，為同數，與左相消，得\Tian{-4;1248;92160}，開平方，得一百二十步，倍之，即城徑也。合問。}{Working: Set up the celestial element as the radius. Double it and add B's eastward walk, obtaining \(2x+16\) for the middle base. Subtract the middle base from A's eastward walk, obtaining \(-2x+304\) for the base rate. The celestial element, the radius, itself is the altitude rate. Set out A's eastward walk as the great base and multiply it by the altitude rate, obtaining \(320x\). It should be divided by the base rate; it does not divide out, so simply take this as the great altitude (carrying the base rate denominator within). Again set out the celestial element, double it, and multiply it by the base rate, obtaining \(-4x^{2}+608x\). Subtract it from the great altitude, leaving \(4x^{2}-288x\) for the altitude--circle difference, placed above (with the base rate denominator within). Also subtract twice the celestial element from A's eastward walk, obtaining \(-2x+320\) for the small difference. Multiply the quantity in the upper position by it, obtaining \(-8x^{3}+1{,}856x^{2}-92{,}160x\) for half the square of the yellow square (with the base rate denominator within). Set this aside on the left. Then multiply the celestial element by itself, multiply by the base rate, and double the result as it stands, obtaining \(-4x^{3}+608x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(-4x^{2}+1{,}248x=92{,}160\). Extract the square root, obtaining 120 bu. Double it: that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-017.8}{17.8}{或問：乙出東門南行三十步而立，甲從乾隅東行三百二十步，望乙與城叅相直。問答同前。}{Someone asks: B goes out the east gate, walks south for 30 bu, and stops. A walks east for 320 bu from the corner at point Qian and sees B in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-017.9}{17.9}{法曰：甲乙相乘為實，甲東行為從，二虚法，得半徑。}{Rule: Multiply A's and B's walks together for the dividend. Use A's eastward walk as the appended coefficient and 2 as the empty divisor. This gives the radius.}
\Unit{ceyuan-017.10}{17.10}{草曰：識别具見大股第二問中。立天元為半徑，内減乙南行，得\Tian{1元;-30}，為虚股，以乘通勾甲東行，得\Tian{320元;-9600}，為半段城徑冪{\zhsmall 寄左}。然後以天元自之，又就分二之，得\Tian{2;0元}，為同數，與左相消，得\Tian{-2;320元;9600}，開平方，得一百二十步，倍之，即城徑也。合問。}{Working: The identification is given in full in question 2 on the great altitude. Set up the celestial element as the radius. Subtract B's southward walk from it, obtaining \(x-30\) for the void altitude. Multiply the through base, A's eastward walk, by it, obtaining \(320x-9{,}600\) for half the square of the diameter of the city (set this aside on the left). Then multiply the celestial element by itself and double the result as it stands, obtaining \(2x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(-2x^{2}+320x=9{,}600\). Extract the square root, obtaining 120 bu. Double it: that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-017.11}{17.11}{或問：乙出南門直行一百三十五步而立，甲從乾隅東行三百二十步，望見乙。問答同前。}{Someone asks: B goes out the south gate, walks straight for 135 bu, and stops. A walks east for 320 bu from the corner at point Qian and sights B. The question and answer are the same as before.}
\Unit{ceyuan-017.12}{17.12}{法曰：以乙南行乘甲東行冪，為實；二之乙南行乘甲東行，為從方；亷空；二步常法；得半徑。}{Rule: Multiply the square of A's eastward walk by B's southward walk for the dividend. Multiply twice B's southward walk by A's eastward walk for the appended coefficient. The edge coefficient is empty. Take 2 bu as the constant divisor. This gives the radius.}
\Unit{ceyuan-017.13}{17.13}{草曰：立天元一為半城徑，以二之，加於乙南行，得\Tian{2元;135}，為股率；以天元減甲東行，得\Tian{-1元;320}，為勾率。乃置乙南行，以勾率乘之，得\Tian{-135元;43200}，合股率除，不除，便以此為小勾，此即半梯之頭{\zhsmall 内帶股率分母}。又以勾率乘之，得\Tian{135;-86400元;13824000}，為半徑冪{\zhsmall 内𢃄股率分母}，寄左。乃以股率乘天元冪，得\Tian{2;135;0元}，為同數，與左相消，得\Tian{2;0;86400;13824000}，開立方，得一百二十步，倍之，即城徑也。合問。}{Working: Set up the celestial element as half the diameter of the city. Double it and add it to B's southward walk, obtaining \(2x+135\) for the altitude rate. Subtract the celestial element from A's eastward walk, obtaining \(-x+320\) for the base rate. Now set out B's southward walk and multiply it by the base rate, obtaining \(-135x+43{,}200\). It should be divided by the altitude rate; without dividing, simply take this as the small base. This is just the top of the half trapezoid (carrying the altitude rate denominator within). Multiply it again by the base rate, obtaining \(135x^{2}-86{,}400x+13{,}824{,}000\) for the square of the radius (carrying the altitude rate denominator within). Set this aside on the left. Now multiply the square of the celestial element by the altitude rate, obtaining \(2x^{3}+135x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(2x^{3}+86{,}400x=13{,}824{,}000\). Extract the cube root, obtaining 120 bu. Double it: that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-017.14}{17.14}{或問：乙出南門東行七十二步，甲從西北隅取直行三百二十步，見乙。問答同前。}{Someone asks: B goes out the south gate and walks east for 72 bu. A takes a straight path from the northwest corner for 320 bu and sees B. The question and answer are the same as before.}
\Unit{ceyuan-017.15}{17.15}{法曰：二行相乘為實，以東行為從，一步常法，得半徑。}{Rule: Multiply the two walks together for the dividend. Use the eastward walk {\zhsmall [this edition: B's]} as the appended coefficient and 1 bu as the constant divisor. This gives the radius.}
\Unit{ceyuan-017.16}{17.16}{草曰：立天元一為半城徑，以減甲東行步，得\Tian{-1元;320}，為梯底；以乙東行七十二步為梯頭，以乘之，得\Tian{-72元;23040}，為半徑冪{\zhsmall 寄左}。然後以天元冪與左相消，得\Tian{1;72元;23040}，以平方開之，得一百二十步，倍之，即城徑也。合問。}{Working: Set up the celestial element as half the diameter of the city. Subtract it from A's eastward walk, obtaining \(-x+320\) for the trapezoid bottom. Take B's eastward walk of 72 bu as the trapezoid top and multiply by it, obtaining \(-72x+23{,}040\) for the square of the radius (set this aside on the left). Then take the square of the celestial element and cancel it against the left, obtaining \(x^{2}+72x=23{,}040\). Extract the square root, obtaining 120 bu. Double it: that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-017.17}{17.17}{或問：乙從西南隅直東行一百九十二步，甲從西北隅直東行三百二十步，望見乙。問答同前。}{Someone asks: B walks straight east for 192 bu from the southwest corner. A walks straight east for 320 bu from the northwest corner and sights B. The question and answer are the same as before.}
\Unit{ceyuan-017.18}{17.18}{法曰：二行步相乘為實，二行相併為法，得半徑。}{Rule: Multiply the two walks together for the dividend and add them together for the divisor. This gives the radius.}
\Unit{ceyuan-017.19}{17.19}{草曰：立天元一為半徑，副置之。上以減於乙東行，得\Tian{-1元;192}，為梯頭，於上；下位減於甲東行，得\Tian{-1元;320}，為梯底；以乘上位，得\Tian{1;-512元;61440}，為半徑冪{\zhsmall 寄左}。然後以天元冪與左相消，得\Tian{512元;61440}，上法下實，即半徑也。合問。}{Working: Set up the celestial element as the radius and set it out in duplicate. In the upper position subtract it from B's eastward walk, obtaining \(-x+192\) for the trapezoid top, placed above. Subtract the quantity in the lower position from A's eastward walk, obtaining \(-x+320\) for the trapezoid bottom. Multiply the quantity in the upper position by it, obtaining \(x^{2}-512x+61{,}440\) for the square of the radius (set this aside on the left). Then take the square of the celestial element and cancel it against the left, obtaining \(512x=61{,}440\). The upper is the divisor, the lower the dividend. That gives the radius. This agrees with the question.}
\Unit{ceyuan-017.20}{17.20}{或問：乙從坤隅直南行三百六十步而止，甲從乾隅直東行三百二十步，望見乙。問答同前。}{Someone asks: B walks straight south for 360 bu from the corner at point Kun and stops. A walks straight east for 320 bu from the corner at point Qian and sights B. The question and answer are the same as before.}
\Unit{ceyuan-017.21}{17.21}{法曰：二行步相乗，倍之，為實；二之甲東行，為從；一步常法；得城徑。}{Rule: Multiply the two walks together and double the result for the dividend. Use twice A's eastward walk {\zhsmall [this edition: the calculation gives twice B's southward walk, 720]} as the appended coefficient and 1 bu as the constant divisor. This gives the diameter of the city.}
\Unit{ceyuan-017.22}{17.22}{草曰：立天元一以為城徑，加一南行，得\Tian{1元;360}，為股；二行步相併，得六百八十步，為弦；甲東行為勾。勾股相乘，得\Tian{320元;115200}，又倍之，得\Tian{640元;230400}，為二直積{\zhsmall 寄左}。然後以勾股弦相併，得\Tian{1元;1360}，為三事和，以天元乘之，得\Tian{1;1360元}，為同數，與左相消，得\Tian{1;720;230400}，開平方，得二百四十步，即城徑也。合問。}{Working: Set up the celestial element as the diameter of the city. Add the southward walk once, obtaining \(x+360\) for the altitude. Add the two walks together, obtaining 680 bu for the hypotenuse. A's eastward walk is the base. Multiply the base and altitude together, obtaining \(320x+115{,}200\), and double it, obtaining \(640x+230{,}400\) for twice the rectangular product (set this aside on the left). Then add the base, altitude, and hypotenuse together, obtaining \(x+1{,}360\) for the perimeter. Multiply it by the celestial element, obtaining \(x^{2}+1{,}360x\) for the equal quantity. Cancel it against the left, obtaining \(x^{2}+720x=230{,}400\). Extract the square root, obtaining 240 bu. That is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-017.23}{17.23}{或問：東門南不知逺近有樹，甲從乾隅東行三百二十步，望樹與城叅相直，復就樹斜行一百七十步至樹。問答同前。}{Someone asks: South of the east gate there is a tree at an unknown distance. A walks east for 320 bu from the corner at point Qian and sees the tree in one line with the city, then heads for the tree on an oblique walk of 170 bu and reaches it. The question and answer are the same as before.}
\Unit{ceyuan-017.24}{17.24}{法曰：兩段東行步冪内減兩段東行斜行相乗數，為實{\zhsmall 按：或云倍東行步以二行差東之，亦同}；二之東行，為從；一益隅；得城徑。}{Rule: From twice the square of the eastward walk subtract twice the product of the eastward and oblique walks for the dividend [Siku editors: Some say to double the eastward walk and multiply it by the difference of the two walks; that too is the same.] Use twice the eastward walk as the appended coefficient and 1 as the augmenting corner coefficient. This gives the diameter of the city.}
\Unit{ceyuan-017.25}{17.25}{草曰：别得東行步即大勾，斜行步即小弦也。乃立天元一為城徑，減東行步，得\Tian{-1元;320}，為勾圓差也{\zhsmall 今為小勾}。置東行步，以斜步乘之，得\Tian{54400}，合以小勾除之，今不受除，便以此為大弦{\zhsmall 内帶小勾分母}。再置東行步，以小勾乘之，得\Tian{-320元;102400}，為大勾；以減大弦，得\Tian{320元;-48000}，為大差，合以小差乗之{\zhsmall 縁内帶小差分母}，更不湏乗，便以此為半段黄方冪{\zhsmall 更無分母}。又二之，得\Tian{640元;-96000}，為一段黄方冪{\zhsmall 寄左}。然後以天元冪與左相消，得\Tian{-1;640元;96000}，開平方，得二百四十步，即城徑也。合問。}{Working: Separately one obtains that the eastward walk is just the great base and the oblique walk just the small hypotenuse. Now set up the celestial element as the diameter of the city and subtract it from the eastward walk, obtaining \(-x+320\) for the base--circle difference (now taken as the small base). Set out the eastward walk and multiply it by the oblique walk, obtaining \(54{,}400\). It should be divided by the small base; it does not divide out, so simply take this as the great hypotenuse (carrying the small base denominator within). Again set out the eastward walk and multiply it by the small base, obtaining \(-320x+102{,}400\) for the great base. Subtract it from the great hypotenuse, obtaining \(320x-48{,}000\) for the great difference. It should be multiplied by the small difference; (since it carries the small difference denominator within) there is no need to multiply again. Simply take this as half the square of the yellow square (there is no longer a denominator). Double it, obtaining \(640x-96{,}000\) for the full square of the yellow square (set this aside on the left). Then take the square of the celestial element and cancel it against the left, obtaining \(-x^{2}+640x=96{,}000\). Extract the square root, obtaining 240 bu. That is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-017.26}{17.26}{依前問，假令乙出東門南行，不知步數而止，甲從乾東行三百二十步，望乙與城相直，復就乙斜行一百七十步。}{As in the preceding question, suppose B goes out the east gate, walks south for an unknown number of bu, and stops. A walks east for 320 bu from point Qian and sees B in one line with the city, then takes an oblique walk of 170 bu toward B.}
\Unit{ceyuan-017.27}{17.27}{法曰：以甲東行乘二行差冪，為實；以甲東行乘二之二行差，為從方；二之二行差，為隅法；得半徑。}{Rule: Multiply the square of the difference of the two walks by A's eastward walk for the dividend. Multiply twice the difference of the two walks by A's eastward walk for the appended coefficient. Take twice the difference of the two walks as the corner coefficient. This gives the radius.}
\Unit{ceyuan-017.28}{17.28}{草曰：識别得二行相減餘一百五十，即半城徑與乙南行共數也。得此數，更不湏用斜。立天元一為半徑，減於二行差，得\Tian{-1元;150}，即半梯頭也。又以二天元減甲東行步，得\Tian{-2元;320}，為勾率；又以一百五十為股率。乃置甲東行，以股率乘之，得\Tian{48000}，合勾率除，不除，便以此為大股{\zhsmall 内寄勾率分母}。再置天元，以勾率乘之，得\Tian{-2;320元}，以減於大股，得\Tian{2;-320元;48000}，為半梯底也。頭底相乘，得下\Tian{-2;620;-96000;7200000}，為半徑冪也{\zhsmall 内帶勾率分母}，寄左。然後以勾率乘天元冪，得\Tian{-2;320;0元}，為同數，與左相消，得\Tian{-300;96000;7200000}，開平方，得一百二十步，倍之，即城徑也。合問。}{Working: By identification one obtains 150 as the remainder when one walk is subtracted from the other. This is just half the diameter of the city and B's southward walk together. Once you have this number, there is no more need for the oblique walk. Set up the celestial element as the radius and subtract it from the difference of the two walks, obtaining \(-x+150\), which is just the half-trapezoid top. Also subtract twice the celestial element from A's eastward walk, obtaining \(-2x+320\) for the base rate, and take 150 as the altitude rate. Now set out A's eastward walk and multiply it by the altitude rate, obtaining \(48{,}000\). It should be divided by the base rate; without dividing, simply take this as the great altitude (with the base rate denominator retained within). Again set out the celestial element and multiply it by the base rate, obtaining \(-2x^{2}+320x\). Subtract it from the great altitude, obtaining \(2x^{2}-320x+48{,}000\) for the half-trapezoid bottom. Multiply the top and bottom together, obtaining the following expression, \(-2x^{3}+620x^{2}-96{,}000x+7{,}200{,}000\), for the square of the radius (carrying the base rate denominator within). Set this aside on the left. Then multiply the square of the celestial element by the base rate, obtaining \(-2x^{3}+320x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(-300x^{2}+96{,}000x=7{,}200{,}000\). Extract the square root, obtaining 120 bu. Double it: that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-017.29}{17.29}{或問：南門東不知逺近有樹，甲從乾隅東行三百二十步見樹，復向樹斜行二百七十二步至樹。問答同前。}{Someone asks: East of the south gate there is a tree at an unknown distance. A walks east for 320 bu from the corner at point Qian and sees the tree, then heads toward it on an oblique walk of 272 bu and reaches it. The question and answer are the same as before.}
\Unit{ceyuan-017.30}{17.30}{法曰：二之二行差乘二之甲東行，為實；併二之二行差及二之甲東行，為從；二步益隅；得城徑。}{Rule: Multiply twice the difference of the two walks by twice A's eastward walk for the dividend. Add twice the difference of the two walks and twice A's eastward walk together for the appended coefficient. Take 2 bu as the augmenting corner coefficient. This gives the diameter of the city.}
\Unit{ceyuan-017.31}{17.31}{草曰：别得二行相減餘四十八步，即虚積之勾也。立天元一為城徑，内減二之二行差，得\Tian{1元;-96}，為梯頭，於上。置甲東行步，以二之，内減天元，得\Tian{-1元;640}，為梯底，以乘上位，得\Tian{-1;736元;-61440}，為城徑冪{\zhsmall 寄左}。然後以天元冪與左相消，得\Tian{-2;736元;61440}，開平方，得二百四十步，即城徑也。合問。}{Working: Separately one obtains 48 bu as the remainder when one walk is subtracted from the other. This is just the base of the void area. Set up the celestial element as the diameter of the city. Subtract twice the difference of the two walks from it, obtaining \(x-96\) for the trapezoid top, placed above. Set out A's eastward walk, double it, and subtract the celestial element from it, obtaining \(-x+640\) for the trapezoid bottom. Multiply the quantity in the upper position by it, obtaining \(-x^{2}+736x-61{,}440\) for the square of the diameter of the city (set this aside on the left). Then take the square of the celestial element and cancel it against the left, obtaining \(-2x^{2}+736x=61{,}440\). Extract the square root, obtaining 240 bu. That is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-017.32}{17.32}{或問：甲從乾隅東行三百二十步而止，乙出南門直行，不知步數，望見甲，復就甲斜行四百二十五步，與甲相㑹。問答同前。}{Someone asks: A walks east for 320 bu from the corner at point Qian and stops. B goes out the south gate, walks straight for an unknown number of bu and sights A, then heads for A on an oblique walk of 425 bu and meets A. The question and answer are the same as before.}
\Unit{ceyuan-017.33}{17.33}{法曰：二行步相減，以乘東行冪，得數半之，為實；以半之東行步乗東行步，於上；二行步相減餘乗東行步，減上位，為從；二之東行步，為益亷；一步常法；得半徑。}{Rule: Subtract one walk from the other, multiply the square of the eastward walk by the remainder, and halve the result for the dividend. Multiply the eastward walk by half the eastward walk and place the result above. Multiply the eastward walk by the remainder from subtracting one walk from the other, then subtract the result from the quantity in the upper position for the appended coefficient. Take twice the eastward walk as the augmenting edge coefficient and 1 bu as the constant divisor. This gives the radius.}
\Unit{ceyuan-017.34}{17.34}{草曰：識别得二行相減，是髙積上勾股較{\zhsmall 此勾即半徑也}；又别得是髙弦不及股圓差數。乃立天元為半城徑，以減東行步，得\Tian{-1元;320}，為中勾；其斜行步即中弦也。又置半城徑，以斜步乗之，得\Tian{425元}，合以中勾除之，不受除，便以此為髙弦{\zhsmall 内寄中勾為母}。又以二行步相減餘一百五步，為髙弦不及股圓差數，置此數，以中勾乘之，得\Tian{-105元;33600}，加入髙弦，得\Tian{320元;33600}，為大差，於上{\zhsmall 内帶中勾分母}。又倍天元減東行步，得\Tian{-2元;320}，為小差，又半之，得\Tian{-1元;160}，以乘上位，得\Tian{-320;17600元;5376000}，為半徑冪{\zhsmall 内有中勾分母}，寄左。乃以天元自乗，又以中勾乘之，得\Tian{-1;320;0元}，為同數，與左相消，得\Tian{-1;640;-17600;5376000}，以立方開，得一百二十步，倍之，即城徑也。合問。}{Working: By identification one obtains that the difference of the two walks is the difference of base and altitude in the high area (this base is just the radius). Separately one also obtains that it is the amount by which the high hypotenuse falls short of the altitude--circle difference. Now set up the celestial element as half the diameter of the city and subtract it from the eastward walk, obtaining \(-x+320\) for the middle base. The oblique walk is just the middle hypotenuse. Also set out half the diameter of the city and multiply it by the oblique walk, obtaining \(425x\). It should be divided by the middle base; it does not divide out, so simply take this as the high hypotenuse (with the middle base retained within as denominator). Again take the remainder of 105 bu from subtracting one walk from the other as the amount by which the high hypotenuse falls short of the altitude--circle difference. Set out this amount and multiply it by the middle base, obtaining \(-105x+33{,}600\). Add it to the high hypotenuse, obtaining \(320x+33{,}600\) for the great difference, placed above (carrying the middle base denominator within). Then double the celestial element and subtract it from the eastward walk, obtaining \(-2x+320\) for the small difference, and halve it, obtaining \(-x+160\). Multiply the quantity in the upper position by it, obtaining \(-320x^{2}+17{,}600x+5{,}376{,}000\) for the square of the radius (with the middle base denominator within). Set this aside on the left. Now multiply the celestial element by itself and then by the middle base, obtaining \(-x^{3}+320x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(-x^{3}+640x^{2}-17{,}600x=5{,}376{,}000\). Extract the cube root, obtaining 120 bu. Double it: that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-017.35}{17.35}{或問：甲乙二人俱在乾隅，乙直南行，不知步數而立；甲直東行三百二十步，望見乙，復就乙斜行六百八十步，與乙相㑹。問答同前。}{Someone asks: A and B are both at the corner at point Qian. B walks straight south for an unknown number of bu and stops. A walks straight east for 320 bu, sights B, then heads for B on an oblique walk of 680 bu and meets B. The question and answer are the same as before.}
\Unit{ceyuan-017.36}{17.36}{法曰：以二行差乘甲東行步，又二之，為實；以二之二行差，為從；一步常法；得城徑。}{Rule: Multiply A's eastward walk by the difference of the two walks and double the result for the dividend. Use twice the difference of the two walks as the appended coefficient and 1 bu as the constant divisor. This gives the diameter of the city.}
\Unit{ceyuan-017.37}{17.37}{草曰：别得二行步相減餘三百六十步，即股圓差也。乃立天元一為圓徑，以減於甲東行步，得\Tian{-1元;320}，為小差；以東行斜行差三百六十步乘之，得\Tian{-360元;115200}；倍之，得\Tian{-720元;230400}，為一段城徑冪{\zhsmall 寄左}。乃以天元冪與左相消，得\Tian{1;720元;230400}，開平方，得二百四十步，即城徑也。合問。}{Working: Separately one obtains 360 bu as the remainder when one walk is subtracted from the other. This is just the altitude--circle difference. Now set up the celestial element as the diameter of the circle and subtract it from A's eastward walk, obtaining \(-x+320\) for the small difference. Multiply it by 360 bu, the difference of the eastward and oblique walks, obtaining \(-360x+115{,}200\). Double it, obtaining \(-720x+230{,}400\) for the full square of the diameter of the city (set this aside on the left). Now take the square of the celestial element and cancel it against the left, obtaining \(x^{2}+720x=230{,}400\). Extract the square root, obtaining 240 bu. That is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-017.38}{17.38}{或問：東門外不知逺近有樹，甲從乾隅東行三百二十步，望樹與城叅相直，復就樹斜行一百三十六步至樹。問答同前。}{Someone asks: Outside the east gate there is a tree at an unknown distance. A walks east for 320 bu from the corner at point Qian and sees the tree in one line with the city, then heads for the tree on an oblique walk of 136 bu and reaches it. The question and answer are the same as before.}
\Unit{ceyuan-017.39}{17.39}{法曰：倍二行相減數，内減甲東行，得數復以乘甲東行，為實{\zhsmall 按：或云倍斜步以減甲東行，餘以甲東行乗之，亦同}；倍二行差，為從；二步虚常法；得半徑。}{Rule: Double the difference of the two walks and subtract A's eastward walk from it. Then multiply A's eastward walk by the remainder for the dividend [Siku editors: Some say to double the oblique walk, subtract it from A's eastward walk, and multiply the remainder by A's eastward walk; that too is the same.] Use twice the difference of the two walks as the appended coefficient and 2 bu as the empty constant divisor. This gives the radius.}
\Unit{ceyuan-018.1}{18.1}{草曰：識别得斜行步乃樹至城心步也。立天元一為半徑，加斜行步，得\Tian{1元;136}，即樹至城西門之步也。乃以減於甲東行，得下\Tian{-1元;184}，為小勾率；其天元半徑即小股率；其斜步即小弦數也。再置甲東行步，内減天元，得\Tian{-1元;320}，為梯底，於上。又置梯底，内減二之小勾率，得\Tian{1元;-48}{\zhsmall 按：倍小勾得三百六十八步少二元，以少二元減梯底之少一元，反為多一元；以三百六十八步減梯底之三百二十步，反為少四十八步也。}，以乘上位，得\Tian{-1;368元;-15360}，為半徑冪。乃以天元冪與左相消，得下式\Tian{-2;368元;15360}，以平方開之，得一百二十步，倍之即城徑也。合問。}{Working: By identification one obtains that the oblique walk is the distance in bu from the tree to the city center. Set up the celestial element as the radius and add the oblique walk, obtaining \(x+136\), which is just the distance in bu from the tree to the west gate of the city. Now subtract it from A's eastward walk, obtaining the following expression, \(-x+184\), for the small base rate. The celestial element, the radius, is just the small altitude rate, and the oblique walk is just the measure of the small hypotenuse. Again set out A's eastward walk and subtract the celestial element from it, obtaining \(-x+320\) for the trapezoid bottom, placed above. Again set out the trapezoid bottom and subtract twice the small base rate from it, obtaining \(x-48\) [Siku editors: Doubling the small base gives 368 bu less 2 yuan. Subtracting its shortfall of 2 yuan from the trapezoid bottom's shortfall of 1 yuan gives an excess of 1 yuan instead; subtracting 368 bu from the trapezoid bottom's 320 bu gives a shortfall of 48 bu instead], and multiply the quantity in the upper position by it, obtaining \(-x^{2}+368x-15{,}360\) for the square of the radius. Now take the square of the celestial element and cancel it against the left, obtaining the following expression, \(-2x^{2}+368x=15{,}360\). Extract the square root, obtaining 120 bu. Double it: that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-018.2}{18.2}{或問：南門外不知步數有槐一株。甲從乾隅直東行至柳樹下，望見槐樹，復斜行至槐樹下。甲自云：「我共行了七百四十五步。」乙從坤隅南行，望見槐柳與城叅相直，復斜行至槐樹下。乙自云：「我南行步多於斜行步一百五步。」}{Someone asks: Outside the south gate there is a pagoda tree an unknown number of bu away. A walks straight east from the corner at point Qian to the foot of a willow, sights the pagoda tree, then walks obliquely to its foot. A says, ``I walked 745 bu in all.'' B walks south from the corner at point Kun and sees the pagoda tree and the willow in one line with the city, then walks obliquely to the foot of the pagoda tree. B says, ``My southward walk was 105 bu longer than my oblique walk.''}
\Unit{ceyuan-018.3}{18.3}{按：此問下有草無法，今依細草補之。}{[Siku editors: Under this problem there was a working but no rule. We have now supplied it from the detailed working.]}
\Unit{ceyuan-018.4}{18.4}{法曰：置甲共步，内減乙較步，餘數折半，自之，再倍乙較步乗之，為立方實。置上減餘折半數，又減二之乙較步，復以減餘折半數乗之，為從。甲共步内減乙較步，為亷。五分為負隅。開立方，得城徑。}{[Siku editors: Rule: Set out A's total walk, subtract B's excess in bu from it, halve the remainder, and multiply it by itself. Then double B's excess in bu and multiply by it for the dividend for cube-root extraction. Set out half the remainder from the subtraction above, subtract twice B's excess in bu, and then multiply by half the remainder from the subtraction for the appended coefficient. Subtract B's excess in bu from A's total walk for the edge coefficient. Take 0.5 as the negative corner coefficient. Extract the cube root to obtain the diameter of the city.]}
\Unit{ceyuan-018.5}{18.5}{草曰：識别得一百五步是大差多於髙弦數，又為髙弦上勾股差數。又别得是甲斜行多於東行數也。乃副置甲共行七百四十五步在地：其上位加一百五步而半之，得四百二十五步，即甲斜行也；其下位減一百五步而半之，得三百二十步，即甲東行也。乃立天元一為圓徑，以半之，減於甲東行步，得\Tian{-0.5元;320}，為中勾；其甲斜行四百二十五步即中弦也。再置天元，以半之，為小勾，以中弦乘之，得\Tian{212.5元}，合以中勾除，不除，便以為髙弦，於上{\zhsmall 内𢃄中勾分母}。别置乙多步一百五步，以中勾乘之，得\Tian{-52.5元;33600}，為大差多於髙弦數也；以加入上位，得下式\Tian{160元;33600}，為一个大差也。置甲東行，以天元減之，又倍之，得\Tian{-2元;640}，為二个小差；以乗大差，得下\Tian{-320;35200;21504000}，為一段黄方冪{\zhsmall 内帶中股分母}，寄左。然後置天元冪\Tian{1;0元}，以中勾通之，得\Tian{-0.5;320;0元}，與左相消，得\Tian{-0.5;640;-35200元;21504000}，開立方，得二百四十步，即城徑也。合問。}{Working: By identification one obtains that 105 bu is the amount by which the great difference exceeds the high hypotenuse, and is also the difference of base and altitude for the high hypotenuse. Separately one also obtains that this is the amount by which A's oblique walk exceeds A's eastward walk. Now set out A's total walk of 745 bu in duplicate on the counting surface. In the upper position add 105 bu and halve the sum, obtaining 425 bu, just A's oblique walk. In the lower position subtract 105 bu and halve the remainder, obtaining 320 bu, just A's eastward walk. Now set up the celestial element as the diameter of the circle. Halve it and subtract it from A's eastward walk, obtaining \(-0.5x+320\) for the middle base. A's oblique walk of 425 bu is just the middle hypotenuse. Again set out the celestial element, halve it for the small base, and multiply it by the middle hypotenuse, obtaining \(212.5x\). It should be divided by the middle base; without dividing, simply take this as the high hypotenuse, placed above (carrying the middle base denominator within). Set out B's excess of 105 bu separately and multiply it by the middle base, obtaining \(-52.5x+33{,}600\) for the amount by which the great difference exceeds the high hypotenuse. Add it to the quantity in the upper position, obtaining the following expression, \(160x+33{,}600\), for 1 great difference. Set out A's eastward walk, subtract the celestial element from it, and double the result, obtaining \(-2x+640\) for 2 small differences. Multiply the great difference by it, obtaining the following expression, \(-320x^{2}+35{,}200x+21{,}504{,}000\), for the full square of the yellow square (carrying the middle altitude {\zhsmall [this edition: the denominator is the middle base]} denominator within). Set this aside on the left. Then set out the square of the celestial element \(x^{2}\) and multiply through by the middle base, obtaining \(-0.5x^{3}+320x^{2}\). Cancel it against the left, obtaining \(-0.5x^{3}+640x^{2}-35{,}200x=21{,}504{,}000\). Extract the cube root, obtaining 240 bu. That is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-018.6}{18.6}{或問：出東門直行，不知步數，有槐樹一株；出南門東行，不知步數，有柳樹一株。槐栁斜相距一百五十三步。甲從乾東行三百二十步，望槐柳與城㕘相直。問答同前。}{Someone asks: Go straight out the east gate {\zhsmall [this edition: with 153 bu between the trees it is the south gate, and so the working has it]} an unknown number of bu and there is a pagoda tree; go out the south gate and east an unknown number of bu and there is a willow. The pagoda tree and the willow are 153 bu apart on the oblique. A walks east for 320 bu from point Qian and sees the pagoda tree and the willow in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-018.7}{18.7}{法曰：二行相乘訖，又以乗甲東行冪，為實。斜行乗甲東行冪，又三之，為從方。甲東行冪内減兩段二行相乘數，為第一亷。二之甲東行，為益二亷。二步常法。開三乗方，得半徑。}{Rule: Multiply the two walks together, then multiply the square of A's eastward walk by the result for the dividend. Multiply the square of A's eastward walk by the oblique walk and then triple it for the appended coefficient. From the square of A's eastward walk subtract twice the product of the two walks for the first edge coefficient. Take twice A's eastward walk as the augmenting second edge coefficient and 2 bu as the constant divisor. Extract the root of the third-multiplication power to obtain the radius.}
\Unit{ceyuan-018.8}{18.8}{草曰：立天元一為半徑，以二之，減於甲東行，得\Tian{-2元;320}，為小差。以自之，得\Tian{4;-1280元;102400}，加於甲東行冪，復半之，得\Tian{2;-640元;102400}，為大弦{\zhsmall 内寄小差分母}。又置斜相距步，以大勾乘之，得\Tian{48960}，合大弦除，不除，便以此為小勾{\zhsmall 内𢃄大弦分母}。乃以天元減甲東行數，得\Tian{-1元;320}，為半梯底；以乘小勾半梯頭，得\Tian{-48960元;15667200}，為半徑冪，於上。此半徑冪内有大弦分母，此大弦分母元𢃄小差分母，故先用小差分母以乗上半徑冪，得\Tian{97920;-47001600元;5013504000}，為半徑冪也，内𢃄本大弦分母{\zhsmall 寄左}。然後以大弦乘天元冪，得\Tian{2;-640;102400;0元}，為同數，與左相消，得\Tian{2;-640;4480;47001600元;5013504000}，開三乗方，得一百二十步，即半城徑也。合問。}{Working: Set up the celestial element as the radius. Double it and subtract it from A's eastward walk, obtaining \(-2x+320\) for the small difference. Multiply it by itself, obtaining \(4x^{2}-1{,}280x+102{,}400\). Add it to the square of A's eastward walk and then halve the sum, obtaining \(2x^{2}-640x+102{,}400\) for the great hypotenuse (with the small difference denominator retained within). Also set out the oblique distance in bu and multiply it by the great base, obtaining \(48{,}960\). It should be divided by the great hypotenuse; without dividing, simply take this as the small base (carrying the great hypotenuse denominator within). Now subtract the celestial element from A's eastward walk, obtaining \(-x+320\) for the half-trapezoid bottom. Multiply the small base, the half-trapezoid top, by it, obtaining \(-48{,}960x+15{,}667{,}200\) for the square of the radius, placed above. This square of the radius has the great hypotenuse denominator within it, and that great hypotenuse denominator already carries the small difference denominator within. So first multiply the square of the radius above by the small difference denominator, obtaining \(97{,}920x^{2}-47{,}001{,}600x+5{,}013{,}504{,}000\) for the square of the radius, carrying the original great hypotenuse denominator within (set this aside on the left). Then multiply the square of the celestial element by the great hypotenuse, obtaining \(2x^{4}-640x^{3}+102{,}400x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(2x^{4}-640x^{3}+4{,}480x^{2}+47{,}001{,}600x=5{,}013{,}504{,}000\). Extract the root of the third-multiplication power, obtaining 120 bu. That is just half the diameter of the city. This agrees with the question.}
\Unit{ceyuan-018.9}{18.9}{或問：甲從乾隅東行三百二十步而止；丙出東門南行，乙出東門直行，各不知步數而立。甲廻望乙丙，悉與城叅相直。既而乙就丙斜行三十四步相㑹。問答同前。}{Someone asks: A walks east for 320 bu from the corner at point Qian and stops. C goes out the east gate and walks south; B goes straight out the east gate. Each walks an unknown number of bu and stops. A looks back at B and C and sees them both in one line with the city. Then B takes an oblique walk of 34 bu toward C, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-018.10}{18.10}{法曰：甲東行再自之，於上；以二之斜行步乘甲東行冪，減上位，為立方實。兩段南行冪内減東行斜行相乘數，為益從。以甲東行加五{\zhsmall 按：加五即加半}，為從亷。五分虚隅。得全徑。}{Rule: Multiply A's eastward walk by itself twice and place the result above. Multiply the square of A's eastward walk by twice the oblique walk and subtract it from the quantity in the upper position for the dividend for cube-root extraction. From twice the square of the southward walk {\zhsmall [this edition: the calculation gives the square of the eastward walk, \(2\times 102{,}400\)]} subtract the product of the eastward and oblique walks for the augmenting appended coefficient. Add 5 to A's eastward walk [Siku editors: Adding 5 means adding half.] for the appended edge coefficient. Take 0.5 as the empty corner coefficient. This gives the full diameter.}
\Unit{ceyuan-018.11}{18.11}{草曰：立天元一為城徑，以減於甲東行步，得\Tian{-1元;320}，為小差。以自之，得\Tian{1;-640元;102400}，為小差冪也。乃置甲東行冪，内加小差冪而半之，得\Tian{0.5;-320元;102400}，為大弦也{\zhsmall 内帶小差分母}。又置甲東行冪，乃減小差冪而半之，得\Tian{-0.5;320元;0}，為大股也{\zhsmall 内帶小差分母}。乃置斜行步在地，以大股乘之，得\Tian{-17;10880元}，合以大弦除之，不除，而又倍之，得\Tian{-34;21760元}，為梯頭也{\zhsmall 即兩个小股，内寄大弦為母，權寄}。乃置天元圓徑，以半之，以小差分母通之，得\Tian{-0.5;160元}，以減於大股，餘得\Tian{160元}，又倍之，得\Tian{320元}，為梯底也{\zhsmall 即兩个邊股，内亦有小差分母}。以乘權寄，得\Tian{-10880;6963200;0元}，為城徑冪也{\zhsmall 内寄大弦及小差分母}，寄左。然後以天元自之為冪，以大弦通之，又以小差通之，得\Tian{-0.5;480;-204800;32768000;0元}，為同數，與左相消，得\Tian{0.5;-480;193920;25804800}，開立方，得二百四十步，即城徑也。合問。}{Working: Set up the celestial element as the diameter of the city and subtract it from A's eastward walk, obtaining \(-x+320\) for the small difference. Multiply it by itself, obtaining \(x^{2}-640x+102{,}400\) for the square of the small difference. Now set out the square of A's eastward walk, add the square of the small difference to it, and halve the sum, obtaining \(0.5x^{2}-320x+102{,}400\) for the great hypotenuse (carrying the small difference denominator within). Also set out the square of A's eastward walk, subtract the square of the small difference from it, and halve the remainder, obtaining \(-0.5x^{2}+320x\) for the great altitude (carrying the small difference denominator within). Now set out the oblique walk on the counting surface and multiply it by the great altitude, obtaining \(-17x^{2}+10{,}880x\). It should be divided by the great hypotenuse; without dividing, double it as well, obtaining \(-34x^{2}+21{,}760x\) for the trapezoid top [Note: that is, 2 small altitudes, with the great hypotenuse retained within as denominator; set this aside for now]. Now set out the celestial element, the diameter of the circle, halve it, and multiply through by the small difference denominator, obtaining \(-0.5x^{2}+160x\). Subtract it from the great altitude, leaving \(160x\), and double it, obtaining \(320x\) for the trapezoid bottom (that is, 2 side altitudes, also with the small difference denominator within). Multiply the quantity set aside for now by it, obtaining \(-10{,}880x^{3}+6{,}963{,}200x^{2}\) for the square of the diameter of the city (with the great hypotenuse and small difference denominators retained within). Set this aside on the left. Then multiply the celestial element by itself to make its square, multiply through by the great hypotenuse, and then multiply through by the small difference, obtaining \(-0.5x^{5}+480x^{4}-204{,}800x^{3}+32{,}768{,}000x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(0.5x^{3}-480x^{2}+193{,}920x=25{,}804{,}800\). Extract the cube root, obtaining 240 bu. That is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-018.12}{18.12}{依前問，假令東門外有樹，乙出東門南行，不知步數而立{\zhsmall 只云樹去城步少於乙南行步}。甲從乾隅向東行三百二十步，望乙與樹，悉與城叅相直。乙復就樹斜行三十四步到樹。問答同前。}{As in the preceding question, suppose there is a tree outside the east gate. B goes out the east gate, walks south for an unknown number of bu, and stops (we are told only that the distance in bu from the tree to the city is less than B's southward walk). A walks east for 320 bu from the corner at point Qian and sees B and the tree both in one line with the city. B then takes an oblique walk of 34 bu toward the tree and reaches it. The question and answer are the same as before.}
\Unit{ceyuan-018.13}{18.13}{法曰：甲東行自之，又以斜步乘之，為立方實。置半段甲東行冪於上，以斜步乗甲東行，減上位，為從。亷空。半步常法。得勾圓差。}{Rule: Multiply A's eastward walk by itself, then multiply by the oblique walk for the dividend for cube-root extraction. Set out half the square of A's eastward walk above. Multiply A's eastward walk by the oblique walk and subtract the result from the quantity in the upper position for the appended coefficient. The edge coefficient is empty. Take \(\tfrac{1}{2}\) bu as the constant divisor. This gives the base--circle difference.}
\Unit{ceyuan-018.14}{18.14}{草曰：别得乙斜行即叀弦也，叀弦得小勾股即大股弦較也。乃立天元一為勾圓差，以自之為冪，副之：上以加於甲東行冪而半之，得\Tian{0.5;0元;51200}，為大弦也{\zhsmall 寄小差分母}；下以減於甲東行冪而半之，得\Tian{-0.5;0元;51200}，為大股也{\zhsmall 寄小差分母}。乃置斜步，以大股乘之，得\Tian{-17;0元;1740800}，合大弦除，不除，便以此為小股{\zhsmall 寄大弦分母}。又置斜步，以甲東行乗之，得\Tian{10880}，合大弦除，不除，便以此為小勾，而又以通母分通之，得\Tian{10880元}，為同分小勾也{\zhsmall 寄大弦分母}。注：{\zhsmall 大股乘時有小差分母，今大勾無母，故又以齊同之。}又置斜步，以大弦通之，得\Tian{17;0元;1740800}，為同分小弦也。三位相併，得\Tian{10880元;3481600}，為勾圓差也{\zhsmall 寄左}。然後置天元，以大弦通之，得\Tian{0.5;0;51200元}，為同數，與左相消，得\Tian{0.5;0;40320元;3481600}，開立方，得八十步，即勾圓差也。以勾圓差減於甲東行步，餘二百四十步，即城徑也。合問。}{Working: Separately one obtains that B's oblique walk is just the zhuan hypotenuse, and that the zhuan hypotenuse together with the small base and small altitude is just the difference of the great altitude and hypotenuse. Now set up the celestial element as the base--circle difference. Multiply it by itself to make its square and set it out in duplicate. In the upper position add it to the square of A's eastward walk and halve the sum, obtaining \(0.5x^{2}+51{,}200\) for the great hypotenuse (with the small difference denominator retained). In the lower position subtract it from the square of A's eastward walk and halve the remainder, obtaining \(-0.5x^{2}+51{,}200\) for the great altitude (with the small difference denominator retained). Now set out the oblique walk and multiply it by the great altitude, obtaining \(-17x^{2}+1{,}740{,}800\). It should be divided by the great hypotenuse; without dividing, simply take this as the small altitude (with the great hypotenuse denominator retained). Also set out the oblique walk and multiply it by A's eastward walk, obtaining \(10{,}880\). It should be divided by the great hypotenuse; without dividing, simply take this as the small base. Then multiply it through by the factor for the common denominator, obtaining \(10{,}880x\) for the small base with the common denominator (with the great hypotenuse denominator retained). Comment: [Note: The great altitude, when used to multiply, had the small difference denominator, but now the great base has no denominator. So multiply through again to bring them to the common denominator.] Also set out the oblique walk and multiply through by the great hypotenuse, obtaining \(17x^{2}+1{,}740{,}800\) for the small hypotenuse with the common denominator. Add the quantities in the three positions together, obtaining \(10{,}880x+3{,}481{,}600\) for the base--circle difference (set this aside on the left). Then set out the celestial element and multiply through by the great hypotenuse, obtaining \(0.5x^{3}+51{,}200x\) for the equal quantity. Cancel it against the left, obtaining \(0.5x^{3}+40{,}320x=3{,}481{,}600\). Extract the cube root, obtaining 80 bu. That is the base--circle difference. Subtract the base--circle difference from A's eastward walk, leaving 240 bu. That is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-018.15}{18.15}{或問：南門外不知步數有樹。甲從乾東行三百二十步而立。乙出西門，便南行，望樹及甲與城叅相直，却就樹斜行二百五十五步至樹。問答同前。}{Someone asks: There is a tree outside the south gate, an unknown number of bu away. A walks east for 320 bu from point Qian and stops. B goes out the west gate and at once walks south, sees the tree and A in one line with the city, then heads for the tree on an oblique walk of 255 bu and reaches it. The question and answer are the same as before.}
\Unit{ceyuan-018.16}{18.16}{法曰：二行相乘於上，以半之甲東行乗之，為實。二行相乘於上，又半之甲東行，以乘甲東行，加上位，為益從。甲東行為從亷。一步虚法。開立方，得半徑。}{Rule: Multiply the two walks together and place the result above. Multiply it by half A's eastward walk for the dividend. Multiply the two walks together and place the result above. Then halve A's eastward walk and multiply A's eastward walk by it. Add the result to the quantity in the upper position for the augmenting appended coefficient. Use A's eastward walk as the appended edge coefficient and 1 bu as the empty divisor. Extract the cube root to obtain the radius.}
\Unit{ceyuan-018.17}{18.17}{草曰：立天元一為半徑，便以為小勾；其斜行即小弦也。乃以甲東行為大勾，以小弦乘之，復以天元除之，得\Tian{0太;81600}，即大弦也。又倍天元，減東行，餘\Tian{-2元;320}，為小差；以減大弦，餘\Tian{2元;-320;81600}，為大股也。又倍天元，以減股，餘\Tian{-320太;81600}，為大差也。却以半小差\Tian{-1元;160}乗之，得下式\Tian{320元;-132800;13056000}，為半徑冪{\zhsmall 寄左}。乃以天元冪與左相消，得\Tian{1;-320;132800;13056000}，開立方，得一百二十步，倍之即城徑也。合問。}{Working: Set up the celestial element as the radius and simply take it as the small base. The oblique walk is just the small hypotenuse. Now take A's eastward walk as the great base, multiply it by the small hypotenuse, and then divide by the celestial element, obtaining \(81{,}600x^{-1}\), which is just the great hypotenuse. Then double the celestial element and subtract it from the eastward walk, leaving \(-2x+320\) for the small difference. Subtract it from the great hypotenuse, leaving \(2x-320+81{,}600x^{-1}\) for the great altitude. Double the celestial element again and subtract it from the altitude, leaving \(-320+81{,}600x^{-1}\) for the great difference. Now multiply it by half the small difference \(-x+160\), obtaining the following expression, \(320x-132{,}800+13{,}056{,}000x^{-1}\), for the square of the radius (set this aside on the left). Now take the square of the celestial element and cancel it against the left, obtaining \(x^{2}-320x+132{,}800=13{,}056{,}000x^{-1}\). Extract the cube root, obtaining 120 bu. Double it: that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-018.18}{18.18}{或問：南門外不知步數有槐樹一株，東門外不知步數有柳樹一株，槐柳相距二百八十九步。甲從乾東行三百二十步，斜望槐柳與城叅相直。問答同前。}{Someone asks: Outside the south gate there is a pagoda tree an unknown number of bu away, and outside the east gate there is a willow an unknown number of bu away. The pagoda tree and willow are 289 bu apart. A walks east for 320 bu from point Qian and looks obliquely toward the pagoda tree and the willow, seeing them in one line with the city. The question and answer are the same as before.}
\Unit{ceyuan-018.19}{18.19}{法曰：二行相乗得數，又自增乘，為實。斜行冪乘甲東行，又倍之，為益從。兩行相乘，又倍之，為益亷。二之斜步，為第二亷。二步常法。開三乘方，得栁至城心步。}{Rule: Multiply the two walks together and then multiply the result by itself for the dividend. Multiply A's eastward walk by the square of the oblique walk, then double it for the augmenting appended coefficient. Multiply the two walks together, then double the result for the augmenting edge coefficient. Use twice the oblique walk as the second edge coefficient and 2 bu as the constant divisor. Extract the root of the third-multiplication power to obtain the distance in bu from the willow to the city center.}
\Unit{ceyuan-018.20}{18.20}{草曰：别得柳至城心步即甲立處柳樹步也。立天元一為柳至城心步，加斜步，得\Tian{1元;289}，為底弦；以天元乘之，得\Tian{1;289元;0}，合斜步除，不除，便以此為底勾{\zhsmall 寄斜步分母}。乃再置通勾，以斜步乘之，得\Tian{92480}，為帶母通勾；内減底勾，餘\Tian{-1;-289元;92480}，為半徑；以自之，得\Tian{1;578;-101439;-53453440;8552550400}，為半徑冪，内帶斜步冪分母{\zhsmall 寄左}。乃以天元減斜步，得\Tian{-1元;289}，為明弦；以天元乘之，得\Tian{-1;289元}，合斜步除，不除，便以此為半梯頭{\zhsmall 寄斜步為母}。復以底勾半梯底乘之，得\Tian{-1;0;83521;0元}，為同數，與左相消，得\Tian{-2;-578;184960;53453440;8552550400}，開三乘方，得一百三十六步，即柳至城心步也。合問。}{Working: Separately one obtains that the distance in bu from the willow to the city center is just the distance in bu from where A stands to the willow. Set up the celestial element as the distance in bu from the willow to the city center and add the oblique walk, obtaining \(x+289\) for the bottom hypotenuse. Multiply it by the celestial element, obtaining \(x^{2}+289x\). It should be divided by the oblique walk; without dividing, simply take this as the bottom base (with the oblique walk denominator retained). Now again set out the through base and multiply it by the oblique walk, obtaining \(92{,}480\) for the through base carrying the denominator. Subtract the bottom base from it, leaving \(-x^{2}-289x+92{,}480\) for the radius. Multiply it by itself, obtaining \(x^{4}+578x^{3}-101{,}439x^{2}-53{,}453{,}440x+8{,}552{,}550{,}400\) for the square of the radius, carrying the square of the oblique walk as denominator within (set this aside on the left). Now subtract the celestial element from the oblique walk, obtaining \(-x+289\) for the bright hypotenuse. Multiply it by the celestial element, obtaining \(-x^{2}+289x\). It should be divided by the oblique walk; without dividing, simply take this as the half-trapezoid top (with the oblique walk retained as denominator). Then multiply it by the bottom base, the half-trapezoid bottom, obtaining \(-x^{4}+83{,}521x^{2}\) for the equal quantity. Cancel it against the left, obtaining \(-2x^{4}-578x^{3}+184{,}960x^{2}+53{,}453{,}440x=8{,}552{,}550{,}400\). Extract the root of the third-multiplication power, obtaining 136 bu. That is the distance in bu from the willow to the city center. This agrees with the question.}
\Unit{ceyuan-018.21}{18.21}{或問：甲從乾隅東行三百二十步而立，乙出城東行，丙出城南行，三人相望，俱與城相直。乙丙共行了一百五十一步。問答同前。}{Someone asks: A walks east for 320 bu from the corner at point Qian and stops. B goes out of the city and walks east; C goes out of the city and walks south. The three look at each other, all in one line with the city. B and C's total walk is 151 bu. The question and answer are the same as before.}
\Unit{ceyuan-018.22}{18.22}{法曰：以甲東行為冪，折半，又以自之，為三乘方實。倍共步，加甲東行，以乗半段甲行冪，為從方。甲行乗共數，為從亷。甲東行加五，為第二益亷。二分五釐常法。得小差。}{Rule: Square A's eastward walk, halve it, then multiply it by itself for the dividend for extracting the root of the third-multiplication power. Double the total walk, add A's eastward walk, and multiply half the square of A's walk by the result for the appended coefficient. Multiply the total by A's walk for the appended edge coefficient. Add 5 to A's eastward walk for the augmenting second edge coefficient. Take 0.25 as the constant divisor. This gives the small difference.}
\Unit{ceyuan-019.1}{19.1}{草曰：别得乙丙共行步，即明股叀勾共也。立天元一為小差，以自之，副置二位：上位減於甲東行冪，以天元除之，又折半，得\Tian{-0.5元;0;51200}，即大股也；下位加甲行冪，以天元除之，又折半，得\Tian{0.5元;0;51200}，為大弦也。其甲東行即大勾也。併大勾、大股，得\Tian{-0.5元;320;51200}，即大和也。再立天元，以減甲東行步，得\Tian{-1元;320}，即圓徑也。以圓徑加共行步，得\Tian{-1元;471}，即皇極和也{\zhsmall 即小和，又為髙弦、平弦共數}。又倍之，得\Tian{-2元;942}，即黄長弦、黄廣弦共也。内減大弦，得下式\Tian{-2.5元;942;-51200}，為皇極内小黄方也{\zhsmall 亦為虚弦}。再置大和\Tian{-0.5元;320;51200}，以小黄方乘之，得下式\Tian{1.25;-1271元;199040;31846400;-2621440000}，合以小和除之，不除，便以為城徑，内寄小和為母{\zhsmall 寄左}。然後天元減甲東行，得\Tian{-1元;320}，為大黄方，以小和乘之，得\Tian{1;-791元;150720}，為同數，與左相消，得\Tian{0.25;-480;48320;31846400;2621440000}，開三乗方，得八十步，即小差也。以小差減甲東行，餘二百四十步，即城徑也。合問。}{Working: Separately one obtains that B and C's total walk is just the bright altitude and the zhuan base together. Set up the celestial element as the small difference, multiply it by itself, and set it out in duplicate in two positions. Subtract the quantity in the upper position from the square of A's eastward walk, divide by the celestial element, and then halve it, obtaining \(-0.5x+51{,}200x^{-1}\), which is just the great altitude. Add the quantity in the lower position to the square of A's walk, divide by the celestial element, and then halve it, obtaining \(0.5x+51{,}200x^{-1}\) for the great hypotenuse. A's eastward walk is just the great base. Add the great base and great altitude together, obtaining \(-0.5x+320+51{,}200x^{-1}\), which is just the great leg sum. Again set up the celestial element and subtract it from A's eastward walk, obtaining \(-x+320\), which is just the diameter of the circle. Add the diameter of the circle to the total walk, obtaining \(-x+471\), which is just the imperial-pole leg sum (that is, the small leg sum, and also the high hypotenuse and level hypotenuse together). Double it, obtaining \(-2x+942\), which is just the yellow-length hypotenuse and yellow-breadth hypotenuse together. Subtract the great hypotenuse from it, obtaining the following expression, \(-2.5x+942-51{,}200x^{-1}\), for the small yellow square within the imperial pole (also the void hypotenuse). Again set out the great leg sum \(-0.5x+320+51{,}200x^{-1}\) and multiply it by the small yellow square, obtaining the following expression, \(1.25x^{2}-1{,}271x+199{,}040+31{,}846{,}400x^{-1}-2{,}621{,}440{,}000x^{-2}\). It should be divided by the small leg sum; without dividing, simply take it as the diameter of the city, with the small leg sum retained within as denominator (set this aside on the left). Then subtract the celestial element from A's eastward walk, obtaining \(-x+320\) for the great yellow square, and multiply it by the small leg sum, obtaining \(x^{2}-791x+150{,}720\) for the equal quantity. Cancel it against the left, obtaining \(0.25x^{2}-480x+48{,}320+31{,}846{,}400x^{-1}=2{,}621{,}440{,}000x^{-2}\). Extract the root of the third-multiplication power, obtaining 80 bu. That is the small difference. Subtract the small difference from A's eastward walk, leaving 240 bu. That is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-019.2}{19.2}{或問：丙出南門東行，乙出東門南行，各不知步數而立。甲從乾隅東行三百二十步，望乙、丙，悉與城㕘相直。乙就丙斜行一百二步相㑹。問答同前。}{Someone asks: C goes out the south gate and walks east; B goes out the east gate and walks south. Each walks an unknown number of bu and stops. A walks east for 320 bu from the corner at point Qian and sees B and C both in one line with the city. B takes an oblique walk of 102 bu toward C, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-019.3}{19.3}{法曰：甲東行自之於上，倍斜行步乘之，為立方實；倍斜行步乘甲東行於上，加兩段甲東行冪，為從；四之甲東行，為益亷；四為隅法。得半城徑。}{Rule: Multiply A's eastward walk by itself and place the result above. Double the oblique walk and multiply by it for the dividend for cube-root extraction. Multiply A's eastward walk by twice the oblique walk and place the result above. Add twice the square of A's eastward walk for the appended coefficient. Use 4 times A's eastward walk as the augmenting edge coefficient and 4 as the corner coefficient. This gives half the diameter of the city.}
\Unit{ceyuan-019.4}{19.4}{草曰：别得斜步即虛弦，減於全徑，即小和也。乃立天元一為半徑，以二之，減於甲東行，得\Tian{-2元;320}，為小差也。以自之，得\Tian{4;-1280元;102400}，為小差冪也。置甲東行冪，内加小差冪而半之，得下\Tian{2;-640元;102400}，為大弦{\zhsmall 内帶小差分母}。置甲東行冪，内減小差冪而半之，得\Tian{-2;640元}，為大股也，内亦帶小差為母。又以小差乘大勾，得\Tian{-640元;102400}，併入大股，得\Tian{-2;0元;102400}，為大和也{\zhsmall 帶小差母}。乃先以小弦乗大和，得下\Tian{-204;0元;10444800}，寄左。次以斜步減於二天元，得\Tian{2元;-102}，為小和，以乗大弦，得下式\Tian{4;-1484;270080元;-10444800}，為同數，與左相消，得\Tian{4;-1280;270080;20889600}，開立方，得一百二十步，即半城徑也。合問。}{Working: Separately one obtains that the oblique walk is just the void hypotenuse. Subtract it from the full diameter and that is just the small leg sum. Now set up the celestial element as the radius, double it, and subtract it from A's eastward walk, obtaining \(-2x+320\) for the small difference. Multiply it by itself, obtaining \(4x^{2}-1{,}280x+102{,}400\) for the square of the small difference. Set out the square of A's eastward walk, add the square of the small difference to it, and halve the sum, obtaining the following expression, \(2x^{2}-640x+102{,}400\), for the great hypotenuse (carrying the small difference denominator within). Set out the square of A's eastward walk, subtract the square of the small difference from it, and halve the remainder, obtaining \(-2x^{2}+640x\) for the great altitude, also carrying the small difference within as denominator. Then multiply the great base by the small difference, obtaining \(-640x+102{,}400\), and add it to the great altitude, obtaining \(-2x^{2}+102{,}400\) for the great leg sum (carrying the small difference denominator). Now first multiply the great leg sum by the small hypotenuse, obtaining the following expression, \(-204x^{2}+10{,}444{,}800\). Set this aside on the left. Next subtract the oblique walk from twice the celestial element, obtaining \(2x-102\) for the small leg sum. Multiply the great hypotenuse by it, obtaining the following expression, \(4x^{3}-1{,}484x^{2}+270{,}080x-10{,}444{,}800\), for the equal quantity. Cancel it against the left, obtaining \(4x^{3}-1{,}280x^{2}+270{,}080x=20{,}889{,}600\). Extract the cube root, obtaining 120 bu. That is just half the diameter of the city. This agrees with the question.}
\Unit{ceyuan-019.5}{19.5}{依前問，假令乙出東門南行，丙出南門東行，各不知步數而立{\zhsmall 只云丙行多於乙行步}。甲從乾隅東行三百二十步，望乙、丙，與城㕘相直。其乙丙共行一百二步。問答同前。}{As in the preceding question, suppose B goes out the east gate and walks south, and C goes out the south gate and walks east. Each walks an unknown number of bu and stops (we are told only that C walks more bu than B). A walks east for 320 bu from the corner at point Qian and sees B and C in one line with the city. B and C's total walk is 102 bu. The question and answer are the same as before.}
\Unit{ceyuan-019.6}{19.6}{法曰：倍共步，以乗甲東行冪，為立方實；共步乗甲東行於上，又以甲東行自之，加上位，為益從；甲東行為從亷；五分隅常法。得城徑。}{Rule: Double the total walk and multiply the square of A's eastward walk by it for the dividend for cube-root extraction. Multiply A's eastward walk by the total walk and place the result above. Then multiply A's eastward walk by itself and add it to the quantity in the upper position for the augmenting appended coefficient. Use A's eastward walk as the appended edge coefficient and 0.5 as the constant divisor at the corner. This gives the diameter of the city.}
\Unit{ceyuan-019.7}{19.7}{草曰：别得共步便為小弦，得小勾、小股，即與圓徑同。立天元為城徑，以減乙東行，得\Tian{-1元;320}，為小差，以自之，得\Tian{1;-640元;102400}，為小差冪也。乃置甲東行，以自之為冪，副之：上以加小差冪而半之，得\Tian{0.5;-320元;102400}，為大弦也{\zhsmall 内寄小差分母}；下以減小差冪而半之，得\Tian{-0.5;320元;0}，為大股也{\zhsmall 内寄小差分母}。乃置共步在地，以大股乘之，得\Tian{-51;32640元}，合大弦除，不除，便以此為小股也{\zhsmall 寄大弦分母}。又置共步，以甲東行乘之，得\Tian{32640}，合以大弦除，不除，便以此為小勾，而又以元分母小差乘之，得\Tian{-32640元;10444800}，為同分小勾{\zhsmall 只寄大弦分母}。注{\zhsmall 其大弦内元帶小差分母，其大勾内却無分母，故母故今復以小差通之，齊同其分母也}。又置共步，以大弦通之，得\Tian{51;-32640元;10444800}，同分小弦也。三位相併，得\Tian{-32640元;20889600}，為城徑也{\zhsmall 内有大弦分母}，寄左。然後置天元城徑\Tian{1元}，以大弦分母通之，得\Tian{0.5;-320;102400元;0}，為同數，與左相消，得\Tian{0.5;-320;135040;20889600}，開立方，得二百四十步，即城徑也。合問。}{Working: Separately one obtains that the total walk simply serves as the small hypotenuse. Take the small base and small altitude together with it, and it is the same as the diameter of the circle. Set up the celestial element as the diameter of the city and subtract it from B's eastward walk {\zhsmall [this edition: it is A's eastward walk, 320]}, obtaining \(-x+320\) for the small difference. Multiply it by itself, obtaining \(x^{2}-640x+102{,}400\) for the square of the small difference. Now set out A's eastward walk, multiply it by itself to make its square, and set it out in duplicate. In the upper position add the square of the small difference and halve the sum, obtaining \(0.5x^{2}-320x+102{,}400\) for the great hypotenuse (with the small difference denominator retained within). In the lower position subtract the square of the small difference and halve the remainder, obtaining \(-0.5x^{2}+320x\) for the great altitude (with the small difference denominator retained within). Now set out the total walk on the counting surface and multiply it by the great altitude, obtaining \(-51x^{2}+32{,}640x\). It should be divided by the great hypotenuse; without dividing, simply take this as the small altitude (with the great hypotenuse denominator retained). Also set out the total walk and multiply it by A's eastward walk, obtaining \(32{,}640\). It should be divided by the great hypotenuse; without dividing, simply take this as the small base. Then multiply it by the small difference, the original denominator, obtaining \(-32{,}640x+10{,}444{,}800\) for the small base with the common denominator (with only the great hypotenuse denominator retained). Comment: [Note: The great hypotenuse originally carries the small difference denominator within, but the great base has no denominator within. So the denominator, so now multiply through again by the small difference to bring them to the common denominator.] Also set out the total walk and multiply through by the great hypotenuse, obtaining \(51x^{2}-32{,}640x+10{,}444{,}800\) for the small hypotenuse with the common denominator. Add the quantities in the three positions together, obtaining \(-32{,}640x+20{,}889{,}600\) for the diameter of the city (with the great hypotenuse denominator within). Set this aside on the left. Then set out the celestial element, the diameter of the city \(x\), and multiply through by the great hypotenuse denominator, obtaining \(0.5x^{3}-320x^{2}+102{,}400x\) for the equal quantity. Cancel it against the left, obtaining \(0.5x^{3}-320x^{2}+135{,}040x=20{,}889{,}600\). Extract the cube root, obtaining 240 bu. That is the diameter of the city. This agrees with the question.}
\UnitEnd{ceyuan-019.8}{19.8}{測圓海鏡卷六}{Sea Mirror of Circle Measurements, Volume 6}
\Chapter{8}{卷七}{Volume 7. The Bright and Zhuan Triangles, the First 18 Questions}{Volume 7. The Bright and Zhuan Triangles, the First 18 Questions}{Volume 7. The Bright and Zhuan Triangles, the First 18 Questions}
\UnitHead{ceyuan-020.1}{20.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{ceyuan-020.2}{20.2}{測圓海鏡卷七}{Sea Mirror of Circle Measurements, Volume 7}
\UnitHead{ceyuan-020.3}{20.3}{元·李冶撰}{Written by Li Ye of the Yuan}
\UnitHead{ceyuan-020.4}{20.4}{明叀前一十八問}{Bright and Zhuan: The First 18 Questions}
\Unit{ceyuan-020.5}{20.5}{或問：出南門東行七十二步有樹，出東門南行三十步見之。問答同前。}{Someone asks: Go out the south gate and walk 72 bu east: there is a tree. Go out the east gate and walk 30 bu south, and the tree comes into view. The question and answer are the same as before.}
\Unit{ceyuan-020.6}{20.6}{法曰：倍南行以乘倍東行，為平實；併二行，又倍之，為從；一虚隅；得城徑。}{Rule: Double the southward walk and use it to multiply twice the eastward walk for the dividend for square-root extraction. Add the 2 walks together and double the sum for the appended coefficient. Take 1 as the empty corner coefficient. This gives the diameter of the city.}
\Unit{ceyuan-020.7}{20.7}{草曰：識别得此問名為弦外容圓，又為内率求虚積。其二行步相併為虚弦，若以相減即虚較也。又倍東行為弦較和，倍南行即弦較較，此二數相乘則兩虚積也。若直以二行相乘，則半个虚積也。又倍東行減於城徑，餘即二虚勾也；倍南行減於城徑，則二虚股也。虚積上三事和即城徑也。乃立天元一為圓徑，便以為三事和也。倍二行步減之，得\Tian{1元;-204}，為黄方。一天元乘之，得\Tian{1;-204元}，為二虚積{\zhsmall 寄左}。然後倍東行以乗倍南行，得八千六百四十，為同數。與左相消，得\Tian{1;-204元;8640}，益積開平方，得二百四十步，即城徑也。合問。}{Working: By identification one obtains the name for this question: a circle contained outside the hypotenuse. It is also a case of finding the void product from the inner rates. Add the 2 walks together for the void hypotenuse; subtract one from the other for the void leg difference. Twice the eastward walk is the sum of the hypotenuse and the leg difference, and twice the southward walk is the difference of the hypotenuse and the leg difference. Multiply these 2 quantities together and the result is twice the void product. If one simply multiplies the 2 walks together, the result is half the void product. Subtract twice the eastward walk from the diameter of the city, and what is left is twice the void base. Subtract twice the southward walk from the diameter of the city, and what is left is twice the void altitude. The perimeter for the void product is the diameter of the city itself. So set up the celestial element as the diameter of the circle and simply take it as the perimeter. Double the 2 walks and subtract them from it, obtaining \(x-204\) as the yellow square. Multiply it by 1 celestial element, obtaining \(x^{2}-204x\) as twice the void product (set this aside on the left). Then multiply twice the southward walk by twice the eastward walk, obtaining 8,640 as the equal quantity. Cancel it against the left, obtaining \(x^{2}-204x=8{,}640\). Extract the square root with an augmented dividend, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-020.8}{20.8}{又法：二行步相乘為實；二行步相併為從；一步虛法；得半徑。}{Another rule: Multiply the 2 walks together for the dividend. Add the 2 walks together for the appended coefficient. Take 1 bu as the empty divisor. This gives the radius.}
\Unit{ceyuan-020.9}{20.9}{草曰：立天元一為半徑，副置二位。上加東行步，得\Tian{1元;72}，為大差勾；下加叀股，得\Tian{1元;30}，為小差股。此二數相乘，得下式\Tian{1;102元;2160}，為半段黄方冪{\zhsmall 寄左}。然後立天元以自之，又二之，與左相消，得\Tian{1;-102元;2160}，益積開平方，得一百二十步，即半城徑也。}{Working: Set up the celestial element as the radius and set it out in duplicate in 2 positions. Add the eastward walk to the upper position, obtaining \(x+72\) as the great-difference base. Add the zhuan altitude to the lower position, obtaining \(x+30\) as the small-difference altitude. Multiply these 2 quantities together, obtaining the following expression, \(x^{2}+102x+2{,}160\), as half the square of the yellow square (set this aside on the left). Then set up the celestial element, multiply it by itself, and double it. Cancel it against the left, obtaining \(x^{2}-102x=2{,}160\). Extract the square root with an augmented dividend, obtaining 120 bu, half the diameter of the city.}
\Unit{ceyuan-020.10}{20.10}{又法：二云數相乘，倍之於上，加云數差冪，權寄。併二云數，又自增乗，得數内減上位，為平實；併云數而倍之，為從；二步益隅；得半徑。}{Another rule: Multiply the 2 stated numbers together, double the result, and place it above. Add the square of the difference of the stated numbers and set it aside for now. Add the 2 stated numbers together and multiply the sum by itself. Subtract the upper position from the result for the dividend for square-root extraction. Add the stated numbers together and double the sum for the appended coefficient. Take 2 bu as the augmenting corner coefficient. This gives the radius.}
\Unit{ceyuan-020.11}{20.11}{草曰：立天元一為半徑，副之。上減明勾，得下\Tian{1元;-72}，為虚勾；下減叀股，得\Tian{1元;-30}，為虚股。勾股相乘，得\Tian{1;-102元;2160}；又倍之，得\Tian{2;-204元;4320}；又加二行差冪\Tian{1764}，得\Tian{2;-204元;6084}，為弦冪{\zhsmall 寄左}。然後併云步以自之，得\Tian{10404}，為同數。與左相消，得\Tian{2;-204元;4320}，益積開平方，得一百二十步，即半城徑也。}{Working: Set up the celestial element as the radius and set it out in duplicate. Subtract the bright base from the upper position, obtaining the following expression, \(x-72\), as the void base. Subtract the zhuan altitude from the lower position, obtaining \(x-30\) as the void altitude. Multiply the base and altitude together, obtaining \(x^{2}-102x+2{,}160\); double it, obtaining \(2x^{2}-204x+4{,}320\); then add the square of the difference of the 2 walks, \(1{,}764\), obtaining \(2x^{2}-204x+6{,}084\) as the square of the hypotenuse (set this aside on the left). Then add the stated walks together and multiply the sum by itself, obtaining \(10{,}404\) as the equal quantity. Cancel it against the left, obtaining \(2x^{2}-204x=4{,}320\). Extract the square root with an augmented dividend, obtaining 120 bu, the radius.}
\Unit{ceyuan-020.12}{20.12}{又法：云數相乘，又倍之，為平實；云數相減，為從；一常法；得虚勾。}{Another rule: Multiply the stated numbers together and double the result for the dividend for square-root extraction. Subtract one stated number from the other for the appended coefficient. Take 1 as the constant divisor. This gives the void base.}
\Unit{ceyuan-020.13}{20.13}{草曰：立天元一為虚勾。以南行減東行，餘四十二步，為虚較也。以虚較加天元，得\Tian{1;42太}，為虛股。以天元乘之，得下\Tian{1;42元}，為直積{\zhsmall 寄左}。然後倍南行乘東行，得\Tian{4320}，與左相消，得\Tian{1;42元;4320}，開平方，得四十八步，即虚勾也。以勾除積，得九十步，即虚股也。併勾股，得\Tian{138}，為虚和也。内加入二行併\Tian{102}，得\Tian{240}，即圓徑也。}{Working: Set up the celestial element as the void base. Subtract the southward walk from the eastward walk, leaving 42 bu, the void leg difference. Add the void leg difference to the celestial element, obtaining \(x+42\) as the void altitude. Multiply it by the celestial element, obtaining the following expression, \(x^{2}+42x\), as the rectangular product (set this aside on the left). Then double the southward walk and multiply the eastward walk by it, obtaining \(4{,}320\). Cancel it against the left, obtaining \(x^{2}+42x=4{,}320\). Extract the square root, obtaining 48 bu, the void base. Divide the product by the base, obtaining 90 bu, the void altitude. Add the base and altitude together, obtaining \(138\) as the void leg sum. Add to it the sum of the 2 walks, \(102\), obtaining \(240\), the diameter of the circle.}
\Unit{ceyuan-020.14}{20.14}{又法：併兩行步以自乘於上；又倍南行乘倍東行，加上位，為平實；一隅法；得小和。}{Another rule: Add the 2 walks together, multiply the sum by itself, and place the result above. Then multiply twice the eastward walk by twice the southward walk and add this to the upper position for the dividend for square-root extraction. Take 1 as the corner coefficient. This gives the small leg sum.}
\Unit{ceyuan-020.15}{20.15}{草曰：立天元一為小和，併二行步加之，得\Tian{1元;102}，為三事和也。倍二行步而併之，得\Tian{204}，以減三事和，餘\Tian{1元;-102}，為黄方。却以三事和乘之，得下\Tian{1;0元;-10404}，為二虚積也{\zhsmall 寄左}。乃倍南行以乘倍東行，得\Tian{8640}，為同數。與左相消，得\Tian{1;0元;19044}，開平方，得一百三十八步，即虚和也。加入二行步，得二百四十步，即城徑也。合問。}{Working: Set up the celestial element as the small leg sum. Add the 2 walks together and add them to it, obtaining \(x+102\) as the perimeter. Double the 2 walks and add them together, obtaining \(204\). Subtract it from the perimeter, leaving \(x-102\) as the yellow square. Now multiply it by the perimeter, obtaining the following expression, \(x^{2}-10{,}404\), as twice the void product (set this aside on the left). Then double the southward walk and use it to multiply twice the eastward walk, obtaining \(8{,}640\) as the equal quantity. Cancel it against the left, obtaining \(x^{2}=19{,}044\). Extract the square root, obtaining 138 bu, the void leg sum. Add the 2 walks, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-020.16}{20.16}{或問：丙出南門直行一百三十五步而立，甲出東門直行一十六步見之。問答同前。}{Someone asks: C goes out the south gate, walks straight on for 135 bu, and stands there. A goes out the east gate, walks straight on for 16 bu, and sees C. The question and answer are the same as before.}
\Unit{ceyuan-020.17}{20.17}{法曰：以丙行步一百三十五步再自之，得二百四十六萬零三百七十五，於上。又以甲行步一十六乘丙行冪一萬八千二百二十五，得二十九萬一千六百，以乘上位，得七千一百七十四億四千五百三十五萬，為三乘方實。以二行步相乘，又倍之，得四千三百二十，以乘丙行步再自之數，得一百六億二千八百八十二萬，為益從。第一亷空。以甲行乘丙行冪，得二十九萬一千六百，又倍之，得五十八萬三千二百，於上；四之甲行冪一千零二十四，以乘丙行步，得一十三萬八千二百四十，減上位，餘四十四萬四千九百六十，為第二亷。二行步相乘，得二千一百六十，為虚常法。得丙行步上勾弦差八十一。}{Rule: Multiply C's walk of 135 bu by itself, then by the walk again, obtaining 2,460,375. Place it above. Multiply the square of C's walk, 18,225, by A's walk of 16, obtaining 291,600. Multiply the upper position by this, obtaining 717,445,350,000 as the dividend for the third-multiplication power. Multiply the 2 walks together and double the result, obtaining 4,320. Use this to multiply the result of multiplying C's walk by itself and then by the walk again, obtaining 10,628,820,000 as the augmenting appended coefficient. The first edge coefficient is empty. Multiply the square of C's walk by A's walk, obtaining 291,600, and double it, obtaining 583,200. Place this above. Take 4 times the square of A's walk, 1,024, and multiply it by C's walk, obtaining 138,240. Subtract this from the upper position, leaving 444,960 as the second edge coefficient. Multiply the 2 walks together, obtaining 2,160 as the empty constant divisor. This gives 81 for the difference of base and hypotenuse on C's walk.}
\Unit{ceyuan-020.18}{20.18}{按：法中載數自此始，亦擇其數繁者詳之，使人易曉也。}{[Siku editors: Recording numbers inside the rule begins here. He also chooses those with intricate numbers to spell them out in detail, so that people can understand them easily.]}
\Unit{ceyuan-020.19}{20.19}{草曰：識得二數相併，以減於皇極弦，餘即虚勾虛股併也。若以二數相減，餘為髙弦内減平弦，又為皇極弦内少个小差弦，又為大差弦内減个皇極弦也。立天元一為丙行大差數。置丙行步一百三十五，自乘，得\Tian{18225}，用天元除之，得\Tian{0太;18225}，為勾弦併也。上減天元，得\Tian{-1;0太;18225}，為二丙勾也。復用丙南行乘之，得\Tian{-135;0太;2460375}，為二積也。又以天元除之，得\Tian{0元;-135;0;2460375}，為丙勾外容圓徑{\zhsmall 泛寄}。}{Working: By identification one finds that adding the 2 numbers together and subtracting them from the imperial-pole hypotenuse leaves the void base and void altitude added together. If instead one subtracts one number from the other, the remainder is the high hypotenuse less the level hypotenuse. It is also the imperial-pole hypotenuse less the small-difference hypotenuse, and the great-difference hypotenuse less the imperial-pole hypotenuse. Set up the celestial element as the great difference on C's walk. Set out C's walk of 135 and multiply it by itself, obtaining \(18{,}225\). Divide it by the celestial element, obtaining \(18{,}225x^{-1}\) as the sum of base and hypotenuse. Subtract the celestial element from it, obtaining \(-x+18{,}225x^{-1}\) as twice C's base. Next multiply it by C's southward walk, obtaining \(-135x+2{,}460{,}375x^{-1}\) as twice the product. Then divide by the celestial element, obtaining \(-135+2{,}460{,}375x^{-2}\) as the diameter of the circle contained outside C's base (set this aside provisionally).}
\Unit{ceyuan-020.20}{20.20}{别置丙南行，用二甲勾乘之，得\Tian{4320太}，合用二丙勾除之，不受除，便以此為甲股{\zhsmall 内寄二丙勾為分母}。復用二甲勾三十二乘之，得\Tian{138240太}，為二个甲直積也。又置丙南行，内減天元，得\Tian{-1元;135}，為黄方。以自乘，得\Tian{1;-270元;18225}，為丙上勾弦差乘股弦差二段。以天元除之，得\Tian{1元;-270;18225}，為两个丙小差也。乃用甲股乗之，得下式\Tian{4320;-1166400太;78732000}；復用丙南行除之，得\Tian{32元;-8640;583200}；又折半，得\Tian{16元;-4320;291600}，為一个甲步股弦差也，内亦帶前二丙勾分母。}{Separately set out C's southward walk and multiply it by twice A's base, obtaining \(4{,}320\). It should be divided by twice C's base, but it does not admit the division. Simply take this as A's altitude (with twice C's base retained within as denominator). Then multiply it by twice A's base, 32, obtaining \(138{,}240\) as twice A's rectangular product. Again set out C's southward walk and subtract the celestial element from it, obtaining \(-x+135\) as the yellow square. Multiply it by itself, obtaining \(x^{2}-270x+18{,}225\) as twice the product of the difference of base and hypotenuse and the difference of altitude and hypotenuse on C's walk. Divide it by the celestial element, obtaining \(x-270+18{,}225x^{-1}\) as twice C's small difference. Now multiply it by A's altitude, obtaining the following expression, \(4{,}320x-1{,}166{,}400+78{,}732{,}000x^{-1}\). Then divide it by C's southward walk, obtaining \(32x-8{,}640+583{,}200x^{-1}\), and halve it, obtaining \(16x-4{,}320+291{,}600x^{-1}\) as the difference of altitude and hypotenuse on A's walk taken once, again carrying the earlier denominator of twice C's base within.}
\Unit{ceyuan-020.21}{20.21}{復置二个甲直積，内已寄此甲股弦差分母，便為甲步股外容圓徑{\zhsmall 寄左}。乃再置先求到泛寄{\zhsmall 按即前所寄\Tian{0元;-135;0;2460375}之數}，用甲股弦差分母乘之，得\Tian{-2160元;583200;0;-10628820000;717445350000}，為同數。與左相消，得下式\Tian{2160;-444960;0;10628820000;717445350000}，開三乗方，得八十一步，即丙步上勾弦差也。}{Again set out twice A's rectangular product. It already has this difference of A's altitude and hypotenuse retained within as denominator, so it is the diameter of the circle contained outside the altitude on A's walk (set this aside on the left). Then again set out the quantity first found and set aside provisionally [Siku editors: This is the quantity \(-135+2{,}460{,}375x^{-2}\) set aside earlier], and multiply it by the difference of A's altitude and hypotenuse that serves as denominator, obtaining \(-2{,}160x+583{,}200-10{,}628{,}820{,}000x^{-2}+717{,}445{,}350{,}000x^{-3}\) as the equal quantity. Cancel it against the left, obtaining the following expression, \(2{,}160x-444{,}960+10{,}628{,}820{,}000x^{-2}=717{,}445{,}350{,}000x^{-3}\). Extract the root of the third-multiplication power, obtaining 81 bu, the difference of base and hypotenuse on C's walk.}
\Unit{ceyuan-020.22}{20.22}{《鈐經》載此法：以勾弦差率冪減丙行差冪，復以丙行乘之為實，以差率冪為法，如法得徑。此法只是以勾外求容圓半，合以大差除陪積，而今皆以大差冪為分母也。依法求之：勾弦差八十一，自之，得六千五百六十一，以減於丙行冪一萬八千二百二十五，餘一萬一千六百六十四；復以丙行一百三十五乘之，得一百五十七萬四千六百四十，為實；以大差冪六千五百六十一為法；如法得二百四十步，即城徑也。}{The \emph{Key Classic} records this rule: Subtract the square of the rate for the difference of base and hypotenuse from the square of the difference given by C's walk {\zhsmall [this edition: the calculation gives the square of C's walk, \(135^{2}=18{,}225\)]}, then multiply it by C's walk for the dividend. Take the square of the difference rate as the divisor. Divide by the divisor to find the diameter. This rule simply finds half the circle contained outside the base. One should divide twice the product by the great difference, but here the square of the great difference is used as the denominator throughout. It is found according to the rules: Multiply 81, the difference of base and hypotenuse, by itself, obtaining 6,561. Subtract it from the square of C's walk, 18,225, leaving 11,664. Then multiply it by C's walk of 135, obtaining 1,574,640 as the dividend. Take the square of the great difference, 6,561, as the divisor. Divide by the divisor, obtaining 240 bu, the diameter of the city.}
\Unit{ceyuan-020.23}{20.23}{又法：二行相乘，得數又自之，為三乘方實；併二行步，以乗二行相乘數，又倍之，為從；二行相併數以自乘於上，又二行相減數自乗，減上位，為第一亷；第二亷空；一益隅；益積開之，得半徑{\zhsmall 其第一亷只是四段二行相乗數}。}{Another rule: Multiply the 2 walks together, then multiply the result by itself, for the dividend for the third-multiplication power. Add the 2 walks together, multiply their product by the sum, and double the result for the appended coefficient. Multiply the sum of the 2 walks by itself and place the result above. Then multiply the difference of the 2 walks by itself and subtract it from the upper position for the first edge coefficient. The second edge coefficient is empty. Take 1 as the augmenting corner coefficient. Extract the root with an augmented dividend, obtaining the radius [Note: The first edge coefficient is just 4 times the product of the 2 walks].}
\Unit{ceyuan-020.24}{20.24}{草曰：立天元一為半城徑，副置之。上加南行步，得\Tian{1元;135}，為股；下位加東行步，得\Tian{1元;16}，為勾。勾股相乘，得\Tian{1;151元;2160}，為直積一段。以天元除之，得\Tian{1;151太;2160}，為弦。以自之，得\Tian{1;302;27121太;652320;4665600}，為弦冪{\zhsmall 寄左}。乃以勾自之，得\Tian{1;32元;256}；又以股自之，得\Tian{1;270元;18225}；二位相併，得\Tian{2;302元;18481}，為同數。與左相消，得\Tian{1;0;-8640;-652320;4665600}，益積開三乘方，得一百二十步，即半城徑也。}{Working: Set up the celestial element as half the diameter of the city and set it out in duplicate. Add the southward walk to the upper position, obtaining \(x+135\) as the altitude. Add the eastward walk to the lower position, obtaining \(x+16\) as the base. Multiply the base and altitude together, obtaining \(x^{2}+151x+2{,}160\) as 1 rectangular product. Divide it by the celestial element, obtaining \(x+151+2{,}160x^{-1}\) as the hypotenuse. Multiply it by itself, obtaining \(x^{2}+302x+27{,}121+652{,}320x^{-1}+4{,}665{,}600x^{-2}\) as the square of the hypotenuse (set this aside on the left). Now multiply the base by itself, obtaining \(x^{2}+32x+256\), and the altitude by itself, obtaining \(x^{2}+270x+18{,}225\). Add the 2 positions together, obtaining \(2x^{2}+302x+18{,}481\) as the equal quantity. Cancel it against the left, obtaining \(x^{2}-8{,}640-652{,}320x^{-1}=4{,}665{,}600x^{-2}\). Extract the root of the third-multiplication power with an augmented dividend, obtaining 120 bu, the radius.}
\Unit{ceyuan-020.25}{20.25}{又法：條段同前。}{Another rule: The terms are the same as before.}
\Unit{ceyuan-020.26}{20.26}{草曰：以前求得勾股率，置出南門步為小股，以勾率乘之，得\Tian{135元;2160}，合以股率除，不除，寄為母，便以此為半梯頭，於上。又置南行步，加二天元，得\Tian{2元;135}，為大股，以勾率乘之，得\Tian{2;167元;2160}，合以股率除，不除，寄為母，便以此為梯底。以乘上位，得\Tian{270;26865;652320元;4665600}，為半徑自乘數，内帶股率冪為母{\zhsmall 寄左}。然後置天元以自之，又以股率冪乘之，得下\Tian{1;270;18225;0元}，為同數。與左相消，得數一如前答。}{Working: Using the base and altitude rates found before, set out the walk from the south gate as the small altitude. Multiply it by the base rate, obtaining \(135x+2{,}160\). It should be divided by the altitude rate; without dividing, retain it as denominator, and simply take this as half the trapezoid top in the upper position. Again set out the southward walk and add twice the celestial element, obtaining \(2x+135\) as the great altitude. Multiply it by the base rate, obtaining \(2x^{2}+167x+2{,}160\). It should be divided by the altitude rate; without dividing, retain it as denominator, and simply take this as the trapezoid bottom. Multiply the upper position by it, obtaining \(270x^{3}+26{,}865x^{2}+652{,}320x+4{,}665{,}600\) as the radius multiplied by itself, carrying the square of the altitude rate within as denominator (set this aside on the left). Then set out the celestial element, multiply it by itself, and multiply it by the square of the altitude rate, obtaining the following expression, \(x^{4}+270x^{3}+18{,}225x^{2}\), as the equal quantity. Cancel it against the left. The result is exactly as in the preceding answer.}
\Unit{ceyuan-020.27}{20.27}{又法：以二行差冪數自乗，又倍之，為實；併二行步，以乘二行差冪，又四之，為益從；四段南行冪内減二段差冪，於上，又二段差冪内減四段東行冪，餘以減上位{\zhsmall 按併二行冪減二行差冪四因之亦同}，為第一亷；四之二行共，為第二亷；二步虚法；益積開之，得皇極弦二百八十九。}{Another rule: Multiply the square of the difference of the 2 walks by itself and double it for the dividend. Add the 2 walks together, multiply the square of their difference by the sum, and take 4 times the result for the augmenting appended coefficient. Subtract twice the square of the difference from 4 times the square of the southward walk and place the result above. Then subtract 4 times the square of the eastward walk from twice the square of the difference. Subtract what remains from the upper position [Siku editors: Adding the squares of the 2 walks, subtracting the square of their difference, and multiplying by 4 gives the same result], for the first edge coefficient. Take 4 times the sum of the 2 walks as the second edge coefficient, and 2 bu as the empty divisor. Extract the root with an augmented dividend, obtaining 289 as the imperial-pole hypotenuse.}
\Unit{ceyuan-020.28}{20.28}{草曰：立天元一為皇極弦，以自之為弦冪，於上。以二行步相減，餘\Tian{119}，以自之，得\Tian{14161}，為較冪，以減上，得\Tian{1;0元;-14161}，為二直積。復以天元除之，得\Tian{1元;0;-14161}，為一个城徑也。副置之：上位加二之東行步，得\Tian{1元;32;-14161}，為二勾也，以自增乘，得\Tian{1;64元;-27298;-906304;200533921}，為四段勾冪，於上；下位加二之南行，得\Tian{1元;270;-14161}，為二股也，以自增乘，得\Tian{1;540元;44578;-7646940;200533921}，為四段股冪也。併入上位，得下式\Tian{2;604元;17280;-8553244;401067842}，為四段弦冪{\zhsmall 寄左}。然後以天元為冪，四之，為同數。與左相消，得下式\Tian{2;-604;-17280;8553244;401067842}，益積開三乘方，得二百八十九步，即皇極弦也。}{Working: Set up the celestial element as the imperial-pole hypotenuse, multiply it by itself for the square of the hypotenuse, and place it above. Subtract one of the 2 walks from the other, leaving \(119\), and multiply it by itself, obtaining \(14{,}161\) as the square of the leg difference. Subtract this from the upper position, obtaining \(x^{2}-14{,}161\) as twice the rectangular product. Then divide by the celestial element, obtaining \(x-14{,}161x^{-1}\) as 1 diameter of the city. Set it out in duplicate: add twice the eastward walk to the upper position, obtaining \(x+32-14{,}161x^{-1}\) as twice the base. Multiply it by itself, obtaining \(x^{2}+64x-27{,}298-906{,}304x^{-1}+200{,}533{,}921x^{-2}\) as 4 times the square of the base, and place it above. Add twice the southward walk to the lower position, obtaining \(x+270-14{,}161x^{-1}\) as twice the altitude. Multiply it by itself, obtaining \(x^{2}+540x+44{,}578-7{,}646{,}940x^{-1}+200{,}533{,}921x^{-2}\) as 4 times the square of the altitude. Add it to the upper position, obtaining the following expression, \(2x^{2}+604x+17{,}280-8{,}553{,}244x^{-1}+401{,}067{,}842x^{-2}\), as 4 times the square of the hypotenuse (set this aside on the left). Then square the celestial element and take 4 times the square as the equal quantity. Cancel it against the left, obtaining the following expression, \(2x^{2}-604x-17{,}280+8{,}553{,}244x^{-1}=401{,}067{,}842x^{-2}\). Extract the root of the third-multiplication power with an augmented dividend, obtaining 289 bu, the imperial-pole hypotenuse.}
\Unit{ceyuan-020.29}{20.29}{欲見城徑者：别立天元半徑，副之，加東行為勾，加南行為股，勾股各為冪，併之，與弦冪相消，開方，得城徑也。}{To see what the diameter of the city is: Set up a separate celestial element as the radius and set it out in duplicate. Add the eastward walk to make the base and the southward walk to make the altitude. Square the base and altitude separately, add their squares together, and cancel the sum against the square of the hypotenuse. Extract the root, obtaining the diameter of the city {\zhsmall [this edition: the root is the radius, 120; the diameter is twice that]}.}
\Unit{ceyuan-021.1}{21.1}{又法：以二行差一百一十九自乘，得一萬四千一百六十一，為差冪。以東行步乘之，得二十二萬六千五百七十六，為汎率。又自增乗，得五百一十三億三千六百六十八萬三千七百七十六，為五乘方實。倍東行步，得三十二，以二行差一百一十九乘之，得三千八百八，為小汎。以乘泛率，又倍之，得一十七億二千五百六十○萬二千八百一十六，為從方。併兩行而倍之，得三百二，以乘泛率，得六千八百四十二萬五千九百五十二於上位；以小泛冪一千四百五十萬○○八百六十四加入上位，共得八千二百九十二萬六千八百一十六，為第一亷。併兩行而倍之，得三百二，以乗小泛，得一百一十五萬○○一十六，為寄數。倍二行差以乘差冪，得三百三十七萬零三百一十八，内減寄數，餘二百二十二萬零三百零二，為第二亷。六段二行差冪八萬四千九百六十六，内減二行併數冪二萬二千八百一，餘六萬二千一百六十五，為第三益亷。六之二行差七百一十四，為第四益亷。二步虚法，得叀弦三十四步。}{Another rule: Multiply the difference of the 2 walks, 119, by itself, obtaining 14,161 as the square of the difference. Multiply it by the eastward walk, obtaining 226,576 as the provisional rate. Multiply this by itself, obtaining 51,336,683,776 as the dividend for the fifth-multiplication power. Double the eastward walk, obtaining 32, and multiply it by 119, the difference of the 2 walks, obtaining 3,808 as the small provisional quantity. Multiply the provisional rate by it and double the result, obtaining 1,725,602,816 as the appended coefficient. Add the 2 walks together and double the sum, obtaining 302. Multiply the provisional rate by this, obtaining 68,425,952 in the upper position. Add the square of the small provisional quantity, 14,500,864, to the upper position, obtaining 82,926,816 in all as the first edge coefficient. Add the 2 walks together and double the sum, obtaining 302. Multiply the small provisional quantity by this, obtaining 1,150,016 as the quantity to set aside. Multiply the square of the difference by twice the difference of the 2 walks, obtaining 3,370,318. Subtract the quantity set aside from it, leaving 2,220,302 as the second edge coefficient {\zhsmall [this edition: an augmenting one, like the third and the fourth: it has the same sign as they, against the first]}. Take 6 times the square of the difference of the 2 walks, which makes 84,966. Subtract the square of the sum of the 2 walks, 22,801, leaving 62,165 as the third augmenting edge coefficient. Take 6 times the difference of the 2 walks, 714 in all, as the fourth augmenting edge coefficient. Take 2 bu as the empty divisor. This gives 34 bu for the zhuan hypotenuse.}
\Unit{ceyuan-021.2}{21.2}{草曰：立天元一為皇極弦上股弦差，{\zhsmall 即東行步上斜也，亦謂叀斜。}以元加二行差，得\Tian{1元;119}，即明弦也。{\zhsmall 此即皇極弦上勾弦差也。}以天元乗之，又倍之，得\Tian{2;238元;0太}，即皇極内黄方冪也。{\zhsmall 泛寄。}置皇極弦上勾弦差，以東行步乘之，得\Tian{16元;1904}，以天元除之，得\Tian{16太;1904}，為明勾也。又置天元，以南行乘之，得\Tian{135;0太}，合用明弦除，不除，寄為母，便以此為叀股於上。{\zhsmall 寄明弦母。}乃再置明勾，以明弦乘之，得\Tian{16;3808太;226576}，亦為帶分明勾，加入上位，得\Tian{151;3808太;226576}，即是一个虚弦也。以自增乘，得下式\Tian{22801;1150016;82926816太;1725602816;51336683776}，為一段虚弦冪也，内帶明弦冪分母。{\zhsmall 寄左。}然後置明弦，以自之，得\Tian{1;238元;14161}，為明弦冪，以乘泛寄，得\Tian{2;714;84966;3370318元}，為同數。與左相消，得下式\Tian{2;714;62165;2220302;-82926816;-1725602816;51336683776}。開五乗方，得三十四步，為東行步上斜步也。{\zhsmall 即叀弦。}其東行十六步即叀勾也。勾弦各自為冪，以相減，餘九百步，開方得三十步，即叀股也。既各得此數，乃以股外容圓半法求圓徑，得二百四十步，即城徑也。合問。}{Working: Set up the celestial element as the difference of altitude and hypotenuse on the imperial-pole hypotenuse, (this is the oblique on the eastward walk, also called the zhuan oblique) and add it to the difference of the 2 walks, obtaining \(x+119\), the bright hypotenuse itself. (This is the difference of base and hypotenuse on the imperial-pole hypotenuse.) Multiply it by the celestial element and then double it, obtaining \(2x^{2}+238x\), the square of the yellow square inside the imperial-pole triangle. (Set this aside provisionally.) Set out the difference of base and hypotenuse on the imperial-pole hypotenuse and multiply it by the eastward walk, obtaining \(16x+1{,}904\). Divide it by the celestial element, obtaining \(16+1{,}904x^{-1}\) as the bright base. Again set out the celestial element and multiply it by the southward walk, obtaining \(135x\). It should be divided by the bright hypotenuse; without dividing, retain it as denominator, and simply take this as the zhuan altitude in the upper position. (Retain the bright hypotenuse as denominator.) Now again set out the bright base and multiply it by the bright hypotenuse, obtaining \(16x+3{,}808+226{,}576x^{-1}\), the bright base likewise carrying the denominator. Add it to the upper position, obtaining \(151x+3{,}808+226{,}576x^{-1}\) as 1 void hypotenuse. Multiply it by itself, obtaining the following expression, \(22{,}801x^{2}+1{,}150{,}016x+82{,}926{,}816+1{,}725{,}602{,}816x^{-1}+51{,}336{,}683{,}776x^{-2}\), as 1 square of the void hypotenuse, carrying the square of the bright hypotenuse within as denominator. (Set this aside on the left.) Then set out the bright hypotenuse and multiply it by itself, obtaining \(x^{2}+238x+14{,}161\) as the square of the bright hypotenuse. Multiply the quantity set aside provisionally by it, obtaining \(2x^{4}+714x^{3}+84{,}966x^{2}+3{,}370{,}318x\) as the equal quantity. Cancel it against the left, obtaining the following expression, \(2x^{4}+714x^{3}+62{,}165x^{2}+2{,}220{,}302x-82{,}926{,}816-1{,}725{,}602{,}816x^{-1}=51{,}336{,}683{,}776x^{-2}\). Extract the root of the fifth-multiplication power, obtaining 34 bu as the length of the oblique on the eastward walk. (That is, the zhuan hypotenuse.) The eastward walk of 16 bu is the zhuan base itself. Multiply the base and hypotenuse each by itself and take the difference of their squares, leaving 900 bu. Extract the square root, obtaining 30 bu, the zhuan altitude. Once each of these quantities has been found, use the rule for half the circle contained outside the altitude to find the diameter of the circle, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-021.3}{21.3}{按：此草又法求叀弦，至開帶縱五乘方，法愈繁，數愈賾，而天元一之用愈見其妙。苐所得帶縱五乘方亷隅積數雖具，而未習其法者不能信其數之必然。今姑取已得之叀弦數，按亷隅數推其積數，以明其數之無可疑焉。}{[Siku editors: In this working, the alternative rule for finding the zhuan hypotenuse goes as far as extracting the root of a fifth-multiplication power with appended terms. The more intricate the rule and the deeper the numbers, the more clearly the subtlety of using the celestial element shows itself. Yet although the edge, corner, and dividend numbers for this fifth-multiplication power with appended terms are all set out, people unpracticed in the rule cannot be sure that the numbers must hold. For now we take the zhuan hypotenuse already found and work out its dividend from the edge and corner numbers, to make clear that the numbers are beyond doubt.]}
\Unit{ceyuan-021.4}{21.4}{置五乘方數二，以叀弦三十四乘之，得六十八，與四乘方數七百一十四相加，得七百八十二；又以叀弦乘之，得二萬六千五百八十八，與三乘方數六萬二千一百六十五相加，得八萬八千七百五十三；又以叀弦乘之，得三百零一萬七千六百零二，與立方數二百二十二萬零三百零二相加，得五百二十三萬七千九百零四；又以叀弦乘之，得一億七千八百零八萬八千七百三十六，内減所少平方數八千二百九十二萬六千八百一十六，餘九千五百一十六萬一千九百二十；又以叀弦乘之，得三十二億三千五百五十萬零五千二百八十，内減所少元數十七億二千五百六十萬零二千八百一十六，餘十五億零九百九十萬零二千四百六十四；又以叀弦乗之，得五百一十三億三千六百六十八萬三千七百七十六，為積數，與草中積數合。{\zhsmall 此即無次商帶縱五乘方法。}}{[Siku editors: Set out 2, the coefficient of the fifth-multiplication power. Multiply it by the zhuan hypotenuse, 34, obtaining 68, and add this to 714, the coefficient of the fourth-multiplication power, obtaining 782. Multiply this again by the zhuan hypotenuse, obtaining 26,588, and add it to 62,165, the coefficient of the third-multiplication power, obtaining 88,753. Multiply this again by the zhuan hypotenuse, obtaining 3,017,602, and add it to 2,220,302, the coefficient of the cube, obtaining 5,237,904. Multiply this again by the zhuan hypotenuse, obtaining 178,088,736, and subtract from it the shortfall in the square term, 82,926,816, leaving 95,161,920. Multiply this again by the zhuan hypotenuse, obtaining 3,235,505,280, and subtract from it the shortfall in the celestial element term, 1,725,602,816, leaving 1,509,902,464. Multiply this again by the zhuan hypotenuse, obtaining 51,336,683,776 as the value of the product, which agrees with the value of the product in the working. (This is precisely the rule for the fifth-multiplication power with appended terms and no second quotient.)]}
\Unit{ceyuan-021.5}{21.5}{或問：出東門一十六步有樹，出南門東行七十二步見之。問答同前。}{Someone asks: There is a tree 16 bu outside the east gate. Go out the south gate and walk 72 bu east, and it comes into view. The question and answer are the same as before.}
\Unit{ceyuan-021.6}{21.6}{法曰：二行步相減，得數以自之於上；又以出東門步自之，減上位，為平方實；二之出南門東行步，為益從；一步常法；翻開，得半徑。}{Rule: Subtract one of the 2 walks from the other, multiply the result by itself, and place it above. Then multiply the walk from the east gate by itself and subtract it from the upper position for the dividend for square-root extraction. Double the eastward walk from the south gate for the augmenting appended coefficient. Take 1 bu as the constant divisor. Extract by the reversal method, obtaining the radius.}
\Unit{ceyuan-021.7}{21.7}{草曰：别得人到樹即平弦也，半圓徑即平股也，其東行七十二步則平勾平弦差也。乃立天元一為半徑，加一十六，減七十二，得\Tian{1元;-56}，為勾也。以自之，得\Tian{1;-112元;3136}，為勾冪；又加入天元股冪，得\Tian{2;-112元;3136}，為弦冪。{\zhsmall 寄左。}再立天元一為半徑，加出東門步，得\Tian{1元;16}，即弦也。以自之，得\Tian{1;32元;256}，為同數。與左相消，得\Tian{-1;144元;2880}，翻法開之，得一百二十步，即半城徑也。合問。}{Working: Separately one obtains the distance from the person to the tree as the level hypotenuse, and half the diameter of the circle as the level altitude. The eastward walk of 72 bu is the difference of the level base and the level hypotenuse. So set up the celestial element as the radius, add 16, and subtract 72, obtaining \(x-56\) as the base. Multiply it by itself, obtaining \(x^{2}-112x+3{,}136\) as the square of the base. Then add the square of the altitude given by the celestial element, obtaining \(2x^{2}-112x+3{,}136\) as the square of the hypotenuse. (Set this aside on the left.) Again set up the celestial element as the radius and add the walk from the east gate, obtaining \(x+16\), the hypotenuse itself. Multiply it by itself, obtaining \(x^{2}+32x+256\) as the equal quantity. Cancel it against the left, obtaining \(-x^{2}+144x=2{,}880\). Extract the root by the reversal method, obtaining 120 bu, the radius. This agrees with the question.}
\Unit{ceyuan-021.8}{21.8}{或問：出南門一百三十五步有樹，出東門南行三十步見之。問答同前。}{Someone asks: There is a tree 135 bu outside the south gate. Go out the east gate and walk 30 bu south, and the tree comes into view. The question and answer are the same as before.}
\Unit{ceyuan-021.9}{21.9}{法曰：樹去城步内減南行步，餘以為冪於上；又以樹去城步為冪，内減上位，為平實；倍樹去城步，為從；一虚隅；翻法，得半城徑。}{Rule: Subtract the southward walk from the distance of the tree from the city. Square the remainder and place it above. Then square the distance of the tree from the city and subtract the upper position from it for the dividend for square-root extraction. Double the distance of the tree from the city {\zhsmall [this edition: the calculation gives twice the southward walk, 60: \(x^{2}-60x=7{,}200\)]} for the appended coefficient. Take 1 as the empty corner coefficient. The reversal method gives the radius.}
\Unit{ceyuan-021.10}{21.10}{草曰：别得人距樹即髙弦也，半圓徑即髙勾也，其南行三十步即髙弦上小差也。乃立天元一為半徑，加樹去城步為弦，内減小差\Tian{30}，得\Tian{1元;105}，即股也。以自之，得\Tian{1;210元;11025}，為股冪；内加入天元冪，得\Tian{2;210元;11025}，為弦冪。{\zhsmall 寄左。}再置弦\Tian{1元;135}，自之，得\Tian{1;270元;18225}，為同數。與左相消，得\Tian{1;-60;7200}，翻開，得一百二十步，即半城徑也。合問。}{Working: Separately one obtains the distance from the person to the tree as the high hypotenuse, and half the diameter of the circle as the high base. The southward walk of 30 bu is the small difference on the high hypotenuse. So set up the celestial element as the radius. Add the distance of the tree from the city to make the hypotenuse, and subtract the small difference, \(30\), from it, obtaining \(x+105\), the altitude itself. Multiply it by itself, obtaining \(x^{2}+210x+11{,}025\) as the square of the altitude. Add to it the square of the celestial element, obtaining \(2x^{2}+210x+11{,}025\) as the square of the hypotenuse. (Set this aside on the left.) Again set out the hypotenuse, \(x+135\), and multiply it by itself, obtaining \(x^{2}+270x+18{,}225\) as the equal quantity. Cancel it against the left, obtaining \(x^{2}-60x=7{,}200\). Extract by the reversal method, obtaining 120 bu, the radius. This agrees with the question.}
\Unit{ceyuan-021.11}{21.11}{或問：乙出東門，不知逺近而立；甲出南門東行七十二步，望見乙，就乙斜行一百三十六步，與乙相會。問答同前。}{Someone asks: B goes out the east gate and stands an unknown distance away. A goes out the south gate and walks 72 bu east, sights B, and walks 136 bu obliquely toward B, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-021.12}{21.12}{法曰：以斜行步自之於上，以二行相減餘自為冪，減上位，為平實；從空；一步常法；得半徑。}{Rule: Multiply the oblique walk by itself and place it above. Multiply the remainder from subtracting one of the 2 walks from the other by itself and subtract the square from the upper position for the dividend for square-root extraction. The appended coefficient is empty. Take 1 bu as the constant divisor. This gives the radius.}
\Unit{ceyuan-021.13}{21.13}{草曰：别得七十二步即大差也，斜行即弦，半徑即股也。立天元一為半徑，以自之，為股冪；又以二行差六十四以自之，得\Tian{4096}，為勾冪；併二冪，得\Tian{1;0元;4096}，為弦冪。{\zhsmall 寄左。}然後以斜行步自之，得\Tian{18496太}，為同數。與左相消，得\Tian{1;0元;14400}，開平方，得一百二十步，倍之即城徑也。合問。}{Working: Separately one obtains the 72 bu as the great difference, the oblique walk as the hypotenuse, and the radius as the altitude. Set up the celestial element as the radius and multiply it by itself for the square of the altitude. Then take the difference of the 2 walks, 64, and multiply it by itself, obtaining \(4{,}096\) as the square of the base. Add the 2 squares together, obtaining \(x^{2}+4{,}096\) as the square of the hypotenuse. (Set this aside on the left.) Then multiply the oblique walk by itself, obtaining \(18{,}496\) as the equal quantity. Cancel it against the left, obtaining \(x^{2}=14{,}400\). Extract the square root, obtaining 120 bu. Double it for the diameter of the city. This agrees with the question.}
\Unit{ceyuan-021.14}{21.14}{或問：甲出南門，不知逺近而立；乙出東門南行三十步，望見甲，却就甲斜行二百五十五步，與甲相㑹。問答同前。}{Someone asks: A goes out the south gate and stands an unknown distance away. B goes out the east gate and walks 30 bu south, sights A, then walks 255 bu obliquely toward A, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-021.15}{21.15}{法曰：二行差自之為冪，以減於斜行冪，為平實；一虚隅；得半徑。}{Rule: Multiply the difference of the 2 walks by itself and subtract the square from the square of the oblique walk for the dividend for square-root extraction. Take 1 as the empty corner coefficient. This gives the radius.}
\Unit{ceyuan-021.16}{21.16}{草曰：别得南行步即股弦差也，斜步即弦也，半徑即勾也。乃立天元一為半城徑，以自之，為冪；以二行相減餘二百二十五，以自之，得\Tian{50625}，為股冪；二冪相併，得\Tian{1;0元;50625}，為弦冪。{\zhsmall 寄左。}然後以斜行自之，得\Tian{65025}，為同數。與左相消，得下\Tian{1;0元;14400}，開平方，得一百二十步，即半徑也。合問。}{Working: Separately one obtains the southward walk as the difference of altitude and hypotenuse, the oblique walk as the hypotenuse, and the radius as the base. So set up the celestial element as half the diameter of the city and multiply it by itself to make its square. Subtract one of the 2 walks from the other, leaving 225, and multiply it by itself, obtaining \(50{,}625\) as the square of the altitude. Add the 2 squares together, obtaining \(x^{2}+50{,}625\) as the square of the hypotenuse. (Set this aside on the left.) Then multiply the oblique walk by itself, obtaining \(65{,}025\) as the equal quantity. Cancel it against the left, obtaining the following expression, \(x^{2}=14{,}400\). Extract the square root, obtaining 120 bu, the radius. This agrees with the question.}
\Unit{ceyuan-021.17}{21.17}{或問：甲出南門東行，不知步數而立；乙出東門南行三十步，望見甲，斜行一百二步相㑹。問答同前。}{Someone asks: A goes out the south gate, walks an unknown number of bu east, and stands there. B goes out the east gate and walks 30 bu south, sights A, and walks 102 bu obliquely to meet A. The question and answer are the same as before.}
\Unit{ceyuan-021.18}{21.18}{法曰：二行相乘，四之於上，又加入斜行冪，為平實，得虚和一百三十八。}{Rule: Multiply the 2 walks together {\zhsmall [this edition: that is B's 30 and A's \(102-30=72\)]}, take 4 times the product, and place it above. Then add the square of the oblique walk for the dividend for square-root extraction. This gives 138 as the void leg sum.}
\Unit{ceyuan-021.19}{21.19}{草曰：别得斜步内減南行，為甲東行步也。此問以弦外容圓入之。以二行相減數乘乙南行三十步，得\Tian{2160}，又四之，得\Tian{8640}，為二直積也；又加入斜步冪\Tian{10404}，共得\Tian{19044}，即和冪也。平方而一，得一百三十八步，即虚和也。又加斜步，得二百四十步，即城徑也。合問。}{Working: Separately one obtains A's eastward walk by subtracting the southward walk from the oblique walk. This question comes under a circle contained outside the hypotenuse. Multiply the difference of the 2 walks by B's southward walk of 30 bu, obtaining \(2{,}160\), then take 4 times this, obtaining \(8{,}640\) as twice the rectangular product. Add the square of the oblique walk, \(10{,}404\), making \(19{,}044\) in all, the square of the leg sum. Extract the square root, obtaining 138 bu, the void leg sum. Then add the oblique walk, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-021.20}{21.20}{或問：乙出東門南行，不知步數而立；甲出南門東行七十二步，望見乙，斜行一百二步，與乙相㑹。問答同前。}{Someone asks: B goes out the east gate, walks an unknown number of bu south, and stands there. A goes out the south gate and walks 72 bu east, sights B, then walks 102 bu obliquely, and they meet. The question and answer are the same as before.}
\Unit{ceyuan-021.21}{21.21}{法曰：倍相減步，以乘倍東行，得數復以減於斜步冪，餘為實，平方而一，得較也。又以二行相減數乘倍東行，為平實；以較為從方；得勾。勾較共為長。又以斜步併入勾股共，即城徑。}{Rule: Double the difference of the walks and use it to multiply twice the eastward walk. Subtract the result from the square of the oblique walk, taking the remainder as the dividend. Extract the square root, obtaining the leg difference. Then multiply twice the eastward walk by the difference of the 2 walks for the dividend for square-root extraction. Take the leg difference as the appended coefficient. This gives the base. Add the base and the leg difference to make the longer leg. Then add the oblique walk to the base and altitude together. This is the diameter of the city.}
\Unit{ceyuan-021.22}{21.22}{草曰：别得二行相減餘\Tian{30}，為乙南行步也。以此數又減於甲東行，餘四十二步，即較也。乃以二行相減數\Tian{30}乘倍東行，得\Tian{4320}，為平實；以較為從；平方開，得四十八，即勾也。勾内加較，得九十步，即股也。勾股共得一百三十八，又加入斜步，共得二百四十步，即城徑也。合問。}{Working: Separately one obtains \(30\) as what remains when one of the 2 walks is subtracted from the other. This is B's southward walk. Subtract this in turn from A's eastward walk, leaving 42 bu, the leg difference. Now use the difference of the 2 walks, \(30\), to multiply twice the eastward walk, obtaining \(4{,}320\) as the dividend for square-root extraction. Take the leg difference as the appended coefficient. Extract the square root, obtaining 48, the base. Add the leg difference to the base, obtaining 90 bu, the altitude. The base and altitude add up to 138. Add the oblique walk, making 240 bu in all, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-021.23}{21.23}{或問：乙出南門東行，甲出東門南行，兩相望見。既而乙云：「我東行不及城徑一百六十八步。」甲云：「我南行不及城徑二百一十。」問答同前。}{Someone asks: B goes out the south gate and walks east. A goes out the east gate and walks south. They sight each other. Then B says, ``My eastward walk falls short of the diameter of the city by 168 bu.'' A says, ``My southward walk falls short of the diameter of the city by 210.'' The question and answer are the same as before.}
\Unit{ceyuan-021.24}{21.24}{法曰：半甲不及步，以自之為冪；半甲不及步内減云數差，以自之為冪；二冪相併，内却減差冪，為平實；二之乙不及，為益從；三步半虚法；得甲南行。}{Rule: Halve A's shortfall in bu and multiply it by itself for a square. Subtract the difference of the stated numbers from half of A's shortfall and multiply the result by itself for another square. Add the 2 squares together, then subtract the square of the difference for the dividend for square-root extraction. Take twice B's shortfall as the augmenting appended coefficient and \(3\tfrac{1}{2}\) bu as the empty divisor. This gives A's southward walk.}
\Unit{ceyuan-021.25}{21.25}{草曰：别得乙不及為虚勾半徑共，又為徑内減明勾也；甲不及為虛股半徑共，又為徑内減叀股也；又二云數相併，為虚和圓徑共也；云數相減，即虚較也。乃立天元一為甲南行，以減於甲不及步，又半之，得\Tian{-0.5元;105太}，為虚股也。虚股内減虚較，得\Tian{-0.5元;63太}，為虚勾。勾自之，得\Tian{0.25;-63元;3969}，為勾冪也；又股自之，得下式\Tian{0.25;-105元;11025}，為股冪也；二冪相併，得\Tian{0.5;-168元;14994}，為弦冪。{\zhsmall 寄左。}然後以天元加虚較，得\Tian{1元;42}，為乙東行；又加入天元甲南行，得\Tian{2元;42}，為虚弦。以自之，得\Tian{4;168元;1764}，為同數。與左相消，得\Tian{3.5;336;13230}，開平方，得三十步，即甲南行也。内加少步，即城徑也。合問。}{Working: Separately one obtains B's shortfall as the void base and radius together, and also as the diameter less the bright base. A's shortfall is the void altitude and radius together, and also the diameter less the zhuan altitude. Add the 2 stated numbers together, and they give the void leg sum and the diameter of the circle together. Subtract one from the other, and they give the void leg difference. So set up the celestial element as A's southward walk. Subtract it from A's shortfall and halve the result, obtaining \(-0.5x+105\) as the void altitude. Subtract the void leg difference from the void altitude, obtaining \(-0.5x+63\) as the void base. Multiply the base by itself, obtaining \(0.25x^{2}-63x+3{,}969\) as the square of the base, and the altitude by itself, obtaining the following expression, \(0.25x^{2}-105x+11{,}025\), as the square of the altitude. Add the 2 squares together, obtaining \(0.5x^{2}-168x+14{,}994\) as the square of the hypotenuse. (Set this aside on the left.) Then add the void leg difference to the celestial element, obtaining \(x+42\) as B's eastward walk. Add the celestial element, A's southward walk, to it, obtaining \(2x+42\) as the void hypotenuse. Multiply it by itself, obtaining \(4x^{2}+168x+1{,}764\) as the equal quantity. Cancel it against the left, obtaining \(3.5x^{2}+336x=13{,}230\). Extract the square root, obtaining 30 bu, A's southward walk. Add the shortfall to it, and this is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-022.1}{22.1}{或問：丙出南門直行，甲出東門直行，兩相望見。既而丙云：「我行少於城徑一百五步。」甲云：「我行少於城徑二百二十四步。」問答同前。}{Someone asks: C goes out the south gate and walks straight on. A goes out the east gate and walks straight on. They sight each other. Then C says, ``I walked 105 bu less than the diameter of the city.'' A says, ``I walked 224 bu less than the diameter of the city.'' The question and answer are the same as before.}
\Unit{ceyuan-022.2}{22.2}{法曰：二少歩相乘訖，又自乗為實；六之共步，乘云數相乘數，為益從；十八之云數相乘數，於上；又三之共步自乘，加上位，内復減丙少步冪、甲少步冪，為從亷；四十八之共步，為益二亷；六十三步，常法；翻法開三乗方，得一百二十步，即半徑。}{Rule: Once the 2 shortfalls have been multiplied together, multiply the result by itself for the dividend. Take 6 times the sum in bu and use it to multiply the product of the stated numbers for the augmenting appended coefficient. Place 18 times the product of the stated numbers above. Then take 3 times the sum in bu and multiply it by itself. Add this to the upper position, then subtract the square of C's shortfall and the square of A's shortfall from it for the appended edge coefficient. Take 48 times the sum in bu as the augmenting second edge coefficient, and 63 bu as the constant divisor. Extract the root of the third-multiplication power by the reversal method, obtaining 120 bu, the radius.}
\Unit{ceyuan-022.3}{22.3}{草曰：别得云數共，減於倍城徑，為甲丙共數；又云數相減，即皇極差，亦為甲行不及丙行數。立天元一為半城徑，以三之，副置二位：上位減丙少步，得\Tian{3元;-105}，為皇極股也；下位減甲少步，得\Tian{3元;-224}，為皇極勾也。勾股相乘，得\Tian{9;-987元;23520}，以天元除之，得\Tian{9元;-987;23520}，為弦也。弦自之，得\Tian{81;-17766元;1397529;-46428480;553190400}，為弦冪{\zhsmall 寄左}。然後以股自之，得下\Tian{9;-630;11025}，為股冪，於上；又以勾自之，得\Tian{9;-1344;50176}，為勾冪，併以加入上位，得\Tian{18;-1974元;61201}，為同數，與左相消，得\Tian{-63;15792;-1336328;46428480;553190400}，翻法開三乘方，得一百二十步，即半城徑也。合問。}{Working: Separately one obtains the total for A and C by subtracting the sum of the stated numbers from twice the diameter of the city. Subtracting one stated number from the other gives the imperial-pole leg difference, which is also the amount by which A's walk falls short of C's. Set up the celestial element as half the diameter of the city, triple it, and set it out in duplicate in 2 positions. Subtract C's shortfall from the upper position, obtaining \(3x-105\) as the imperial-pole altitude. Subtract A's shortfall from the lower position, obtaining \(3x-224\) as the imperial-pole base. Multiply the base and altitude together, obtaining \(9x^{2}-987x+23{,}520\), and divide it by the celestial element, obtaining \(9x-987+23{,}520x^{-1}\) as the hypotenuse. Multiply the hypotenuse by itself, obtaining \(81x^{2}-17{,}766x+1{,}397{,}529-46{,}428{,}480x^{-1}+553{,}190{,}400x^{-2}\) as the square of the hypotenuse (set this aside on the left). Then multiply the altitude by itself, obtaining the following expression, \(9x^{2}-630x+11{,}025\), as the square of the altitude, and place it above. Multiply the base by itself, obtaining \(9x^{2}-1{,}344x+50{,}176\) as the square of the base, and add it to the upper position, obtaining \(18x^{2}-1{,}974x+61{,}201\) as the equal quantity. Cancel it against the left, obtaining \(-63x^{2}+15{,}792x-1{,}336{,}328+46{,}428{,}480x^{-1}=553{,}190{,}400x^{-2}\). Extract the root of the third-multiplication power by the reversal method, obtaining 120 bu, the radius. This agrees with the question.}
\Unit{ceyuan-022.4}{22.4}{或問：甲出東門直行，丙出南門直行，各不知步數而立。乙望見甲，就甲斜行了二百八十九步，與甲相㑹。其二直行共一百五十一步。問答同前。}{Someone asks: A goes out the east gate and walks straight on, and C goes out the south gate and walks straight on. Each walks an unknown number of bu and stands there. B {\zhsmall [this edition: it is C, who went out of the south gate]} sights A, then walks 289 bu obliquely toward A, and they meet. The 2 straight walks total 151 bu. The question and answer are the same as before.}
\Unit{ceyuan-022.5}{22.5}{法曰：斜冪内減共步冪，為平實；倍共步，内減斜步，為從；一，常法。得徑。}{Rule: Subtract the square of the total walk from the square of the oblique walk for the dividend for square-root extraction. Double the total walk and subtract the oblique walk from it for the appended coefficient. Take 1 as the constant divisor. This gives the diameter.}
\Unit{ceyuan-022.6}{22.6}{草曰：别得共數、城徑併，即皇極和也。立天元一為圓徑，加共步，得\Tian{1元;151}，為皇極和。以自之，得\Tian{1;302元;22801}，於上。以斜行冪\Tian{83521}減上位，餘\Tian{1;302元;-60720}，為二直積{\zhsmall 寄左}。然後以天元乘斜步，得\Tian{289;0太}，與左相消，得\Tian{1;13;60720}，開平方，得二百四十步，即城徑也。合問。}{Working: Separately one obtains the imperial-pole leg sum by adding the total walk and the diameter of the city together. Set up the celestial element as the diameter of the circle and add the total walk, obtaining \(x+151\) as the imperial-pole leg sum. Multiply it by itself, obtaining \(x^{2}+302x+22{,}801\), and place it above. Subtract the square of the oblique walk, \(83{,}521\), from the upper position, leaving \(x^{2}+302x-60{,}720\) as twice the rectangular product (set this aside on the left). Then multiply the oblique walk by the celestial element, obtaining \(289x\). Cancel it against the left, obtaining \(x^{2}+13x=60{,}720\). Extract the square root, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-022.7}{22.7}{或問：甲出東門直行，乙出東門南行，丙出南門直行，丁出南門東行，各不知步數而立。四人遥相望，悉與城叅相直。只云甲丙共行了一百五十一步，乙丁立處相距一百二步。又云丙直行步多於甲直行步。問答同前。}{Someone asks: A goes out the east gate and walks straight on. B goes out the east gate and walks south. C goes out the south gate and walks straight on. D goes out the south gate and walks east. Each walks an unknown number of bu and stands there. The four look at each other from afar, all in one line with the city. They say only that A and C have walked 151 bu in all and that B and D stand 102 bu apart. They also say that C's straight walk is longer than A's. The question and answer are the same as before.}
\Unit{ceyuan-022.8}{22.8}{法曰：共步、距步相減，得數，自之，於上；以共步為冪，内減上，為平實；二之距步，内減共步距步差，為從；一步，虚法。得城徑。}{Rule: Subtract the distance apart from the total walk, multiply the result by itself, and place it above. Square the total walk and subtract the upper position from it for the dividend for square-root extraction. Double the distance apart and subtract the difference between the total walk and the distance apart from it for the appended coefficient. Take 1 bu as the empty divisor. This gives the diameter of the city.}
\Unit{ceyuan-022.9}{22.9}{草曰：别得共步得城徑，即皇極和也；相距步，即虚弦也；皇極和内減虚弦，即皇極弦也；又共步距步差\Tian{49}，即皇極弦内減城徑也{\zhsmall 此名旁差}。乃立天元一為城徑，加共步，得\Tian{1元;151}，為皇極和也。以自之，得\Tian{1;302元;22801}，於上。以共步距步差\Tian{49}加天元，得\Tian{1元;49}，為皇極弦也。以自之，得下式\Tian{1;98元;2401}，減上位，餘得\Tian{204;20400太}，為二直積{\zhsmall 寄左}。然後以天元徑乘皇極弦，得\Tian{1;49元}，為同數，與左相消，得\Tian{1;-155;20400}，開平方，得二百四十步，即城徑也。合問。}{Working: Separately one obtains the total walk together with the diameter of the city as the imperial-pole leg sum. The distance apart is the void hypotenuse itself. Subtract the void hypotenuse from the imperial-pole leg sum, and this is the imperial-pole hypotenuse. The difference between the total walk and the distance apart, \(49\), is also what remains when the diameter of the city is subtracted from the imperial-pole hypotenuse (this is called the adjacent difference). So set up the celestial element as the diameter of the city and add the total walk, obtaining \(x+151\) as the imperial-pole leg sum. Multiply it by itself, obtaining \(x^{2}+302x+22{,}801\), and place it above. Add the difference between the total walk and the distance apart, \(49\), to the celestial element, obtaining \(x+49\) as the imperial-pole hypotenuse. Multiply it by itself, obtaining the following expression, \(x^{2}+98x+2{,}401\), and subtract it from the upper position, leaving \(204x+20{,}400\) as twice the rectangular product (set this aside on the left). Then multiply the imperial-pole hypotenuse by the celestial element for the diameter, obtaining \(x^{2}+49x\) as the equal quantity. Cancel it against the left, obtaining \(x^{2}-155x=20{,}400\). Extract the square root, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-022.10}{22.10}{或問：甲出南門東行，不知步數而立。乙出東門南行，望見甲，復就甲斜行，與甲相㑹。乙通計行了一百三十二步，其乙南行步不及斜行七十二步，其甲東行多於乙南行。問答同前。}{Someone asks: A goes out the south gate, walks an unknown number of bu east, and stands there. B goes out the east gate and walks south, sights A, then walks obliquely toward A, and they meet. B walks 132 bu in all. B's southward walk falls 72 bu short of the oblique walk, and A's eastward walk is longer than B's southward walk. The question and answer are the same as before.}
\Unit{ceyuan-022.11}{22.11}{法曰：倍不及步，在地；以不及步減通步，以乗之，為實；以四之不及步為法。得乙南行三十步。}{Rule: Double the shortfall in bu and put it on the counting surface. Subtract the shortfall from the total walk and multiply what is on the counting surface by the result for the dividend. Take 4 times the shortfall as the divisor. This gives B's southward walk of 30 bu.}
\Unit{ceyuan-022.12}{22.12}{草曰：别得乙南行，即叀股也；以減通步，即虚弦也；以減不及步，即虚較也；其不及步，即甲東行也。立天元一為乙南行，置不及步，以天元乘之，又四之，得\Tian{288元}，為二直積{\zhsmall 寄左}。然後倍不及步，以為弦較和，於上\Tian{144}；以不及步減通步，得\Tian{60}，為弦較較；以乗上位，得\Tian{8640太}，為同數，與左相消，得\Tian{288;8640}，上法下實，得三十步，為乙南行也。餘各以數求之。}{Working: Separately one obtains B's southward walk as the zhuan altitude itself. Subtract it from the total walk, and what is left is the void hypotenuse. Subtract it from the shortfall, and what is left is the void leg difference. The shortfall itself is A's eastward walk. Set up the celestial element as B's southward walk. Set out the shortfall and multiply it by the celestial element, then take 4 times the result, obtaining \(288x\) as twice the rectangular product (set this aside on the left). Then double the shortfall for the sum of the hypotenuse and the leg difference, and place it above as \(144\). Subtract the shortfall from the total walk, obtaining \(60\) as the difference of the hypotenuse and the leg difference. Multiply the upper position by it, obtaining \(8{,}640\) as the equal quantity. Cancel it against the left, obtaining \(288x=8{,}640\). The upper is the divisor and the lower the dividend, giving 30 bu for B's southward walk. Find each of the remaining quantities from the numbers.}
\Unit{ceyuan-022.13}{22.13}{又法：别得通行步，為兩个乙南行、一个甲東行共也；其不及步，即東行步也。云步相併，即兩个虚弦；相減，即兩个乙南行也。}{Another rule: Separately one obtains the total walk as B's southward walk taken twice and A's eastward walk taken once, added together. The shortfall itself is the eastward walk. Add the stated walks together, and the result is twice the void hypotenuse. Subtract one from the other, and the result is twice B's southward walk.}
\Unit{ceyuan-022.14}{22.14}{或問：甲出南門東行，不知步數而立。乙出東門南行，望見甲，復斜行，與甲相㑹。二人共行了二百四步。又云：甲行不及乙一百三十二。{\zhsmall 按：甲不及乙六十步，非一百三十二步，當云甲行不及共步，方合。}問答同前。}{Someone asks: A goes out the south gate, walks east for an unknown number of bu, and stops. B goes out the east gate and walks south, sights A, then takes an oblique walk and meets A. The two have walked 204 bu together. It is also said that A's walk falls short of B's by 132. [Siku editors: A falls short of B by 60 bu, not 132 bu. It should say that A's walk falls short of the total walk. Only then does it agree.] The question and answer are the same as before.}
\Unit{ceyuan-022.15}{22.15}{法曰：别得二行共，即兩个虛弦也；其不及步，即乙南行與一虚弦共也。置不及步，内減一弦，餘三十步，即乙南行也。以乙南行反以減虚弦，餘七十二步，即甲東行也。以乙南行減甲東行，餘即虚較也。此問無草。}{Rule: Separately we find that the sum of the two walks is two void hypotenuses, and the shortfall in bu is the sum of B's southward walk and one void hypotenuse. Set out the shortfall in bu and subtract one hypotenuse from it. The remainder, 30 bu, is B's southward walk. Next turn around and subtract B's southward walk from the void hypotenuse. The remainder, 72 bu, is A's eastward walk. Subtract B's southward walk from A's eastward walk, and the remainder is the void leg difference. This problem has no working.}
\Unit{ceyuan-022.16}{22.16}{按：右二問語若淺近，然以發明加減乘除相通之義，最為深切。集中倣此者，可類推之。}{[Siku editors: The two problems above look plain and simple in their wording, yet in bringing out the principle by which addition, subtraction, multiplication, and division connect with one another, they are most profound and incisive. You can work out others in the collection modeled on these by analogy.]}
\Unit{ceyuan-022.17}{22.17}{或問：乙出東門南行，甲出西門南行，甲望見乙，斜行五百一十步，相㑹。乙云：「我南行少於城徑二百一十步。」問答同前。}{Someone asks: B goes out the east gate and walks south, and A goes out the west gate and walks south. A sights B, takes an oblique walk of 510 bu, and meets B. B says, ``My southward walk is 210 bu less than the diameter of the city.'' The question and answer are the same as before.}
\Unit{ceyuan-022.18}{22.18}{法曰：少步冪為平實；四斜步，内減二少步，為益從；五步，常法。得乙南行。}{Rule: Take the square of the shortfall in bu as the dividend for square-root extraction. Subtract twice the shortfall in bu from 4 times the oblique walk in bu for the augmenting appended coefficient. The constant divisor is 5 bu. This gives B's southward walk.}
\Unit{ceyuan-022.19}{22.19}{草曰：别得少步為徑内減叀股。立天元一為乙南行，以二之，減於倍斜行步，得\Tian{-2元;1020}，為梯底也。以二之天元乘之，得\Tian{-4;2040元}，為徑冪{\zhsmall 寄左}。再置天元，加少步，得下式\Tian{1元;210}，為城徑，以自之，得\Tian{1;420元;44100}，與左相消，得\Tian{-5;1620元;44100}，開平方，得三十步，即乙南行也。加少步，即城徑也。合問。}{Working: Separately one obtains that the shortfall in bu is the diameter less the zhuan altitude. Set up the celestial element as B's southward walk. Double it and subtract it from twice the oblique walk in bu, obtaining \(-2x+1{,}020\), the trapezoid bottom. Multiply it by twice the celestial element, obtaining \(-4x^{2}+2{,}040x\), the square of the diameter (set this aside on the left). Again set out the celestial element and add the shortfall in bu, obtaining the following expression, \(x+210\), the diameter of the city. Multiply it by itself, obtaining \(x^{2}+420x+44{,}100\), and cancel it against the left, obtaining \(-5x^{2}+1{,}620x=44{,}100\). Extract the square root, obtaining 30 bu, which is B's southward walk. Add the shortfall in bu, and that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-022.20}{22.20}{或問：乙出南門東行，甲出北門東行，甲望見乙，斜行二百七十二步，與乙相㑹。乙云：「我東行不及城徑一百六十八步。」問答同前。}{Someone asks: B goes out the south gate and walks east, and A goes out the north gate and walks east. A sights B, takes an oblique walk of 272 bu, and meets B. B says, ``My eastward walk falls short of the diameter of the city by 168 bu.'' The question and answer are the same as before.}
\Unit{ceyuan-022.21}{22.21}{法曰：以不及步冪之為實；四斜，内減二之不及步，為虚從；五，常法；平實開，得乙東行七十二。}{Rule: Square the shortfall in bu for the dividend. Subtract twice the shortfall in bu from 4 times the oblique walk for the empty appended coefficient. The constant divisor is 5. Extract the square root with this dividend, obtaining 72 for B's eastward walk.}
\Unit{ceyuan-022.22}{22.22}{草曰：别得不及步，為城徑減明勾也。立天元一為乙東行，以倍之，減於二之斜行步，得下\Tian{-2元;544}，為梯底也。倍天元乘之，得\Tian{-4;1088元}，為徑冪{\zhsmall 寄左}。再置天元，加不及步，得\Tian{1元;168}，為城徑，以自之，得\Tian{1;336元;28224}，為同數，與左相消，得\Tian{-5;752;28224}，開平方，得七十二步，即乙東行也。加入少步，即城徑也。合問。}{Working: Separately one obtains that the shortfall in bu is the diameter of the city less the bright base. Set up the celestial element as B's eastward walk. Double it and subtract it from twice the oblique walk in bu, obtaining the following expression, \(-2x+544\), the trapezoid bottom. Multiply it by twice the celestial element, obtaining \(-4x^{2}+1{,}088x\), the square of the diameter (set this aside on the left). Again set out the celestial element and add the shortfall in bu, obtaining \(x+168\), the diameter of the city. Multiply it by itself, obtaining \(x^{2}+336x+28{,}224\), the equal quantity. Cancel it against the left, obtaining \(-5x^{2}+752x=28{,}224\). Extract the square root, obtaining 72 bu, which is B's eastward walk. Add the shortfall in bu, and that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-022.23}{22.23}{或問：乙出南門東行，丁出東門南行，却有甲、丙二人共在西北隅，甲向東行，丙向南行。四人遥相望見，俱與城叅相直。既而相㑹。甲云：「我多乙二百四十八步。」丙云：「我多於丁五百七十步。」問答同前。}{Someone asks: B goes out the south gate and walks east, and D goes out the east gate and walks south. Meanwhile, A and C are both at the northwest corner. A walks east, and C walks south. All four sight one another from a distance, all in one line with the city. Then they meet. A says, ``I walked 248 bu more than B.'' C says, ``I walked 570 bu more than D.'' The question and answer are the same as before.}
\Unit{ceyuan-022.24}{22.24}{法曰：二多步相乗，為平實；併二多步而半之，為從；七分半，常法。得城徑。}{Rule: Multiply the two excesses in bu together for the dividend for square-root extraction. Add the two excesses and halve their sum for the appended coefficient. The constant divisor is 0.75. This gives the diameter of the city.}
\Unit{ceyuan-022.25}{22.25}{草曰：别得甲多步，為大勾内減明勾也；丙多步，為大股内少叀股也。又乙東行得一虚勾為半徑，丁南行得一虚股為半徑。又二多數相併，得\Tian{818}，為大和内少虚弦也。又二多數相減，餘\Tian{322}，為兩个角差。又甲多步内減半徑，即勾方差也；丙多步内減半徑，即股方差也。立天元一為城徑，以半之，減於甲多步，得\Tian{-0.5元;248}，為勾方差；又以半徑減於丙多步，得\Tian{-0.5;570太}，為股方差。二差相乘，得\Tian{0.25;-409;141360}，為徑冪{\zhsmall 寄左}。然後以天元冪與左相消，得下式\Tian{0.75;409;141360}，開平方，得二百四十步，即城徑也。合問。}{Working: Separately one obtains that A's excess in bu is the great base less the bright base, and C's excess in bu is the great altitude less the zhuan altitude. Also, B's eastward walk with one void base makes the radius, and D's southward walk with one void altitude makes the radius. Also, add the two excesses together, obtaining \(818\), the great leg sum less the void hypotenuse. Subtract one excess from the other, leaving \(322\), twice the corner difference. Also, subtract the radius from A's excess in bu, and that is the base--square difference; subtract the radius from C's excess in bu, and that is the altitude--square difference. Set up the celestial element as the diameter of the city. Halve it and subtract it from A's excess in bu, obtaining \(-0.5x+248\), the base--square difference. Then subtract the radius from C's excess in bu, obtaining \(-0.5x+570\), the altitude--square difference. Multiply the two differences together, obtaining \(0.25x^{2}-409x+141{,}360\), the square of the diameter (set this aside on the left). Then cancel the square of the celestial element against the left, obtaining the following expression, \(0.75x^{2}+409x=141{,}360\). Extract the square root, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-022.26}{22.26}{或問：甲、丙二人俱在西北隅，甲向東行，丙向南行；又乙出南門東行，丁出東門南行，各不知步數而立。四人遥相望見，悉與城叅相直。既而相㑹。甲云：「我與乙共行了三百九十二步。」丙云：「我與丁共行六百三十步。」問答同前。}{Someone asks: A and C are both at the northwest corner. A walks east, and C walks south. B goes out the south gate and walks east, and D goes out the east gate and walks south, each stopping after an unknown number of bu. All four sight one another from a distance, all in one line with the city. Then they meet. A says, ``B and I walked 392 bu together.'' C says, ``D and I walked 630 bu together.'' The question and answer are the same as before.}
\Unit{ceyuan-022.27}{22.27}{法曰：甲乙共自之為冪，丙丁共自之為冪，二冪又相乘，為三乘方實。甲乙共自之為冪，以丙丁共乘之，於上；又以丙丁共自之為冪，以甲乙共乘之，加上位，為益從。甲乙共自之為冪，丙丁共自之為冪，併，以七分半乘之，於上；又以甲乙共乘丙丁共，得數，減上位，為第一益亷。併二共數，以七分半乘之，為第二亷。以七分半自之，得五分六釐二毫五絲，於上位；以一步内減上位，餘四分三釐七毫五絲，為虚隅。得城徑。}{Rule: Multiply the total for A and B by itself to make a square, and multiply the total for C and D by itself to make a square. Multiply the two squares together for the dividend for the third-multiplication power. Multiply the total for A and B by itself to make a square, multiply it by the total for C and D, and place it above. In turn, multiply the total for C and D by itself to make a square, multiply it by the total for A and B, and add it to the upper position for the augmenting appended coefficient. Multiply the total for A and B by itself to make a square, and the total for C and D by itself to make a square. Add the squares together, multiply their sum by 0.75, and place it above. Then multiply the totals for A and B and for C and D together and subtract the result from the upper position for the first augmenting edge coefficient. Add the two totals and multiply their sum by 0.75 for the second edge coefficient. Multiply 0.75 by itself, obtaining 0.5625, and place it above. Subtract the upper position from 1 bu, leaving 0.4375 for the empty corner coefficient. This gives the diameter of the city.}
\Unit{ceyuan-022.28}{22.28}{草曰：别得甲為大勾，乙為明勾，丙為大股，丁為叀股也。甲乙共内減半徑，即是黄長弦也；丙丁共内減半徑，即黄廣弦也。黄長弦、黄廣弦二數相減，餘為兩个皇極差也。乃立天元為城徑，半之，副置二位：上以減於甲乙共數，得\Tian{-0.5;392太}，即黄長弦也；以自之，得\Tian{0.25;-392元;153664}，為黄長弦冪也；内減天元一冪，餘得下式\Tian{-0.75;-392元;153664}，為勾方差冪也。下位以減於丙丁共，得下式\Tian{-0.5;630太}，即黄廣弦也；以自之，得\Tian{0.25;-630元;396900}，為黄廣弦冪也；内減天元一冪，餘得\Tian{-0.75;-630元;396900}，為股方差冪也。再以勾方差冪、股方差冪相乘，得\Tian{0.5625;766.5;-165963;-252393120;60989241600}，為徑冪{\zhsmall 寄左}。然後以天元為冪，又以冪自之，與左相消，得下式\Tian{0.4375;-766.5;165963;252393120;60989241600}，開三乘方，得二百四十步，即城徑也。合問。}{Working: Separately one obtains that A's walk is the great base, B's the bright base, C's the great altitude, and D's the zhuan altitude. Subtract the radius from the total for A and B, and that is the yellow-length hypotenuse. Subtract the radius from the total for C and D, and that is the yellow-breadth hypotenuse. Subtract one of these two hypotenuses from the other, leaving twice the imperial-pole leg difference. Now set up the celestial element as the diameter of the city, halve it, and set it out in duplicate. Subtract the upper position from the total for A and B, obtaining \(-0.5x+392\), which is the yellow-length hypotenuse. Multiply it by itself, obtaining \(0.25x^{2}-392x+153{,}664\), the square of the yellow-length hypotenuse. Subtract the square of the celestial element from it, leaving the following expression, \(-0.75x^{2}-392x+153{,}664\), the square of the base--square difference. Subtract the entry in the lower position from the total for C and D, obtaining the following expression, \(-0.5x+630\), the yellow-breadth hypotenuse. Multiply it by itself, obtaining \(0.25x^{2}-630x+396{,}900\), the square of the yellow-breadth hypotenuse. Subtract the square of the celestial element from it, leaving \(-0.75x^{2}-630x+396{,}900\), the square of the altitude--square difference. Then multiply the squares of the base--square difference and the altitude--square difference together, obtaining \(0.5625x^{4}+766.5x^{3}-165{,}963x^{2}-252{,}393{,}120x+60{,}989{,}241{,}600\), the square of the diameter {\zhsmall [this edition: it is the fourth power of the diameter]} (set this aside on the left). Then square the celestial element, multiply that square by itself, and cancel it against the left, obtaining the following expression, \(0.4375x^{4}-766.5x^{3}+165{,}963x^{2}+252{,}393{,}120x=60{,}989{,}241{,}600\). Extract the root of the third-multiplication power, obtaining 240 bu, which is the diameter of the city. This agrees with the question.}
\UnitEnd{ceyuan-022.29}{22.29}{測圓海鏡卷七}{Sea Mirror of Circle Measurements, Volume 7}
\Chapter{9}{卷八}{Volume 8. The Bright and Zhuan Triangles, the Last 16 Questions}{Volume 8. The Bright and Zhuan Triangles, the Last 16 Questions}{Volume 8. The Bright and Zhuan Triangles, the Last 16 Questions}
\Unit{ceyuan-023.1}{23.1}{《欽定四庫全書》 《測圓海鏡》卷八 元·李冶撰}{Imperially Commissioned Complete Library of the Four Treasuries. Sea Mirror of Circle Measurements, Volume 8. Written by Li Ye of the Yuan.}
\UnitHead{ceyuan-023.2}{23.2}{明叀後一十六問}{Bright and Zhuan: The Last 16 Questions}
\Unit{ceyuan-023.3}{23.3}{或問：出南門向東有槐樹一株，出東門向南有柳樹一株。丙、丁俱出南門，丙直行，丁往至槐樹下；甲、乙俱出東門，甲直行，乙往至柳樹下。四人遥相望見，各不知所行步數，只云丙、丁共行了二百七步，甲、乙共行四十六步，又云甲、丙立處相距二百八十九步。問答同前。}{Someone asks: Out the south gate to the east stands a pagoda tree, and out the east gate to the south stands a willow. C and D both go out the south gate. C walks straight on, and D goes to the foot of the pagoda tree. A and B both go out the east gate. A walks straight on, and B goes to the foot of the willow. The four sight one another from a distance. How many bu each has walked is not known. They say only that C and D have walked 207 bu together and A and B have walked 46 bu together. They also say that the places where A and C stand are 289 bu apart. The question and answer are the same as before.}
\Unit{ceyuan-023.4}{23.4}{法曰：以二共相減數，又以減距數為實，二為法，得平勾。}{Rule: Take the difference of the two totals and subtract it from the distance for the dividend. The divisor is 2. This gives the level base.}
\Unit{ceyuan-023.5}{23.5}{草曰：識别得丙丁共即明和也，甲乙共即叀和也，相距步即極弦也。二共相併，即極弦内少个虚黄也，又為極和内少个虚和也；二共相減，餘為平勾髙股差也，又為虚差極差共也，又為通差内減極差也。立天元為平勾，加入二共相減數，得\Tian{1元;161}，為髙弦；又加天元，得\Tian{2元;161}，為極弦{\zhsmall 寄左}。以相距步二百八十九與左相消，得\Tian{2;128}，上法下實，如法得六十四，即平勾也。以二共相減數加平匀，得二百二十五，為髙股；復以平勾乘之，得一萬四千四百步，開平方，得一百二十步，即城半徑也。合問。}{Working: By identification we find that the total of C and D is the bright leg sum, the total of A and B is the zhuan leg sum, and the distance between them in bu is the pole hypotenuse. Adding the two totals together gives the pole hypotenuse less one void yellow square, and also the pole leg sum less one void leg sum. Subtracting the two totals leaves the difference between the level base and the high altitude, which is also the sum of the void leg difference and the pole leg difference, and also the through leg difference less the pole leg difference. Set up the celestial element as the level base and add the difference of the two totals to get \(x+161\) as the high hypotenuse {\zhsmall [this edition: the calculation gives the high altitude, \(64+161=225\)]}. Add the celestial element again to get \(2x+161\) as the pole hypotenuse (set aside on the left). Cancel the distance of 289 bu between them against the left to get \(2x=128\). The upper is the divisor, the lower the dividend, and dividing by the divisor gives 64, which is the level base. Add the difference of the two totals to the level base to get 225 as the high altitude. Multiply this again by the level base to get 14,400 bu, and extract the square root to get 120 bu, which is the radius of the city. This agrees with the question.}
\Unit{ceyuan-023.6}{23.6}{又法：二共數併，以減相距數，餘者半為泛率；以泛率加丙丁共為長，以泛率加甲乙共為闊，長闊相乘為平方實，得半徑。}{Another rule: Add the two totals and subtract their sum from the distance apart. Halve the remainder for the provisional rate. Add the provisional rate to the total for C and D for the length, and to the total for A and B for the breadth. Multiply the length and breadth together for the dividend for square-root extraction. This gives the radius.}
\Unit{ceyuan-023.7}{23.7}{草曰：置極弦，内減二共併數，餘三十六步，即虚黄也。半之，副置二位：上以加明和，得二百二十五步，為髙股也；下以加叀和，得六十四步，為平勾也。二位相乘，得一萬四千四百步，開平方，得一百二十步，即半徑也。合問。}{Working: Set out the pole hypotenuse and subtract the sum of the two totals from it, leaving 36 bu, which is the side of the void yellow square. Halve it and set it out in duplicate. Add the upper position to the bright leg sum, obtaining 225 bu, the high altitude. Add the lower position to the zhuan leg sum, obtaining 64 bu, the level base. Multiply the two entries together, obtaining 14,400 bu. Extract the square root, obtaining 120 bu, which is the radius. This agrees with the question.}
\Unit{ceyuan-023.8}{23.8}{或問：依前見丙丁共二百七步，甲乙共四十六步，又云二樹相去一百二步。問答同前。}{Someone asks: As before, the total for C and D is given as 207 bu and that for A and B as 46 bu. It is also said that the two trees are 102 bu apart. The question and answer are the same as before.}
\Unit{ceyuan-023.9}{23.9}{法曰：以甲乙共乘樹相去步，得數，又以自之，為平實；從空；併二共數為冪於上，内減甲乙共自之數、丙丁共自之數{\zhsmall 按：或云二共數相乘倍之，亦同。}，為益隅；得叀弦。}{Rule: Multiply the distance between the trees in bu by the total for A and B, then multiply the result by itself for the dividend for square-root extraction. The appended coefficient is empty. Square the sum of the two totals and place it above. Subtract from it the total for A and B multiplied by itself and the total for C and D multiplied by itself [Siku editors: One could also say to multiply the two totals together and double the result. It is the same], for the augmenting corner coefficient. This gives the zhuan hypotenuse.}
\Unit{ceyuan-023.10}{23.10}{草曰：識别得兩樹相去步即虚弦也，餘數具前。立天元一為叀弦，置明和，以天元乘之，合叀和除，不除，便以\Tian{207元}為明弦也{\zhsmall 内帶叀和分母}。乃置虚弦，以分母叀和乘之，得\Tian{4692太}，加入明弦，得\Tian{207元;4692}，為極股也，内帶叀和分母。以自之，得下式\Tian{42849;1942488元;22014864}，為極股冪{\zhsmall 内寄叀和羃為分母}。又以天元加虚弦，得\Tian{1元;102}，為極勾；以自之，得\Tian{1;204元;10404}；又以叀和冪\Tian{2116}乘之，得\Tian{2116;431664元;22014864}，為勾冪也。勾股相併，得\Tian{44965;2374152元;44029728}，為兩積一較冪也，内有叀和冪分母{\zhsmall 寄左}。然後置明弦\Tian{207元}於上，以叀和乘天元，得\Tian{46元}，加上位，得\Tian{253元}，為二弦併；又置虚弦，以叀和乘之，得\Tian{4692太}，併入上位，得下式\Tian{253元;4692}，為極弦；以自之，得\Tian{64009;2374152元;22014864}，為同數。與左相消，得\Tian{19044;0元;22014864}，開平方，得三十四步，即叀弦也。}{Working: By identification one obtains that the distance between the two trees in bu is the void hypotenuse. All the other quantities are as before. Set up the celestial element as the zhuan hypotenuse. Set out the bright leg sum and multiply it by the celestial element. It should be divided by the zhuan leg sum; without dividing, simply take \(207x\) as the bright hypotenuse (carrying the zhuan leg sum denominator within). Now set out the void hypotenuse and multiply it by the zhuan leg sum denominator, obtaining \(4{,}692\). Add it to the bright hypotenuse, obtaining \(207x+4{,}692\), the pole altitude, carrying the zhuan leg sum denominator within. Multiply it by itself, obtaining the following expression, \(42{,}849x^{2}+1{,}942{,}488x+22{,}014{,}864\), the square of the pole altitude (with the square of the zhuan leg sum retained within as denominator). Also add the void hypotenuse to the celestial element, obtaining \(x+102\), the pole base. Multiply it by itself, obtaining \(x^{2}+204x+10{,}404\), then multiply it by the square of the zhuan leg sum, \(2{,}116\), obtaining \(2{,}116x^{2}+431{,}664x+22{,}014{,}864\), the square of the base. Add the base and altitude squares together, obtaining \(44{,}965x^{2}+2{,}374{,}152x+44{,}029{,}728\), twice the product plus one square of the leg difference, with the square of the zhuan leg sum as denominator within (set this aside on the left). Then set out the bright hypotenuse, \(207x\), above. Multiply the celestial element by the zhuan leg sum, obtaining \(46x\), and add it to the upper position, obtaining \(253x\), the two hypotenuses added together. Again set out the void hypotenuse and multiply it by the zhuan leg sum, obtaining \(4{,}692\). Add it to the upper position, obtaining the following expression, \(253x+4{,}692\), the pole hypotenuse. Multiply it by itself, obtaining \(64{,}009x^{2}+2{,}374{,}152x+22{,}014{,}864\), the equal quantity. Cancel it against the left, obtaining \(19{,}044x^{2}=22{,}014{,}864\). Extract the square root, obtaining 34 bu, which is the zhuan hypotenuse.}
\Unit{ceyuan-023.11}{23.11}{又法：以樹相去步自之，又以甲乙共乘之，為平實；從空；倍丙丁共，為虚隅；得叀弦。}{Another rule: Multiply the distance between the trees in bu by itself, then multiply it by the total for A and B for the dividend for square-root extraction. The appended coefficient is empty. Double the total for C and D for the empty corner coefficient. This gives the zhuan hypotenuse.}
\Unit{ceyuan-023.12}{23.12}{草曰：立天元一為叀弦，依前術求得明弦\Tian{207元}，便以為皇極勾弦差也{\zhsmall 内帶叀和分母}。以天元叀弦便為皇極股弦差，以乘之，又倍之，得\Tian{414;0元}，為虚弦冪{\zhsmall 内有叀和分母，寄左}。然後以虚弦自之，又以分母\Tian{46}乘之，得四十七萬八千五百八十四，為同數。與左相消，得\Tian{414;0;478584}，開平方，得三十四步，即叀弦也。合問。}{Working: Set up the celestial element as the zhuan hypotenuse. Follow the previous procedure to find the bright hypotenuse, \(207x\), and simply take it as the difference of the imperial-pole base and hypotenuse (carrying the zhuan leg sum denominator within). Simply take the celestial element, the zhuan hypotenuse, as the difference of the imperial-pole altitude and hypotenuse. Multiply by it and double the result, obtaining \(414x^{2}\), the square of the void hypotenuse (with the zhuan leg sum denominator within; set this aside on the left). Then multiply the void hypotenuse by itself and multiply it by the denominator, \(46\), obtaining 478,584, the equal quantity. Cancel it against the left, obtaining \(414x^{2}=478{,}584\). Extract the square root, obtaining 34 bu, which is the zhuan hypotenuse. This agrees with the question.}
\Unit{ceyuan-023.13}{23.13}{或問：皇極大小差共一百八十七步，明黄、叀黄共六十六步。問答同前。}{Someone asks: The great and small imperial-pole differences together are 187 bu, and the bright and zhuan yellow sides together are 66 bu. The question and answer are the same as before.}
\Unit{ceyuan-023.14}{23.14}{法曰：後數自乘為實，前後數相減，餘為法，得虚黄方。}{Rule: Multiply the latter number by itself for the dividend. Subtract one of the two numbers from the other and take the remainder for the divisor. This gives the void yellow square.}
\Unit{ceyuan-023.15}{23.15}{草曰：别得一百八十七即明叀二弦共也，其六十六即太虚大小差共也。又二數相併，得\Tian{253}，即明叀二和共；若以相減，餘\Tian{121}，即明叀四差共也。立天元一為太虚黄方面，加二黄共，得\Tian{1元;66}，即虚弦也；倍虚弦，又加天元，得\Tian{3元;132}，即城徑也；又以虚弦加皇極大小差，得\Tian{1元;253}，即極弦也。以極弦乘城徑，得\Tian{3;891元;33396}，為兩段皇極勾股積{\zhsmall 寄左}。再以極弦、虚弦相併，得\Tian{2元;319}，即皇極勾股共也；自之，得\Tian{4;1276元;101761}，内減皇極弦冪\Tian{1;506元;64009}，得\Tian{3;770元;37752}，為同數。與寄左相消，得\Tian{121;4356}，上法下實，如法得三十六步，即太虚黄方靣也。合問。}{Working: Separately one obtains that 187 is the bright and zhuan hypotenuses together, and that 66 is the great and small differences of the great void together. Also, add the two numbers, obtaining \(253\), the bright and zhuan leg sums together. If instead one subtracts one from the other, the remainder, \(121\), is the four bright and zhuan differences together. Set up the celestial element as the side of the great-void yellow square and add the two yellow sides together to it, obtaining \(x+66\), the void hypotenuse. Double the void hypotenuse and add the celestial element, obtaining \(3x+132\), the diameter of the city. Also add the great and small imperial-pole differences to the void hypotenuse, obtaining \(x+253\), the pole hypotenuse. Multiply the diameter of the city by the pole hypotenuse, obtaining \(3x^{2}+891x+33{,}396\), twice the product of the imperial-pole base and altitude (set this aside on the left). Again, add the pole and void hypotenuses together, obtaining \(2x+319\), the imperial-pole base and altitude together. Multiply this by itself, obtaining \(4x^{2}+1{,}276x+101{,}761\), and subtract the square of the imperial-pole hypotenuse, \(x^{2}+506x+64{,}009\), obtaining \(3x^{2}+770x+37{,}752\), the equal quantity. Cancel it against what was set aside on the left, obtaining \(121x=4{,}356\). The upper is the divisor, the lower the dividend. Divide by the divisor, obtaining 36 bu, which is the side of the great-void yellow square. This agrees with the question.}
\Unit{ceyuan-023.16}{23.16}{或問：東門南有柳一株，南門東有槐一株。甲出東門直行，丙出東門直行，甲、丙、槐、柳悉與城㕘相直。既而甲就柳樹斜行三十四步至柳樹下，丙就槐樹斜行一百五十三步至槐樹下。問答同前。}{Someone asks: There is a willow south of the east gate and a pagoda tree east of the south gate. A goes out the east gate and walks straight on, and C goes out the east gate {\zhsmall [this edition: with 153 bu to the locust tree it is the south gate]} and walks straight on. A, C, the pagoda tree, and the willow are all in one line with the city. Then A takes an oblique walk of 34 bu toward the willow and reaches the foot of the tree, and C takes an oblique walk of 153 bu toward the pagoda tree and reaches the foot of the tree. The question and answer are the same as before.}
\Unit{ceyuan-023.17}{23.17}{法曰：云數相乘，倍之，便為平方實，開方，得虚弦一百二步。以此弦加甲行步，即極勾；以此弦加丙行步，即極股。餘各依法求之。識别：甲斜行即叀弦也，丙斜行即明弦也。無草。}{Rule: Multiply the stated numbers together and double the result. Simply take this as the dividend for square-root extraction. Extract the root, obtaining 102 bu, the void hypotenuse. Add this hypotenuse to A's walk, and that is the pole base; add this hypotenuse to C's walk, and that is the pole altitude. The rest are each found according to the rules. Identification: A's oblique walk is the zhuan hypotenuse, and C's oblique walk is the bright hypotenuse. There is no working.}
\Unit{ceyuan-023.18}{23.18}{或問：東門南有柳一株，南門東有槐一株。甲出東門直行，丙出南門直行，二人遙相望，槐、栁與城邊悉相直。既而甲復斜行至柳樹下，丙復斜行至槐樹下，各不知步數，只云丙共行了二百八十八步，甲斜行與柳至東門步共得六十四步。問答同前。}{Someone asks: There is a willow south of the east gate and a pagoda tree east of the south gate. A goes out the east gate and walks straight on, and C goes out the south gate and walks straight on. The two look at each other from a distance. The pagoda tree and the willow are both in one line with the edge of the city. Then A takes a further oblique walk to the foot of the willow, and C takes a further oblique walk to the foot of the pagoda tree. How many bu each has walked is not known. They say only that C's total walk is 288 bu, and that A's oblique walk and the distance from the willow to the east gate together come to 64 bu. The question and answer are the same as before.}
\Unit{ceyuan-023.19}{23.19}{法曰：二云數相乘於上；以六十四步自之，又二之，減上位，為平實。十四之六十四於上，倍丙行，減上位，為從{\zhsmall 按：倍丙行乃數偶合，當云九个半六十四内減丙行為從。}。二十，常法。得甲直行步。}{Rule: Multiply the two stated numbers together and place the product above. Multiply 64 bu by itself, double the result, and subtract it from the upper position for the dividend for square-root extraction. Place 14 times 64 above. Double C's walk and subtract it from the upper position for the appended coefficient [Siku editors: Doubling C's walk only happens to work for these numbers. It should say to subtract C's walk from \(9\tfrac{1}{2}\) times 64 for the appended coefficient]. The constant divisor is 20. This gives A's straight walk.}
\Unit{ceyuan-023.20}{23.20}{草曰：别得丙共步即明股明弦和也，六十四即平勾也，内甲斜行即叀弦也，柳至東門步即叀股也。又云二數相併，即明差與極弦共也；二云數相減，即明差與平勾髙股差共也。又平勾内減叀勾，即虚勾也。立天元一為叀勾，置丙共步，以天元乘之，復以六十四除之，得\Tian{4.5元;0太}，為明勾也；又以天元減於六十四，得\Tian{-1元;64}，為虚勾也；併虚明二勾\Tian{3.5;64太}，為半徑也。以自之，得\Tian{12.25;448元;4096}，倍之，得\Tian{24.5;896元;8192}，為半段圓城徑冪{\zhsmall 寄左}。乃以天元加六十四，得\Tian{1元;64}，為勾圓差於上；又以明勾加丙共步，得\Tian{4.5;288太}，為股圓差於下；上下相乘，得\Tian{4.5;576元;18432}，為同數。與左相消，得\Tian{20;320;10240}，開平方，得一十六步，即叀勾也。此叀勾乃甲出東門直行步也。餘皆依數求。合問。}{Working: Separately one obtains that C's total in bu is the sum of the bright altitude and hypotenuse, and that 64 is the level base. In that latter quantity A's oblique walk is the zhuan hypotenuse, and the distance from the willow to the east gate is the zhuan altitude. Also, the two stated numbers added together are the bright leg difference and the pole hypotenuse together. Subtract one stated number from the other, and that is the bright leg difference and the difference between the level base and the high altitude together. Also, the level base less the zhuan base is the void base. Set up the celestial element as the zhuan base. Set out C's total in bu, multiply it by the celestial element, and then divide by 64, obtaining \(4.5x\), the bright base. Also subtract the celestial element from 64, obtaining \(-x+64\), the void base. Add the void and bright bases together to give \(3.5x+64\), the radius. Multiply it by itself, obtaining \(12.25x^{2}+448x+4{,}096\), and double the result, obtaining \(24.5x^{2}+896x+8{,}192\), half the square of the diameter of the round city (set this aside on the left). Now add 64 to the celestial element, obtaining \(x+64\), the base--circle difference, placed above. Also add C's total in bu to the bright base, obtaining \(4.5x+288\), the altitude--circle difference, placed below. Multiply the upper and lower positions together, obtaining \(4.5x^{2}+576x+18{,}432\), the equal quantity. Cancel it against the left, obtaining \(20x^{2}+320x=10{,}240\). Extract the square root, obtaining 16 bu, which is the zhuan base. This zhuan base is precisely A's straight walk out of the east gate. Find all the rest from the numbers. This agrees with the question.}
\Unit{ceyuan-023.21}{23.21}{或問：東門南有柳樹一株，南門東有槐樹一株。甲出東門直行，丙出南門直行，二人遥相望，槐、柳與城邊悉相直。既而甲復斜行至柳樹下，丙復斜行至槐樹下，各不知步數，只云甲共行五十步，丙斜行與槐至南門步共得二百二十五步。問答同前。}{Someone asks: There is a willow south of the east gate and a pagoda tree east of the south gate. A goes out the east gate and walks straight on, and C goes out the south gate and walks straight on. The two look at each other from a distance. The pagoda tree and the willow are both in one line with the edge of the city. Then A takes a further oblique walk to the foot of the willow, and C takes a further oblique walk to the foot of the pagoda tree. How many bu each has walked is not known. They say only that A's total walk is 50 bu, and that C's oblique walk and the distance from the pagoda tree to the south gate together come to 225 bu. The question and answer are the same as before.}
\Unit{ceyuan-023.22}{23.22}{法曰：以二百二十五步自之為冪，又以此冪自為冪，於上；置甲共行，以二百二十五步三度乘之，得數，復折半，減上位，為平實。置二百二十五步自之數，以二云數相減數乘之，又倍之，於上；倍五十步在地，以二百二十五步自之數乘之，復折半，加上位，為益從。云數相減自乘，於上；以云數相乘，復折半，減上位，為常法。得明股。}{Rule: Multiply 225 bu by itself to make a square, multiply this square by itself to make another square, and place it above. Set out A's total walk and multiply it by 225 bu 3 times. Halve the result and subtract it from the upper position for the dividend for square-root extraction. Set out 225 bu multiplied by itself, multiply it by the difference of the two stated numbers, double the result, and place it above. Double 50 bu on the counting surface, multiply it by 225 bu multiplied by itself, then halve the result and add it to the upper position for the augmenting appended coefficient. Multiply the difference of the stated numbers by itself and place it above. Multiply the stated numbers together, halve the result, and subtract it from the upper position for the constant divisor. This gives the bright altitude.}
\Unit{ceyuan-023.23}{23.23}{草曰：識别得甲共步即叀勾叀弦共也，二百二十五即髙股也，内丙斜行即明弦，槐至南門步即明勾也。又二云數相併，即極弦内減一个叀差也；云數相減，即叀差與髙股平勾差共也。又髙股内減明股，即虚股也。立天元一為明股，即丙出南門直行步也。置五十步，以天元乘之，得\Tian{50元}，合髙股除，不除，便以此\Tian{50元}為叀股也，内帶髙股\Tian{225}分母。再置髙股，内減天元，得\Tian{-1元;225}，為虚股；以分母髙股乘之，得下式\Tian{-225元;50625}，加入叀股，得\Tian{-175元;50625}，即半徑也。以自增乘，得下\Tian{30625;-17718750;2562890625}，為半徑冪也，内帶髙股冪為母{\zhsmall 寄左}。然後置甲共步，以分母髙股乘之，得\Tian{11250太}，加入叀股，得\Tian{50元;11250}，為勾圓差於上{\zhsmall 内帶髙股分母}；又以天元加髙股，得\Tian{1元;225}，為股圓差於下；上下相乘，得\Tian{50;22500元;2531250}；又以分母髙股乘之，得\Tian{11250;5062500;569531250}；復折半，得\Tian{5625;2531250元;284765625}，為同數。與左相消，得\Tian{-25000;20250000元;2278125000}，開平方，得一百三十五步，即明股也。合問。}{Working: By identification one obtains that A's total in bu is the zhuan base and hypotenuse together, and that 225 is the high altitude. In the latter quantity C's oblique walk is the bright hypotenuse, and the distance from the pagoda tree to the south gate is the bright base. Also, the two stated numbers added together are the pole hypotenuse less one zhuan leg difference. Subtract one stated number from the other, and that is the zhuan leg difference and the difference between the high altitude and the level base together. Also, the high altitude less the bright altitude is the void altitude. Set up the celestial element as the bright altitude, which is C's straight walk out of the south gate. Set out 50 bu and multiply it by the celestial element, obtaining \(50x\). It should be divided by the high altitude; without dividing, simply take this, \(50x\), as the zhuan altitude, carrying the high altitude, \(225\), as denominator within. Again set out the high altitude and subtract the celestial element from it, obtaining \(-x+225\), the void altitude. Multiply it by the high altitude denominator, obtaining the following expression, \(-225x+50{,}625\), and add it to the zhuan altitude, obtaining \(-175x+50{,}625\), which is the radius. Multiply it by itself, obtaining the following expression, \(30{,}625x^{2}-17{,}718{,}750x+2{,}562{,}890{,}625\), the square of the radius, carrying the square of the high altitude as denominator within (set this aside on the left). Then set out A's total in bu and multiply it by the high altitude denominator, obtaining \(11{,}250\). Add it to the zhuan altitude, obtaining \(50x+11{,}250\), the base--circle difference, placed above (carrying the high altitude denominator within). Also add the high altitude to the celestial element, obtaining \(x+225\), the altitude--circle difference, placed below. Multiply the upper and lower positions together, obtaining \(50x^{2}+22{,}500x+2{,}531{,}250\), then multiply the result by the high altitude denominator, obtaining \(11{,}250x^{2}+5{,}062{,}500x+569{,}531{,}250\). Halve it, obtaining \(5{,}625x^{2}+2{,}531{,}250x+284{,}765{,}625\), the equal quantity. Cancel it against the left, obtaining \(-25{,}000x^{2}+20{,}250{,}000x=2{,}278{,}125{,}000\). Extract the square root, obtaining 135 bu, which is the bright altitude. This agrees with the question.}
\Unit{ceyuan-023.24}{23.24}{或問：通勾通弦共一千步，叀勾叀弦共五十步。問答同前。}{Someone asks: The through base and through hypotenuse together are 1,000 bu, and the zhuan base and zhuan hypotenuse together are 50 bu. The question and answer are the same as before.}
\Unit{ceyuan-023.25}{23.25}{法曰：置一千，減二之五十步，為汎率；以自乘，復半之，於上；又置泛率，復以五十乘之，加上位，為平實。二十二之泛率於上{\zhsmall 按：二十二乃此題叀和除通和所得通倍叀數加二數之數，易題則數不同矣，當直云通倍叀數加二數乘泛率。}；以四十二{\zhsmall 按：四十二乃此題倍通倍叀數加二數之數，當直云倍通倍叀數加二數。}乘五十，得數，内減泛率，加上位，為益從。二百{\zhsmall 按：二百乃此題通倍叀數加二數自乘折半於上，又倍通倍叀數併二數以減上位之數，當同上，不必載數。}為常法。得叀股。}{Rule: Set out 1,000 and subtract twice 50 bu from it for the provisional rate. Multiply it by itself, halve it, and place it above. Again set out the provisional rate, multiply it by 50, and add the result to the upper position for the dividend for square-root extraction. Place 22 times the provisional rate above [Siku editors: The 22 in this problem is the through-to-zhuan ratio, found by dividing the through leg sum by the zhuan leg sum, with 2 added. Change the problem and the number changes. It should simply say to add 2 to the through-to-zhuan ratio and multiply the provisional rate by that]; use 42 [Siku editors: The 42 in this problem is twice the through-to-zhuan ratio plus 2. It should simply say twice the through-to-zhuan ratio plus 2.] to multiply 50, subtract the provisional rate from the result, and add it to the upper position for the augmenting appended coefficient. 200 [Siku editors: The 200 in this problem comes from adding 2 to the through-to-zhuan ratio, multiplying the sum by itself, halving it, and placing it above, then subtracting twice the through-to-zhuan ratio plus 2 from that upper position. It should follow the wording above; there is no need to give the number.] is the constant divisor. This gives the zhuan altitude.}
\Unit{ceyuan-024.1}{24.1}{草曰：立天元一為叀股。置一千，以天元乘之，以五十除之，得\Tian{20元}，為通股也。又以天元加五十步，得\Tian{1元;50}，即小差也。通股加小差，得\Tian{21元;50}，即通弦也。以通弦減一千，得\Tian{-21元;950}，即通勾也。以小差減通勾，得\Tian{-22元;900}，即圓徑也。以圓徑減通股，得\Tian{42元;-900}，即大差也。置大差，以小差乘之，得\Tian{42;1200元;-45000}{\zhsmall 寄左}。然後置圓徑，以自之，得\Tian{484;-39600;810000}；折半，得\Tian{242;-19800;405000}；與左相消，得\Tian{-200;21000;450000}；開平方，得三十步，即叀股也。合問。}{Working: Set up the celestial element as the zhuan altitude. Set out 1,000, multiply it by the celestial element, and divide by 50, obtaining \(20x\), the through altitude. Also add 50 bu to the celestial element, obtaining \(x+50\), which is the small difference. Add the small difference to the through altitude, obtaining \(21x+50\), the through hypotenuse. Subtract the through hypotenuse from 1,000, obtaining \(-21x+950\), the through base. Subtract the small difference from the through base, obtaining \(-22x+900\), the diameter of the circle. Subtract the diameter of the circle from the through altitude, obtaining \(42x-900\), the great difference. Set out the great difference and multiply it by the small difference, obtaining \(42x^{2}+1{,}200x-45{,}000\) (set this aside on the left). Then set out the diameter of the circle and multiply it by itself, obtaining \(484x^{2}-39{,}600x+810{,}000\). Halve it, obtaining \(242x^{2}-19{,}800x+405{,}000\), and cancel it against the left, obtaining \(-200x^{2}+21{,}000x=450{,}000\). Extract the square root, obtaining 30 bu, which is the zhuan altitude. This agrees with the question.}
\Unit{ceyuan-024.2}{24.2}{按：此題通勾弦和為叀勾弦和度盡之數，則不用寄分而用除法，以從省便。作者蓋舉一以例其餘也。}{[Siku editors: In this problem the through sum of base and hypotenuse is a number evenly measured by the zhuan sum of base and hypotenuse, so he uses division rather than retaining a denominator, for the sake of brevity and convenience. The author is here giving one example to stand for the rest.]}
\Unit{ceyuan-024.3}{24.3}{或問：通勾、通弦共一千步，明勾、明弦共二百二十五步。問答同前。}{Someone asks: The through base and through hypotenuse together are 1,000 bu, and the bright base and bright hypotenuse together are 225 bu. The question and answer are the same as before.}
\Unit{ceyuan-024.4}{24.4}{法曰：以後數再自乘，又以前數乘之，為平實；以後數為冪，又以前數乘之，為從；以前數冪為常法。得明股。}{Rule: Multiply the latter number by itself twice, then multiply the result by the former number for the dividend for square-root extraction. Square the latter number and multiply the square by the former number for the appended coefficient {\zhsmall [this edition: an augmenting one, against the constant divisor: \(1{,}000{,}000x^{2}-50{,}625{,}000x=11{,}390{,}625{,}000\)]}. Take the square of the former number for the constant divisor. This gives the bright altitude.}
\Unit{ceyuan-024.5}{24.5}{草曰：别得二百二十五步，即髙股也。立天元一為明股。置一千，以天元乘之，合以髙股除，不除，便以此\Tian{1000元}為通股{\zhsmall 内帶髙股為母}。以天元加髙股，\Tian{1元;225}，即大差也。置大差，以髙股分母乘之，得\Tian{225元;50625}，即帶分大差也。以此減於通股，餘\Tian{775元;-50625}，即圓徑也。以自增乘，得\Tian{600625;-78468750元;2562890625}，寄左{\zhsmall 内𢃄髙股冪分母}。然後置一千，以髙股分母通之，得\Tian{225000太}；内減帶分大差，得\Tian{-225元;174375}，為兩个通勾也；内減兩个圓徑，得\Tian{-1775元;275625}，為兩个小差也。以帶分大差乘之，得下式\Tian{-399375;-27843750;13953515625}，為同數。與左相消，得\Tian{1000000;-50625000}，開平方，得一百三十五步，即明股也。合問。}{Working: Separately one obtains that 225 bu is the high altitude. Set up the celestial element as the bright altitude. Set out 1,000 and multiply it by the celestial element. It should be divided by the high altitude; without dividing, simply take this, \(1{,}000x\), as the through altitude (carrying the high altitude as denominator within). Add the high altitude to the celestial element. \(x+225\) is the great difference. Set out the great difference and multiply it by the high altitude denominator, obtaining \(225x+50{,}625\), the great difference with its denominator retained. Subtract this from the through altitude, leaving \(775x-50{,}625\), the diameter of the circle. Multiply it by itself, obtaining \(600{,}625x^{2}-78{,}468{,}750x+2{,}562{,}890{,}625\), and set this aside on the left (carrying the square of the high altitude as denominator within). Then set out 1,000 and multiply through by the high altitude denominator, obtaining \(225{,}000\). Subtract the great difference with its denominator retained, obtaining \(-225x+174{,}375\), twice the through base. Subtract twice the diameter of the circle from it, obtaining \(-1{,}775x+275{,}625\), twice the small difference. Multiply by the great difference with its denominator retained, obtaining the following expression, \(-399{,}375x^{2}-27{,}843{,}750x+13{,}953{,}515{,}625\), the equal quantity. Cancel it against the left, obtaining \(1{,}000{,}000x^{2}-50{,}625{,}000x\) {\zhsmall [this edition: the last row, 11{,}390{,}625{,}000, is missing: \(1{,}000{,}000x^{2}-50{,}625{,}000x=-11{,}390{,}625{,}000\)]}. Extract the square root, obtaining 135 bu, which is the bright altitude. This agrees with the question.}
\Unit{ceyuan-024.6}{24.6}{或問：通股、通弦共一千二百八十步，叀股、叀弦共六十四步。問答同前。}{Someone asks: The through altitude and through hypotenuse together are 1,280 bu, and the zhuan altitude and zhuan hypotenuse together are 64 bu. The question and answer are the same as before.}
\Unit{ceyuan-024.7}{24.7}{法曰：云數相乘為平實，前數為益從。置前數，以後數除之，得二十，為泛率；泛率減一，以自乘，於上；又倍泛率減一，加上位，為常法。倒積開，得叀勾。}{Rule: Multiply the stated numbers together for the dividend for square-root extraction. The former number is the augmenting appended coefficient. Set out the former number and divide it by the latter, obtaining 20, the provisional rate. Subtract 1 from the provisional rate, multiply the result by itself, and place it above. Also double the provisional rate, subtract 1, and add the result to the upper position for the constant divisor. Extract the root by reversal of the dividend, obtaining the zhuan base.}
\Unit{ceyuan-024.8}{24.8}{草曰：别得六十四步，即平勾也。立天元一為叀勾。置前數，以天元乘之，以後數除之，得\Tian{20元}，即通勾也。又置天元，加後數，得\Tian{1元;64}，即小差也。以小差減通勾，餘\Tian{19元;-64}，即圓徑也。以自之，得\Tian{361;-2432元;4096}{\zhsmall 寄左}。然後以小差減於前數，得\Tian{-1元;1216}，為二通股；内減兩个圓徑，得\Tian{-39元;1344}，為二大差也。以小差乘之，得下\Tian{-39;-1152元;86016}，與左相消，得\Tian{400;-1280元;81920}，開平方，得一十六步，即叀勾也。合問。}{Working: Separately one obtains that 64 bu is the level base. Set up the celestial element as the zhuan base. Set out the former number, multiply it by the celestial element, and divide it by the latter number, obtaining \(20x\), the through base. Again set out the celestial element and add the latter number, obtaining \(x+64\), the small difference. Subtract the small difference from the through base, leaving \(19x-64\), the diameter of the circle. Multiply it by itself, obtaining \(361x^{2}-2{,}432x+4{,}096\) (set this aside on the left). Then subtract the small difference from the former number, obtaining \(-x+1{,}216\), twice the through altitude. Subtract twice the diameter of the circle from it, obtaining \(-39x+1{,}344\), twice the great difference. Multiply by the small difference, obtaining the following expression, \(-39x^{2}-1{,}152x+86{,}016\). Cancel it against the left, obtaining \(400x^{2}-1{,}280x=81{,}920\). Extract the square root, obtaining 16 bu, which is the zhuan base. This agrees with the question.}
\Unit{ceyuan-024.9}{24.9}{或問：通股、通弦共一千二百八十步，明股、明弦共二百八十八步。問答同前。}{Someone asks: The through altitude and through hypotenuse together are 1,280 bu, and the bright altitude and bright hypotenuse together are 288 bu. The question and answer are the same as before.}
\Unit{ceyuan-024.10}{24.10}{法曰：二數相減，以後數乘之，内減後數冪，又半之，為泛率；以自乘，為平實{\zhsmall 按：或云前數内減二後數，餘以後數乘之，折半，自之，亦同}。置前數，加二之後數而半之，為次率；以乘泛率，於上；以後數乘泛率，減上位{\zhsmall 按：或云二數相加，以乘前折半數，亦同}，為益從。次率自乘之，於上；以前數加次率，復以後數乘之，減上位{\zhsmall 按：或云前數折半，内減後數，又以半前數乘之，亦同}，為隅法。得明勾。}{Rule: Subtract the two numbers, multiply by the second number, subtract the square area of the second number from it, and halve it as the provisional rate. Multiply this by itself as the dividend for square-root extraction [Siku editors: Or you may say, subtract twice the second number from the first number, multiply the remainder by the second number, halve it, and multiply by itself, which is the same]. Set out the first number, add twice the second number, and halve it as the secondary rate. Multiply the provisional rate by it, placed above {\zhsmall [this edition: the calculation gives twice this product: \(2\times 928\times 101{,}376-288\times 101{,}376=158{,}957{,}568\), as in the note that follows]}. Multiply the provisional rate by the second number and subtract this from the upper position [Siku editors: Or you may say, add the two numbers together and multiply by the preceding halved number, which is the same], as the augmenting appended coefficient. Multiply the secondary rate by itself, placed above. Add the secondary rate to the first number, multiply again by the second number, and subtract this from the upper position [Siku editors: Or you may say, halve the first number, subtract the second number from it, and multiply again by half the first number, which is the same], as the corner coefficient. This gives the bright base.}
\Unit{ceyuan-024.11}{24.11}{草曰：别得二數相減，餘\Tian{992}，為通勾、通股及明勾共也。立天元一為明勾。置前數，以天元乘之，合以後數除之，不除，便以此\Tian{1280元}為通勾也{\zhsmall 内寄後數分母}。又以二數相減，得數内又減天元，得\Tian{-1元;992}，為通和也。乃以分母二百八十八乘之，得下式\Tian{-288元;285696}；内減通勾，餘\Tian{-1568元;285696}，為通股也。又以天元加後數，又以分母{\zhsmall 即後數也}通之，得\Tian{288元;82944}，為大差也。以此大差減於通股，得下式\Tian{-1856元;202752}，為一个圓徑也。半之，得\Tian{-928元;101376}，以自得之\Tian{861184;-188153856;10277093376}，為半徑冪{\zhsmall 寄左}。然後以半圓徑減通勾，得\Tian{2208元;-101376}，為底勾；又以天元乘之，又以分母二百八十八乘之，得\Tian{635904;-29196288;0太}，為同數。與左相消，得\Tian{-225280;158957568;10277093376}，開平方，得七十二步，即明勾也。合問。}{Working: Separately one obtains that subtracting one number from the other leaves \(992\), the through base, through altitude, and bright base together. Set up the celestial element as the bright base. Set out the former number and multiply it by the celestial element. It should be divided by the latter number; without dividing, simply take this, \(1{,}280x\), as the through base (with the latter number retained within as denominator). Also subtract one number from the other, and subtract the celestial element from the result, obtaining \(-x+992\), the through leg sum. Now multiply it by the denominator, 288, obtaining the following expression, \(-288x+285{,}696\). Subtract the through base from it, leaving \(-1{,}568x+285{,}696\), the through altitude. Also add the latter number to the celestial element, then use the denominator (which is the latter number) to multiply through, obtaining \(288x+82{,}944\), the great difference. Subtract this great difference from the through altitude, obtaining the following expression, \(-1{,}856x+202{,}752\), which is one diameter of the circle. Halve it, obtaining \(-928x+101{,}376\), and multiply it by itself, obtaining \(861{,}184x^{2}-188{,}153{,}856x+10{,}277{,}093{,}376\), the square of the radius (set this aside on the left). Then subtract half the diameter of the circle from the through base, obtaining \(2{,}208x-101{,}376\), the bottom base. Multiply it by the celestial element and then by the denominator, 288, obtaining \(635{,}904x^{2}-29{,}196{,}288x\), the equal quantity. Cancel it against the left, obtaining \(-225{,}280x^{2}+158{,}957{,}568x=10{,}277{,}093{,}376\). Extract the square root, obtaining 72 bu, which is the bright base. This agrees with the question.}
\Unit{ceyuan-024.12}{24.12}{或問：明股、明弦併二百八十八步，叀勾、叀弦併五十步，又云明股、叀勾併多於虚弦四十九步。問答同前。}{Someone asks: The bright altitude and bright hypotenuse together are 288 bu, and the zhuan base and zhuan hypotenuse together are 50 bu. It is also said that the bright altitude and zhuan base together exceed the void hypotenuse by 49 bu. The question and answer are the same as before.}
\Unit{ceyuan-024.13}{24.13}{法曰：前二數相併，内減二之多步，即圓徑。又只以前二數相乘，便是半徑冪。}{Rule: Add the first two numbers together and subtract twice the excess in bu from the sum. That is the diameter of the circle. Also, just multiply the first two numbers together, and that is the square of the radius.}
\Unit{ceyuan-024.14}{24.14}{草曰：識别得前二數相減而半之，即極差也。其多步名傍差，又圓徑不及極弦數。}{Working: By identification we find that subtracting the first two numbers and halving the remainder gives the pole leg difference. The excess in bu is called the adjacent difference, and is also the amount by which the diameter of the circle falls short of the pole hypotenuse.}
\Unit{ceyuan-024.15}{24.15}{或問：平差、髙差共一百六十一步，明股、叀勾併多於虚弦四十九步。問答同前。}{Someone asks: The level and high leg differences together are 161 bu, and the bright altitude and zhuan base together exceed the void hypotenuse by 49 bu. The question and answer are the same as before.}
\Unit{ceyuan-024.16}{24.16}{法曰：二數相減，又半之，以自乘，為實；後數為法。得平勾。}{Rule: Subtract one number from the other, halve the result, and multiply it by itself for the dividend. The latter number is the divisor. This gives the level base.}
\Unit{ceyuan-024.17}{24.17}{草曰：立天元一為平勾，以加前數，得\Tian{1元;161}，為髙股也。又以天元加髙股，得\Tian{2元;161}，為極弦；内減後數，得\Tian{2元;112}；又半之，得\Tian{1元;56}，為半徑；以自之，得\Tian{1;112元;3136}{\zhsmall 寄左}。然後以天元乘髙股，得\Tian{1;161元}，為同數。與左相消，得\Tian{49元;3136}，上法下實，得六十四步，即平勾也。合問。}{Working: Set up the celestial element as the level base. Add it to the former number, obtaining \(x+161\), the high altitude. Add the celestial element to the high altitude as well, obtaining \(2x+161\), the pole hypotenuse. Subtract the latter number from it, obtaining \(2x+112\). Halve it, obtaining \(x+56\), the radius. Multiply it by itself, obtaining \(x^{2}+112x+3{,}136\) (set this aside on the left). Then multiply the high altitude by the celestial element, obtaining \(x^{2}+161x\), the equal quantity. Cancel it against the left, obtaining \(49x=3{,}136\). The upper is the divisor, the lower the dividend. This gives 64 bu, which is the level base. This agrees with the question.}
\Unit{ceyuan-024.18}{24.18}{或問：平勾、髙股差一百六十一步，明差、叀差併七十七步，又云極弦多於城徑四十九步。問答同前。}{Someone asks: The difference between the level base and the high altitude is 161 bu, the bright and zhuan leg differences together are 77 bu, and it is also said that the pole hypotenuse exceeds the diameter of the city by 49 bu. The question and answer are the same as before.}
\Unit{ceyuan-024.19}{24.19}{法曰：併上二位而半之，為平率；其四十九，即旁率也。副置平率，上加旁率，下減旁率，以相乘，為實；倍旁差為法。得勾圓差{\zhsmall 按：求實數有誤，當云併上二位而半之，内減後數，於上；又置上前數，内減後數，以乘上位，為實，方合}。}{Rule: Add the two upper positions together and halve the sum for the level rate. The 49 is the adjacent rate. Set out the level rate in duplicate. Add the adjacent rate to the upper position and subtract it from the lower. Multiply the two entries together for the dividend. Twice the adjacent difference is the divisor. This gives the base--circle difference [Siku editors: There is a mistake in calculating the dividend. It should say to add the two upper positions together, halve the sum, subtract the latter number from it, and place the result above. Then set out the former of the upper numbers, subtract the latter number from it, and multiply the upper position by the result for the dividend. Only then does it agree].}
\Unit{ceyuan-024.20}{24.20}{草曰：識别得平勾、髙股差名為角差。副置角差，上加七十七而半之，得\Tian{119}，即極差也；下減七十七而半之，得\Tian{42}，即虚差也。角差加極差，得\Tian{280}，即通差也。又極弦多於城徑步，名為旁差。副置角差，上加旁差，得\Tian{210}，為兩个髙段上勾股較；下減傍差，得\Tian{112}，為兩个平段上勾股較也。又副置極差，上加傍差，得\Tian{168}，為股圓差上勾股較；下減旁差，\Tian{70}，為勾圓差上勾股較也。立天元一為勾圓差。依法求得通差，加入天元，得\Tian{1元;280}，即大差也。以天元乘之，得\Tian{1;280元}，為半段圓徑冪{\zhsmall 寄左}。乃置大差\Tian{1元;280}，内減股圓差上勾股較\Tian{168}，餘有\Tian{1元;112}，為股圓差之勾，於上；再置天元，内加勾圓差上勾股較\Tian{70}，得\Tian{1元;70}，為勾圓差之股；以乘上位，得\Tian{1;182元;7840}，為同數。與左相消，得\Tian{98元;7840}，上法下實，得八十歩，即勾圓差也。}{Working: By identification one obtains that the difference between the level base and the high altitude is called the corner difference. Set out the corner difference in duplicate. Add 77 to the upper position and halve it, obtaining \(119\), the pole leg difference. Subtract 77 from the lower position and halve it, obtaining \(42\), the void leg difference. Add the pole leg difference to the corner difference, obtaining \(280\), the through leg difference. Also, the amount in bu by which the pole hypotenuse exceeds the diameter of the city is called the adjacent difference. Set out the corner difference in duplicate. Add the adjacent difference to the upper position, obtaining \(210\), twice the leg difference on the high piece. Subtract the adjacent difference from the lower position, obtaining \(112\), twice the leg difference on the level piece. Again set out the pole leg difference in duplicate. Add the adjacent difference to the upper position, obtaining \(168\), the leg difference on the altitude--circle difference. Subtract the adjacent difference from the lower position; \(70\) is the leg difference on the base--circle difference. Set up the celestial element as the base--circle difference. Find the through leg difference according to the rule and add it to the celestial element, obtaining \(x+280\), which is the great difference. Multiply it by the celestial element, obtaining \(x^{2}+280x\), half the square of the diameter of the circle (set this aside on the left). Now set out the great difference, \(x+280\), and subtract from it the leg difference on the altitude--circle difference, \(168\), leaving \(x+112\), the base of the altitude--circle difference, placed above. Again set out the celestial element and add to it the leg difference on the base--circle difference, \(70\), obtaining \(x+70\), the altitude of the base--circle difference. Multiply the upper position by it, obtaining \(x^{2}+182x+7{,}840\), the equal quantity. Cancel it against the left, obtaining \(98x=7{,}840\). The upper is the divisor, the lower the dividend. This gives 80 bu, which is the base--circle difference.}
\Unit{ceyuan-024.21}{24.21}{又依前問：見角差一百六十一步，見明差、叀差併七十七步，又見太虚弦較較六十步。問答同前。}{Again, follow the previous question: The corner difference is given as 161 bu, the bright and zhuan leg differences together as 77 bu, and the great-void difference of hypotenuse and difference as 60 bu. The question and answer are the same as before.}
\Unit{ceyuan-024.22}{24.22}{法曰：前二數相減而半之，得數加入半之太虚弦較較，為泛率；以自乘，為平實。置一百六十一，内減二之泛率，為從；一常法。得平勾。}{Rule: Subtract one of the first two numbers from the other and halve the result. Add it to half the great-void difference of hypotenuse and difference for the provisional rate. Multiply it by itself for the dividend for square-root extraction. Set out 161 and subtract twice the provisional rate from it for the appended coefficient. The constant divisor is 1. This gives the level base.}
\Unit{ceyuan-024.23}{24.23}{草曰：别得\Tian{60}，即二叀股也。立天元一為平勾。先以前二數相減而半之，得\Tian{420}，為虛差；以虚差加叀股，得\Tian{72}，即明勾也。以明勾加天元，得\Tian{1;72}，為平弦；以自之，得\Tian{1;144元;5184}；内減天元冪，得\Tian{144元;5184}，為半徑冪{\zhsmall 寄左}。然後以天元加一百六十一，為髙股；以天元乘之，得\Tian{1;161元}，為同數。與左相消，得\Tian{1;17;5184}，開平方，得六十四步，即平勾也。}{Working: Separately one obtains that \(60\) is twice the zhuan altitude. Set up the celestial element as the level base. First subtract one of the first two numbers from the other and halve the result, obtaining \(420\) {\zhsmall [this edition: the print has 420; the calculation gives 42]}, the void leg difference. Add the zhuan altitude to the void leg difference, obtaining \(72\), which is the bright base. Add the celestial element to the bright base, obtaining \(x+72\), the level hypotenuse. Multiply it by itself, obtaining \(x^{2}+144x+5{,}184\), and subtract the square of the celestial element from it, obtaining \(144x+5{,}184\), the square of the radius (set this aside on the left). Then add 161 to the celestial element for the high altitude. Multiply the high altitude by the celestial element, obtaining \(x^{2}+161x\), the equal quantity. Cancel it against the left, obtaining \(x^{2}+17x=5{,}184\). Extract the square root, obtaining 64 bu, which is the level base.}
\Unit{ceyuan-024.24}{24.24}{又法曰：前數内加半之太虚弦較較，以自乘{\zhsmall 按：此語内有誤，當云倍角差加半太虚較，以半太虚較乘之}，為實；前數内減太虚弦較較，為從；一常法。開平方，得平勾。此更不用明差、叀差併也。}{Another rule: Add half the great-void difference of hypotenuse and difference to the former number and multiply the sum by itself [Siku editors: There is a mistake in these words. It should say to double the corner difference, add half the great-void leg difference, and multiply the sum by half the great-void leg difference {\zhsmall [this edition: in both places half of the difference of hypotenuse and difference, 30: \((322+30)\times 30=10{,}560\)]}], for the dividend. Subtract the great-void difference of hypotenuse and difference from the former number for the appended coefficient. The constant divisor is 1. Extract the square root, obtaining the level base. This time there is no need at all for the sum of the bright and zhuan leg differences.}
\Unit{ceyuan-024.25}{24.25}{草曰：依前求平勾。前髙股内加叀股，得\Tian{1元;191}，為髙弦也；以自之，得\Tian{1;382元;36481}，於上位；内減髙股冪\Tian{1;322元;25921}，餘得\Tian{60元;10560}，為半徑冪{\zhsmall 寄左}。然後以天元乘髙股，得\Tian{1;161元}，為同數。與左相消，得下\Tian{1;101;10560}，開平方，得六十四步，即平勾也。合問。}{Working: Find the level base as before. Add the zhuan altitude to the high altitude from before, obtaining \(x+191\), the high hypotenuse. Multiply it by itself, obtaining \(x^{2}+382x+36{,}481\), placed above. Subtract the square of the high altitude, \(x^{2}+322x+25{,}921\), from it, leaving \(60x+10{,}560\), the square of the radius (set this aside on the left). Then multiply the high altitude by the celestial element, obtaining \(x^{2}+161x\), the equal quantity. Cancel it against the left, obtaining the following expression, \(x^{2}+101x=10{,}560\). Extract the square root, obtaining 64 bu, which is the level base. This agrees with the question.}
\Unit{ceyuan-024.26}{24.26}{或問：髙差、平差併一百六十一步，明差、叀差併七十七步。問答同前。}{Someone asks: The high and level leg differences together are 161 bu, and the bright and zhuan leg differences together are 77 bu. The question and answer are the same as before.}
\Unit{ceyuan-024.27}{24.27}{法曰：以前數自乘，於上；二數相併而半之，以自乘，減上位，得數復自增乘，為平實。前數自之，於上；又以四之前數乘之，寄位。以前數自之，於上；併二數而半之，以自乘，減上位，得數又以四之前數乘之{\zhsmall 按：此下落「又倍之」三字}，減於寄位，為從。前數自之，又四之，於上；又以四之前數為冪，加上位，權寄。以前數為冪，於上；併二數而半之，以自乘，減上位，得數復八之，加上位；又以四之前數為冪，加入上位，併以減於權寄，為常法{\zhsmall 按：或云二和併而自之，又半之，以減髙平共差冪，又四之，為常法，亦同}。得平勾。}{Rule: Multiply the former number by itself and place it above. Add the two numbers together, halve their sum, multiply it by itself, and subtract it from the upper position. Then multiply the result by itself for the dividend for square-root extraction. Multiply the former number by itself and place it above, then multiply it by 4 times the former number and set it aside. Multiply the former number by itself and place it above. Add the two numbers together, halve their sum, multiply it by itself, and subtract it from the upper position. Multiply the result by 4 times the former number [Siku editors: The three characters for ``then double it'' are missing here], and subtract it from the entry set aside for the appended coefficient. Multiply the former number by itself and then by 4, and place it above. Also square 4 times the former number, add it to the upper position, and set the result aside for now. Square the former number and place it above. Add the two numbers together, halve their sum, multiply it by itself, and subtract it from the upper position. Multiply the result by 8 and add it to the upper position {\zhsmall [this edition: it takes the upper position itself: \(8\times 11{,}760+644^{2}=508{,}816\), and \(518{,}420-508{,}816=9{,}604\)]}. Again square 4 times the former number, add it to the upper position, and subtract the whole from the entry set aside for now, for the constant divisor [Siku editors: One could also say to add the two sums together and multiply their sum by itself, halve it, subtract it from the square of the combined high and level leg differences {\zhsmall [this edition: the other way round: \(238^{2}/2-161^{2}=2{,}401\)]}, then multiply by 4 for the constant divisor. It is the same]. This gives the level base.}
\Unit{ceyuan-024.28}{24.28}{草曰：識别得二位相併而半之，得\Tian{119}，即極差也。立天元一為平勾，加一百六十一，得\Tian{1元;161}，為髙股；髙股内又加天元，得\Tian{2元;161}，為極弦；以自之，得\Tian{4;644元;25921}，於上；内減極差冪一萬四千一百六十一，餘\Tian{4;644元;11760}，為兩段極積。合以極弦除，不除，寄為母，便以此為城徑；以自增乘，得\Tian{16;5152;508816;15146880;138297600}，為圓徑冪{\zhsmall 内有極弦冪分母，寄左}。然後以天元乘髙股，又四之，得\Tian{4;644元}；又以分母極弦冪\Tian{4;644元;25921}通之，得\Tian{16;5152;518420;16693124;0太}，為同數。與左相消，得\Tian{9604;1546244;138297600}，開平方，得六十四步，即平勾也。合問。}{Working: By identification one obtains that the two entries, added together and halved, give \(119\), the pole leg difference. Set up the celestial element as the level base and add 161, obtaining \(x+161\), the high altitude. Add the celestial element to the high altitude as well, obtaining \(2x+161\), the pole hypotenuse. Multiply it by itself, obtaining \(4x^{2}+644x+25{,}921\), placed above. Subtract the square of the pole leg difference, 14,161, leaving \(4x^{2}+644x+11{,}760\), twice the pole product. It should be divided by the pole hypotenuse; without dividing, retain it as denominator and simply take this as the diameter of the city. Multiply it by itself, obtaining \(16x^{4}+5{,}152x^{3}+508{,}816x^{2}+15{,}146{,}880x+138{,}297{,}600\), the square of the diameter of the circle (with the square of the pole hypotenuse retained within as denominator; set this aside on the left). Then multiply the high altitude by the celestial element and multiply by 4, obtaining \(4x^{2}+644x\). Multiply through by the denominator, the square of the pole hypotenuse, \(4x^{2}+644x+25{,}921\), obtaining \(16x^{4}+5{,}152x^{3}+518{,}420x^{2}+16{,}693{,}124x\), the equal quantity. Cancel it against the left, obtaining the following expression, \(9{,}604x^{2}+1{,}546{,}244x=138{,}297{,}600\). Extract the square root, obtaining 64 bu, which is the level base. This agrees with the question.}
\Unit{ceyuan-025.1}{25.1}{或問：見明和二百七步，叀和四十六步。問答同前。}{Someone asks: The bright leg sum is given as 207 bu, the zhuan leg sum as 46 bu. The question and answer are the same as before.}
\Unit{ceyuan-025.2}{25.2}{法曰：二和上下相減，數同則止，名為泛率。又以二和直相減，餘為泛實{\zhsmall 此則角差也}。乃以泛率除汎實，所得為差率也。以差率加減泛率，若半訖與勾股相應者，其泛率便為和率，其泛實便為較率乘和率也；若不相應，則直取差率以消息之，定為相管和率{\zhsmall 其勾股數少、得見弦黄而相為率者：勾三股四，則其和七而其較一也；勾五股十二，則其和一十七而其較七也；勾八股十五，則其和二十三而其較亦得七七；勾七股二十四，則其和三十一而其較一十七也；勾九股二十，則其和二十九而其較一十一也。此消息之大畧也，餘皆倣此}。乃以和率約二和，其明和所得為明壘率，其叀和所得為叀壘率也。又副置和率，上加差率而半之，則為股率也；下位減差率而半之，則為勾率也。既見勾股及差三率，各以壘率乘之，即各得勾股及差之真數也。}{Rule: Subtract the two leg sums from each other in upper and lower positions, stopping when the numbers are equal. This is named the provisional rate. Also subtract the two leg sums directly. The remainder is the provisional dividend (this is the corner difference). Next divide the provisional dividend by the provisional rate, and what you get is the difference rate. Add the difference rate to the provisional rate and subtract it from the provisional rate. If, once halved, these match a base and altitude, then the provisional rate is directly the sum rate, and the provisional dividend is directly the difference rate multiplied by the sum rate. If they do not match, take the difference rate directly and gauge it to settle on the matching sum rate. [Note: Those with small numbers for base and altitude for which you can find the hypotenuse and yellow square, and which serve as rates to one another, are these. For base 3 and altitude 4, their sum is 7 and their difference is 1. For base 5 and altitude 12, their sum is 17 and their difference is 7. For base 8 and altitude 15, their sum is 23 and their difference also comes to 7. For base 7 and altitude 24, their sum is 31 and their difference is 17. For base 9 and altitude 20, their sum is 29 and their difference is 11 {\zhsmall [this edition: 9 and 20 have no whole hypotenuse; 9 and 40 have, with sum 49 and difference 31]}. This is the general outline of how to gauge them. All the rest follow this pattern.] Next reduce the two leg sums by the sum rate. What you get from the bright leg sum is the bright multiplier rate, and what you get from the zhuan leg sum is the zhuan multiplier rate. Also set out the sum rate in duplicate. Add the difference rate to the upper position and halve it to get the altitude rate. Subtract the difference rate from the lower position and halve it to get the base rate. Once you have the three rates for base, altitude, and difference, multiply each by its multiplier rate, and in each case you get the true numbers for the base, altitude, and difference.}
\Unit{ceyuan-025.3}{25.3}{按：此用約分，以勾股率數求之，甚為省便。然必兩數度盡而得數最小者方可用；若兩數不能度盡，或雖度盡而得數尚大者，轉屬繁難，故又設後法。}{[Siku editors: Here he uses reducing fractions to find the answer from the rate numbers of base and altitude, which is very brief and convenient. Yet you can use it only when the two numbers are evenly measured and the resulting numbers are as small as possible. If the two numbers cannot be evenly measured, or if they can be evenly measured but the resulting numbers are still large, it turns out to be cumbersome and hard instead. So he also sets out the following rule.]}
\Unit{ceyuan-025.4}{25.4}{又法：二云數相併，以自乘於上，二之；云數相乘，又四之；以相併，以四分半乘之，又四之，以併入上位，為從方；以七十步零四分三釐七毫五絲為常法，得叀小差四步。}{Another rule: {\zhsmall [this edition: the working needs the dividend \(161^{2}=25{,}921\) and the appended coefficient \(6{,}198.5\), which this rule does not give; the Siku editors say so below]} Add the 2 stated numbers, multiply the sum by itself, place it above, and double it. Multiply the stated numbers together, then multiply by 4. Take the sum, multiply it by 0.45, then multiply by 4 and add the result into the upper position for the appended coefficient. With 70.4375 bu as the constant divisor, the zhuan small difference is 4 bu.}
\Unit{ceyuan-025.5}{25.5}{按：此法未求實數，其求從隅皆用本題數，不可通用。今依細草意另演一法於後，亦惟二和數可以度盡者用之；若不能度盡者，仍用寄分為便。}{[Siku editors: This rule does not find the dividend, and in finding the appended and corner coefficients it uses the numbers of this particular problem throughout, so it cannot be applied generally. Following the idea of the detailed working, we have now worked out another rule separately below, though it too is used only when the two sums can be evenly measured. If they cannot be evenly measured, it is still more convenient to use retaining a denominator.]}
\Unit{ceyuan-025.6}{25.6}{法曰：二和數相減，自之，為平方實。叀和除明和得數，自而倍之，内減四之除得數，再加二單數，以乘二和相併之數，為從。除得數自而四之於上；又以除得數自乘，内減四之除得數，外加一單數，自之，以減上位，為常法。得叀小差。}{[Siku editors: Rule: Subtract the 2 leg sums from one another and multiply the remainder by itself for the dividend for square-root extraction. Divide the bright leg sum by the zhuan leg sum. Multiply the quotient by itself and double it, subtract 4 times the quotient, and add 2 units. Multiply the result by the sum of the 2 leg sums for the appended coefficient. Multiply the quotient by itself and then by 4, and place the result above. Again multiply the quotient by itself, subtract 4 times the quotient, add 1 unit, and multiply the result by itself. Subtract this from the upper position for the constant divisor. This gives the zhuan small difference.]}
\Unit{ceyuan-025.7}{25.7}{草曰：以二和相約，命得叀率一、明率四步半，其兩數大小差率並同。又别得明小差、叀大差俱為半虚黄也。立天元為叀小差，以四歩半乘之，得\Tian{4.5}，為叀大差也，又為明小差，又為半虚黄。置此叀大差，又以四步半乘之，得\Tian{20.25}，為明大差也。其四差相併，得\Tian{30.25}，減於二和併，得\Tian{-30.25;253太}，即兩段太虚大小差併也。内加三段虚黄方\Tian{27}，得\Tian{-3.25;253太}，合成一个太虚三事和，即圓城徑也。以自增乘，得\Tian{10.5625;-1644.5元;64009}，為徑冪{\zhsmall 寄左}。乃置叀和，加半虚黄，得\Tian{4.5元;46}，為平勾；又置明和，内加半虚黄，得\Tian{4.5元;207}，為髙股。勾相乘，得下式\Tian{20.25;1138.5元;9522}；又四之，得\Tian{81;4554;38088}，為同數，與左相消，得下式\Tian{70.4375;6198.5元;25921}。開平方，得四步，即叀小差也。合問。}{Working: Reduce the 2 leg sums against one another, taking 1 as the zhuan rate and \(4\tfrac{1}{2}\) bu as the bright rate. The rates for the great and small differences of the 2 are both the same as these. Separately one also obtains that the bright small difference and the zhuan great difference are both half the void yellow square. Set up the celestial element as the zhuan small difference and multiply it by \(4\tfrac{1}{2}\) bu, obtaining \(4.5x\), the zhuan great difference. This is also the bright small difference and also half the void yellow square. Set out this zhuan great difference and multiply it again by \(4\tfrac{1}{2}\) bu, obtaining \(20.25x\), the bright great difference. Add the 4 differences together, obtaining \(30.25x\), and subtract this from the sum of the 2 leg sums, obtaining \(-30.25x+253\), twice the sum of the great and small differences of the great void. Add 3 times the void yellow square, \(27x\), obtaining \(-3.25x+253\). This makes up 1 great-void perimeter, which is the diameter of the round city. Multiply it by itself, obtaining \(10.5625x^{2}-1{,}644.5x+64{,}009\), the square of the diameter (set this aside on the left). Then set out the zhuan leg sum and add half the void yellow square, obtaining \(4.5x+46\), the level base. Also set out the bright leg sum and add half the void yellow square, obtaining \(4.5x+207\), the high altitude. Multiply it by the base, obtaining the following expression \(20.25x^{2}+1{,}138.5x+9{,}522\). Multiply this by 4, obtaining \(81x^{2}+4{,}554x+38{,}088\), the equal quantity. Cancel it against the left, obtaining the following expression \(70.4375x^{2}+6{,}198.5x=25{,}921\). Extract the square root, obtaining 4 bu, the zhuan small difference. This agrees with the question.}
\Unit{ceyuan-025.8}{25.8}{或問：明叀二勾共八十八步，明叀二股共一百六十五步。問答同前。}{Someone asks: The 2 bases, bright and zhuan, together measure 88 bu, and the 2 altitudes, bright and zhuan, together measure 165 bu. The question and answer are the same as before.}
\Unit{ceyuan-025.9}{25.9}{法曰：先識别得二大差共、二小差共及四差共，乃以二大差、二小差相乘為實，以四差共為法，如法得半之虚黄方。}{Rule: First, by identification one obtains the sum of the 2 great differences, the sum of the 2 small differences, and the sum of all 4 differences. Then multiply the great-difference and small-difference totals together for the dividend, and take the sum of the 4 differences as the divisor. Divide by the divisor to get half the void yellow square.}
\Unit{ceyuan-025.10}{25.10}{草曰：先置前後云數，以約法約之，得一十一，即壘率也。復各置前後數，如壘率而一，前得八，即勾率也；後得一十五，即股率也。再以勾股率求得較率七、和率二十三、弦率一十七、黄方率六、大差率九、小差率二，即見諸率。各以壘率乘之：其二和共得\Tian{253}，二較共得\Tian{77}，二弦共得\Tian{187}，二黄共得\Tian{66}，二大差共\Tian{99}，二小差共\Tian{22}，四差共\Tian{121}。已上皆為明叀所得之共數也。乃立天元一為半虚黄，便為明小差，又為叀大差也。以減於大差共，得\Tian{-1元;99}，即明大差也；又以減於小差共，得\Tian{-1元;22}，即叀小差也。以二數相增乘，得\Tian{1;-121;2178}{\zhsmall 寄左}。以天元冪與寄左相消，得\Tian{121;-2178}，上法下實，得一十八步，即半之虚黄方也。}{Working: First set out the first and second stated numbers and reduce them by the reduction rule, obtaining 11, the scale factor. Again set out the first and second numbers and divide each by the scale factor. The first gives 8, the base rate; the second gives 15, the altitude rate. Then use the base and altitude rates to find a leg-difference rate of 7, a leg-sum rate of 23, a hypotenuse rate of 17, a yellow-square rate of 6, a great-difference rate of 9, and a small-difference rate of 2. Now all the rates are known. Multiply each by the scale factor: the 2 leg sums together give \(253\), the 2 leg differences together \(77\), the 2 hypotenuses together \(187\), the 2 yellow squares together \(66\), the 2 great differences together \(99\), the 2 small differences together \(22\), and all 4 differences together \(121\). All these are totals for the bright and zhuan. Now set up the celestial element as half the void yellow square. Take it as the bright small difference and also as the zhuan great difference. Subtract it from the sum of the great differences, obtaining \(-x+99\), the bright great difference. Subtract it also from the sum of the small differences, obtaining \(-x+22\), the zhuan small difference. Multiply the 2 numbers together, obtaining \(x^{2}-121x+2{,}178\) (set this aside on the left). Cancel the square of the celestial element against what was set aside on the left, obtaining \(121x-2{,}178=0\). The upper is the divisor, the lower the dividend. This gives 18 bu, half the void yellow square.}
\Unit{ceyuan-025.11}{25.11}{以倍之，得\Tian{36}，又加於二黄共六十六，共得一百二，即明勾叀股共也，又為極黄方，又為虚弦也。又以三十六減於一百八十七，餘一百五十一，即明股叀勾共也。此數内減虚弦，餘\Tian{49}，為明叀二差較也，此名傍差。以旁差減二弦共一百八十七，餘得\Tian{138}，即太虚和也。却加入虚弦一百二，併得\Tian{240}，為太虚三事和，即圓城徑也。合問。}{Double it, obtaining \(36\), and add this to 66, the sum of the 2 yellow squares. Together they give 102, which is the bright base and zhuan altitude together, and is also the pole yellow square and the void hypotenuse. Next subtract 36 from 187, leaving 151, the bright altitude and zhuan base together. Subtract the void hypotenuse from this, leaving \(49\), the difference between the 2 leg differences, bright and zhuan. This is called the adjacent difference. Subtract the adjacent difference from 187, the sum of the 2 hypotenuses, leaving \(138\), the great-void leg sum. Then add in 102, the void hypotenuse, to get \(240\) in all, the great-void perimeter, which is the diameter of the round city. This agrees with the question.}
\Unit{ceyuan-025.12}{25.12}{又或以虚黄方加於上和共二百五十三，得\Tian{289}，為極弦也；以旁差減極弦，餘二百四十步，亦同。}{Or add the void yellow square to 253, the sum of the leg sums above, obtaining \(289\), the pole hypotenuse. Subtract the adjacent difference from the pole hypotenuse, leaving 240 bu, the same result.}
\Unit{ceyuan-025.13}{25.13}{又或前後副置勾股較和弦黄六率在地，前以小差率二因之，則勾得\Tian{16}，股得\Tian{30}，較得\Tian{14}，和得\Tian{46}，弦得\Tian{34}，黄得\Tian{12}，即叀段各數也；後以大差率九因之，則勾得\Tian{72}，股得\Tian{135}，較得\Tian{63}，和得\Tian{207}，弦得\Tian{153}，黄得\Tian{54}，即明段各數也。既得明叀各數，餘可知{\zhsmall 按：此因明弦即皇極形勾弦差，叀弦即皇極形股弦差，故以小差率乘各率，即得叀段各數；以大差率乘各率，即得明段各數也}。}{Or again, set out in duplicate on the counting surface, front and back, the six rates: base, altitude, leg difference, leg sum, hypotenuse, and yellow square. Multiply the front set by the small-difference rate 2, and the base comes to \(16\), the altitude to \(30\), the leg difference to \(14\), the leg sum to \(46\), the hypotenuse to \(34\), and the yellow square to \(12\). These are the respective numbers of the zhuan piece. Multiply the back set by the great-difference rate 9, and the base comes to \(72\), the altitude to \(135\), the leg difference to \(63\), the leg sum to \(207\), the hypotenuse to \(153\), and the yellow square to \(54\). These are the respective numbers of the bright piece. Once you have the respective numbers of the bright and zhuan pieces, you can know the rest. [Siku editors: This is because the bright hypotenuse is the difference of base and hypotenuse of the imperial-pole figure, and the zhuan hypotenuse is the difference of altitude and hypotenuse of the imperial-pole figure. So multiplying each rate by the small-difference rate gives the respective numbers of the zhuan piece, and multiplying each rate by the great-difference rate gives the respective numbers of the bright piece.]}
\Unit{ceyuan-025.14}{25.14}{按：右二卷明叀前十八問、後十六問，在集中尤為神妙，惜其中有偶爾思省未至者，亦未暇修飾故耳。}{[Siku editors: In the two books above, the first 18 problems and the last 16 problems on bright and zhuan are especially wondrous and subtle within the collection. It is only a pity that here and there his thought did not reach far enough, simply because he had not yet found the time to polish them.]}
\UnitEnd{ceyuan-025.15}{25.15}{測圓海鏡卷八}{Sea Mirror of Circle Measurements, Volume 8}
\Chapter{10}{卷九}{Volume 9. The Great Hypotenuse and the Great Leg Sum}{Volume 9. The Great Hypotenuse and the Great Leg Sum}{Volume 9. The Great Hypotenuse and the Great Leg Sum}
\Unit{ceyuan-026.1}{26.1}{欽定四庫全書。《測圓海鏡》卷九。元·李冶撰。}{Imperially Commissioned Complete Library of the Four Treasuries. Sea Mirror of Circle Measurements, Volume 9. Written by Li Ye of the Yuan.}
\UnitHead{ceyuan-026.2}{26.2}{大斜四問}{4 Questions on the Great Hypotenuse}
\Unit{ceyuan-026.3}{26.3}{或問：甲、丙俱在中心，丙望南門直行，不知步數而止；甲出東門直行，不知步數，望見丙，斜行與丙相㑹。二人共行了六百八十步，仍云甲直行少於丙直行一百一十九步。問答同前。}{Someone asks: A and C are both at the center. C walks straight toward the south gate and stops after an unknown number of bu. A walks straight out through the east gate for an unknown number of bu, sights C, and takes an oblique walk to meet C. The two walk 680 bu in all. It is also said that A's straight walk is 119 bu shorter than C's. The question and answer are the same as before.}
\Unit{ceyuan-026.4}{26.4}{法曰：二數相減，餘以為冪，内却減差冪，為平實。二數相減，又四之於上，又加入二之差步，為益從。二步常法。得皇極勾。}{Rule: Subtract the 2 numbers from one another, take the square of the remainder, then subtract the square of the leg difference from it for the dividend for square-root extraction. Subtract the 2 numbers from one another again, multiply the remainder by 4, and place it above. Add in twice the difference in bu for the augmenting appended coefficient. The constant divisor is 2 bu. This gives the imperial-pole base.}
\Unit{ceyuan-026.5}{26.5}{草曰：别得共步即皇極三事和，少步即勾股差也。立天元一為皇極勾，加少步得\Tian{1元;119}，為股也。又以天元加股得\Tian{2元;119}，為和也。以和減共步得\Tian{-2元;561}，為弦也。弦自之得\Tian{4;-2244;314721}，為一段弦冪{\zhsmall 寄左}。然後置股，以天元乘之，又倍之，得\Tian{2;238元}，為二直積；加入少步冪\Tian{14161}，共得\Tian{2;238元;14161}，為同數。與左相消，得\Tian{-2;2482;300560}，平方而一，得一百三十六，即勾也。勾加差為股，勾股相乘倍之為實，勾股和減共步為法，得城徑。}{Working: Separately one obtains that the total walk is the imperial-pole perimeter and that the shortfall in bu is the leg difference. Set up the celestial element as the imperial-pole base. Add the shortfall in bu, obtaining \(x+119\), the altitude. Then add the celestial element to the altitude, obtaining \(2x+119\), the leg sum. Subtract the leg sum from the total walk, obtaining \(-2x+561\), the hypotenuse. Multiply the hypotenuse by itself, obtaining \(4x^{2}-2{,}244x+314{,}721\), 1 square of the hypotenuse (set this aside on the left). Then set out the altitude, multiply it by the celestial element, and double the result, obtaining \(2x^{2}+238x\), twice the rectangular product. Add in the square of the shortfall in bu, \(14{,}161\), obtaining \(2x^{2}+238x+14{,}161\) altogether, the equal quantity. Cancel it against the left, obtaining \(-2x^{2}+2{,}482x=300{,}560\). Extract the square root, obtaining 136, the base. Add the leg difference to the base for the altitude. Multiply the base and altitude together and double the product for the dividend. Subtract the leg sum from the total walk for the divisor. This gives the diameter of the city.}
\Unit{ceyuan-026.6}{26.6}{又法：云數併與云數差相乘{\zhsmall 按：此句有誤，當云和數與倍差相加相減，二得數相乘}，為平實。云數併與二數差相併，得數以減於八之共步，為益從{\zhsmall 按：此只云六因和步為益從，亦同}。一步常法。得皇極黄方。}{Another rule: Multiply the sum of the stated numbers by the difference of the stated numbers [Siku editors: This clause is mistaken, and should say to add and subtract the sum number and twice the difference, then multiply the two resulting numbers together], as the dividend for square-root extraction. Add together the sum of the stated numbers and the difference of the two numbers, and subtract what you get from 8 times the total in bu, as the augmenting appended coefficient [Siku editors: Here simply saying ``multiply the sum in bu by 6 as the augmenting appended coefficient'' is the same]. 1 bu is the constant divisor. This gives the imperial-pole yellow square.}
\Unit{ceyuan-026.7}{26.7}{草曰：立天元一為黄方{\zhsmall 即虚弦也}，副置之。上位加共步，得\Tian{1元;680}，為二和也；下位減共步，得\Tian{-1元;680}，為二弦也。先以二和自乘，得\Tian{1;1360元;462400}，為四段和冪；又以二弦自乘，得\Tian{1;-1360元;462400}，為四段弦冪。二數相減，餘得\Tian{2720元}，又倍之，得下式\Tian{5440元}，為十六段直積於天元位{\zhsmall 寄左}。然後副置二和，上位加二之少步，得\Tian{1元;918}，為四股；下位減二之少步，得\Tian{1元;442}，為四勾。勾股相乘，得\Tian{1;1360元;405756}，為同數。與左相消，得\Tian{-1;4080;405756}，平方而一，得一百二步，即皇極黄方也。餘各依法求之，合問。}{Working: Set up the celestial element as the yellow square (that is, the void hypotenuse), and set it out in duplicate. In the upper position add the total walk, obtaining \(x+680\), twice the leg sum. Subtract the lower position from the total walk, obtaining \(-x+680\), twice the hypotenuse. First multiply twice the leg sum by itself, obtaining \(x^{2}+1{,}360x+462{,}400\), 4 times the square of the leg sum. Then multiply twice the hypotenuse by itself, obtaining \(x^{2}-1{,}360x+462{,}400\), 4 times the square of the hypotenuse. Subtract the 2 numbers from one another, leaving \(2{,}720x\). Double it, obtaining the following expression \(5{,}440x\), 16 times the rectangular product in the celestial-element position (set this aside on the left). Then set out twice the leg sum in duplicate. In the upper position add twice the shortfall in bu, obtaining \(x+918\), 4 times the altitude. In the lower position subtract twice the shortfall in bu, obtaining \(x+442\), 4 times the base. Multiply the base and altitude together, obtaining \(x^{2}+1{,}360x+405{,}756\), the equal quantity. Cancel it against the left, obtaining \(-x^{2}+4{,}080x=405{,}756\). Extract the square root, obtaining 102 bu, the imperial-pole yellow square. The rest are each found according to the rules. This agrees with the question.}
\Unit{ceyuan-026.8}{26.8}{或問：甲、丙俱在西北隅起，丙向南行，不知步數而立；甲向東行，望見丙，就丙斜行六百八十步，與丙相㑹。丙云：「我南行步多於甲東行二百八十步。」問答同前。}{Someone asks: A and C both start at the northwest corner. C walks south and stops after an unknown number of bu. A walks east, sights C, and takes an oblique walk of 680 bu toward C, meeting C. C says, ``My southward walk was 280 bu longer than A's eastward walk.'' The question and answer are the same as before.}
\Unit{ceyuan-026.9}{26.9}{法曰：以云數差乘云數併，為實；倍多步，為從；二為平隅。得大勾。}{Rule: Multiply the difference of the stated numbers by their sum for the dividend. Double the excess in bu for the appended coefficient. Take 2 as the corner coefficient for square-root extraction. This gives the great base.}
\Unit{ceyuan-026.10}{26.10}{草曰：立天元為大平{\zhsmall 按：大平即大勾}，加差得\Tian{1元;280}，為股。倍天元乘之，得\Tian{2;560元}，為二積{\zhsmall 寄左}。然後以斜步多步併\Tian{960}與斜步多步較\Tian{400}相乘，得\Tian{384000}，為同數。與左相消，得\Tian{2;560元;384000}，開平方，得三百二十步，即大勾也。合問。}{Working: Set up the celestial element as the great horizontal [Siku editors: The great horizontal is the great base], and add the difference, obtaining \(x+280\), the altitude. Multiply it by twice the celestial element, obtaining \(2x^{2}+560x\), twice the product (set this aside on the left). Then multiply the sum of the oblique walk and the excess in bu, \(960\), by the difference of the oblique walk and the excess in bu, \(400\), obtaining \(384{,}000\), the equal quantity. Cancel it against the left, obtaining \(2x^{2}+560x=384{,}000\). Extract the square root, obtaining 320 bu, the great base. This agrees with the question.}
\Unit{ceyuan-026.11}{26.11}{或問：甲、乙二人共立於艮隅，乙南行，過城外而立；甲東行，望乙，與城叅相直而止。丙、丁二人共立於坤隅，丁向東行，過城門而立；丙向南行，望丁及甲、乙，悉與城俱相直。丙復就甲斜行六百八十步，與甲相㑹。乙、丁又云：「吾二人直行共得三百四十二。」問答同前。}{Someone asks: A and B are both standing at the corner at point Gen. B walks south, passes outside the city, and stops. A walks east, looks toward B, and stops in one line with B and the city. C and D are both standing at the corner at point Kun. D walks east, passes the city gate, and stops. C walks south and looks toward D as well as A and B, all in one line with the city. C then takes an oblique walk of 680 bu toward A and meets A. B and D also say, ``Our two straight walks come to 342 in all.'' The question and answer are the same as before.}
\Unit{ceyuan-026.12}{26.12}{法曰：二云數相乘，倍之為實。倍斜行於上，以二云數相減，加上位，為從。一步常法。開平方，得城徑。}{Rule: Multiply the 2 stated numbers together and double the product for the dividend. Double the oblique walk and place the result above. Subtract the 2 stated numbers from one another and add their difference to the upper position for the appended coefficient. The constant divisor is 1 bu. Extract the square root to get the diameter of the city.}
\Unit{ceyuan-026.13}{26.13}{草曰：别得斜步即大弦也，其共步則一徑、一虚弦共也，其二數相併為一大和、一虚弦共數也。立天元為徑，減於共步，得\Tian{-1元;342}，為虚弦也。以虚弦復減於天元，得\Tian{2元;-342}，為虚和；以斜步乘之，得\Tian{1360;-232560}{\zhsmall 寄左}。乃以天元加斜步，得\Tian{1元;680}，為大和；以虚弦乘之，得\Tian{-1;-338元;232560}，為同數。與左相消，得\Tian{1;1698;465120}，開平方，得二百四十步，即城徑也。合問。}{Working: Separately one obtains that the oblique walk is the great hypotenuse. The total walk is 1 diameter and 1 void hypotenuse together, and the 2 numbers added together make 1 great leg sum and 1 void hypotenuse. Set up the celestial element as the diameter and subtract it from the total walk, obtaining \(-x+342\), the void hypotenuse. Subtract the void hypotenuse in turn from the celestial element, obtaining \(2x-342\), the void leg sum. Multiply it by the oblique walk, obtaining \(1{,}360x-232{,}560\) (set this aside on the left). Then add the celestial element to the oblique walk, obtaining \(x+680\), the great leg sum. Multiply it by the void hypotenuse, obtaining \(-x^{2}-338x+232{,}560\), the equal quantity. Cancel it against the left, obtaining \(x^{2}+1{,}698x=465{,}120\). Extract the square root, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-026.14}{26.14}{或問：甲從北門向東直行，庚從西門穿城東行，丙從西門向南直行，壬從北門穿城南行，四人遥相望，悉與城叅相直。只云丙相望處六百八十步，庚、壬穿城共行了六百三十一步。問答同前。}{Someone asks: A walks straight east from the north gate. G walks east from the west gate through the city. C walks straight south from the west gate. J walks south from the north gate through the city. The four look at one another from a distance, all in one line with the city. All we are told is that C looks across from 680 bu away {\zhsmall [this edition: the distance between A and C, who look at each other; so the working]} and that G and J walk 631 bu in all through the city. The question and answer are the same as before.}
\Unit{ceyuan-026.15}{26.15}{法曰：共步自之得數；以共步減斜，餘自乘，以減上，為實。二之斜步，加入共步減斜餘數，為從。一步常法。得城徑。}{Rule: Multiply the total walk by itself. Subtract the total walk from the oblique walk, multiply the remainder by itself, and subtract this from the result above for the dividend. To twice the oblique walk add the remainder from subtracting the total walk from the oblique walk, for the appended coefficient. The constant divisor is 1 bu. This gives the diameter of the city.}
\Unit{ceyuan-026.16}{26.16}{草曰：共行步為一徑與皇和共也，又為大和皇弦差也；甲、丙相望即大弦也。以共步減大弦，餘\Tian{49}，為皇極弦上減一徑也。立天元一為圓徑，減於共步，得\Tian{-1元;631}，為皇極和也；以自之，得\Tian{1;-1262;398161}，於上。弦内減共步，餘\Tian{49}，又以天元加之，得\Tian{1元;49}，為皇極弦；以自之，得\Tian{1;98;2401}，減上位，餘得\Tian{-1360;395760}，為兩个皇直積{\zhsmall 寄左}。乃以天元乘皇弦，得下式\Tian{1;49元}，為同數。與左相消，得\Tian{1;1409;395760}，開平方，得二百四十步，即城徑也。合問。}{Working: The total walk is 1 diameter and the imperial leg sum together. It is also the difference between the great leg sum and the imperial hypotenuse. The line on which A and C look at each other is the great hypotenuse. Subtract the total walk from the great hypotenuse, leaving \(49\), the imperial-pole hypotenuse less 1 diameter. Set up the celestial element as the diameter of the circle and subtract it from the total walk, obtaining \(-x+631\), the imperial-pole leg sum. Multiply it by itself, obtaining \(x^{2}-1{,}262x+398{,}161\), and place it above. Subtract the total walk from the hypotenuse, leaving \(49\), then add the celestial element to it, obtaining \(x+49\), the imperial-pole hypotenuse. Multiply it by itself, obtaining \(x^{2}+98x+2{,}401\), and subtract it from the upper position, leaving \(-1{,}360x+395{,}760\), twice the imperial rectangular product (set this aside on the left). Then multiply the celestial element by the imperial hypotenuse, obtaining the following expression \(x^{2}+49x\), the equal quantity. Cancel it against the left, obtaining \(x^{2}+1{,}409x=395{,}760\). Extract the square root, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\UnitHead{ceyuan-026.17}{26.17}{大和八問}{8 Questions on the Great Leg Sum}
\Unit{ceyuan-026.18}{26.18}{或問：庚從西門穿城東行二百五十六步而立，壬從北門穿城南行三百七十五步而立。又有甲、丙二人俱在乾隅，甲向東行，丙向南行，各不知步數而立。四人遙相望，只云甲、丙共行了九百二十步。問答同前。}{Someone asks: G walks east from the west gate through the city for 256 bu and stops. J walks south from the north gate through the city for 375 bu and stops. There are also A and C, both at the corner at point Qian. A walks east and C walks south. Each stops after an unknown number of bu. The four look at one another from a distance. All we are told is that A and C have walked 920 bu in all. The question and answer are the same as before.}
\Unit{ceyuan-026.19}{26.19}{法曰：庚東行冪、壬南行冪相併於上。併庚壬步而倍之，内減大和，餘復減於庚壬共，得數{\zhsmall 按：或云併庚壬步以減大和，亦同}，以自乘，減上位，為平實。併庚壬步，為益從。半步為隅法。得城徑。}{Rule: Add the square of G's eastward walk and the square of J's southward walk, and place the sum above. Add the walks of G and J and double the sum. Subtract the great leg sum from it, then subtract the remainder from the total walk of G and J. Take the result [Siku editors: Or say to add the walks of G and J and subtract their sum from the great leg sum. It is the same] and multiply it by itself. Subtract this from the upper position for the dividend for square-root extraction. Add the walks of G and J for the augmenting appended coefficient. Take \(\tfrac{1}{2}\) bu as the corner coefficient. This gives the diameter of the city.}
\Unit{ceyuan-026.20}{26.20}{草曰：立天元一為圓徑，以半之，副置二位：上以減於庚東行，得\Tian{-0.5元;256}，為平弦也；下以減於壬南行，得\Tian{-0.5元;375}，為髙弦也。二弦相併，得\Tian{-1元;631}，為皇弦虚弦共也。倍此數，得\Tian{-2元;1262}，為大弦虚弦共也。以大弦虚弦共減於大和，餘\Tian{2元;-342}，為虚勾虚股共也。天元内減虚勾虚股共，餘\Tian{-1元;342}，即虚弦也。復置皇弦虚弦共，内減虚弦，餘\Tian{0元;289}，即皇極弦也。以自之，得\Tian{0元;83521}{\zhsmall 寄左}。然後以平弦自之，得下式\Tian{0.25;-256;65536}，為勾冪也；又以髙弦自之，得\Tian{0.25;-375;140625}，為股冪也。二冪相併，得\Tian{0.5;-631;206161}，為同數。與左相消，得\Tian{-0.5;631;122640}，平方而一，得二百四十步，即城徑也。合問。}{Working: Set up the celestial element as the diameter of the circle, halve it, and set it out in duplicate in 2 positions. Subtract the upper position from G's eastward walk, obtaining \(-0.5x+256\), the level hypotenuse. Subtract the lower position from J's southward walk, obtaining \(-0.5x+375\), the high hypotenuse. Add the 2 hypotenuses together, obtaining \(-x+631\), the imperial and void hypotenuses together. Double this number, obtaining \(-2x+1{,}262\), the great and void hypotenuses together. Subtract the sum of the great and void hypotenuses from the great leg sum, leaving \(2x-342\), the void base and void altitude together. Subtract the sum of the void base and void altitude from the celestial element, leaving \(-x+342\), the void hypotenuse. Again set out the sum of the imperial and void hypotenuses and subtract the void hypotenuse, leaving \(289\), the imperial-pole hypotenuse. Multiply it by itself, obtaining \(83{,}521\) (set this aside on the left). Then multiply the level hypotenuse by itself, obtaining the following expression \(0.25x^{2}-256x+65{,}536\), the square of the base. Also multiply the high hypotenuse by itself, obtaining \(0.25x^{2}-375x+140{,}625\), the square of the altitude. Add the 2 squares together, obtaining \(0.5x^{2}-631x+206{,}161\), the equal quantity. Cancel it against the left, obtaining \(-0.5x^{2}+631x=122{,}640\). Extract the square root, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-026.21}{26.21}{或問：丙、甲俱在西北隅，甲向東行，不知步數而立；丙向南行，望見甲，就甲斜行，與甲相㑹。甲直行、丙直行共九百二十步{\zhsmall 甲步少於丙步}。又出東門南行有柳樹一株，出南門東行有槐樹一株。戊、己二人同在巽隅，戊就柳樹，己從槐樹，亦與甲、乙遥相望。只云己行少於戊行數與兩樹相距數相併，得一百四十四步；其二數相減，餘六十步。問答同前。}{Someone asks: C and A are both at the northwest corner. A walks east and stops after an unknown number of bu. C walks south, sights A, and takes an oblique walk toward A to meet A. A's straight walk and C's straight walk come to 920 bu together (A's walk is shorter than C's). There is one willow tree south of the east gate and one pagoda tree east of the south gate. E and F are both at the corner at point Xun. E goes to the willow and F to the pagoda tree, and they and A and B {\zhsmall [this edition: it is C, not B]} also look at one another from a distance. All we are told is that the amount by which F's walk falls short of E's, added to the distance between the two trees, gives 144 bu. Subtract the 2 numbers from one another, and 60 bu remain. The question and answer are the same as before.}
\Unit{ceyuan-026.22}{26.22}{法曰：二云數相併而半之，為虚弦，以乘大和九百二十步於上；以一百四十四減大和，以虚較乘之，減上位，為平實。以一百四十四減大和，又二之於上，以二之虚較減上位{\zhsmall 按：或云倍甲丙直行共，加己戊較與兩樹距之較，減三之己戊較與兩樹距之和，亦同}，為從。四虚隅。得太虚勾。}{Rule: Add the 2 stated numbers and halve the sum for the void hypotenuse. Multiply it by the great leg sum of 920 bu and place the product above. Subtract 144 from the great leg sum, multiply the remainder by the void leg difference, and subtract the product from the upper position for the dividend for square-root extraction. Subtract 144 from the great leg sum, double the remainder, and place it above. Subtract twice the void leg difference from the upper position [Siku editors: Or double the total of A's and C's straight walks, add the difference between the gap in F's and E's walks and the distance between the two trees, and subtract 3 times the sum of the gap in F's and E's walks and the distance between the two trees. It is the same] for the appended coefficient. The empty corner coefficient is 4. This gives the great-void base.}
\Unit{ceyuan-026.23}{26.23}{草曰：别得甲丙直行共即大和也，戊就柳樹步即虚股也，己就槐樹步即虚勾也，其一百四十四步即二明勾，其六十步即二叀股也。立天元一為虚勾，加明勾，得\Tian{1元;72}，為半徑也；倍之，得\Tian{2元;144}，即城徑也{\zhsmall 又為虚弦上三事和}。二云數相併而半之，得\Tian{102}，即小弦也；相減而半之，得\Tian{42}，即小較也。以天元加較，得\Tian{1元;42}，即小股也。小勾股共，得\Tian{2元;42}，即小和也。以小三事減大和，得\Tian{-2元;776}，即大弦也。乃先置小和，以大弦乘之，得下式\Tian{-4;1468;32592}{\zhsmall 寄左}。次以小弦乘大和，得\Tian{0元;93840}，與左相消，得下式\Tian{-4;1468;61248}，開平方，得四十八步，即虚勾也。加明勾，又倍之，得二百四十步，即城徑也。合問。}{Working: Separately one obtains that the total of A's and C's straight walks is the great leg sum, that E's walk to the willow is the void altitude, and that F's walk to the pagoda tree is the void base. The 144 bu are twice the bright base, and the 60 bu twice the zhuan altitude. Set up the celestial element as the void base and add the bright base, obtaining \(x+72\), the radius. Double it, obtaining \(2x+144\), the diameter of the city (also the perimeter on the void hypotenuse). Add the 2 stated numbers and halve the sum, obtaining \(102\), the small hypotenuse. Subtract them from one another and halve the difference, obtaining \(42\), the small leg difference. Add the celestial element to the leg difference, obtaining \(x+42\), the small altitude. Add the small base and altitude together, obtaining \(2x+42\), the small leg sum. Subtract the small perimeter from the great leg sum, obtaining \(-2x+776\), the great hypotenuse. Now first set out the small leg sum and multiply it by the great hypotenuse, obtaining the following expression \(-4x^{2}+1{,}468x+32{,}592\) (set this aside on the left). Next multiply the great leg sum by the small hypotenuse, obtaining \(93{,}840\). Cancel it against the left, obtaining the following expression \(-4x^{2}+1{,}468x=61{,}248\). Extract the square root, obtaining 48 bu, the void base. Add the bright base and double the sum, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-026.24}{26.24}{或問：甲從乾隅東行，乙從艮隅南行，丙從乾隅南行，丁從坤隅東行，四人遥相望見。既而甲還至艮隅就乙，丙還至坤隅就丁。甲、丙直行共九百二十步，甲還就乙共二百三十步，丙還就丁共五百五十二步。問答同前。}{Someone asks: A walks east from the corner at point Qian, B south from the corner at point Gen, C south from the corner at point Qian, and D east from the corner at point Kun. The four sight one another from a distance. Then A goes back to the corner at point Gen and on to B, and C goes back to the corner at point Kun and on to D. A's and C's straight walks come to 920 bu in all. A walks a total of 230 bu in returning to meet B, and C a total of 552 bu in returning to meet D. The question and answer are the same as before.}
\Unit{ceyuan-026.25}{26.25}{法曰：併就數，以減直行共，復以所併就數乘之，為實。併就數減直行共，得數，復加入直行共，為法。得虚弦。}{Rule: Add the meeting walks together and subtract their sum from the total of the straight walks. Multiply the remainder by the sum of the meeting walks for the dividend. Subtract the sum of the meeting walks from the total of the straight walks, then add the result back to the total of the straight walks for the divisor. This gives the void hypotenuse.}
\Unit{ceyuan-026.26}{26.26}{草曰：别得甲丙直行共為大和也，甲還就乙步為小差勾股共也，丙還就丁步為大差勾股共也。以大差勾股共減於大股，餘即虚勾也；以小差勾股共減於大勾，餘即虚股也。二數相併，得\Tian{782}，為大弦虚弦共也；二數相減，餘\Tian{322}，為通差及大虚勾股差共也。又併二數而半之，得\Tian{391}，為太極弦虚弦共，又為太極勾股共也。立天元一為虚弦，先以二共數減於大和，餘\Tian{138}，為虚勾虚股和，於上；次以虚弦減於二共數，餘\Tian{-1元;782}，為大弦，以乘上位，得下\Tian{-138元;107916}{\zhsmall 寄左}。然後以天元乘大和，得\Tian{920元}，為同數。與左相消，得\Tian{1058;107916}，上法下實，得一百二步，即虚弦也。加入虚和，得二百四十步，即城徑也。合問。}{Working: Separately one obtains that the total of A's and C's straight walks is the great leg sum, that A's return walk to B is the small-difference base and altitude together, and that C's return walk to D is the great-difference base and altitude together. Subtract the sum of the great-difference base and altitude from the great altitude, leaving the void base. Subtract the sum of the small-difference base and altitude from the great base, leaving the void altitude. Add the 2 numbers together, obtaining \(782\), the great and void hypotenuses together. Subtract the 2 numbers from one another, leaving \(322\), the sum of the through leg difference and the great-void leg difference. Add the 2 numbers again and halve their sum, obtaining \(391\), the great-pole hypotenuse and the void hypotenuse together, which is also the great-pole base and altitude together. Set up the celestial element as the void hypotenuse. First subtract the sum of the 2 totals from the great leg sum, leaving \(138\), the sum of the void base and altitude, and place it above. Next subtract the void hypotenuse from the sum of the 2 totals, leaving \(-x+782\), the great hypotenuse. Multiply it by the upper position, obtaining the following expression \(-138x+107{,}916\) (set this aside on the left). Then multiply the great leg sum by the celestial element, obtaining \(920x\), the equal quantity. Cancel it against the left, obtaining \(1{,}058x=107{,}916\). The upper is the divisor, the lower the dividend. This gives 102 bu, the void hypotenuse. Add in the void leg sum, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-026.27}{26.27}{又法：併云數，減大和，復以二數相減乘之，為實。併云數減大和，得數，復加入大和，為法。得虚差。}{Another rule: Add the stated numbers, subtract their sum from the great leg sum, and multiply the remainder by the difference of the 2 numbers for the dividend. Subtract the sum of the stated numbers from the great leg sum, then add the result to the great leg sum for the divisor. This gives the void leg difference.}
\Unit{ceyuan-027.1}{27.1}{草曰：立天元一為虚較。先以併云數減大和，餘\Tian{138}為虚和，於上；次以天元減於二就步較\Tian{322}，得\Tian{-1元;322}，為通差，以乘之，得\Tian{-138元;44436}{\zhsmall 寄左}。然後以天元乘大和，得\Tian{920元}，為同數，與左相消，得\Tian{1058;44436}，上法下實，得四十二步，即虚差也。副置虚和為二位：上加虚差而半之，得九十，即虚股也；下減虚差而半之，得四十八，即虚勾也。勾冪、股冪相併，得\Tian{10404}，開平方，得一百二步，即虚弦也。加入虚和，得二百四十步，即城徑也。合問。}{Working: Set up the celestial element as the void leg difference. First subtract the sum of the stated numbers from the great leg sum, leaving \(138\), the void leg sum, and place it above. Next subtract the celestial element from the difference of the 2 meeting walks, \(322\), obtaining \(-x+322\), the through leg difference. Multiply the number above by it, obtaining \(-138x+44{,}436\) (set this aside on the left). Then multiply the great leg sum by the celestial element, obtaining \(920x\), the equal quantity. Cancel it against the left, obtaining \(1{,}058x=44{,}436\). The upper is the divisor, the lower the dividend. This gives 42 bu, the void leg difference. Set out the void leg sum in duplicate in 2 positions. In the upper position add the void leg difference and halve the result, obtaining 90, the void altitude. In the lower position subtract the void leg difference and halve the result, obtaining 48, the void base. Add the squares of the base and altitude together, obtaining \(10{,}404\). Extract the square root, obtaining 102 bu, the void hypotenuse. Add in the void leg sum, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-027.2}{27.2}{或問：依前見大和，只云股圓差上勾弦差二百一十六，勾圓差上股弦差二十步。問答同前。}{Someone asks: With the great leg sum given as before, all we are told is that the difference of base and hypotenuse on the altitude--circle difference is 216, and the difference of altitude and hypotenuse on the base--circle difference is 20 bu. The question and answer are the same as before.}
\Unit{ceyuan-027.3}{27.3}{法曰：以云數二十步減通和，復以二十步乘之，於上；以云數二百一十六減九百步{\zhsmall 按：即併二差以減大和}而半之，乘上位，為立實。三因二十步以減通和，得八百六十；以二百一十六減通和而半之，得二百四十二；二數相乗訖，内減二十之九百步；又以三百四十二及二百一十六共得五百五十八，又以之以減之，為從方{\zhsmall 按：取從方内語有誤，當云：三因小差減大和，併二差減大和，半之，相乘於上；三因大和，加大差，減三之小差，半之，以小差乘之，得數減上位，為從方}。以二百一十六減通和，又以三之二十步減通和，相併於上；以二之五百五十八内却減二十步，餘以減上位，為益亷{\zhsmall 按：取益亷内語亦有誤，當云：三因大和減六之小差，為益亷}。四步常法，得小差股。}{Rule: Subtract the stated 20 bu from the through leg sum, multiply the remainder by 20 bu, and place the result above. Subtract the stated 216 from 900 bu [Siku editors: That is, add the 2 differences and subtract their sum from the great leg sum], halve the remainder, and multiply the upper position by it for the dividend for cube-root extraction. Subtract 3 times 20 bu from the through leg sum, obtaining 860. Subtract 216 from the through leg sum and halve the remainder, obtaining 242 {\zhsmall [this edition: the calculation gives 342: both given differences are taken away, \((920-236)/2\)]}. Multiply the 2 numbers together, then subtract 20 times 900 bu from the product. Also add 342 and 216, obtaining 558 together, and use this to subtract from the result {\zhsmall [this edition: 20 times 558 is taken away: \(294{,}120-18{,}000-11{,}160=264{,}960\)]} for the appended coefficient [Siku editors: There is an error in the wording for finding the appended coefficient. It should say: Subtract 3 times the small difference from the great leg sum. Subtract the sum of the 2 differences from the great leg sum and halve the remainder. Multiply the 2 results together and place the product above. Take 3 times the great leg sum, add the great difference, subtract 3 times the small difference, and halve the result. Multiply it by the small difference, then subtract that product from the upper position for the appended coefficient]. Subtract 216 from the through leg sum, and also subtract 3 times 20 bu from the through leg sum. Add the results and place the sum above. From twice 558 subtract 20 bu, then subtract the remainder {\zhsmall [this edition: the calculation adds it: \((920-236)+860+1{,}096=2{,}640\)]} from the upper position for the augmenting edge coefficient [Siku editors: The wording for finding the augmenting edge coefficient is also wrong. It should say to subtract 6 times the small difference from 3 times the great leg sum for the augmenting edge coefficient]. With 4 bu as the constant divisor, this gives the small-difference altitude.}
\Unit{ceyuan-027.4}{27.4}{草曰：别得小差上股弦差\Tian{20}，加二股，為大勾也；大差上勾弦差\Tian{216}，加二勾，為大股也。立天元一為小差股，加\Tian{20}，得\Tian{1元;20}，為小差弦也。小差弦上又加天元，得\Tian{2元;20}，為通勾，以減於和步，得\Tian{-2元;900}，為通股也。通股内減大差上勾弦差\Tian{216}，得\Tian{-2元;684}，半之，得下式\Tian{-1元;342}，即大差之勾也。大差勾上又加勾弦差\Tian{216}，得\Tian{-1元;558}，為大差弦也。再置通股，以小差弦乘之，得\Tian{-2;860;18000}，以天元除之，得\Tian{-2元;860太;18000}，為一个大弦也{\zhsmall 泛寄}。再置通勾，以大差弦乘之，得\Tian{-2;1096元;11160}，合以大差勾除，不除，寄母，便以為大弦{\zhsmall 寄左}。乃以大差勾乘泛寄，得\Tian{2;-1544元;276120太;6156000}，為同數，與左相消，得\Tian{-4;2640;-264960;6156000}，益積開立方，得一百五十步，為小差股也。合問。}{Working: Separately one obtains that the difference of altitude and hypotenuse on the small difference, \(20\), plus twice the altitude, is the great base, and that the difference of base and hypotenuse on the great difference, \(216\), plus twice the base, is the great altitude. Set up the celestial element as the small-difference altitude and add \(20\), obtaining \(x+20\), the small-difference hypotenuse. Add the celestial element to the small-difference hypotenuse, obtaining \(2x+20\), the through base. Subtract it from the sum in bu, obtaining \(-2x+900\), the through altitude. From the through altitude subtract the difference of base and hypotenuse on the great difference, \(216\), obtaining \(-2x+684\). Halve it, obtaining the following expression \(-x+342\), the great-difference base. Then add the difference of base and hypotenuse, \(216\), to the great-difference base, obtaining \(-x+558\), the great-difference hypotenuse. Again set out the through altitude and multiply it by the small-difference hypotenuse, obtaining \(-2x^{2}+860x+18{,}000\). Divide by the celestial element, obtaining \(-2x+860+18{,}000x^{-1}\), 1 great hypotenuse (set this aside provisionally). Again set out the through base and multiply it by the great-difference hypotenuse, obtaining \(-2x^{2}+1{,}096x+11{,}160\). It should be divided by the great-difference base; without dividing, retain it as denominator and simply take this as the great hypotenuse (set this aside on the left). Then multiply what was set aside provisionally by the great-difference base, obtaining \(2x^{2}-1{,}544x+276{,}120+6{,}156{,}000x^{-1}\), the equal quantity. Cancel it against the left, obtaining \(-4x^{2}+2{,}640x-264{,}960=6{,}156{,}000x^{-1}\). Extract the cube root with the augmented dividend, obtaining 150 bu, the small-difference altitude. This agrees with the question.}
\Unit{ceyuan-027.5}{27.5}{或問：依見前大和，只云髙弦平弦共得三百九十一步，髙弦平弦相較得一百一十九步。問答同前。}{Someone asks: With the great leg sum given as before, all we are told is that the high and level hypotenuses together give 391 bu, and that the difference between the high and level hypotenuses is 119 bu. The question and answer are the same as before.}
\Unit{ceyuan-027.6}{27.6}{法曰：以較數冪減於共數冪，又半之，為實；以共數減大和，為益從；一步常法；開平方，得圓徑。}{Rule: Subtract the square of the difference from the square of the sum, and halve the result for the dividend. Subtract the sum from the great leg sum for the augmenting appended coefficient. The constant divisor is 1 bu. Extract the square root to get the diameter of the circle.}
\Unit{ceyuan-027.7}{27.7}{草曰：别得髙數減於通股，為邊股内減明股也；平弦減於通勾，為邊勾内減明勾也。其共數即大弦内減皇極弦，又為皇極勾股共也；其相較步即皇極差也。二云數相併，即黄廣弦也；二云數相減，餘即黄長弦也。以共數減於大和，餘\Tian{529}為皇極弦與圓徑共。立天元一為圓徑，以減皇極弦與圓徑共，得\Tian{-1元;529}，為皇極弦也。以共數自之，得\Tian{152881}，於上；以相較數自之，得\Tian{14161}，減上位，餘\Tian{138720}，又半之，得\Tian{69360}，為兩段皇極積{\zhsmall 寄左}。乃以天元乘皇極弦，得\Tian{-1;529元}，為同數，與左相消，得下\Tian{-1;529;69360}，開平方，得二百四十步，即城徑也。合問。}{Working: Separately one obtains that subtracting the high number {\zhsmall [this edition: that is the high hypotenuse, 255; the print has 數 for \mbox{弦]}} from the through altitude gives the side altitude less the bright altitude, and subtracting the level hypotenuse from the through base gives the side base less the bright base. The given sum is the great hypotenuse less the imperial-pole hypotenuse, and is also the imperial-pole base and altitude together. The given difference in bu is the imperial-pole leg difference. Add the 2 stated numbers together for the yellow-breadth hypotenuse. Subtract the 2 stated numbers from one another, leaving the yellow-length hypotenuse. Subtract the sum from the great leg sum, leaving \(529\), the imperial-pole hypotenuse and the diameter of the circle together. Set up the celestial element as the diameter of the circle, and subtract it from the sum of the imperial-pole hypotenuse and the diameter of the circle, obtaining \(-x+529\), the imperial-pole hypotenuse. Multiply the sum by itself, obtaining \(152{,}881\), and place it above. Multiply the difference by itself, obtaining \(14{,}161\), and subtract it from the upper position, leaving \(138{,}720\). Halve it, obtaining \(69{,}360\), twice the imperial-pole product (set this aside on the left). Then multiply the imperial-pole hypotenuse by the celestial element, obtaining \(-x^{2}+529x\), the equal quantity. Cancel it against the left, obtaining the following expression \(-x^{2}+529x=69{,}360\). Extract the square root, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-027.8}{27.8}{或問：依前見大和，只云大差弦四百八步，小差弦一百七十步。問答同前。}{Someone asks: With the great leg sum given as before, all we are told is that the great-difference hypotenuse is 408 bu and the small-difference hypotenuse is 170 bu. The question and answer are the same as before.}
\Unit{ceyuan-027.9}{27.9}{法曰：以併云數減大和，復以乘大和，又倍之，為平實；三之通和，於上，又以併云數減大和，加上位，為從；二步虚法；得圓徑。}{Rule: Subtract the sum of the stated numbers from the great leg sum. Multiply the great leg sum by the remainder and double the product for the dividend for square-root extraction. Take 3 times the through leg sum and place it above. Again subtract the sum of the stated numbers from the great leg sum, and add the result to the upper position for the appended coefficient. The empty divisor is 2 bu. This gives the diameter of the circle.}
\Unit{ceyuan-027.10}{27.10}{草曰：大差弦減和步，餘\Tian{512}為大勾大差勾共也；以小差弦減大和，餘\Tian{750}為大股小差股共也。云數相併\Tian{578}，即大弦内減虚弦也；云數相減，得\Tian{238}，為虚弦平弦共也{\zhsmall 按：此二語因數偶合而誤，見前}。以相併數減於大和，餘\Tian{342}為大差勾小差股共，又為圓徑虚弦共也。立天元一為圓徑，減於\Tian{342}，得\Tian{-1元;342}，為虚弦也；返以減於圓徑，得\Tian{2元;-342}，為小和也。以天元減大和，得\Tian{-1元;920}，為大弦，以乘小和，得\Tian{-2;2182;-314640}{\zhsmall 寄左}。乃再置虚弦，以通和乘之，得\Tian{-920;314640}，與左相消，得\Tian{-2;3102;629280}，開平方，得二百四十步，即城徑也。合問。}{Working: Subtract the great-difference hypotenuse from the sum in bu, leaving \(512\), the great base and the great-difference base together. Subtract the small-difference hypotenuse from the great leg sum, leaving \(750\), the great altitude and the small-difference altitude together. Add the stated numbers, giving \(578\), which is the great hypotenuse less the void hypotenuse. Subtract the stated numbers from one another, obtaining \(238\), which is the void and level hypotenuses together [Siku editors: These 2 statements are mistakes, made because the numbers happen to agree. See above]. Subtract the sum of the stated numbers from the great leg sum, leaving \(342\), the great-difference base and small-difference altitude together, which is also the diameter of the circle and the void hypotenuse together. Set up the celestial element as the diameter of the circle and subtract it from \(342\), obtaining \(-x+342\), the void hypotenuse. In turn subtract this from the diameter of the circle, obtaining \(2x-342\), the small leg sum. Subtract the celestial element from the great leg sum, obtaining \(-x+920\), the great hypotenuse. Multiply it by the small leg sum, obtaining \(-2x^{2}+2{,}182x-314{,}640\) (set this aside on the left). Then again set out the void hypotenuse and multiply it by the through leg sum, obtaining \(-920x+314{,}640\). Cancel it against the left, obtaining \(-2x^{2}+3{,}102x=629{,}280\). Extract the square root, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-027.11}{27.11}{或問：依前見大和，只云黄廣弦五百一十步，黄長弦二百七十二步。問答同前。}{Someone asks: With the great leg sum given as before, all we are told is that the yellow-breadth hypotenuse is 510 bu and the yellow-length hypotenuse is 272 bu. The question and answer are the same as before.}
\Unit{ceyuan-027.12}{27.12}{法曰：云數相併減大和，復以相併數乘之，為實；云數相併減大和，得數，復以加大和，為法；得虚弦。}{Rule: Add the stated numbers and subtract their sum from the great leg sum. Multiply the remainder by the sum of the stated numbers for the dividend. Add the stated numbers and subtract their sum from the great leg sum, then add the result to the great leg sum for the divisor. This gives the void hypotenuse.}
\Unit{ceyuan-027.13}{27.13}{草曰：别得黄廣弦又為大差弦虚弦共，又為邊股叀股共也；黄長弦又為小差弦虚弦共，又為底勾明勾共也。以黄廣弦減於大股，餘即虚股；以黄長弦減於大勾，餘即虚勾。故併數以減於大和，餘\Tian{138}為虚和也。以虚和減徑\Tian{1元;-138}，即虚弦也。二云數相併，得\Tian{782}，為大弦虚弦共也；云數相減，餘\Tian{238}，為虚弦平弦共{\zhsmall 按：此句誤同上}。立天元一為虚弦，以減於七百八十二，得\Tian{-1元;782}，為大弦也；以小和乘之，得\Tian{-138元;107916}{\zhsmall 寄左}。乃以天元虚弦乘大和，得\Tian{920元;0太}，為同數，與左相消，得\Tian{1058;107916}，上法下實，得一百二步，即虚弦也。合問。}{Working: Separately one obtains that the yellow-breadth hypotenuse is also the great-difference and void hypotenuses together, and also the side altitude and zhuan altitude together. The yellow-length hypotenuse is also the small-difference and void hypotenuses together, and also the bottom base and bright base together. Subtract the yellow-breadth hypotenuse from the great altitude, leaving the void altitude. Subtract the yellow-length hypotenuse from the great base, leaving the void base. So subtract their sum from the great leg sum, leaving \(138\), the void leg sum. Subtract the void leg sum from the diameter, giving \(x-138\), the void hypotenuse. Add the 2 stated numbers, obtaining \(782\), the great and void hypotenuses together. Subtract the stated numbers from one another, leaving \(238\), the void and level hypotenuses together [Siku editors: This sentence has the same error as above]. Set up the celestial element as the void hypotenuse and subtract it from 782, obtaining \(-x+782\), the great hypotenuse. Multiply this by the small leg sum, obtaining \(-138x+107{,}916\) (set this aside on the left). Then multiply the great leg sum by the celestial element, the void hypotenuse, obtaining \(920x\), the equal quantity. Cancel it against the left, obtaining \(1{,}058x=107{,}916\). The upper is the divisor, the lower the dividend. This gives 102 bu, the void hypotenuse. This agrees with the question.}
\Unit{ceyuan-027.14}{27.14}{或問：依前見大和，只云邊弦五百四十四步，底弦四百二十五。問答同前。}{Someone asks: With the great leg sum given as before, all we are told is that the side hypotenuse is 544 bu and the bottom hypotenuse is 425. The question and answer are the same as before.}
\Unit{ceyuan-027.15}{27.15}{法曰：云數相減，自之，為實；以大和減併數，為法；得皇極弦。}{Rule: Subtract the stated numbers from one another and multiply the remainder by itself for the dividend. Subtract the great leg sum from the sum of the stated numbers for the divisor. This gives the imperial-pole hypotenuse.}
\Unit{ceyuan-027.16}{27.16}{草曰：别得以邊弦減大股，餘為半徑内減平勾，又為平弦内減勾圓差也；以底弦減於大勾，餘為髙股内少半徑，又為股圓差内少髙股也。二云數相併，得九百六十九，為大弦皇極弦共也；二云數相減\Tian{119}，為皇極勾股差也。併數内減通和，餘\Tian{49}為皇極弦内減圓徑也。立天元一為皇極弦，以自之，於上；以一百一十九自之，減上位，得\Tian{1;0元;-14161}，為二皇積{\zhsmall 寄左}。復置天元，内減四十九，得下式\Tian{1元;-49}，為黄方；復以天元乘之，得\Tian{1;-49元}，與左相消，得\Tian{49;14161}，上法下實，得二百八十九步，即皇極弦也。内減四十九，餘即城徑也。合問。}{Working: Separately one obtains that subtracting the side hypotenuse from the great altitude leaves the radius less the level base, which is also the level hypotenuse less the base--circle difference. Subtracting the bottom hypotenuse from the great base {\zhsmall [this edition: the other way round: \(425-320=105=225-120\)]} leaves the high altitude less the radius, which is also the altitude--circle difference less the high altitude {\zhsmall [this edition: the calculation gives the high hypotenuse, \(360-255=105\)]}. Add the 2 stated numbers, obtaining 969, the great hypotenuse and the imperial-pole hypotenuse together. Subtract the 2 stated numbers from one another, obtaining \(119\), the imperial-pole leg difference. Subtract the through leg sum from the sum of the stated numbers, leaving \(49\), the imperial-pole hypotenuse less the diameter of the circle. Set up the celestial element as the imperial-pole hypotenuse, multiply it by itself, and place the result above. Multiply 119 by itself and subtract it from the upper position, obtaining \(x^{2}-14{,}161\), twice the imperial product (set this aside on the left). Again set out the celestial element and subtract 49, obtaining the following expression \(x-49\), the yellow square. Then multiply it by the celestial element, obtaining \(x^{2}-49x\). Cancel it against the left, obtaining \(49x=14{,}161\). The upper is the divisor, the lower the dividend. This gives 289 bu, the imperial-pole hypotenuse. Subtract 49 from it and the remainder is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-027.17}{27.17}{按：右大和八問，每問於大和外復設二數，然多有大和外設一數即可求者。細考其法草所載，皆三數並用，婉轉求之，蓋意在發明三數取用之理，非不知其可省也。}{[Siku editors: In the 8 problems on the great leg sum above, each problem sets two further numbers besides the great leg sum, yet in many of them setting one number besides the great leg sum would already be enough to find the answer. When we look closely at what is recorded in his rules and workings, in every case he uses all three numbers together and works out the answer by winding steps. His aim was clearly to illuminate the principle of putting all three numbers to use, not that he did not know one could be left out.]}
\UnitEnd{ceyuan-027.18}{27.18}{測圓海鏡卷九}{Sea Mirror of Circle Measurements, Volume 9}
\Chapter{11}{卷十}{Volume 10. The Perimeter (\emph{sanshihe})}{Volume 10. The Perimeter (sanshihe)}{Volume 10. The Perimeter (\emph{sanshihe})}
\UnitHead{ceyuan-028.1}{28.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{ceyuan-028.2}{28.2}{測圓海鏡卷十}{Sea Mirror of Circle Measurements, Volume 10}
\UnitHead{ceyuan-028.3}{28.3}{元 李冶 撰}{Written by Li Ye of the Yuan}
\UnitHead{ceyuan-028.4}{28.4}{三事和八問}{8 Questions on the Perimeter}
\Unit{ceyuan-028.5}{28.5}{或問：甲、乙同立於乾隅，乙向東行，不知步數而立；甲向南直行，多於乙步，望見乙，復就東北斜行，與乙相㑹。二人共行了一千六百步。又云：甲南行不及斜行八十步。問答同前。}{Someone asks: A and B both stand at the corner at point Qian. B walks east and stops after an unknown number of bu. A walks straight south, farther than B walks, sights B, then takes an oblique walk to the northeast and meets B. The two walk 1,600 bu in all. It is also said that A's southward walk is 80 bu shorter than the oblique walk. The question and answer are the same as before.}
\Unit{ceyuan-028.6}{28.6}{法曰：共步内減四之小差，復以自之，於上；以十八个小差冪減於上，為實。四之共步，内減十六个小差，於上；却以十八小差加上，為益從。四步常法。開平方，得中差。}{Rule: Subtract 4 times the small difference from the total walk, multiply the remainder by itself, and place the result above. Subtract 18 times the square of the small difference from the upper position for the dividend. From 4 times the total walk subtract 16 times the small difference, and place the result above. Then add 18 times the small difference to the upper position for the augmenting appended coefficient. The constant divisor is 4 bu. Extract the square root to get the middle difference.}
\Unit{ceyuan-028.7}{28.7}{草曰：别得共步為三事和也，不及步即小差也。立天元一為中差，加二之小差，得\Tian{1元;160}，為大小差併。以加入三事和，得\Tian{1元;1760}，為三弦也。倍三事，得三千二百，内去大小差併，得\Tian{-1元;3040}，為三和也。内減三弦，餘\Tian{-2元;1280}，為三个黄方。以自之，得\Tian{4;-5120元;1638400}，為九段黄方冪{\zhsmall 寄左}。再置天元中差，加小差，得\Tian{1元;80}，為大差。以小差\Tian{80}乘之，得\Tian{80元;6400}，為半个黄方冪。就一十八之，得\Tian{1440元;115200}，為同數。與左相消，得\Tian{-4;6560元;1523200}。開平方，得二百八十步，即中差也。其餘各依法求之，合問。}{Working: Separately one obtains that the total walk is the perimeter and the shortfall in bu is the small difference. Set up the celestial element as the middle difference and add twice the small difference, obtaining \(x+160\), the sum of the great and small differences. Add this to the perimeter, obtaining \(x+1{,}760\), 3 times the hypotenuse. Double the perimeter, getting 3,200, and take away the sum of the great and small differences, obtaining \(-x+3{,}040\), 3 times the leg sum. Subtract 3 times the hypotenuse from it, leaving \(-2x+1{,}280\), 3 times the yellow square. Multiply it by itself, obtaining \(4x^{2}-5{,}120x+1{,}638{,}400\), 9 times the square of the yellow square (set this aside on the left). Again set out the celestial element, the middle difference, and add the small difference, obtaining \(x+80\), the great difference. Multiply it by the small difference, \(80\), obtaining \(80x+6{,}400\), half the square of the yellow square. Now multiply this by 18, obtaining \(1{,}440x+115{,}200\), the equal quantity. Cancel it against the left, obtaining \(-4x^{2}+6{,}560x=1{,}523{,}200\). Extract the square root, obtaining 280 bu, the middle difference. The rest are each found according to the rules. This agrees with the question.}
\Unit{ceyuan-028.8}{28.8}{或問：以前三事和，又云：大差三百六十步。問答同前。}{Someone asks: Take the perimeter as before. It is also said that the great difference is 360 bu. The question and answer are the same as before.}
\Unit{ceyuan-028.9}{28.9}{法曰：倍云數，以云數乘之，又九之，於上。倍云數，加三事和，為前數；倍云數，減二之三事和，為後數。二數又相減，餘一百六十，為泛率。以自乘，減上位，為平實。十八之云數，内又加四之泛率，為從。四常法。得中差。}{Rule: Double the stated number, multiply it by the stated number, then multiply by 9 and place the result above. Double the stated number and add the perimeter for the first number. Double the stated number and subtract it from twice the perimeter for the second number. Subtract the 2 numbers from one another, leaving 160, the provisional rate. Multiply it by itself and subtract the result from the upper position for the dividend for square-root extraction. Take 18 times the stated number and add 4 times the provisional rate for the appended coefficient. The constant divisor is 4. This gives the middle difference.}
\Unit{ceyuan-028.10}{28.10}{草曰：立天元一為中差。置云步，倍之，内減天元，得\Tian{-1元;720}，為大小差共數。加於三事和，得\Tian{-1元;2320}，為三弦也。倍三事，内減大小差共數，得下式\Tian{1元;2480}，為三和也。内減三弦，得\Tian{2元;160}，為三个黄方靣也。以自之，得\Tian{4;640;25600}，為九段黄方冪{\zhsmall 寄左}。再以天元減大差，得下式\Tian{-1元;360}，為小差。又倍之，得\Tian{-2元;720}。以云數乘之，得下式\Tian{-720元;259200}。又就分九之，得下式\Tian{-6480元;2332800}。與左相消，得下式\Tian{4;7120;2307200}。開平方，得二百八十步，即中差也。合問。}{Working: Set up the celestial element as the middle difference. Set out the stated walk in bu and double it. Subtract the celestial element, obtaining \(-x+720\), the sum of the great and small differences. Add it to the perimeter, obtaining \(-x+2{,}320\), 3 times the hypotenuse. Double the perimeter and subtract the sum of the great and small differences, obtaining the following expression \(x+2{,}480\), 3 times the leg sum. Subtract 3 times the hypotenuse, obtaining \(2x+160\), 3 times the side of the yellow square. Multiply it by itself, obtaining \(4x^{2}+640x+25{,}600\), 9 times the square of the yellow square (set this aside on the left). Then subtract the celestial element from the great difference, obtaining the following expression \(-x+360\), the small difference. Double it, obtaining the following expression \(-2x+720\). Multiply it by the stated number, obtaining the following expression \(-720x+259{,}200\). Then multiply the entries in place by 9, obtaining the following expression \(-6{,}480x+2{,}332{,}800\). Cancel it against the left, obtaining the following expression \(4x^{2}+7{,}120x=2{,}307{,}200\). Extract the square root, obtaining 280 bu, the middle difference. This agrees with the question.}
\Unit{ceyuan-028.11}{28.11}{或問：依前見三事和，又云：中差二百八十步。問答同前。}{Someone asks: The perimeter is given as before. It is also given that the middle difference is 280 bu. The question and answer are the same as before.}
\Unit{ceyuan-028.12}{28.12}{法曰：和步加差步，以自乘，於上；又和步内減差步，以自乘，加上位，為平實。四之和步，為從。二步益隅。得大弦。}{Rule: Add the difference in bu to the sum in bu, multiply the result by itself, and place it above. Then subtract the difference in bu from the sum in bu, multiply the result by itself, and add it to the upper position for the dividend for square-root extraction. Take 4 times the sum in bu as the appended coefficient. Take 2 bu as the augmenting corner coefficient {\zhsmall [this edition: it has the same sign as the appended coefficient: \(2x^{2}+6{,}400x=5{,}276{,}800\)]}. This gives the great hypotenuse.}
\Unit{ceyuan-028.13}{28.13}{草曰：立天元一為大弦，減共步，得\Tian{-1元;1600}，為和。副置之：上位減差步，得\Tian{-1元;1320}，為二勾，以自之，得\Tian{1;-2640;1742400}，為四段勾冪也；下位加差步，得\Tian{-1元;1880}，為二股，以自之，得\Tian{1;-3760;3534400}，為四段股冪也。二位相併，得\Tian{2;-6400;5276800}，為四段弦冪{\zhsmall 寄左}。然後以天元自之，又四之，得\Tian{4;0元}，為同數。與左相消，得\Tian{2;6400;5276800}。開平方，得六百八十步，即大弦也。倍之，以減於三事和，餘即城徑也。合問。}{Working: Set up the celestial element as the great hypotenuse and subtract it from the total in bu, obtaining \(-x+1{,}600\), the leg sum. Set it out in duplicate. From the upper position subtract the difference in bu, obtaining \(-x+1{,}320\), twice the base. Multiply it by itself, obtaining \(x^{2}-2{,}640x+1{,}742{,}400\), 4 times the square of the base. To the lower position add the difference in bu, obtaining \(-x+1{,}880\), twice the altitude. Multiply it by itself, obtaining \(x^{2}-3{,}760x+3{,}534{,}400\), 4 times the square of the altitude. Add the two positions together, obtaining \(2x^{2}-6{,}400x+5{,}276{,}800\), 4 times the square of the hypotenuse (set this aside on the left). Then multiply the celestial element by itself and take 4 times the result, obtaining \(4x^{2}\), the equal quantity. Cancel it against the left, obtaining the following expression \(2x^{2}+6{,}400x=5{,}276{,}800\). Extract the square root, obtaining 680 bu, the great hypotenuse. Double it and subtract it from the perimeter. The remainder is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-028.14}{28.14}{或問：依前見三事和，又云：小差、大差併四百四十步。問答同前。}{Someone asks: The perimeter is given as before. It is also given that the small and great differences together are 440 bu. The question and answer are the same as before.}
\Unit{ceyuan-028.15}{28.15}{法曰：併前後二數，三而一，為弦；反以減共步，得數；又以減弦，得城徑。}{Rule: Add the first and second numbers together and divide by 3 for the hypotenuse. In turn, subtract it from the total in bu to get a number. Then subtract this from the hypotenuse, obtaining the diameter of the city.}
\Unit{ceyuan-028.16}{28.16}{草曰：二數相併，得\Tian{2040}，三而一，得\Tian{680}，即弦也。以弦減三事和，得\Tian{920}，即和也。弦、和又相減，餘二百四十步，即城徑也。合問。}{Working: Add the two numbers together, obtaining \(2{,}040\). Divide by 3, obtaining \(680\), the hypotenuse. Subtract the hypotenuse from the perimeter, obtaining \(920\), the leg sum. Then take the difference of the hypotenuse and the leg sum. The remaining 240 bu is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-028.17}{28.17}{或問：依前見三事和，又云：小差、中差、大差共七百二十。問答同前。}{Someone asks: The perimeter is given as before. It is also given that the small, middle, and great differences together are 720. The question and answer are the same as before.}
\Unit{ceyuan-028.18}{28.18}{法曰：半云數，自之，又三之，於上；以三事減上位，為平實{\zhsmall 按：「以三事減上位」有誤，此係偶合三事之數耳。當云：「加半段三事冪；又倍三事和，加大差，復以大差乘之，減上位，為平實。」}。倍三事，於上；半云數而五之，加上位，為益從。二常法。得小差。}{Rule: Halve the stated number, multiply it by itself, take 3 times the result, and place it above. Subtract the perimeter from the upper position for the dividend for square-root extraction [Siku editors: ``Subtract the perimeter from the upper position'' is wrong. It is only by coincidence that this is the number for the perimeter. It should say, ``Add half the square of the perimeter. Then double the perimeter, add the great difference, multiply the result by the great difference, and subtract it from the upper position for the dividend for square-root extraction'']. Double the perimeter and place it above. Take 5 times half the stated number and add it to the upper position for the augmenting appended coefficient. Take 2 as the constant divisor. This gives the small difference.}
\Unit{ceyuan-028.19}{28.19}{草曰：别得三差共為二大差也。立天元一為小差，併大差，加入三事和，得\Tian{1元;1960}，為三弦也。以自之，得\Tian{1;3920;3841600}，為十八積九較冪{\zhsmall 寄起}。又以共三事步自之，得\Tian{2560000太}方，於上；又以天元小差乘大差，倍之，得\Tian{720元}，加於上，得\Tian{720元;2560000}，為十二積四較冪。又加五{\zhsmall 按：即三因二歸}，得\Tian{1080元;3840000}，為十八个直積六个較冪。以減寄起，餘得\Tian{1;2840;1600}，為三个較冪{\zhsmall 寄左}。然後以天元小差減大差，得\Tian{-1元;360}，為中差。以自之，得\Tian{1;-720元;129600}，又三之，得下式\Tian{3;-2160;388800}，為同數。與寄左相消，得\Tian{-2;5000;387200}。平方而一，得八十步，即小差也。餘各依數求之，合問。}{Working: Separately one obtains that the three differences together are twice the great difference. Set up the celestial element as the small difference, add the great difference to it, and add this to the perimeter, obtaining \(x+1{,}960\), 3 times the hypotenuse. Multiply it by itself, obtaining \(x^{2}+3{,}920x+3{,}841{,}600\), 18 times the product plus 9 times the square of the leg difference (set this aside). Then multiply the perimeter in bu by itself, obtaining \(2{,}560{,}000\) square bu, and place it above. Then multiply the great difference by the celestial element, the small difference, and double the result, obtaining \(720x\). Add it to what is above, obtaining \(720x+2{,}560{,}000\), 12 times the product plus 4 times the square of the leg difference. Then add \(\tfrac{5}{10}\) of it [Siku editors: That is, multiply by 3 and divide by 2], obtaining \(1{,}080x+3{,}840{,}000\), 18 times the rectangular product plus 6 times the square of the leg difference. Subtract it from what was set aside, leaving \(x^{2}+2{,}840x+1{,}600\), 3 times the square of the leg difference (set this aside on the left). Then subtract the celestial element, the small difference, from the great difference, obtaining \(-x+360\), the middle difference. Multiply it by itself, obtaining \(x^{2}-720x+129{,}600\), and take 3 times the result, obtaining the following expression \(3x^{2}-2{,}160x+388{,}800\), the equal quantity. Cancel it against what was set aside on the left, obtaining \(-2x^{2}+5{,}000x=387{,}200\). Extract the square root, obtaining 80 bu, the small difference. Find each of the rest from the numbers. This agrees with the question.}
\Unit{ceyuan-028.20}{28.20}{或問：依前見三事和，又云：明黄方、叀黄方共六十六。問答同前。}{Someone asks: The perimeter is given as before. It is also given that the bright and zhuan yellow squares together are 66. The question and answer are the same as before.}
\Unit{ceyuan-028.21}{28.21}{法曰：二事内加二之共步，復以二之共步乘之，於上位；三事内減二之共步，復以二之共步乘之，得數，減上位，為平實。三事内加二之共步，又倍之，於上；又三{\zhsmall 按：三當作六}之共步，加上位，為泛寄。三事内減二之共步，又四之，於上；又三{\zhsmall 按：三亦當作六}之共步，減上位，得數，以減泛寄，為從。作十八段虚平方開之，得虚黄方。}{Rule: Add twice the total in bu to the sum of the two quantities {\zhsmall [this edition: the calculation gives the perimeter, \((1{,}600+132)\times 132\); the print has 二事 for \mbox{三事]}}, then multiply the result by twice the total in bu and place it in the upper position. Subtract twice the total in bu from the perimeter, then multiply the result by twice the total in bu. Subtract the number you get from the upper position for the dividend for square-root extraction. Add twice the total in bu to the perimeter, double the result, and place it above. Then add 3 [Siku editors: 3 should read 6] times the total in bu to the upper position and set the result aside provisionally. Subtract twice the total in bu from the perimeter, take 4 times the result, and place it above. Then subtract 3 [Siku editors: Here too 3 should read 6] times the total in bu from the upper position. Subtract that number {\zhsmall [this edition: the other way round: \(5{,}476-3{,}860=1{,}616\)]} from what was set aside provisionally for the appended coefficient. Take 18 empty squares and extract the square root, obtaining the void yellow square.}
\Unit{ceyuan-028.22}{28.22}{草曰：别得共步即虚大小差也。立天元一為虚黄方，以三之，加入倍之共步，得\Tian{3元;132}，為圓徑也。以圓徑加三事，得\Tian{3元;1732}，為二通和；以圓徑減三事，得\Tian{-3;1468}，為二通弦。又副置圓徑：上加天元，得\Tian{4元;132}，為二虚和；下減天元，得\Tian{2元;132}，為二虚弦。乃置二大和，以二小弦乘之，得下\Tian{6;3860;228624}{\zhsmall 寄左}。然後置二大弦，以二小和乘之，得下式\Tian{-12;5476;193776}。與左相消，得\Tian{-18;1616;34848}。平方開之，得三十六步，即虚黄方也。其餘各依法求之，合問。}{Working: Separately one obtains that the total in bu is just the great and small differences of the void triangle together. Set up the celestial element as the void yellow square, take 3 times it, and add this to twice the total in bu, obtaining \(3x+132\), the diameter of the circle. Add the diameter of the circle to the perimeter, obtaining \(3x+1{,}732\), twice the through leg sum. Subtract the diameter of the circle from the perimeter, obtaining \(-3x+1{,}468\), twice the through hypotenuse. Then set out the diameter of the circle in duplicate. Add the celestial element to the upper position, obtaining \(4x+132\), twice the void leg sum. Subtract the celestial element from the lower position, obtaining \(2x+132\), twice the void hypotenuse. Now set out twice the great leg sum and multiply it by twice the small hypotenuse, obtaining the following expression \(6x^{2}+3{,}860x+228{,}624\) (set this aside on the left). Then set out twice the great hypotenuse and multiply it by twice the small leg sum, obtaining the following expression \(-12x^{2}+5{,}476x+193{,}776\). Cancel it against the left, obtaining \(-18x^{2}+1{,}616x=34{,}848\). Extract the square root, obtaining 36 bu, the void yellow square. The others are each found according to the rules. This agrees with the question.}
\Unit{ceyuan-028.23}{28.23}{或問：依前見三事和，又云：皇極弦二百八十九步。問答同前。}{Someone asks: The perimeter is given as before. It is also given that the imperial-pole hypotenuse is 289 bu. The question and answer are the same as before.}
\Unit{ceyuan-028.24}{28.24}{法曰：二數相乘，為實。從空。一益隅。得大弦。}{Rule: Multiply the two numbers together for the dividend. The appended coefficient is empty. Take 1 as the augmenting corner coefficient. This gives the great hypotenuse.}
\Unit{ceyuan-028.25}{28.25}{草曰：立天元一為通弦，内減皇弦，餘\Tian{1元;-289}，為皇極勾股和。以自之，得\Tian{1;-578;83521}，於上；以皇極弦冪減上位，得\Tian{1;-578元}，為二直積。合於皇極除之，不除，寄為母，便以此為城徑{\zhsmall 寄左}。乃以二之天元弦減共步，得\Tian{-2元;1600}，為黄方面。以皇弦通之，得\Tian{-578元;462400}。與左相消，得\Tian{1;0元;462400}。開平方，得六百八十步，即大弦也。合問。}{Working: Set up the celestial element as the through hypotenuse and subtract the imperial hypotenuse from it, leaving \(x-289\), the imperial-pole base and altitude together. Multiply it by itself, obtaining \(x^{2}-578x+83{,}521\), and place it above. Subtract the square of the imperial-pole hypotenuse from the upper position, obtaining \(x^{2}-578x\), twice the rectangular product. It should be divided by the imperial pole; without dividing, retain it as denominator and simply take this as the diameter of the city (set this aside on the left). Now subtract twice the celestial-element hypotenuse from the total in bu, obtaining \(-2x+1{,}600\), the side of the yellow square. Multiply through by the imperial hypotenuse, obtaining \(-578x+462{,}400\). Cancel it against the left, obtaining \(x^{2}=462{,}400\). Extract the square root, obtaining 680 bu, the great hypotenuse. This agrees with the question.}
\Unit{ceyuan-028.26}{28.26}{或問：依前見三事和，又云：見太虚弦一百二步。問答同前。}{Someone asks: The perimeter is given as before. It is also given that the great-void hypotenuse is 102 bu. The question and answer are the same as before.}
\Unit{ceyuan-028.27}{28.27}{法曰：半虚弦，乘三事，為實。三事為從。四虚隅。翻開之，得半大弦。}{Rule: Multiply half the void hypotenuse by the perimeter for the dividend. Take the perimeter as the appended coefficient. Take 4 as the empty corner coefficient. Extract the root by the reversal method, obtaining half the great hypotenuse.}
\Unit{ceyuan-028.28}{28.28}{草曰：識别得：以虚弦減大弦，半之，為皇極弦；以虚弦加大弦，半之，為皇極勾股共也。立天元一為半大弦，以二之，内減虚弦，得\Tian{2元;-102}；折半，得\Tian{1元;-51}，為皇極弦也。又以虚弦加大弦而半之，得\Tian{1元;51}，為皇極和也。和自之，得\Tian{1;102元;2601}，於上；又以弦自之，得\Tian{1;-102;2601}，減上位，餘得下\Tian{204元}，為二直積。合以皇極弦除之，不除，寄為分母，便以此為城徑{\zhsmall 寄左}。然後以四之天元減三事共，餘\Tian{-4元;1600}；又以皇極弦分母通之，得\Tian{-4;1804;-81600}，為同數。與左相消，得\Tian{-4;1600元;81600}。倒積開，得三百四十步，倍之，即大弦也。合問。}{Working: By identification one obtains the imperial-pole hypotenuse by subtracting the void hypotenuse from the great hypotenuse and halving the result, and the imperial-pole base and altitude together by adding the void hypotenuse to the great hypotenuse and halving the sum. Set up the celestial element as half the great hypotenuse, double it, and subtract the void hypotenuse from it, obtaining \(2x-102\). Halve it, obtaining \(x-51\), the imperial-pole hypotenuse. Then add the void hypotenuse to the great hypotenuse and halve the sum, obtaining \(x+51\), the imperial-pole leg sum. Multiply the leg sum by itself, obtaining \(x^{2}+102x+2{,}601\), and place it above. Then multiply the hypotenuse by itself, obtaining \(x^{2}-102x+2{,}601\), and subtract it from the upper position, leaving the following expression \(204x\), twice the rectangular product. It should be divided by the imperial-pole hypotenuse; without dividing, retain it as denominator and simply take this as the diameter of the city (set this aside on the left). Then subtract 4 times the celestial element from the perimeter, leaving \(-4x+1{,}600\). Multiply through by the imperial-pole hypotenuse denominator, obtaining \(-4x^{2}+1{,}804x-81{,}600\), the equal quantity. Cancel it against the left, obtaining \(-4x^{2}+1{,}600x=81{,}600\). Extract the root by reversal of the dividend, obtaining 340 bu. Double it, and that is the great hypotenuse. This agrees with the question.}
\UnitEnd{ceyuan-028.29}{28.29}{測圓海鏡卷十}{Sea Mirror of Circle Measurements, Volume 10}
\Chapter{12}{卷十一}{Volume 11. Miscellaneous Questions (\emph{zarou})}{Volume 11. Miscellaneous Questions (zarou)}{Volume 11. Miscellaneous Questions (\emph{zarou})}
\UnitHead{ceyuan-029.1}{29.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{ceyuan-029.2}{29.2}{測圓海鏡卷十一}{Sea Mirror of Circle Measurements, Volume 11}
\UnitHead{ceyuan-029.3}{29.3}{元 李冶 撰}{Written by Li Ye of the Yuan}
\UnitHead{ceyuan-029.4}{29.4}{雜糅一十八問}{18 Miscellaneous Questions}
\Unit{ceyuan-029.5}{29.5}{或問：城南有槐樹一株，城東有柳樹一株。甲出北門東行，丙出西門南行，甲、丙、槐、柳悉與城叅相直。既而丙就柳行五百四十四步，至柳樹下；甲就槐行四百二十五步，至槐樹下。問答同前。}{Someone asks: South of the city stands a pagoda tree, and east of the city stands a willow. A goes out the north gate and walks east, and C goes out the west gate and walks south. A, C, the pagoda tree, and the willow are all in one line with the city. Then C walks 544 bu toward the willow and reaches the foot of the tree; A walks 425 bu toward the pagoda tree and reaches the foot of the tree. The question and answer are the same as before.}
\Unit{ceyuan-029.6}{29.6}{法曰：甲就步自之於上；以二行相減數自之，減上位，為實；二之二行相減數，併入二之甲就步，為從；一步常法。得平弦。}{Rule: Multiply A's approach walk by itself and place it above. Multiply the difference between the two walks by itself and subtract it from the upper position for the dividend. Add twice the difference between the two walks to twice A's approach walk for the appended coefficient. Take 1 bu as the constant divisor. This gives the level hypotenuse.}
\Unit{ceyuan-029.7}{29.7}{草曰：别得丙就步為邊弦也，甲就步為底弦也。邊弦即皇弦、髙弦共也；底弦即皇弦、平弦共也。二行相併，即大弦、皇弦共也；二行相減，即皇極勾股較也。倍皇弦以減於大弦，餘即虚弦也；倍皇弦内減邊弦，餘即叀弦也；倍皇弦内減底弦，餘即明弦也。皇極弦加一差{\zhsmall 按：一差即皇極勾股較。}，則大差弦也；内減一差，則小差弦也。立天元一為平弦，加一皇極勾股差，得\Tian{1元;119}，即髙弦也。髙弦自之，得\Tian{1;238元;14161}；内加天元冪，得\Tian{2;238;14161}，為皇弦冪{\zhsmall 寄左}。然後以天元減底弦，得下式\Tian{-1元;425}；自之，得\Tian{1;-850;180625}，為同數，與左相消，得\Tian{1;1088元;166464}。開平方，得一百三十六步，即平弦也。餘各依法求之。合問。}{Working: Separately one obtains that C's approach walk is the side hypotenuse and A's approach walk is the bottom hypotenuse. The side hypotenuse is just the imperial hypotenuse and the high hypotenuse together; the bottom hypotenuse is just the imperial hypotenuse and the level hypotenuse together. Adding the two walks together gives just the great hypotenuse and the imperial hypotenuse together. Taking their difference gives just the imperial-pole leg difference. Subtract twice the imperial hypotenuse from the great hypotenuse, and what remains is the void hypotenuse. Subtract the side hypotenuse from twice the imperial hypotenuse, and what remains is the zhuan hypotenuse. Subtract the bottom hypotenuse from twice the imperial hypotenuse, and what remains is the bright hypotenuse. Add one difference [Siku editors: The one difference is just the imperial-pole leg difference.] to the imperial-pole hypotenuse, and that is the great-difference hypotenuse. Subtract one difference from it, and that is the small-difference hypotenuse. Set up the celestial element as the level hypotenuse and add one imperial-pole leg difference, obtaining \(x+119\), the high hypotenuse. Multiply the high hypotenuse by itself, obtaining \(x^{2}+238x+14{,}161\). Add the square of the celestial element, obtaining \(2x^{2}+238x+14{,}161\), the square of the imperial hypotenuse (set this aside on the left). Then subtract the celestial element from the bottom hypotenuse, obtaining the following expression \(-x+425\). Multiply it by itself, obtaining \(x^{2}-850x+180{,}625\), the equal quantity, and cancel it against the left, obtaining \(x^{2}+1{,}088x=166{,}464\). Extract the square root, obtaining 136 bu, the level hypotenuse. The others are each found according to the rules. This agrees with the question.}
\Unit{ceyuan-029.8}{29.8}{或問：出南門東行有槐樹一株。甲出北門東行，斜望槐樹，與城相直，就槐樹行二百七十二步。出東門南行有柳樹一株。丙出西門南行，斜望柳樹，與城相直，就柳樹行五百一十步。問答同前。}{Someone asks: Out the south gate and to the east stands a pagoda tree. A goes out the north gate and walks east, looks obliquely toward the pagoda tree, in one line with the city, and walks 272 bu to the tree. Out the east gate and to the south stands a willow. C goes out the west gate and walks south, looks obliquely toward the willow, in one line with the city, and walks 510 bu to the tree. The question and answer are the same as before.}
\Unit{ceyuan-029.9}{29.9}{法曰：云數相併而半之，以自乘於上；半丙斜行以為冪，半甲斜行以為冪，併二冪，減上位，為實；併云數為益從；一步平隅。得虚弦。}{Rule: Add the stated numbers together and halve the sum. Multiply it by itself and place it above. Take the square of half C's oblique walk and the square of half A's oblique walk. Add the two squares together and subtract the sum from the upper position for the dividend. Take the sum of the stated numbers as the augmenting appended coefficient. Take 1 bu as the corner coefficient for square-root extraction. This gives the void hypotenuse.}
\Unit{ceyuan-029.10}{29.10}{草曰：别得丙斜行為黄廣弦也，亦為兩个髙弦也，此勾則城徑也；甲斜行即黄長弦也，亦為兩个平弦也，此股則城徑也。二數相併，得\Tian{782}，即大弦、虚弦共也；二數相減，餘\Tian{238}，即兩个皇極差也；二數相併而半之，得\Tian{391}，即皇極和也。立天元一為虚弦，以減于皇極和，得\Tian{-1元;391}，即皇極弦也。以自之，得\Tian{1;-782;152881}，為皇弦冪{\zhsmall 寄左}。然後以髙弦自之，得\Tian{65025}；以平弦自之，得\Tian{18496}；二自乘數相併，得\Tian{83521}，與左相消，得\Tian{-1;782;69360}。開平方，得一百二，即虚弦也。合問。}{Working: Separately one obtains that C's oblique walk is the yellow-breadth hypotenuse. It is also twice the high hypotenuse, and its base is the diameter of the city. A's oblique walk is just the yellow-length hypotenuse. It is also twice the level hypotenuse, and its altitude is the diameter of the city. Add the two numbers together, obtaining \(782\), just the great hypotenuse and the void hypotenuse together. Take their difference, leaving \(238\), just twice the imperial-pole leg difference. Add the two numbers together and halve the sum, obtaining \(391\), the imperial-pole leg sum. Set up the celestial element as the void hypotenuse and subtract it from the imperial-pole leg sum, obtaining \(-x+391\), the imperial-pole hypotenuse. Multiply it by itself, obtaining \(x^{2}-782x+152{,}881\), the square of the imperial hypotenuse (set this aside on the left). Then multiply the high hypotenuse by itself, obtaining \(65{,}025\), and multiply the level hypotenuse by itself, obtaining \(18{,}496\). Add the two squares together, obtaining \(83{,}521\), and cancel it against the left, obtaining \(-x^{2}+782x=69{,}360\). Extract the square root, obtaining 102, the void hypotenuse. This agrees with the question.}
\Unit{ceyuan-029.11}{29.11}{或問：甲從坤隅南行，不知步數而立；乙從艮隅南行一百五十步，望見甲，復斜行五百一十步，與甲相㑹。問答同前。}{Someone asks: A walks south from the corner at point Kun for an unknown number of bu and stands there. B walks 150 bu south from the corner at point Gen, sights A, then walks obliquely for 510 bu and meets him. The question and answer are the same as before.}
\Unit{ceyuan-029.12}{29.12}{法曰：斜行自之於上；倍南行，減斜，餘自之，以減上，為實；倍南行，減斜，又四之，為從；八步常法。平方，得半徑。}{Rule: Multiply the oblique walk by itself and place it above. Subtract twice the southward walk from the oblique walk, multiply the remainder by itself, and subtract it from what is above for the dividend. Subtract twice the southward walk from the oblique walk and take 4 times the result for the appended coefficient. Take 8 bu as the constant divisor. Extract the square root, obtaining the radius.}
\Unit{ceyuan-029.13}{29.13}{草曰：别得南行即小差股，斜行即黄廣弦也。小差股内減半徑，餘即半个黄廣積上股弦差也；全徑即其勾也。立天元一為半城徑，減于乙南行，倍之，得\Tian{-2元;300}，即一个黄廣即上股弦差也。以減于斜行步，餘\Tian{2元;210}，即股也。自之，得\Tian{4;840元;44100}，為股冪也。又倍天元以自之，得\Tian{4;0元}，為大勾冪；加入大股冪，得\Tian{8;840元;44100}{\zhsmall 寄左}。然後以斜行冪\Tian{260100}與寄左相消，得下式\Tian{8;840元;216000}。開平方，得一百二十步，即半徑也。合問。}{Working: Separately one obtains that the southward walk is the small-difference altitude and that the oblique walk is the yellow-breadth hypotenuse. Subtract the radius from the small-difference altitude. The remainder is just half the difference of altitude and hypotenuse in the yellow-breadth area. The full diameter is its base. Set up the celestial element as half the diameter of the city, subtract it from B's southward walk, and double the result, obtaining \(-2x+300\), just the difference of altitude and hypotenuse in one yellow-breadth triangle. Subtract it from the oblique walk, leaving \(2x+210\), the altitude. Multiply it by itself, obtaining \(4x^{2}+840x+44{,}100\), the square of the altitude. Then double the celestial element and multiply it by itself, obtaining \(4x^{2}\), the square of the great base. Add it to the square of the great altitude, obtaining \(8x^{2}+840x+44{,}100\) (set this aside on the left). Then cancel the square of the oblique walk, \(260{,}100\), against what was set aside on the left, obtaining the following expression \(8x^{2}+840x=216{,}000\). Extract the square root, obtaining 120 bu, the radius. This agrees with the question.}
\Unit{ceyuan-029.14}{29.14}{或問：乙從艮隅東行，不知逺近而止；甲從坤隅東行一百九十二步，望見乙，復斜行二百七十二步，與乙相㑹。問答同前。}{Someone asks: B walks an unknown distance east from the corner at point Gen and stops. A walks 192 bu east from the corner at point Kun, sights B, then walks obliquely for 272 bu and meets him. The question and answer are the same as before.}
\Unit{ceyuan-029.15}{29.15}{法曰：倍東行，減斜行，得數自為冪，以減于斜行冪，為平實；倍東行，減斜行，又四之，為從；八益隅。翻法開平方，得半徑。}{Rule: Subtract twice the eastward walk from the oblique walk. Multiply the result by itself to make a square and subtract it from the square of the oblique walk for the dividend for square-root extraction. Subtract twice the eastward walk from the oblique walk and take 4 times the result for the appended coefficient. Take 8 as the augmenting corner coefficient. Extract the square root by the reversal method, obtaining the radius.}
\Unit{ceyuan-029.16}{29.16}{草曰：别得甲東行即大差勾也，斜行則黄長弦也。大差勾内減半徑，餘即半个黄長積上勾弦差也；全徑即其股也。立天元一為半徑，減於東行，倍之，得\Tian{-2元;384}，即一个黄長積上勾弦差也。以減于斜行步，得\Tian{2元;-112}，即黄長勾也。以自之，得\Tian{4;-448元;12544}，為勾冪于上；倍天元以自之，得\Tian{4;0元}，加上位，得下式\Tian{8;-448元;12544}，為弦冪{\zhsmall 寄左}。然後以斜行冪\Tian{73984}為同數，與左相消，得\Tian{8;-448元;61440}。平開，得一百二十步，即半城徑也。合問。}{Working: Separately one obtains that A's eastward walk is the great-difference base and that the oblique walk is the yellow-length hypotenuse. Subtract the radius from the great-difference base. The remainder is just half the difference of base and hypotenuse in the yellow-length area. The full diameter is its altitude. Set up the celestial element as the radius, subtract it from the eastward walk, and double the result, obtaining \(-2x+384\), just the difference of base and hypotenuse in one yellow-length area. Subtract it from the oblique walk, obtaining \(2x-112\), the yellow-length base. Multiply it by itself, obtaining \(4x^{2}-448x+12{,}544\), the square of the base, and place it above. Double the celestial element and multiply it by itself, obtaining \(4x^{2}\). Add it to the upper position, obtaining the following expression \(8x^{2}-448x+12{,}544\), the square of the hypotenuse (set this aside on the left). Then take the square of the oblique walk, \(73{,}984\), as the equal quantity and cancel it against the left, obtaining \(8x^{2}-448x=61{,}440\). Extract the square root, obtaining 120 bu, half the diameter of the city. This agrees with the question.}
\Unit{ceyuan-029.17}{29.17}{或問：甲從坤東行一百九十二步，丙從艮南行一百五十步，望見之。問答同前。}{Someone asks: A walks 192 bu east from point Kun. C walks 150 bu south from point Gen and sights him. The question and answer are the same as before.}
\Unit{ceyuan-029.18}{29.18}{法曰：二行相乘，倍之，為平實。如法，得圓徑。}{Rule: Multiply the two walks together and double the result for the dividend for square-root extraction. Proceed according to the rule, obtaining the diameter of the circle.}
\Unit{ceyuan-029.19}{29.19}{草曰：别得甲行即大差勾，丙行即小差股。此二數相乘，恰與大小差相乘正同。如法相乘訖，倍之，得\Tian{57600}，為圓徑冪{\zhsmall 寄左}。然然立天元為圓徑，以自之，與左相消，得\Tian{1;0元;57600}。開平方，得二百四十步，即城徑也。合問。}{Working: Separately one obtains that A's walk is the great-difference base and C's walk is the small-difference altitude. Multiplying these two numbers together gives exactly the same result as multiplying the great and small differences together. After multiplying them together according to the rule, double the result, obtaining \(57{,}600\), the square of the diameter of the circle (set this aside on the left). Then set up the celestial element as the diameter of the circle. Multiply it by itself and cancel it against the left, obtaining \(x^{2}=57{,}600\). Extract the square root, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-029.20}{29.20}{又法：以二行相減數減于二行相併數，餘者半之于上；復以二行相減數加于上，即城徑。}{Another rule: Subtract the difference between the two walks from their sum, halve the remainder, and place it above. Then add the difference between the two walks to what is above, and that is the diameter of the city.}
\Unit{ceyuan-029.21}{29.21}{草曰：别得甲東行減于徑，為虚勾也；丙南行減于徑，為虚股也。二行共為一徑、一虚弦共也。二行相減，即虚和也。以相併數、相減數又相減，即兩个虚弦也。如法求得虚和\Tian{138}、虚弦\Tian{102}，相併，得\Tian{240}，即城徑也。合問。}{Working: Separately we find that subtracting A's eastward walk from the diameter gives the void base, and subtracting C's southward walk from the diameter gives the void altitude. The sum of the two walks is the sum of one diameter and one void hypotenuse. Subtracting the two walks gives the void leg sum. Next, subtracting the difference from the sum gives two void hypotenuses. By the rule we find the void leg sum \(138\) and the void hypotenuse \(102\). Adding them together gives \(240\), which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-029.22}{29.22}{按：又法未合。蓋以二行相減為虚較，而草中誤以為虚和也。其義甚淺，非難知者，是殆偶爾之遺忘；然亦可以決其為當日未定之稿矣。}{[Siku editors: The alternative rule does not hold. For subtracting the two walks gives the void leg difference, whereas the working mistakenly takes it for the void leg sum. The principle is very plain and not hard to know, so this was doubtless a passing lapse of memory. Yet it also lets us settle that this was an unfinished draft of his day.]}
\Unit{ceyuan-029.23}{29.23}{或問：出西門南行二百二十五步有塔；出北門東行六十四步，望塔，正當城徑之半。問答同前。}{Someone asks: Out the west gate and 225 bu south stands a pagoda. Walk out the north gate and 64 bu east, and look toward the pagoda: the line passes exactly through the midpoint of the diameter of the city. The question and answer are the same as before.}
\Unit{ceyuan-029.24}{29.24}{法曰：二行相乘，為平實；一步常法。得半徑。}{Rule: Multiply the two walks together for the dividend for square-root extraction. Take 1 bu as the constant divisor. This gives the radius.}
\Unit{ceyuan-029.25}{29.25}{草曰：别得二百二十五步為髙股，此乃半徑為勾之股也；其六十四步為平勾，此乃半徑為股之勾也。二數相併，即太極弦也；二數相減，即中差内去皇極差也。又别得二行相乘，恰是半徑冪一段，此與半梯頭相乘，其意正同。今且以弦上容圓取之：立天元一為半徑，副之；上加南行，得\Tian{1元;225}，為股也；下加東行步，得\Tian{1元;64}，為勾也。勾股相乘，得\Tian{1;289元;14400}，為大直積；以天元半徑除之，得\Tian{1元;289太;14400}，為勾股和{\zhsmall 寄左}。然後併勾股，得\Tian{2元;289}，與左相消，得\Tian{1;0;14400}。開平方，得一百二十步，即半徑也。合問。}{Working: Separately one obtains that 225 bu is the high altitude, the altitude with the radius as base. The 64 bu is the level base, the base with the radius as altitude. Adding the two numbers together gives the great-pole hypotenuse. Taking their difference gives what is left after subtracting the imperial-pole leg difference from the middle difference. Separately one also obtains that multiplying the two walks together gives exactly one piece of the square of the radius. The idea is just the same as multiplying the halves of the trapezoid tops together. For now, let us find it using a circle contained on the hypotenuse. Set up the celestial element as the radius and set it out in duplicate. Add the southward walk to the upper position, obtaining \(x+225\), the altitude. Add the eastward walk to the lower position, obtaining \(x+64\), the base. Multiply the base and altitude together, obtaining \(x^{2}+289x+14{,}400\), the great rectangular product. Divide it by the celestial element, the radius, obtaining \(x+289+14{,}400x^{-1}\), the leg sum (set this aside on the left). Then add the base and altitude together, obtaining \(2x+289\), and cancel it against the left, obtaining \(x=14{,}400x^{-1}\). Extract the square root, obtaining 120 bu, the radius. This agrees with the question.}
\Unit{ceyuan-029.26}{29.26}{或問：丙從乾隅南行，丁從艮隅亦南行；甲從乾隅東行，乙從坤隅亦東行；各不知步數，四人悉與城相直。只云：丙行内減丁行，餘四百五十步；甲行内減乙行，餘一百二十八步。問答同前。}{Someone asks: C walks south from the corner at point Qian, and D also walks south from the corner at point Gen. A walks east from the corner at point Qian, and B also walks east from the corner at point Kun. It is not known how many bu each walks, but all four are in one line with the city. It is only given that subtracting D's walk from C's leaves 450 bu, and subtracting B's walk from A's leaves 128 bu. The question and answer are the same as before.}
\Unit{ceyuan-029.27}{29.27}{法曰：二行相乘，為實；一步常法。得城徑。}{Rule: Multiply the two walks together for the dividend. Take 1 bu as the constant divisor. This gives the diameter of the city.}
\Unit{ceyuan-029.28}{29.28}{草曰：别得丙行即大股，丁行即小差之股也；甲行即大勾，乙行即大差之勾也。其\Tian{450}即黄廣股，其\Tian{128}即黄長之勾也。立天元一為城徑。先置黄廣股\Tian{450}為股方差，以\Tian{128}為勾方差，以乘之，得\Tian{57600}，為城徑冪{\zhsmall 寄左}。然後以天元冪與左相消，得下式\Tian{1;0元;57600}。開平方，得二百四步。合問。}{Working: Separately one obtains that C's walk is the great altitude and D's walk is the small-difference altitude, and that A's walk is the great base and B's walk is the great-difference base. The \(450\) is just the yellow-breadth altitude, and the \(128\) is just the yellow-length base. Set up the celestial element as the diameter of the city. First set out the yellow-breadth altitude \(450\) as the altitude--square difference. Take \(128\) as the base--square difference and multiply the two together, obtaining \(57{,}600\), the square of the diameter of the city (set this aside on the left). Then cancel the square of the celestial element against the left, obtaining the following expression \(x^{2}=57{,}600\). Extract the square root, obtaining 204 bu {\zhsmall [this edition: the calculation gives 240]}. This agrees with the question.}
\Unit{ceyuan-029.29}{29.29}{或問：出南門東行有槐樹一株，出東門南行有柳樹一株。丙、丁二人同立于坤隅，甲、乙二人同立于艮隅。丁直東行，至槐而止；乙直南行，至柳而止；丙直南行，甲直東行，四人遥相望見。只云：丙行多于丁行一百六十八步，乙行多于甲行七十步。問答同前。}{Someone asks: Out the south gate and to the east stands a pagoda tree, and out the east gate and to the south stands a willow. C and D stand together at the corner at point Kun, and A and B stand together at the corner at point Gen. D walks straight east and stops at the pagoda tree; B walks straight south and stops at the willow. C walks straight south, and A walks straight east. All four sight one another from a distance. It is only given that C's walk exceeds D's by 168 bu, and B's walk exceeds A's by 70 bu. The question and answer are the same as before.}
\Unit{ceyuan-029.30}{29.30}{法曰：云數相乘，為實；二數相減，又半之，為法。得城徑。}{Rule: Multiply the stated numbers together for the dividend. Take the difference of the two numbers and halve it for the divisor. This gives the diameter of the city.}
\Unit{ceyuan-029.31}{29.31}{草曰：别得\Tian{168}即大差勾股較也，其\Tian{70}即小差上勾股較也。二數相併，為大差弦内減小差弦也；二數相較又半之，皇極弦與城徑差也；二數相併而半之，即皇極差也。立天元一為圓徑。二云相減數又半之，加天元，得\Tian{1元;49}，為極弦也。併二數而半之，得\Tian{119}，為極差也。副置極弦：上位加極差，得\Tian{1元;168}，為弦較和也；下位内減極差，得\Tian{1元;-70}，為弦較較也。上下相乘，得\Tian{1;98;-11760}，為二直積{\zhsmall 寄左}。然後以天元一乘極弦，得下式\Tian{1;49元}，為同數，與左相消，得\Tian{49;11760}。上法下實而一，得二百四十步，即城徑也。合問。}{Working: Separately one obtains that \(168\) is just the great-difference leg difference, and \(70\) is just the leg difference in the small-difference triangle. Adding the two numbers together gives the great-difference hypotenuse less the small-difference hypotenuse. Taking their difference and halving it gives the difference between the imperial-pole hypotenuse and the diameter of the city. Adding the two numbers together and halving the sum gives just the imperial-pole leg difference. Set up the celestial element as the diameter of the circle. Take the difference of the two stated numbers, halve it, and add it to the celestial element, obtaining \(x+49\), the pole hypotenuse. Add the two numbers together and halve the sum, obtaining \(119\), the pole leg difference. Set out the pole hypotenuse in duplicate. Add the pole leg difference to the upper position, obtaining \(x+168\), the sum of hypotenuse and difference. Subtract the pole leg difference from the lower position, obtaining \(x-70\), the difference of hypotenuse and difference. Multiply the upper and lower quantities together, obtaining \(x^{2}+98x-11{,}760\), twice the rectangular product (set this aside on the left). Then multiply the pole hypotenuse by 1 celestial element, obtaining the following expression \(x^{2}+49x\), the equal quantity. Cancel it against the left, obtaining \(49x=11{,}760\). The upper is the divisor, the lower the dividend. Divide, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-029.32}{29.32}{或問：甲從坤東行，丙從艮南行，適相見，斜行一百二步，甲、丙相㑹。丙云：「我南行不及汝四十二步。」問答同前。}{Someone asks: A walks east from point Kun and C walks south from point Gen. They happen to sight one another, and after an oblique walk of 102 bu A and C meet. C says, ``My southward walk falls short of yours by 42 bu.'' The question and answer are the same as before.}
\Unit{ceyuan-029.33}{29.33}{法曰：二數相併，以斜行乘於上；二數相併而半之，以乘相併數，減上位，為平實；不及步為從；一步常法。得虚勾。}{Rule: Add the two numbers together, multiply the sum by the oblique walk, and place it above. Add the two numbers together and halve the sum. Multiply this by the sum and subtract the result from the upper position for the dividend for square-root extraction. Take the shortfall in bu as the appended coefficient. Take 1 bu as the constant divisor. This gives the void base.}
\Unit{ceyuan-029.34}{29.34}{草曰：别得一百二步即虚弦，四十二步即虚較也。又斜行得虚股為乙東行，此便為大差勾也；斜行步得虚勾為丙東行，此便是小差股也。立天元一為虚勾，加斜行步，得\Tian{1元;102}，為小差股也。以不及步加于小差股，得下式\Tian{1元;144}，為大差勾也。勾股相乘，得\Tian{1;246元;14688}，為半段黄方冪{\zhsmall 寄左}。然後再置虚勾，加不及步，得\Tian{1元;42}，為虚股；又加入天元，得\Tian{2元;42}，為虚和；又加入虚弦，得\Tian{2元;144}，為圓徑。以自之，得\Tian{4;576;20736}；又半之，得\Tian{2;288;10368}，與寄左相消，得\Tian{1;42元;4320}。平方開，得四十八步，即虚勾也。合問。}{Working: Separately one obtains that 102 bu is just the void hypotenuse and 42 bu is just the void leg difference. Then the oblique walk with the void altitude added makes B's eastward walk {\zhsmall [this edition: it is A's, \(102+90=192\)]}; simply take this as the great-difference base. The oblique walk in bu with the void base added makes C's eastward walk {\zhsmall [this edition: it is C's southward walk, \(102+48=150\)]}; this is simply the small-difference altitude. Set up the celestial element as the void base and add the oblique walk, obtaining \(x+102\), the small-difference altitude. Add the shortfall in bu to the small-difference altitude, obtaining the following expression \(x+144\), the great-difference base. Multiply the base and altitude together, obtaining \(x^{2}+246x+14{,}688\), half the square of the yellow square (set this aside on the left). Then again set out the void base and add the shortfall in bu, obtaining \(x+42\), the void altitude. Add the celestial element, obtaining \(2x+42\), the void leg sum. Then add the void hypotenuse, obtaining \(2x+144\), the diameter of the circle. Multiply it by itself, obtaining \(4x^{2}+576x+20{,}736\). Halve it, obtaining \(2x^{2}+288x+10{,}368\), and cancel it against what was set aside on the left, obtaining \(x^{2}+42x=4{,}320\). Extract the square root, obtaining 48 bu, the void base. This agrees with the question.}
\Unit{ceyuan-029.35}{29.35}{或問：甲從城心東行，丙從城心南行，庚從巽隅西行，壬從巽隅北行，四人遥相望見，各不知步數。只云：甲、丙共行了三百九十一，庚、壬共行了一百三十八。問答同前。}{Someone asks: A walks east from the city center, C walks south from the city center, G walks west from the corner at point Xun, and J walks north from the corner at point Xun. The four sight one another from a distance. How many bu each walks is not known. It is only given that A and C have a total walk of 391, and G and J a total walk of 138. The question and answer are the same as before.}
\Unit{ceyuan-029.36}{29.36}{法曰：云數相乘，為實；相併，為法。得虚弦。}{Rule: Multiply the stated numbers together for the dividend and add them together for the divisor. This gives the void hypotenuse.}
\Unit{ceyuan-030.1}{30.1}{草曰：别得甲丙共為皇極和也，又為極弦、極黄共；庚壬共為太虚和也，又為虚弦、虚黄共。立天元一為皇極黄方靣{\zhsmall 亦為虚弦也}，減于甲丙共，得\Tian{-1元;391}，即極弦也。又以天元減于庚壬共，得\Tian{-1元;138}，即太虚黄方靣也。以太虚黄方靣乘極弦，得\Tian{1;-529;53958}{\zhsmall 寄左}。然後以天元冪與左相消，得\Tian{529;53958}，上法下實，如法得一百二步，即皇極黄方靣也。合問。{\zhsmall 按此亦係相消後得一邊之二數者}}{Working: Separately one obtains that the total for A and C is the imperial-pole leg sum, and also the pole hypotenuse and the pole yellow square together. The total for G and J is the great-void leg sum, and also the void hypotenuse and the void yellow square together. Set up the celestial element as the side of the imperial-pole yellow square (which is also the void hypotenuse) and subtract it from the total for A and C, obtaining \(-x+391\), the pole hypotenuse. Then subtract the celestial element from the total for G and J, obtaining \(-x+138\), the side of the great-void yellow square. Multiply the pole hypotenuse by the side of the great-void yellow square, obtaining \(x^{2}-529x+53{,}958\) (set this aside on the left). Then cancel the square of the celestial element against the left, obtaining \(529x=53{,}958\). The upper is the divisor, the lower the dividend. Divide by the divisor, obtaining 102 bu, the side of the imperial-pole yellow square. This agrees with the question. [Siku editors: This too is a case where cancellation gives the two numbers on one side.]}
\Unit{ceyuan-030.2}{30.2}{或問：甲從乾隅東行，不知步數而止；丙向南行，亦不知步數，望見甲，就甲斜行七百八十步，與甲相㑹。甲云：「我行地雖少于汝，以我東行步為法，除汝南行步，則汝止得二步四分。」問答同前。}{Someone asks: A walks east from the corner at point Qian and stops after an unknown number of bu. C walks south, also an unknown number of bu, sights A, then walks obliquely 780 bu toward A and meets him. A says, ``Though I have walked less far than you, if you use my eastward walk as the divisor and divide your southward walk by it, you get only 2.4 bu.'' The question and answer are the same as before.}
\Unit{ceyuan-030.3}{30.3}{法曰：斜步自之為平實，除步自之，又加一步為隅，得甲東行。}{Rule: Multiply the oblique walk by itself for the dividend for square-root extraction. Multiply the quotient in bu by itself and add 1 bu for the corner coefficient. This gives A's eastward walk.}
\Unit{ceyuan-030.4}{30.4}{草曰：此問所求城徑與諸問並同，其勾股則與前後諸率不同。今特為此草者，欲使後學有以考較諸率當否也。立天元一為甲東行{\zhsmall 即大勾}，以乗二步四分，得\Tian{2.4元}為長；以自之，得\Tian{5.76;0元}為股冪；又併入天元冪，得\Tian{6.76;0元}為弦冪{\zhsmall 寄左}。乃以斜行自之，得\Tian{608400}為同數，與左相消，得\Tian{6.76;0元;608400}，開平方得三百，即甲東行也。以二步四分乘之，得七百二十步，即丙南行也。倍丙東行，以甲東行乘之，得四十三萬二千為實；以三事和一千八百為法除之，得二百四十步，即城徑也。合問。}{Working: The diameter of the city sought in this question is the same as in all the others, but its base and altitude differ from the rates before and after this question. I have made a point of giving the working for this one so that later learners will have a way to check whether the various rates are right. Set up the celestial element as A's eastward walk (that is, the great base) and multiply it by 2.4 bu, obtaining \(2.4x\) for the length. Multiply it by itself, obtaining \(5.76x^{2}\), the square of the altitude. Add it to the square of the celestial element, obtaining \(6.76x^{2}\), the square of the hypotenuse (set this aside on the left). Now multiply the oblique walk by itself, obtaining \(608{,}400\), the equal quantity. Cancel it against the left, obtaining \(6.76x^{2}=608{,}400\). Extract the square root, obtaining 300, A's eastward walk. Multiply it by 2.4 bu, obtaining 720 bu, C's southward walk. Double C's eastward walk {\zhsmall [this edition: it is his southward walk, 720]} and multiply it by A's eastward walk, obtaining 432,000 for the dividend. Divide by the perimeter, 1,800, as the divisor, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-030.5}{30.5}{或問：小差黄方靣少于大差黄方靣八十四步，太虚黄方靣少于皇極黄方靣六十六步。問答同前。}{Someone asks: The side of the small-difference yellow square falls short of the side of the great-difference yellow square by 84 bu, and the side of the great-void yellow square falls short of the side of the imperial-pole yellow square by 66 bu. The question and answer are the same as before.}
\Unit{ceyuan-030.6}{30.6}{法：半八十四為中差；以中差減六十六為二小差，半之為小差；又中、小差相併為大差。乃以小差乘大差為平實，半步常法，得虚黄。}{Rule: Take half of 84 for the middle difference. Subtract the middle difference from 66 for twice the small difference, and halve this for the small difference. Then add the middle and small differences together for the great difference. Now multiply the great difference by the small difference for the dividend for square-root extraction. Take \(\tfrac{1}{2}\) bu as the constant divisor. This gives the void yellow square.}
\Unit{ceyuan-030.7}{30.7}{草曰：别得八十四為兩个虚積中差，其六十六為虚積大小差併。半八十四，得\Tian{42}，為虚中差也。以中差減六十六，餘二十四，半之，得\Tian{12}，即虚小差也。以小差反減六十六，餘\Tian{54}，即虚大差也。又别得小差黄方為兩叀股，大差黄方為兩明勾也。立天元一為虚黄方，置三位：上加小差，得\Tian{1元;12}，為虚勾也；中加大差，得下\Tian{1元;54}，為虚股也；下加大小差併，得\Tian{1元;66}，為虚弦也。三位併之，得\Tian{3元;132}，即城徑也。倍虚勾減城徑，得\Tian{1元;108}，為大差黄方靣也；又倍虚股減城徑，得\Tian{1元;24}，為小差黄方靣也。半小差黄方靣，得\Tian{0.5元;12}，以乘大差黄方，得\Tian{0.5;66;1296}，為一个虚直積{\zhsmall 寄左}。乃以虚勾、虚股相乘，得\Tian{1;66;648}，為同數，與左相消，得\Tian{0.5;0元;648}，平方開得三十六步，即虚黄方靣也。其餘依法求之。合問。據此問既别得大小差正數，自可以求得黄方靣也。諸如此數，實不湏草，今特為細草者，庶使後學知其來歴。}{Working: Separately one obtains that 84 is twice the middle difference in the void area, and that 66 is the great and small differences in the void area together. Halve 84, obtaining \(42\), the void middle difference. Subtract the middle difference from 66, leaving 24. Halve it, obtaining \(12\), the void small difference. Go back and subtract the small difference from 66, leaving \(54\), the void great difference. Separately one also obtains that the small-difference yellow square is twice the zhuan altitude and the great-difference yellow square is twice the bright base. Set up the celestial element as the void yellow square and set it out in three positions. To the upper position add the small difference, obtaining \(x+12\), the void base; to the middle position add the great difference, obtaining the following expression \(x+54\), the void altitude; to the lower position add the sum of the great and small differences, obtaining \(x+66\), the void hypotenuse. Add the three positions together, obtaining \(3x+132\), the diameter of the city. Double the void base and subtract it from the diameter of the city, obtaining \(x+108\), the side of the great-difference yellow square. Then double the void altitude and subtract it from the diameter of the city, obtaining \(x+24\), the side of the small-difference yellow square. Halve the side of the small-difference yellow square, obtaining \(0.5x+12\), and multiply the great-difference yellow square by it, obtaining \(0.5x^{2}+66x+1{,}296\), one void rectangular product (set this aside on the left). Now multiply the void base and the void altitude together, obtaining \(x^{2}+66x+648\), the equal quantity. Cancel it against the left, obtaining \(0.5x^{2}=648\). Extract the square root, obtaining 36 bu, the side of the void yellow square. The others are found according to the rules. This agrees with the question. In this question, once the actual numbers for the great and small differences have been found separately, the side of the yellow square can of course be found. Numbers of this sort really need no working. I have made a point of giving the working in detail here so that later learners may know where they come from.}
\Unit{ceyuan-030.8}{30.8}{或問：大差弦較較減皇極弦，餘四十九步；小差弦較和減太虚弦，餘一百三十八步；又皇極差一百一十九步。問答同前。}{Someone asks: Subtract the difference of hypotenuse and difference in the great-difference triangle from the imperial-pole hypotenuse, leaving 49 bu. Subtract the great-void hypotenuse from the sum of hypotenuse and difference in the small-difference triangle, leaving 138 bu. The imperial-pole leg difference is also given as 119 bu. The question and answer are the same as before.}
\Unit{ceyuan-030.9}{30.9}{法曰：併前二數為冪，内減極差冪為平實，從空，二益隅，得虚弦。}{Rule: Square the sum of the first two numbers and subtract the square of the pole leg difference from it for the dividend for square-root extraction. The appended coefficient is empty. Take 2 as the augmenting corner coefficient. This gives the void hypotenuse.}
\Unit{ceyuan-030.10}{30.10}{草曰：别得大差弦較較與小差弦較和，皆同為圓徑也。又二數相併，得\Tian{187}，為明弦、叀弦共，又為極和内少兩个虚弦也。其一百三十八即虚和也，\Tian{49}則旁差也。立天元一為虚弦，加入一百三十八，得\Tian{1元;138}，為圓徑也；又加入\Tian{49}，得\Tian{1元;187}，為極弦。以自之，得\Tian{1;374;34969}；又倍之，得\Tian{2;748;69938}；内却減極差冪\Tian{14161}，得下式\Tian{2;748;55777}，為和冪{\zhsmall 寄左}。乃倍天元加併數，得\Tian{2元;187}，為極和，以自增乘，得\Tian{4;748;34969}，為同數，與左相消，得\Tian{2;0元;20808}，開平方得一百二步，即虚弦也。加入一百三十八，得二百四十步，為圓徑。合問。{\zhsmall 前二數相併加虚弦便是極弦}}{Working: Separately one obtains that the difference of hypotenuse and difference in the great-difference triangle and the sum of hypotenuse and difference in the small-difference triangle are both equal to the diameter of the circle. Then add the two numbers together, obtaining \(187\), the bright hypotenuse and the zhuan hypotenuse together, and also the pole leg sum less twice the void hypotenuse. The 138 is just the void leg sum, while \(49\) is the adjacent difference. Set up the celestial element as the void hypotenuse and add 138, obtaining \(x+138\), the diameter of the circle. Then add \(49\), obtaining \(x+187\), the pole hypotenuse. Multiply it by itself, obtaining \(x^{2}+374x+34{,}969\), and double it, obtaining \(2x^{2}+748x+69{,}938\). Now subtract the square of the pole leg difference, \(14{,}161\), obtaining the following expression \(2x^{2}+748x+55{,}777\), the square of the leg sum (set this aside on the left). Then double the celestial element and add the sum, obtaining \(2x+187\), the pole leg sum. Multiply it by itself, obtaining \(4x^{2}+748x+34{,}969\), the equal quantity. Cancel it against the left, obtaining \(2x^{2}=20{,}808\). Extract the square root, obtaining 102 bu, the void hypotenuse. Add it to 138, obtaining 240 bu, the diameter of the circle. This agrees with the question. (The first two numbers together, with the void hypotenuse added, simply give the pole hypotenuse.)}
\Unit{ceyuan-030.11}{30.11}{或問：小差不及平弦五十六步，髙弦不及大差一百五步。問答同前。}{Someone asks: The small difference falls short of the level hypotenuse by 56 bu, and the high hypotenuse falls short of the great difference by 105 bu. The question and answer are the same as before.}
\Unit{ceyuan-030.12}{30.12}{法曰：以前數自之為實，二數相減為法，得平勾。}{Rule: Multiply the first number by itself for the dividend. Take the difference of the two numbers for the divisor. This gives the level base.}
\Unit{ceyuan-030.13}{30.13}{草曰：别得云數相併，得\Tian{161}，為平勾不及髙股也。此數得極差，則通差也；此數内減虚差，則極差也。云數相減，餘\Tian{49}，即城徑不及極弦也。以前數減于半徑，餘即平勾；以後數加于半徑，即髙股也。倍前數加小差，則為股圓差之勾也，此與前數加平弦同；倍後數減于大差，則為勾圓差之股也，此與後數減于髙弦同。立天元一為平勾，加相併數，得\Tian{1元;161}，即髙股也；又加天元，得\Tian{2元;161}，即極弦也；内減二云數差，得\Tian{2元;112}，為城徑也。半之，得\Tian{1元;56}，以自之，得\Tian{1;112元;3136}，為半徑冪{\zhsmall 寄左}。然後以天元乘髙股，得\Tian{1;161元}，為同數，與左相消，得\Tian{49;3136}，上法下實，得六十四步，即平勾也。合問。}{Working: Separately we find that adding the stated numbers together gives \(161\), which is the amount by which the level base falls short of the high altitude. Adding the pole leg difference to this number gives the through leg difference, and subtracting the void leg difference from it gives the pole leg difference. Subtracting the stated numbers leaves \(49\), which is the amount by which the diameter of the city falls short of the pole hypotenuse. Subtracting the first number from the radius leaves the level base, and adding the second number to the radius gives the high altitude. Doubling the first number and adding the small difference gives the base of the altitude--circle difference, which is the same as adding the first number to the level hypotenuse. Doubling the second number and subtracting it from the great difference gives the altitude of the base--circle difference, which is the same as subtracting the second number from the high hypotenuse. Set up the celestial element as the level base and add the sum to get \(x+161\), which is the high altitude. Add the celestial element again to get \(2x+161\), which is the pole hypotenuse. Subtract the difference of the two stated numbers from it to get \(2x+112\) as the diameter of the city. Halve it to get \(x+56\), and multiply it by itself to get \(x^{2}+112x+3{,}136\) as the square area of the radius (set aside on the left). Next multiply the high altitude by the celestial element to get \(x^{2}+161x\) as the equal quantity. Cancel it against the left to get \(49x=3{,}136\). The upper is the divisor, the lower the dividend, giving 64 bu, which is the level base. This agrees with the question.}
\Unit{ceyuan-030.14}{30.14}{又法：云數相得為實，相減為法，得半徑。}{Another rule: Multiply the stated numbers together for the dividend and take their difference for the divisor. This gives the radius.}
\Unit{ceyuan-030.15}{30.15}{草曰：立天元為半徑，副之：上内減五十六，得\Tian{1元;-56}，為平勾；下加一百五，得\Tian{1元;105}，為髙股。上下相乘，得\Tian{1;49;-5880}，為半徑冪{\zhsmall 寄左}。以天元冪與左相消，得下式\Tian{49;5880}，上法下實，得一百二十步，即半徑也。合問。}{Working: Set up the celestial element as the radius and set it out in duplicate. Subtract 56 from the upper position, obtaining \(x-56\), the level base. Add 105 to the lower position, obtaining \(x+105\), the high altitude. Multiply the upper and lower quantities together, obtaining \(x^{2}+49x-5{,}880\), the square of the radius (set this aside on the left). Cancel the square of the celestial element against the left, obtaining the following expression \(49x=5{,}880\). The upper is the divisor, the lower the dividend. This gives 120 bu, the radius. This agrees with the question.}
\Unit{ceyuan-030.16}{30.16}{或問：通勾、通弦共一千步，大差、小差共得四百四十步。問答同前。}{Someone asks: The through base and through hypotenuse together are 1,000 bu, and the great and small differences together are 440 bu. The question and answer are the same as before.}
\Unit{ceyuan-030.17}{30.17}{法曰：以二差共減于一千，又半之，以自乘為平實；以二差共減于一千，又半之，加入二之前數為縱{\zhsmall 前數謂一千也。按此語有誤，應加入二之後數，後數謂大小差共也}；二步二分五釐益隅；得勾圓差。}{Rule: Subtract the sum of the two differences from 1,000, halve the result, and multiply it by itself for the dividend for square-root extraction. Subtract the sum of the two differences from 1,000, halve the result, and add it to twice the first number for the appended coefficient [Note: The first number means 1,000.] [Siku editors: This wording is wrong. It should be added to twice the second number. The second number means the great and small differences together]. Take 2.25 bu as the augmenting corner coefficient. This gives the base--circle difference.}
\Unit{ceyuan-030.18}{30.18}{草曰：立天元一為小差數，加入後數，得\Tian{1元;440}；却以減于前數，得\Tian{-1元;560}；折半，得\Tian{-0.5元;280}，為一个圓徑也。以自之，得下式\Tian{0.25;-280元;78400}{\zhsmall 寄左}。然後以天元減後數，得\Tian{-1元;440}，為大差；以天元乘之，又倍之，得\Tian{-2;880元}，與左相消，得\Tian{-2.25;1160元;78400}，開平方得八十步，即勾圓差也。}{Working: Set up the celestial element as the small difference and add it to the second number, obtaining \(x+440\). Subtract this in turn from the first number, obtaining \(-x+560\). Halve it, obtaining \(-0.5x+280\), one diameter of the circle. Multiply it by itself, obtaining the following expression \(0.25x^{2}-280x+78{,}400\) (set this aside on the left). Then subtract the celestial element from the second number, obtaining \(-x+440\), the great difference. Multiply it by the celestial element and double the result, obtaining \(-2x^{2}+880x\). Cancel it against the left, obtaining \(-2.25x^{2}+1{,}160x=78{,}400\). Extract the square root, obtaining 80 bu, the base--circle difference.}
\Unit{ceyuan-030.19}{30.19}{或問：皇極三事和六百八十步，太虚弦和較三十六。問答同前。}{Someone asks: The imperial-pole perimeter is 680 bu, and the difference of hypotenuse and leg sum in the great-void triangle is 36. The question and answer are the same as before.}
\Unit{ceyuan-030.20}{30.20}{法曰：二數相得為實，半之後數為益從，五分常法，平開得城徑。}{Rule: Multiply the two numbers together for the dividend. Take half the second number as the augmenting appended coefficient and 0.5 as the constant divisor. Extract the square root, obtaining the diameter of the city.}
\Unit{ceyuan-030.21}{30.21}{草曰：别得皇極三事和即大弦也。立天元一為城徑，減三个後數\Tian{-108}而半之，得\Tian{0.5元;-54}，為太虚大小差併也；却加入兩个後數\Tian{72}，得下\Tian{0.5元;18}，為虚和也；又以虚和減天元，得下\Tian{0.5元;-18}，為虚弦也。置通弦{\zhsmall 即皇極三事和也}，内加天元，得下式\Tian{1元;680}，即通和也。乃置通和，以虚弦乘之，得下式\Tian{0.5;322;-12240}{\zhsmall 寄左}。再置虚和，以通弦乘之，得下\Tian{340元;12240}，為同數，與左相消，得\Tian{0.5;-18元;24480}，開平方得二百四十步，即城徑也。合問。}{Working: Separately one obtains that the imperial-pole perimeter is just the great hypotenuse. Set up the celestial element as the diameter of the city, subtract 3 times the second number \(-108\), and halve the result, obtaining \(0.5x-54\), the great and small differences of the great-void triangle together. Add back twice the second number \(72\), obtaining the following expression \(0.5x+18\), the void leg sum. Then subtract the void leg sum from the celestial element, obtaining the following expression \(0.5x-18\), the void hypotenuse. Set out the through hypotenuse (which is just the imperial-pole perimeter) and add the celestial element, obtaining the following expression \(x+680\), the through leg sum. Now set out the through leg sum and multiply it by the void hypotenuse, obtaining the following expression \(0.5x^{2}+322x-12{,}240\) (set this aside on the left). Again set out the void leg sum and multiply it by the through hypotenuse, obtaining the following expression \(340x+12{,}240\), the equal quantity. Cancel it against the left, obtaining \(0.5x^{2}-18x=24{,}480\). Extract the square root, obtaining 240 bu, the diameter of the city. This agrees with the question.}
\Unit{ceyuan-030.22}{30.22}{或問：出南門行一百三十五步有樹；出北門行一十五步，折而東行二百八步，望見。問答同前。}{Someone asks: There is a tree 135 bu beyond the south gate. Go out the north gate and walk 15 bu, then turn and walk 208 bu east, and you sight it. The question and answer are the same as before.}
\Unit{ceyuan-030.23}{30.23}{法曰：以東行步乘南行步，得數，又自乘為實；以東行步自乘，乘南行步，又倍之為從；東行步自乘于上，併南北二行步以減于東行步，餘數自之為冪，以減上，再寄位；又併南北二行步，以東行步乘而倍之，内減再寄，為第一益亷；四之東行步于上，又併南北二行步減于東行步，又四之，減上位，為第二益亷；四步虚隅；開三乘方，得半徑。}{Rule: Multiply the southward walk by the eastward walk. Multiply the number you get by itself for the dividend. Multiply the eastward walk by itself, multiply the result by the southward walk, and double it for the appended coefficient. Multiply the eastward walk by itself and place it above. Add the southward and northward walks together and subtract the sum from the eastward walk. Multiply the remainder by itself to make a square, subtract it from what is above, and set the result aside in a second position. Then add the southward and northward walks together, multiply the sum by the eastward walk, and double it. Subtract what was set aside in the second position from this for the first augmenting edge coefficient. Place 4 times the eastward walk above. Then add the southward and northward walks together and subtract the sum from the eastward walk. Take 4 times the result and subtract it from the upper position for the second augmenting edge coefficient. Take 4 bu as the empty corner coefficient. Extract the root of the third-multiplication power, obtaining the radius.}
\Unit{ceyuan-030.24}{30.24}{草曰：立天元一為半徑{\zhsmall 即髙勾也}。置南行步，加天元，得\Tian{1元;135}，為髙弦也。置大勾\Tian{208}，以髙弦乘之，得\Tian{208元;28080}；復以髙勾除之，得下式\Tian{208太;28080}，為大弦也。令之自乘，得\Tian{43264太;11681280;788486400}{\zhsmall 寄左}。又置二之天元，加南北行併，得\Tian{2元;150}，為大股；復用大勾二百八減之，得\Tian{2元;-58}，為較也。以自乘，得\Tian{4;-232元;3364}，為較冪；以減寄左，得\Tian{-4;232;39900太;11681280;788486400}，為二直積{\zhsmall 寄左}。再置大股\Tian{2元;150}，以大勾\Tian{208}乘之，得\Tian{416元;31200}，為直積；又倍之，得\Tian{832元;62400}，為同數，與左相消，得\Tian{4;600;22500;-11681280;788486400}，翻法開三乘方，得一百二十步，即城徑之半也。合問。}{Working: Set up the celestial element as the radius (which is the high base). Set out the southward walk and add the celestial element, obtaining \(x+135\), the high hypotenuse. Set out the great base \(208\) and multiply it by the high hypotenuse, obtaining \(208x+28{,}080\). Then divide it by the high base, obtaining the following expression \(208+28{,}080x^{-1}\), the great hypotenuse. Multiply it by itself, obtaining \(43{,}264+11{,}681{,}280x^{-1}+788{,}486{,}400x^{-2}\) (set this aside on the left). Then set out twice the celestial element and add the sum of the southward and northward walks, obtaining \(2x+150\), the great altitude. Then subtract the great base of 208 from it, obtaining \(2x-58\), the leg difference. Multiply it by itself, obtaining \(4x^{2}-232x+3{,}364\), the square of the leg difference. Subtract it from what was set aside on the left, obtaining \(-4x^{2}+232x+39{,}900+11{,}681{,}280x^{-1}+788{,}486{,}400x^{-2}\), twice the rectangular product (set this aside on the left). Again set out the great altitude \(2x+150\) and multiply it by the great base \(208\), obtaining \(416x+31{,}200\), the rectangular product. Double it, obtaining \(832x+62{,}400\), the equal quantity, and cancel it against the left, obtaining \(4x^{2}+600x+22{,}500-11{,}681{,}280x^{-1}=788{,}486{,}400x^{-2}\). Extract the root of the third-multiplication power by the reversal method, obtaining 120 bu, half the diameter of the city. This agrees with the question.}
\Unit{ceyuan-030.25}{30.25}{或問：出北門一十五步，折而東行二百八步有樹；出西門八步，折而南行四百九十五步見之。問答同前。}{Someone asks: Go 15 bu beyond the north gate, turn east, and go 208 bu: there is a tree. Go 8 bu beyond the west gate, turn south, and go 495 bu: you see it. The question and answer are the same as before.}
\Unit{ceyuan-030.26}{30.26}{法曰：先置南行步，内減一東二西併步，餘二百七十一，為前泛率；次併一南二北，内減東行步，餘三百一十七，為中泛率；次併東西步，以南行步乘之于上位，又以西行乘南北併，得數減上位，餘一十萬二千八百四十，為後泛率。乃以後泛率自乘，得一百五億七千六百六萬五千六百，為三乘方實；以前中二泛相減，餘四十六，以乘後法數為從；前中二泛相乘，得八萬五千九百七，加入二之後泛數，共得二十九萬一千五百八十七于上位；又併東西行以乘南北併，得二十二萬三百二十，加上位，通得五十一萬一千九百七，為第一亷；二之前泛數，加入四之東西併，得一千四百五十二于上位；又以前中二泛相減于四十六，減上位，餘一千四百六，為第二亷；一步常法；得半徑。{\zhsmall 按此法乃取於又法草中，其求第二亷云「二之前泛數」句誤，當云「二之四數併」。若二之前泛數加入四之東西併，便得第二亷一千四百零六，更不待再減，然原文之意不如是也}}{Rule: First set out the southward walk and subtract from it the sum of 1 eastward walk and 2 westward walks. The remainder, 271, is the first provisional rate. Next add 1 southward walk and 2 northward walks and subtract the eastward walk from the sum. The remainder, 317, is the middle provisional rate. Next add the eastward and westward walks, multiply the sum by the southward walk, and place the result above. Then multiply the sum of the southward and northward walks by the westward walk and subtract the result from the upper position. The remainder, 102,840, is the last provisional rate. Multiply the last provisional rate by itself, giving 10,576,065,600 for the dividend of the third-multiplication power. Subtract the first and middle provisional rates from one another, leaving 46, and use it to multiply the last provisional number, giving the appended coefficient. Multiply the first and middle provisional rates together, giving 85,907, and add twice the last provisional rate, giving 291,587 in all. Place this above. Then add the eastward and westward walks and multiply their sum by the sum of the southward and northward walks, giving 220,320 {\zhsmall [this edition: the calculation gives twice the product, \(2\times 216\times 510\)]}. Add this to the upper position, giving 511,907 in all for the first edge coefficient. Double the first provisional rate and add 4 times the sum of the eastward and westward walks, giving 1,452 in the upper position. Again take the difference of 46 between the first and middle provisional rates and subtract it from the upper position. The remainder, 1,406, is the second edge coefficient. With 1 bu as the constant divisor, get the radius. [Siku editors: This rule is taken from the working for the other rule. In finding the second edge coefficient, the phrase ``double the first provisional rate'' is wrong. It should say ``double the sum of the 4 numbers.'' If you add twice the first provisional rate to 4 times the sum of the eastward and westward walks, you get the second edge coefficient, 1,406, straightaway, without another subtraction. But that is not what the original text intends.]}
\Unit{ceyuan-031.1}{31.1}{草曰：立天元一為半城徑，加入東行、西行併，得\Tian{1元;216}，為大勾也。又置天元，加入南行、北行併，得\Tian{1元;510}，為大股也。置西行八步，以大股乘之，得下式\Tian{8元;4080}，合以大勾除之，不除，寄為母，便以此為股尖也。置南行四百九十五步，減天元，得\Tian{-1元;495}，用分母大勾乘之，乘訖得下式\Tian{-1;279元;106920}，内減了股尖，餘\Tian{-1;271;102840}，為小股也。{\zhsmall 内帶大勾分母。}置小股，合以大勾乘了，復以大股除之，為小勾；今為小股内已有大勾為母，更不湏乘，只以小股\Tian{-1;271;102840}便為小勾也。{\zhsmall 内帶大股為母。}小勾、小股相乘，得數為一个小勾股相乘直積，内帶大勾股相乘直積為分母也。乃以半城徑{\zhsmall 即天元也}除之，為一个弦較和也：\Tian{1;-542;-132239;55739280太;10576065600}。此法本取勾外容圓，合以弦較和除二積，為勾外所容之圓；今用天元半徑除一个積，則却得一个弦較和也。内依舊帶大積分母也。{\zhsmall 寄左。}}{Working: Set up the celestial element as half the diameter of the city. Add the sum of the eastward and westward walks, obtaining \(x+216\) for the great base. Then set out the celestial element and add the sum of the southward and northward walks, obtaining \(x+510\) for the great altitude. Set out the westward walk of 8 bu and multiply it by the great altitude, obtaining the following expression, \(8x+4{,}080\). It should be divided by the great base; without dividing, retain the great base as denominator. Simply take this as the altitude tip. Set out the southward walk of 495 bu and subtract the celestial element, obtaining \(-x+495\). Multiply by the great base in the denominator, obtaining the following expression, \(-x^{2}+279x+106{,}920\). Subtract the altitude tip from it, leaving \(-x^{2}+271x+102{,}840\) for the small altitude. (Carrying the great base within as denominator.) Set out the small altitude. It should be multiplied by the great base and then divided by the great altitude to give the small base. But since the small altitude already carries the great base as denominator, there is no need to multiply again. Simply take the small altitude \(-x^{2}+271x+102{,}840\) as the small base. (Carrying the great altitude within as denominator.) Multiply the small base and small altitude together. This gives 1 rectangular product of the small base and altitude, carrying the rectangular product of the great base and altitude within as denominator. Now divide it by half the diameter of the city (that is, the celestial element), giving 1 sum of hypotenuse and difference: \(x^{3}-542x^{2}-132{,}239x+55{,}739{,}280+10{,}576{,}065{,}600x^{-1}\). This rule originally takes a circle contained outside the base. Twice the product should be divided by the sum of hypotenuse and difference to give the circle contained outside the base. Here, instead, dividing 1 product by the celestial-element radius gives 1 sum of hypotenuse and difference. It still carries the great product within as denominator. (Set this aside on the left.)}
\Unit{ceyuan-031.2}{31.2}{然後再置小股\Tian{-1;271;102840}，合用大積乘之，縁内已帶大勾分母，今只用大股\Tian{1元;510}乘之，得\Tian{-1;-239;241050元;52448400}，為大積所乘小股，于上。再置小勾，合用大積乘之，縁内已帶大股分母，合只用大勾\Tian{1元;216}乘之，得\Tian{-1;55;161376元;22213440}，為大積所乘之小勾也。以此小勾減上小股，得\Tian{-294;79674元;30234960}，即帶分小較也。又二因小較，得下式\Tian{-588;159348元;60469920}，為帶分二較也。又以大勾股直積\Tian{1;726元;110160}乘二之天元半徑，得\Tian{2;1452;220320元}，為一个帶分弦較較也。{\zhsmall 弦較較乘弦較和為二直積，既以圓徑除二百積為弦較和，則是圓徑為弦較較也；今又為半天元圓徑除一積為弦較和，故倍天元半徑作一个弦較較也。}遂将此弦較較加入前二較，得\Tian{2;864;379668元;60469920}，亦為一个弦較和也。與寄左相消，得下式\Tian{1;1406;511907;4730640;10576065600}，開三乘方，得一百二十步，即城半徑也。合問。}{Then again set out the small altitude \(-x^{2}+271x+102{,}840\). It should be multiplied by the great product, but since it already carries the great base as denominator, multiply it here only by the great altitude \(x+510\), obtaining \(-x^{3}-239x^{2}+241{,}050x+52{,}448{,}400\) for the small altitude multiplied by the great product. Place it above. Again set out the small base. It should be multiplied by the great product, but since it already carries the great altitude as denominator, it should be multiplied only by the great base \(x+216\), obtaining \(-x^{3}+55x^{2}+161{,}376x+22{,}213{,}440\) for the small base multiplied by the great product. Subtract this small base from the small altitude above, obtaining \(-294x^{2}+79{,}674x+30{,}234{,}960\), the small leg difference with the denominator carried along. Then double the small leg difference, obtaining the following expression, \(-588x^{2}+159{,}348x+60{,}469{,}920\), for twice the leg difference with the denominator carried along. Then multiply the rectangular product of the great base and altitude, \(x^{2}+726x+110{,}160\), by twice the celestial-element radius, obtaining \(2x^{3}+1{,}452x^{2}+220{,}320x\) for 1 difference of hypotenuse and difference with the denominator carried along. [Note: Multiplying the difference of hypotenuse and difference by the sum of hypotenuse and difference gives twice the rectangular product. Since dividing 200 products {\zhsmall [this edition: the 2 rectangular products; the print has 二百 for \mbox{二直]}} by the diameter of the circle gives the sum of hypotenuse and difference, the diameter of the circle is the difference of hypotenuse and difference. Here, in turn, dividing 1 product by half the diameter of the circle, the celestial element, gives the sum of hypotenuse and difference. So double the celestial-element radius to make 1 difference of hypotenuse and difference.] So add this difference of hypotenuse and difference to twice the earlier leg difference, obtaining \(2x^{3}+864x^{2}+379{,}668x+60{,}469{,}920\), which is also 1 sum of hypotenuse and difference. Cancel it against what was set aside on the left, obtaining the following expression, \(x^{3}+1{,}406x^{2}+511{,}907x+4{,}730{,}640=10{,}576{,}065{,}600x^{-1}\). Extract the root of the third-multiplication power, giving 120 bu, which is the radius of the city. This agrees with the question.}
\Unit{ceyuan-031.3}{31.3}{又法：此問係是洞淵測圓門第一十三，前答亦依洞淵細草，用勾外容圓術以入于弦較和，然其數煩碎，宛轉費力。今别草一法，其亷從與前不殊，而中間段絡逕捷明白，方之前術，極為省易，學者當自知也。}{Another rule: This problem is No. 13 of Dongyuan's Circle Measurement section, and the previous answer also followed Dongyuan's detailed working, using the method of a circle contained outside the base to enter by way of the sum of the hypotenuse and leg difference. Yet its numbers are tangled and fragmented, winding and laborious. Here I have worked out a different rule. Its edge and appended coefficients do not differ from those before, while the steps and connections in between are direct, swift, and clear. Compared with the earlier method, it is very brief and easy, as students will see for themselves.}
\Unit{ceyuan-031.4}{31.4}{立天元一為半徑，副之：上併加東西行，得\Tian{1元;216}，為通勾率；下併加南北行，得\Tian{1元;510}，為通股率。乃置西行八步，以通股乘之，得下\Tian{8元;4080}，合通勾除，不除，寄為母，便以此為南小股也。又置南行四百九十五步，内減天元，得\Tian{-1元;495}，用通勾乘之，得\Tian{-1;279;106920}，内減了南小股，下式\Tian{-1;271;102840}為股圓差也，内帶通勾分母。又置北行一十五步，以通勾乘之，得\Tian{15元;3240}，合通股除，不除，寄為母，便以此為北小勾也。又置東行二百八步，内減天元，得\Tian{-1元;208}，用通股乘之，得\Tian{-1;-302;106080}，内減了北小勾，餘\Tian{-1;-317;102840}，為勾圓差也。{\zhsmall 内帶通股分母。}乃以二差相乘，得下式\Tian{1;46;-291587;-4730640元;10576065600}，為半段圓徑冪也，内帶通積為母。{\zhsmall 寄左。}然後以通勾、通股相乘，得\Tian{1;726元;110160}，以天元冪乘之，得\Tian{1;726;110160;0元}，又倍之，得下式\Tian{2;1452;220320;0元}，為同數，與左相消，得亷從一與前同。合問。}{Set up the celestial element as the radius and set it out in duplicate. Above, add the sum of the eastward and westward walks, obtaining \(x+216\) for the through base rate. Below, add the sum of the southward and northward walks, obtaining \(x+510\) for the through altitude rate. Now set out the westward walk of 8 bu and multiply it by the through altitude, obtaining the following expression, \(8x+4{,}080\). It should be divided by the through base; without dividing, retain the through base as denominator. Simply take this as the southern small altitude. Then set out the southward walk of 495 bu and subtract the celestial element from it, obtaining \(-x+495\). Multiply by the through base, obtaining \(-x^{2}+279x+106{,}920\), and subtract the southern small altitude from it. The following expression, \(-x^{2}+271x+102{,}840\), is the altitude--circle difference, carrying the through base within as denominator. Then set out the northward walk of 15 bu and multiply it by the through base, obtaining \(15x+3{,}240\). It should be divided by the through altitude; without dividing, retain the through altitude as denominator. Simply take this as the northern small base. Then set out the eastward walk of 208 bu and subtract the celestial element from it, obtaining \(-x+208\). Multiply by the through altitude, obtaining \(-x^{2}-302x+106{,}080\), and subtract the northern small base from it, leaving \(-x^{2}-317x+102{,}840\) for the base--circle difference. (Carrying the through altitude within as denominator.) Now multiply the 2 differences together, obtaining the following expression, \(x^{4}+46x^{3}-291{,}587x^{2}-4{,}730{,}640x+10{,}576{,}065{,}600\), for half the square of the diameter of the circle, carrying the through product within as denominator. (Set this aside on the left.) Then multiply the through base and through altitude together, obtaining \(x^{2}+726x+110{,}160\). Multiply it by the square of the celestial element, obtaining \(x^{4}+726x^{3}+110{,}160x^{2}\), and double it, obtaining the following expression, \(2x^{4}+1{,}452x^{3}+220{,}320x^{2}\), for the equal quantity. Cancel it against the left. The edge and appended coefficients are all the same as before. This agrees with the question.}
\Unit{ceyuan-031.5}{31.5}{按：洞淵疑為古之精於算者。序中謂「老大以來，得洞淵九容之說」，而於此問又明其為洞淵測圓門第十三題，前答亦依其細草。大抵是書之作，皆師其意而演之者也。今洞淵之為人與書雖不可考，而即此一草觀之，其取徑遙深，而惟變所適，亦可見文豹之一班矣。至謂「其數煩碎宛轉費力」，特為初學難易而言，讀者宜善㑹也。}{[Siku editors: Dongyuan was probably an ancient master skilled in reckoning. In his preface the author says, ``Since growing old, I obtained Dongyuan's teaching of the nine contained circles.'' In this problem he further makes clear that it is Problem 13 of Dongyuan's Circle Measurement section, and that the preceding answer also followed his detailed working. On the whole, in writing this book he always took those ideas as his model and developed them. Today neither Dongyuan the man nor his book can be traced, yet looking at this one working alone, we see that his path runs far and deep, adapting wherever change leads, so we can still glimpse a single spot of the patterned leopard. As for saying that ``its numbers are tangled and fragmented, winding and laborious,'' he spoke only with regard to what is easy or hard for beginners. Readers should grasp his meaning well.]}
\UnitEnd{ceyuan-031.6}{31.6}{測圓海鏡卷十一}{Sea Mirror of Circle Measurements, Volume 11}
\Chapter{13}{卷十二}{Volume 12. Fractions (\emph{zhifen})}{Volume 12. Fractions (zhifen)}{Volume 12. Fractions (\emph{zhifen})}
\Unit{ceyuan-032.1}{32.1}{欽定四庫全書 測圓海鏡卷十二 元 李冶 撰}{Imperially Commissioned Complete Library of the Four Treasuries. Sea Mirror of Circle Measurements, Volume 12. Written by Li Ye of the Yuan.}
\UnitHead{ceyuan-032.2}{32.2}{之分一十四問}{Fractions: 14 Questions}
\Unit{ceyuan-032.3}{32.3}{或問：甲、乙二人俱在西北隅。乙向直東行，不知步數而止；甲向直南行，望見乙，復向乙斜行。甲告乙云：「我直行、斜行共一千二百八十步，汝東行步居我南行步十五分之八。」}{Someone asks: A and B are both at the northwest corner. B walks due east for an unknown number of bu and stops. A walks due south, sights B, and then walks obliquely toward B. A tells B, ``My straight and oblique walks come to 1,280 bu altogether. Your eastward walk is \(\tfrac{8}{15}\) of my southward walk.''}
\Unit{ceyuan-032.4}{32.4}{法曰：十六之共步冪為實，二百五十七之共步為益從，一十六步常法，得勾圓差。}{Rule: Multiply the square of the total walk by 16 for the dividend and the total walk by 257 for the augmenting appended coefficient. With 16 bu as the constant divisor, get the base--circle difference.}
\Unit{ceyuan-032.5}{32.5}{草曰：别得共步即股弦共也。立天元一為小差，以乘共步，得\Tian{1280元}，為勾冪；就分以二百二十五通之，得\Tian{288000元}，為二百二十五段勾冪{\zhsmall 寄左}。然後再置共步，内減小差，得\Tian{-1元;1280}，為二股；就分四之，得\Tian{-4元;5120}，為一十五勾；以自之，得\Tian{16;-40960元;26214400}，為同數。與左相消，得\Tian{-16;328960;26214400}，平方開之，得八十步，即小差也。既得小差，加共步而半之，得六百八十步，即弦也；若以減共步而半之，得六百步，即股也。以股冪減弦冪，餘一十萬二千四百步，開平方，得三百二十步，即勾也。勾股相乘，倍之，得三十八萬四千步，為實；以弦和和一千六百步為法；實如法而一，得二百四十步，即城徑也。合問。}{Working: Separately one obtains the total walk as exactly the sum of altitude and hypotenuse. Set up the celestial element as the small difference and multiply the total walk by it, obtaining \(1{,}280x\) for the square of the base. To work with the fractions, multiply through by 225, obtaining \(288{,}000x\) for 225 times the square of the base (set this aside on the left). Then again set out the total walk and subtract the small difference from it, obtaining \(-x+1{,}280\) for twice the altitude. To work with the fractions, multiply by 4, obtaining \(-4x+5{,}120\) for 15 times the base. Multiply it by itself, obtaining \(16x^{2}-40{,}960x+26{,}214{,}400\) for the equal quantity. Cancel it against the left, obtaining \(-16x^{2}+328{,}960x=26{,}214{,}400\), and extract the square root, giving 80 bu, which is the small difference. Now that you have the small difference, add it to the total walk and halve the result, giving 680 bu, which is the hypotenuse. If instead you subtract it from the total walk and halve the result, you get 600 bu, which is the altitude. Subtract the square of the altitude from the square of the hypotenuse, leaving 102,400 bu. Extract the square root, giving 320 bu, which is the base. Multiply the base and altitude together and double the result, giving 384,000 bu for the dividend. Take the sum of hypotenuse and leg sum, 1,600 bu, as the divisor. Divide the dividend by the divisor, giving 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-032.6}{32.6}{或問：甲、乙二人俱在西北隅。乙直南行，不知步數而立；甲直東行，望見乙，復向乙斜行，與乙相㑹。甲云：「我共行了一千步。」又云：「我東行步居汝南行步十五分之八。」}{Someone asks: A and B are both at the northwest corner. B walks due south for an unknown number of bu and stops. A walks due east, sights B, and then walks obliquely toward B, and they meet. A says, ``I walked 1,000 bu in all.'' A adds, ``My eastward walk is \(\tfrac{8}{15}\) of your southward walk.''}
\Unit{ceyuan-032.7}{32.7}{法曰：二百二十五段共步冪為實，七百六之共步為益從，二百二十五步常法，得股圓差。}{Rule: Take 225 times the square of the total walk as the dividend and 706 times the total walk as the augmenting appended coefficient. With 225 bu as the constant divisor, get the altitude--circle difference.}
\Unit{ceyuan-032.8}{32.8}{草曰：别得共步即勾弦共也。立天元一為大差，以乘共步，得\Tian{1000元}；又就分以二百五十六通之，得\Tian{256000元}，為二百五十六个股冪{\zhsmall 寄左}。然後再置共步，内減天元大差，得\Tian{-1元;1000}，為二勾；就分以一十五之，得\Tian{-15元;15000}，為十六个股也；以自之，得\Tian{225;-450000元;225000000}，為同數。與左相消，得\Tian{-225;706000;225000000}，開平方，得三百六十，即大差也。副置共步：上位減大差而半之，得三百二十步，即勾也；下位加大差而半之，得六百八十步，即弦也。餘數各依法求之。合問。}{Working: Separately one obtains the total walk as exactly the sum of base and hypotenuse. Set up the celestial element as the great difference and multiply the total walk by it, obtaining \(1{,}000x\). Then, to work with the fractions, multiply through by 256, obtaining \(256{,}000x\) for 256 times the square of the altitude (set this aside on the left). Then again set out the total walk and subtract the celestial-element great difference from it, obtaining \(-x+1{,}000\) for twice the base. To work with the fractions, multiply by 15, obtaining \(-15x+15{,}000\) for 16 times the altitude. Multiply it by itself, obtaining \(225x^{2}-450{,}000x+225{,}000{,}000\) for the equal quantity. Cancel it against the left, obtaining \(-225x^{2}+706{,}000x=225{,}000{,}000\), and extract the square root, giving 360, which is the great difference. Set out the total walk in duplicate. In the upper position subtract the great difference and halve the result, giving 320 bu, which is the base. In the lower position add the great difference and halve the result, giving 680 bu, which is the hypotenuse. The remaining numbers are each found according to the rules. This agrees with the question.}
\Unit{ceyuan-032.9}{32.9}{或問：甲、乙俱在城西北隅。甲南行，不知步數而立；乙東行，亦不知步數，望見甲，就甲斜行，與之相㑹。乙云：「我東步少于城周九分之五。」甲云：「我南行却多于汝東行二百八十步。」問答同前。}{Someone asks: A and B are both at the northwest corner of the city. A walks south for an unknown number of bu and stops. B walks east, also for an unknown number of bu, sights A, and walks obliquely to meet A. B says, ``My eastward walk falls short of the circumference of the city by \(\tfrac{5}{9}\).'' A says, ``My southward walk, on the other hand, is 280 bu longer than your eastward walk.'' The question and answer are the same as before.}
\Unit{ceyuan-032.10}{32.10}{法曰：别得周居九分，徑居三分，乙東行居四分。{\zhsmall 按：此法未詳，當加「倍較步為實，徑分數自之，内減二分數為法，得數三之，即城徑」二十四字。}}{Rule: Separately one obtains 9 parts for the circumference, 3 parts for the diameter, and 4 parts for B's eastward walk. [Siku editors: This rule is not fully stated. The 24 characters ``Double the excess in bu for the dividend. Multiply the number of parts in the diameter by itself and subtract 2 parts from it for the divisor. Multiply the resulting number by 3: that is the diameter of the city'' should be added.]}
\Unit{ceyuan-032.11}{32.11}{草曰：立天元一為一分之數，以三之，得\Tian{3元}，為徑；以四之，得\Tian{4元}，為勾。以徑減勾，餘\Tian{1元}，為小差{\zhsmall 只天元便是小差}。再置小差，加入甲多步，得\Tian{1元;280}，為大差。倍大差，以天元乘之，得\Tian{2;560元}，為一段圓徑冪{\zhsmall 寄左}。再置城徑，以自之，得下式\Tian{9;0元}，為同數。與左相消，得\Tian{7;560}，上法下實，得八十步，即一分之數也。以三之，得二百四十步，即城徑也。合問。}{Working: Set up the celestial element as the amount in 1 part. Multiply it by 3, obtaining \(3x\) for the diameter, and by 4, obtaining \(4x\) for the base. Subtract the diameter from the base, leaving \(x\) for the small difference (the celestial element itself is simply the small difference). Again set out the small difference and add A's excess in bu, obtaining \(x+280\) for the great difference. Double the great difference and multiply it by the celestial element, obtaining \(2x^{2}+560x\) for 1 square of the diameter of the circle (set this aside on the left). Again set out the diameter of the city and multiply it by itself, obtaining the following expression, \(9x^{2}\), for the equal quantity. Cancel it against the left, obtaining \(7x=560\). The upper is the divisor, the lower the dividend. This gives 80 bu, which is the amount in 1 part. Multiply it by 3, giving 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-032.12}{32.12}{或問：甲出西門南行，不知步數而立；乙出北門東行，望見甲。既而乙云：「我所行居城徑六分之五。」甲云：「然則我所行却多于汝二百八十步。」問答同前。}{Someone asks: A goes out the west gate, walks south for an unknown number of bu, and stops. B goes out the north gate, walks east, and sights A. Then B says, ``I walked \(\tfrac{5}{6}\) of the diameter of the city.'' A says, ``Then it turns out I walked 280 bu more than you did.'' The question and answer are the same as before.}
\Unit{ceyuan-032.13}{32.13}{法曰：四之却多步為實；分自之于上，半分母減子，得數倍之，又以減數乘之，減上位，為法；得一分之數。}{Rule: Multiply the excess in bu by 4 for the dividend. Multiply the number of parts by itself and place it above. Subtract half the denominator from the numerator. Double the result, then multiply it by the difference just found. Subtract this from the upper position for the divisor. This gives the amount in 1 part.}
\Unit{ceyuan-032.14}{32.14}{草曰：别得却多步即勾股差也。乃立天元一為一分數，以六之為城徑，以五之為乙行。置乙行，内減半城徑，得\Tian{2元}，為小差也；又加入却多步，得\Tian{2元;280}；又二之，得\Tian{4元;560}，為二大差；又以小差乘之，得\Tian{8;1120元}，為徑冪{\zhsmall 寄左}。然後以徑冪\Tian{36;0元}與左相消，得下\Tian{28;1120}，上法下實，得四十步，即一分之數也。六之則為城徑，五之則為乙行，又以却多步加乙行，即甲行步也。合問。}{Working: Separately one obtains the excess in bu as exactly the leg difference. Now set up the celestial element as the amount in 1 part. Multiply it by 6 for the diameter of the city and by 5 for B's walk. Set out B's walk and subtract half the diameter of the city from it, obtaining \(2x\) for the small difference. Add the excess in bu, obtaining \(2x+280\), and double it, obtaining \(4x+560\) for twice the great difference. Then multiply it by the small difference, obtaining \(8x^{2}+1{,}120x\) for the square of the diameter (set this aside on the left). Then cancel the square of the diameter, \(36x^{2}\), against the left, obtaining the following expression, \(28x=1{,}120\). The upper is the divisor, the lower the dividend. This gives 40 bu, which is the amount in 1 part. Multiply it by 6 for the diameter of the city, and by 5 for B's walk. Then add the excess in bu to B's walk, and you have A's walk. This agrees with the question.}
\Unit{ceyuan-032.15}{32.15}{或問：甲、丙二人俱在西北隅。甲向東行，不知步數而立；丙向南行，望見甲，與之相㑹。丙語甲云：「我行既多于汝，又城徑少于我四十分之十六。」{\zhsmall 按：四十為股分，十六為徑，當云「徑少於我為四十分之十六」，原文脫「為」字，似十六為股圓差分矣。}甲云：「然則吾二人共行了九百二十步。」問答同前。}{Someone asks: A and C are both at the northwest corner. A walks east for an unknown number of bu and stops. C walks south, sights A, and meets A. C tells A, ``My walk is longer than yours, and the diameter of the city is \(\tfrac{16}{40}\) less than my walk.'' [Siku editors: 40 is the number of parts in the altitude, and 16 in the diameter. It should say, ``The diameter, shorter than my walk, is \(\tfrac{16}{40}\) of it.'' The character for ``is'' is missing in the original, so 16 looks like the number of parts in the altitude--circle difference.] A says, ``Then the two of us walked 920 bu in all.'' The question and answer are the same as before.}
\Unit{ceyuan-032.16}{32.16}{法曰：倍子以減倍母，又乘共行步，為實；倍子減倍母，以乘子母併數，于上，又以子冪加上位，為法；如法，得一十五步，即一分之數也。}{Rule: Subtract twice the numerator from twice the denominator and multiply the result by the total walk for the dividend. Subtract twice the numerator from twice the denominator, multiply the sum of the numerator and denominator by the result, and place it above. Then add the square of the numerator to the upper position for the divisor. Divide by the divisor, giving 15 bu, which is the amount in 1 part.}
\Unit{ceyuan-032.17}{32.17}{草曰：别得共行步即通和也。又别得四十分之十六，或作二十分之八，或作十分之四，亦得，但所得分數不同耳。乃立天元一為一分之數，以十六之為城徑，以四十之為丙行。丙行減和步，得\Tian{-40元;920}，為通勾；勾内減徑，餘得\Tian{-56元;920}，為小差，于上。以分母、分子相減，餘\Tian{24元}；又倍之，得\Tian{48元}，為兩个大差；以乘上位，得\Tian{-2688;44160元}，為圓徑冪{\zhsmall 寄左}。然後以分子十六分自之，得下\Tian{256;0元}，與左相消，得\Tian{2944;44160}，上法下實，得一十五步，即一分之數也。以十六之，得二百四十步，即城徑也。合問。}{Working: Separately one obtains the total walk as exactly the through leg sum. Separately one also obtains that \(\tfrac{16}{40}\) can be written as \(\tfrac{8}{20}\) or as \(\tfrac{4}{10}\), and either will do. It is only the amount in a part that comes out different. Now set up the celestial element as the amount in 1 part. Multiply it by 16 for the diameter of the city and by 40 for C's walk. Subtract C's walk from the sum in bu, obtaining \(-40x+920\) for the through base. Subtract the diameter from the base, leaving \(-56x+920\) for the small difference, and place it above. Take the difference of the denominator and numerator, leaving \(24x\). Double it, obtaining \(48x\) for twice the great difference. Use it to multiply the upper position, obtaining \(-2{,}688x^{2}+44{,}160x\) for the square of the diameter of the circle (set this aside on the left). Then multiply the numerator of 16 parts by itself, obtaining the following expression, \(256x^{2}\). Cancel it against the left, obtaining \(2{,}944x=44{,}160\). The upper is the divisor, the lower the dividend. This gives 15 bu, which is the amount in 1 part. Multiply it by 16, giving 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-032.18}{32.18}{或問：甲、乙俱立于城中心。乙出東門直行，不知步數而立；甲出南門直行，亦不知步數，望見乙，向乙斜行，與之相㑹。乙云：「我居汝南行十五分之八。」又云：「斜行步内若減甲直行，餘三十四步；若減乙直行，餘一百五十三步。」問答同前。}{Someone asks: A and B are both standing at the center of the city. B walks straight out through the east gate and stops after an unknown number of bu. A walks straight out through the south gate, likewise for an unknown number of bu, sights B, and walks obliquely toward B, and they meet. B says, ``My walk is \(\tfrac{8}{15}\) of your southward walk.'' B adds, ``If you subtract A's straight walk from the oblique walk, 34 bu are left. If you subtract B's straight walk, 153 bu are left.'' The question and answer are the same as before.}
\Unit{ceyuan-032.19}{32.19}{法曰：以云數二減步為小差、大差，以相乘，倍之，開平方，加入大小差併，以自之於上；又以大小差相較數以自之，減上位，為實；甲行分、乙行分相乘，又倍之，為隅法；得一分之數。}{Rule: Take the 2 stated remainders in bu as the small and great differences. Multiply them together, double the result, extract the square root, and add it to the sum of the great and small differences. Multiply this by itself and place it above. Next multiply the difference between the great and small differences by itself and subtract it from the upper position for the dividend. Multiply the number of parts in A's walk by the number in B's and double the result for the corner coefficient. This gives the amount in 1 part.}
\Unit{ceyuan-032.20}{32.20}{草曰：别得云步相併，得一百八十七，是于皇極弦内少一个皇極黄方靣也。又别得三十四步是个小勾圓差，其一百五十三步是一个小股圓差，此二差又相減，餘一百一十九，即中差也。乃立天元一為一分之數，以八之，得\Tian{8元}，為乙東行數；以十五之，得\Tian{15元}，為甲南行數；以二數相乘，又倍之，得\Tian{240;0元}，為二直積，于上{\zhsmall 寄左}。然後以云步三十四乘一百五十三，得五千二百二；又倍之，得一萬四百四，為平方實，開之，得一百二步，即小黄方也；加入相併數一百八十七，得二百八十九，為小弦也；以自之，得八萬三千五百二十一，為弦冪，于上；以中差冪一萬四千一百六十一減上位，餘\Tian{69360}，與左相消，得\Tian{240;0元;69360}，平方開之，得一十七步，即一分之數也。副置一分之數：上位以八之，得一百三十六，即乙東行也；下位以十五之，得二百五十五，即甲東行也。二位相乘，得三萬四千六百八十；又倍之，得六萬九千三百六十，為實；以弦二百八十九為法；如法，得二百四十步，即城徑也。合問。}{Working: Separately one obtains 187 by adding the stated numbers in bu. This falls short of the imperial-pole hypotenuse by one side of the imperial-pole yellow square. Separately one also obtains 34 bu as a small base--circle difference and 153 bu as a small altitude--circle difference. Subtract these 2 differences from one another, leaving 119, which is the middle difference. Now set up the celestial element as the amount in 1 part. Multiply it by 8, obtaining \(8x\) for B's eastward walk, and by 15, obtaining \(15x\) for A's southward walk. Multiply the 2 numbers together and double the result, obtaining \(240x^{2}\) for twice the rectangular product. Place it above (set this aside on the left). Then multiply the stated 34 bu by 153, giving 5,202. Double it, giving 10,404 for the dividend for square-root extraction. Extract the root, giving 102 bu, which is the small yellow square. Add it to the sum, 187, giving 289 for the small hypotenuse. Multiply it by itself, giving 83,521 for the square of the hypotenuse, and place it above. Subtract the square of the middle difference, 14,161, from the upper position, leaving \(69{,}360\). Cancel it against the left, obtaining \(240x^{2}=69{,}360\), and extract the square root, giving 17 bu, which is the amount in 1 part. Set out the amount in 1 part in duplicate. In the upper position multiply by 8, giving 136, which is B's eastward walk. In the lower position multiply by 15, giving 255, which is A's eastward walk {\zhsmall [this edition: it is A's southward walk]}. Multiply the 2 positions together, giving 34,680, and then double it, giving 69,360 for the dividend. Take the hypotenuse, 289, as the divisor. Divide by the divisor, giving 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-032.21}{32.21}{或問：甲出西門南行，乙出北門東行，各不知逺近，兩相望見，復相斜行，各行了三百四十步相㑹。甲云：「城徑居我南行二分之一。」乙云：「我東行居城徑六分之五。」問答同前。}{Someone asks: A goes out the west gate and walks south, and B goes out the north gate and walks east, each for an unknown distance. They sight each other, then walk obliquely toward each other. Each walks 340 bu before they meet. A says, ``The diameter of the city is \(\tfrac{1}{2}\) of my southward walk.'' B says, ``My eastward walk is \(\tfrac{5}{6}\) of the diameter of the city.'' The question and answer are the same as before.}
\Unit{ceyuan-032.22}{32.22}{法曰：以二之斜行步自之為實；以各行分數自之為冪{\zhsmall 按：此語未詳，當云「以城徑六分乘甲南行二分，得十二分，加半城徑三分，得十五分，為大股分；乙東行五分，加半城徑三分，得八分，為大勾分；各自之為冪」。}又相併為隅法；開平方，得一分之數。}{Rule: Double the oblique walk and multiply it by itself for the dividend. Multiply the number of parts in each walk by itself for the squares [Siku editors: This is not fully stated. It should say, ``Multiply the 2 parts of A's southward walk by the 6 parts of the diameter of the city, giving 12 parts. Add the 3 parts of half the diameter of the city, giving 15 parts, the number for the great altitude. To the 5 parts of B's eastward walk add the 3 parts of half the diameter of the city, giving 8 parts, the number for the great base. Multiply each by itself for the squares.''] and add them together for the corner coefficient. Extract the square root, giving the amount in 1 part.}
\Unit{ceyuan-032.23}{32.23}{草曰：别得倍斜行為大弦。又别得乙行五分，城徑六分，甲行十二分。乃立天元一為一分之數，以六之，得\Tian{6元}，為城徑；以五之，得\Tian{5元}，為乙行分；以十二之，得\Tian{12元}，為甲行分。乃副置半城徑：上位加甲行步，得\Tian{15元}，以自之，得\Tian{225;0元}，為甲行冪；下位加乙行步，得\Tian{8元}，以自之，得\Tian{64;0元}，為乙行冪。二冪又相併，得\Tian{289;0元}，為大弦冪{\zhsmall 寄左}。然後置大弦六百八十步，以自之，得\Tian{462400太}，與左相消，得\Tian{289;0元;462400太}，平方開之，得四十步，即一分之數也。以六之，得二百四十步，即城徑也。合問。}{Working: Separately one obtains twice the oblique walk as the great hypotenuse. Separately one also obtains 5 parts for B's walk, 6 parts for the diameter of the city, and 12 parts for A's walk. Now set up the celestial element as the amount in 1 part. Multiply it by 6, obtaining \(6x\) for the diameter of the city; by 5, obtaining \(5x\) for the parts of B's walk; and by 12, obtaining \(12x\) for the parts of A's walk. Now set out half the diameter of the city in duplicate. In the upper position add A's walk, obtaining \(15x\), and multiply it by itself, obtaining \(225x^{2}\) for the square of A's walk. In the lower position add B's walk, obtaining \(8x\), and multiply it by itself, obtaining \(64x^{2}\) for the square of B's walk. Then add the 2 squares together, obtaining \(289x^{2}\) for the square of the great hypotenuse (set this aside on the left). Then set out the great hypotenuse of 680 bu and multiply it by itself, obtaining \(462{,}400\). Cancel it against the left, obtaining \(289x^{2}=462{,}400\), and extract the square root, giving 40 bu, which is the amount in 1 part. Multiply it by 6, giving 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-032.24}{32.24}{或問：甲出西門南行，不知步數而立；乙出北門東行，見之，乙斜行與甲相㑹。甲、乙二人共行了一千三百六十步，其甲南行居斜十七分之十二，其乙東行居斜十七分之五。問答同前。}{Someone asks: A goes out the west gate, walks south for an unknown number of bu, and stops. B goes out the north gate, walks east, and sees A. B walks obliquely and meets A. A and B walked 1,360 bu in all. A's southward walk is \(\tfrac{12}{17}\) of the oblique walk, and B's eastward walk is \(\tfrac{5}{17}\) of it. The question and answer are the same as before.}
\Unit{ceyuan-032.25}{32.25}{法曰：别得共步即二弦也。半共步，得六百八十步，副置：上位以五之，得三千四百，以十七而一，得二百步，即乙東行也；下位以十二之，得八萬一千六百，以十七而一，得四百八十，即甲南行也。二行相減，餘二百八十，即勾股差也。其餘各依法求之。合問。}{Rule: Separately one obtains the total walk as exactly twice the hypotenuse. Halve the total walk, giving 680 bu, and set it out in duplicate. In the upper position multiply by 5, giving 3,400, and divide by 17, giving 200 bu, which is B's eastward walk. In the lower position multiply by 12, giving 81,600 {\zhsmall [this edition: the calculation gives 8,160]}, and divide by 17, giving 480, which is A's southward walk. Subtract one walk from the other, leaving 280, which is the leg difference. The rest are each found according to the rules. This agrees with the question.}
\Unit{ceyuan-033.1}{33.1}{或問：甲出西門南行，不知步數而立；乙出北門東行，望見之。既而乙謂甲云：「我取汝六分之五，得六百步。」甲謂乙云：「我取汝五分之三，亦得六百步。」問答同前。}{Someone asks: A leaves the West Gate, walks south an unknown number of bu, and stops. B leaves the North Gate, walks east, and sights him. Then B says to A, ``If I take \(\tfrac{5}{6}\) of yours, I get 600 bu.'' A says to B, ``If I take \(\tfrac{3}{5}\) of yours, I also get 600 bu.'' The question and answer are the same as before.}
\Unit{ceyuan-033.2}{33.2}{法曰：求得各行步{\zhsmall 按見後草}，相併，以自之于上；併甲南行冪、乙東行冪，以減上，為實；併各行為從；半步常法；得全徑。}{Rule: Find each walk [Siku editors: See the working below], add them together, multiply the sum by itself, and place it above. Add the squares of A's southward walk and B's eastward walk and subtract the sum from the upper position for the dividend. Add the walks together for the appended coefficient. With \(\tfrac{1}{2}\) bu as the constant divisor, get the full diameter.}
\Unit{ceyuan-033.3}{33.3}{草曰：置{\zhsmall 乙取甲六分之五，六百步；甲取乙五分之三，六百步}。以上六分、五分各自直乗步數訖，得人{\zhsmall 六分之五，三千六百步；五分之三，三千步}。别得左行三千六百步，為六乙行、五甲行也；右行三千步，為五甲行、三乙行也。以方程法入之，乃再置{\zhsmall 五甲行，六乙行，三千六百步；五甲行，三乙行，三千步}。先以左行直減右行：右上空，中餘三乙行，下餘六百步，上法下實，得二百步，即乙行也。却以今右行減于元左行：上餘五甲行，空中，下餘二千四百步，上法下實，得四百八十步，即甲行也。既得此數，乃立天元一為城徑，以半之，副置二位：上以加甲行，得\Tian{0.5元;480}，為通股；以自之，得\Tian{0.25;480元;230400}，為大股冪。下位加乙行，得\Tian{0.5元;200}，為通勾；以自之，得\Tian{0.25;200元;40000}，為大勾冪。二冪相併，得\Tian{0.5;680元;270400}，為大弦冪{\zhsmall 寄左}。乃併甲行、乙行，以自乗，得下式\Tian{462400太}，亦為大弦冪。與左相消，得下\Tian{0.5;680元;192000}，開平方，得二百四十步，即城徑也。合問。}{Working: Set out [Note: B adds in \(\tfrac{5}{6}\) of A's walk, 600 bu; A adds in \(\tfrac{3}{5}\) of B's walk, 600 bu]. Multiply straight down, each number of bu by the 6 or the 5 parts that stand above it. When this is done, you get people {\zhsmall [this edition: a character \mbox{人,} person, stands here in the print and does not belong]} [Note: \(\tfrac{5}{6}\), 3,600 bu; \(\tfrac{3}{5}\), 3,000 bu]. Separately one obtains 3,600 bu in the left column as 6 times B's walk plus 5 times A's, and 3,000 bu in the right column as 5 times A's walk plus 3 times B's. Apply the array method to this and again set out [Note: 5 times A's walk, 6 times B's walk, 3,600 bu; 5 times A's walk, 3 times B's walk, 3,000 bu]. First subtract the left column straight down from the right column. At the top of the right column there is a blank, in the middle 3 times B's walk remains, and at the bottom 600 bu remains. The upper is the divisor, the lower the dividend. This gives 200 bu, which is B's walk. Now subtract the present right column from the original left column. At the top, 5 times A's walk remains; the middle is blank, and at the bottom, 2,400 bu remains. The upper is the divisor, the lower the dividend. This gives 480 bu, which is A's walk. Once you have this number, set up the celestial element as the diameter of the city. Halve it and set it out in duplicate in 2 positions. Above, add A's walk, obtaining \(0.5x+480\) for the through altitude. Multiply it by itself, obtaining \(0.25x^{2}+480x+230{,}400\) for the square of the great altitude. In the lower position add B's walk, obtaining \(0.5x+200\) for the through base. Multiply it by itself, obtaining \(0.25x^{2}+200x+40{,}000\) for the square of the great base. Add the 2 squares together, obtaining \(0.5x^{2}+680x+270{,}400\) for the square of the great hypotenuse (set this aside on the left). Now add A's walk and B's walk and multiply the sum by itself, obtaining the following expression, \(462{,}400\), also for the square of the great hypotenuse. Cancel it against the left, obtaining the following expression, \(0.5x^{2}+680x=192{,}000\). Extract the square root, giving 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-033.4}{33.4}{或問：甲從坤隅南行，不知步數而立；乙從艮隅東行，望見之。既而乙謂甲云：「我所行取汝所行三分之一，得二百步。」甲謂乙云：「我所行内減汝所行四分之三，得三百步。」問答同前。}{Someone asks: A walks south from the corner at point Kun for an unknown number of bu and stops. B walks east from the corner at point Gen and sights A. Then B tells A, ``If I add \(\tfrac{1}{3}\) of your walk to mine, I get 200 bu.'' A tells B, ``If I subtract \(\tfrac{3}{4}\) of your walk from mine, I get 300 bu.'' The question and answer are the same as before.}
\Unit{ceyuan-033.5}{33.5}{法曰：如法求得各行{\zhsmall 按見後草}，以相乗，又二之，開平方，得全徑。}{Rule: Find each walk according to the rules [Siku editors: See the working below], multiply them together, double the result, and extract the square root. This gives the full diameter.}
\Unit{ceyuan-033.6}{33.6}{草曰：置{\zhsmall 乙取甲三分之一，二百步；甲減乙四分之三，三百步}。以上三分、四分置乗步數訖，得{\zhsmall 三分之一，六百步；四分之三，一千二百步}。别得右行六百步，為三乙行、一甲行也；左行一千二百步，為四甲行内少三之乙行步也。以方程法入之，乃再置{\zhsmall 一甲行，三乙行，六百步；四甲行，三乙行負，一千二百步}。先以左行直加右行：右上得五甲行，中空，下一千八百步，上法下實，得三百六十步，即甲行也。次以一甲行減元右行六百步，餘二百四十步，以中三除之，得八十步，即乙行步也。甲行、乙行二數相乘，得數，又倍之，開平方，即城徑也。合問。}{Working: Set out [Note: B adds in \(\tfrac{1}{3}\) of A's walk, 200 bu; A subtracts \(\tfrac{3}{4}\) of B's walk, 300 bu]. Set out the 3 parts and the 4 parts above to multiply the numbers of bu. When this is done, you get [Note: \(\tfrac{1}{3}\), 600 bu; \(\tfrac{3}{4}\), 1,200 bu]. Separately one obtains 600 bu in the right column as 3 times B's walk plus 1 times A's, and 1,200 bu in the left column as 4 times A's walk less 3 times B's. Apply the array method to this and again set out [Note: 1 times A's walk, 3 times B's walk, 600 bu; 4 times A's walk, negative 3 times B's walk, 1,200 bu]. First add the left column straight down to the right. At the top of the right column you get 5 times A's walk, the middle is blank, and at the bottom is 1,800 bu. The upper is the divisor, the lower the dividend. This gives 360 bu, which is A's walk. Next subtract 1 times A's walk from the original 600 bu in the right column, leaving 240 bu. Divide it by the 3 in the middle, giving 80 bu, which is B's walk. Multiply the 2 numbers for A's and B's walks together. Double the result and extract the square root: that is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-033.7}{33.7}{或問：股圓差如股五分之三，勾圓差如勾四分之一。又云：其大、小差相減，餘二百八十步。問答同前。}{Someone asks: The altitude--circle difference is \(\tfrac{3}{5}\) of the altitude, and the base--circle difference is \(\tfrac{1}{4}\) of the base. It is also stated: Subtract the small difference from the great difference and 280 bu remain. The question and answer are the same as before.}
\Unit{ceyuan-033.8}{33.8}{法曰：二之中差為實；置股子，以勾母乗之，内減股母，為法；得小差。}{Rule: Double the middle difference for the dividend. Set out the numerator for the altitude, multiply it by the denominator for the base, and subtract the denominator for the altitude from it for the divisor. This gives the small difference.}
\Unit{ceyuan-033.9}{33.9}{草曰：别得勾圓差即小差，股圓差即大差，云步即中差。乃立天元一為小差，以四之，得\Tian{4元}，為勾；勾上加中差，得\Tian{4元;280}，為股；又三之，得\Tian{12元;840}，為五个大差也；内減五个天元，得\Tian{7元;840}，為五个中差也{\zhsmall 寄左}。乃以五之相減步\Tian{1400太}，與左相消，得\Tian{7元;560}，上法下實，得八十步，即小差也。合問。}{Working: Separately one obtains the base--circle difference as exactly the small difference, the altitude--circle difference as the great difference, and the stated number of bu as the middle difference. Now set up the celestial element as the small difference. Multiply it by 4, obtaining \(4x\) for the base. Add the middle difference to the base, obtaining \(4x+280\) for the altitude. Then multiply it by 3, obtaining \(12x+840\) for 5 times the great difference. Subtract 5 times the celestial element from it, obtaining \(7x+840\) for 5 times the middle difference (set this aside on the left). Now take 5 times the difference in bu, \(1{,}400\), and cancel it against the left, obtaining \(7x=560\). The upper is the divisor, the lower the dividend. This gives 80 bu, which is the small difference. This agrees with the question.}
\Unit{ceyuan-033.10}{33.10}{或問：股圓差如股五分之三，勾圓差如勾四分之一。又云：勾母每分少于股母每分四十步。問答同前。}{Someone asks: The altitude--circle difference is \(\tfrac{3}{5}\) of the altitude, and the base--circle difference is \(\tfrac{1}{4}\) of the base. It is also stated: Each part in the denominator for the base is 40 bu less than each part in the denominator for the altitude. The question and answer are the same as before.}
\Unit{ceyuan-033.11}{33.11}{法曰：二之少步，實；以股子母相減數減勾子母相減數，為法；如法得小差。}{Rule: Double the shortfall in bu for the dividend. Subtract the difference between numerator and denominator for the altitude from the difference between numerator and denominator for the base, for the divisor. Divide by the divisor, giving the small difference.}
\Unit{ceyuan-033.12}{33.12}{草曰：立天元一為勾圓差，便為勾母每分數。以天元加四十步，得\Tian{1元;40}，為股母每分數，于上。乃以股子減股母，餘二分，以乘上位，得\Tian{2;80元}，為城徑{\zhsmall 寄左}。再置天元在地，以勾子減勾母，餘三分，以乗之，得\Tian{3;0元}，為同數。與左相消，得下\Tian{1;80}，上法下實，得八十步，即勾圓差也。合問。}{Working: Set up the celestial element as the base--circle difference, which is simply the amount in each part of the denominator for the base. Add 40 bu to the celestial element, obtaining \(x+40\) for the amount in each part of the denominator for the altitude. Place it above. Now subtract the numerator for the altitude from its denominator, leaving 2 parts. Multiply the upper position by this, obtaining \(2x+80\) {\zhsmall [this edition: in the print the mark 元 stands one row too low, here and in the next expression]} for the diameter of the city (set this aside on the left). Again set out the celestial element on the counting surface. Subtract the numerator for the base from its denominator, leaving 3 parts. Multiply the celestial element by this, obtaining \(3x\) for the equal quantity. Cancel it against the left, obtaining the following expression, \(x=80\). The upper is the divisor, the lower the dividend. This gives 80 bu, which is the base--circle difference. This agrees with the question.}
\Unit{ceyuan-033.13}{33.13}{或問：甲出南門直行；乙出東門直行，望見甲，斜行與甲相㑹。甲云：「我行不及股圓差二十四分之十五。」乙云：「我行不及勾圓差五分之四。」又云：甲行多于乙行一百一十九，股圓差多于勾圓差二百八十。問答同前。}{Someone asks: A walks straight out of the south gate. B walks straight out of the east gate, sights A, and walks obliquely, and they meet. A says, ``My walk falls short of the altitude--circle difference by \(\tfrac{15}{24}\).'' B says, ``My walk falls short of the base--circle difference by \(\tfrac{4}{5}\).'' It is also stated: A's walk is 119 more than B's, and the altitude--circle difference is 280 more than the base--circle difference. The question and answer are the same as before.}
\Unit{ceyuan-033.14}{33.14}{法曰：以大差母分二十四，以乘甲多一百一十九，得數；倍小差母五，得一十，以乘之，于上。以小差母五乗二之二差相較數，又九之，減上位，為實。倍小差母，得一十，却以小差乗之，又九之，于上；倍甲分母，以小差母乗之，得數，減上位，以為法。得小差一分之數。}{Rule: Multiply A's excess, 119, by the 24 parts in the denominator for the great difference. Double the denominator for the small difference, 5, giving 10, and multiply the number just found by this. Place it above. Multiply twice the difference between the 2 differences by 5, the denominator for the small difference, then multiply by 9. Subtract this from the upper position for the dividend. Double the denominator for the small difference, giving 10, then multiply it by the small difference {\zhsmall [this edition: that is, by its 5 parts: \(10\times 5\times 9=450\)]} and multiply the result by 9. Place it above. Double A's denominator and multiply it by the denominator for the small difference. Subtract the resulting number from the upper position for the divisor. This gives the amount in 1 part of the small difference.}
\Unit{ceyuan-033.15}{33.15}{草曰：立天元一為小差一分之數{\zhsmall 此一分之數便是乙直行之數也}，以五之，得\Tian{5元}，為小差；加二百八十，得下\Tian{5元;280}，為大差；又倍之，得\Tian{10元;560}；以小差乗之，得下式\Tian{50;2800元}，為一个圓徑冪；又九之，得\Tian{450;25200元}{\zhsmall 寄左}。乃又置乙行步，加一百一十九，\Tian{1元;119}，即甲行步也；以二十四之，得\Tian{24元;2856}，為九个大差也；倍小差母，得\Tian{10元}，以乘之，得\Tian{240;28560元}，為同數。與左相消，得\Tian{210;3360}，上法下實，得一十六步，即小差一分之數也。既得此數，餘各如法求之。合問。}{Working: Set up the celestial element as the amount in 1 part of the small difference [Note: the amount in this 1 part is simply B's straight walk]. Multiply it by 5, obtaining \(5x\) for the small difference. Add 280, obtaining the following expression, \(5x+280\), for the great difference. Double it, obtaining \(10x+560\), and multiply it by the small difference, obtaining the following expression, \(50x^{2}+2{,}800x\), for 1 square of the diameter of the circle. Then multiply by 9, obtaining \(450x^{2}+25{,}200x\) (set this aside on the left). Now set out B's walk as well and add 119: \(x+119\) is A's walk. Multiply it by 24, obtaining \(24x+2{,}856\) for 9 times the great difference. Double the denominator for the small difference, obtaining \(10x\), and use it to multiply, obtaining \(240x^{2}+28{,}560x\) for the equal quantity. Cancel it against the left, obtaining \(210x=3{,}360\). The upper is the divisor, the lower the dividend. This gives 16 bu, which is the amount in 1 part of the small difference. Once this number is known, the rest are each found according to the rules. This agrees with the question.}
\Unit{ceyuan-033.16}{33.16}{或問：大勾、大股、大弦三事和一千六百步；以明勾除大股，得八步三分之一；以叀股除大勾，得一十步三分之二；以虚勾、明勾相減，餘二十四步；以虚股、叀股相減，餘六十步。問答同前。}{Someone asks: The perimeter formed by the great base, the great altitude, and the great hypotenuse is 1,600 bu. Dividing the great altitude by the bright base gives \(8\tfrac{1}{3}\) bu. Dividing the great base by the zhuan altitude gives \(10\tfrac{2}{3}\) bu. The difference between the void base and the bright base is 24 bu; the difference between the void altitude and the zhuan altitude is 60 bu. The question and answer are the same as before.}
\Unit{ceyuan-033.17}{33.17}{法曰：六十步加入大三事和，又三之，二而一，為實；併二云數分母分子，内減六步，為法；如法得叀股。}{Rule: Add 60 bu to the great perimeter, multiply by 3, and divide by 2, for the dividend {\zhsmall [this edition: the working needs 1{,}530: \((1{,}600+2\times 60)\times\tfrac{3}{2}-25\times 42\); divided by 51 it gives 30]}. Add together the denominators and numerators of the 2 stated numbers and subtract 6 bu from the sum, for the divisor. Divide by the divisor to get the zhuan altitude.}
\Unit{ceyuan-033.18}{33.18}{草曰：别得六十步與二十四步二數相併而半之，得\Tian{42}，即明勾、叀股差也，又為虚勾、虚股差也。若以二數直相減，即虚黄方也。其二十四步得二虚勾，即半徑也；其六十步得二叀股，亦為半徑也。立天元一為叀股，加差步，得\Tian{1元;42}，為明勾也；以乗八步三分之一，得\Tian{25元;1050}，為大股也。以天元乗一十步三分之二，得\Tian{32元}，為大勾也。勾股相併，得下\Tian{57元;1050}，為大和也{\zhsmall 寄左}。然後四之天元，加入二之六十步，得\Tian{4元;120}，為小三事和；以小三事和加入大三事和，得\Tian{4元;1720}，為二个大和也。合折半為大和了，又就三分之為前數；今不折半三因，但身外加五，得\Tian{6元;2580}，為同數。與左相消，得\Tian{51元;1530}，上法下實，得三十步，即叀股也。四之叀股，加入二之六十步，得二百四十步，即城徑也。合問。}{Working: Separately one obtains \(42\) by adding the 2 numbers, 60 bu and 24 bu, and halving the sum. This is the difference between the bright base and the zhuan altitude, and also the difference between the void base and the void altitude. If you simply subtract one of the 2 numbers from the other, you have the void yellow square. The 24 bu together with twice the void base gives the radius; the 60 bu together with twice the zhuan altitude also gives the radius. Set up the celestial element as the zhuan altitude. Add the difference in bu, obtaining \(x+42\) for the bright base. Use it to multiply \(8\tfrac{1}{3}\) bu, obtaining \(25x+1{,}050\) for the great altitude. Multiply \(10\tfrac{2}{3}\) bu by the celestial element, obtaining \(32x\) for the great base. Add the base and altitude together, obtaining the following expression, \(57x+1{,}050\), for the great leg sum (set this aside on the left). Then multiply the celestial element by 4 and add twice 60 bu, obtaining \(4x+120\) for the small perimeter. Add the small perimeter to the great perimeter, obtaining \(4x+1{,}720\) for twice the great leg sum. It should be halved for the great leg sum, then scaled for the denominator of 3 to match the earlier numbers. Here, instead of halving and multiplying by 3, just add 5 tenths of the number to itself, obtaining \(6x+2{,}580\) for the equal quantity. Cancel it against the left, obtaining \(51x=1{,}530\). The upper is the divisor, the lower the dividend. This gives 30 bu, which is the zhuan altitude. Multiply the zhuan altitude by 4 and add twice 60 bu, giving 240 bu, which is the diameter of the city. This agrees with the question.}
\Unit{ceyuan-033.19}{33.19}{按：之分即通分也。張邱建謂學者不患乘除之為難，而患通分之為難；又謂夏侯陽之方倉、孫子之蕩杯，皆未盡其妙；於是作為《算經》三卷，以發其義。是書末設十四問，皆以立天元一之法御之，尤為簡妙，殆所以明立天元一之法其用無不周也。又按：問中兩言「以方程入之」，《張邱建算經》内數問亦然。蓋有通分而乗除不窮，有方程而通分益便；此又因通分及之，非立天元一本法也。秦九韶謂時人誤以大衍法為方程者，蓋此類也。}{[Siku editors: Fractional parts means unifying fractions. Zhang Qiujian said that students do not worry about multiplication and division being hard, but worry about unifying fractions being hard. He also said that Xiahou Yang's square granary and Sunzi's washing the bowls both fell short of bringing out its full subtlety. So he composed Mathematical Classic in 3 books to develop its principles. At the end of this book are 14 problems, all handled by the rule of setting up the celestial element, which is especially brief and subtle, no doubt to show that there is nothing the use of the rule of setting up the celestial element does not cover. Note further: Within these problems he twice says, ``enter by measures side by side,'' and the same is true of several problems in \emph{Zhang Qiujian's Mathematical Classic}. For with unifying fractions, multiplication and division never reach an impasse, and with measures side by side, unifying fractions becomes all the more convenient. This too is brought in by way of unifying fractions, and is not the proper rule of setting up the celestial element. When Qin Jiushao said that people of his time mistook the Great Expansion rule for measures side by side, it was cases of this kind.]}
\Unit{ceyuan-033.20}{33.20}{按：右書十二卷，皆為立天元一法而作也。其法神明變化，不可端倪。今略舉數端言之：如諸法中有求之不可得者，此法求之可得；若此法求之不可得者，則必不可求矣。又諸法中有難求者，雖强探力索，毫釐未至，則不可得；此法但知大意，不待深思，加以步算，即可得矣。又諸法中有所求，或先得彼而後得此者，不能移易；此法任其所求，或先得此，或先得彼，無不如志。又諸法有數始可求，一數不具，則不可求；此法數不具亦可求，且有無數即可求者。又諸法遇甚繁甚密者，湏次第步算，或累日累月，其功不能再省；此法有經年步算可約之頃刻而得者。凡此皆尋常智慮所不能及，要皆自然之理數，易知易從；然自不習者觀之，蓋有茫然莫解其故者矣。是書之作，殆深憂𫝊習者難其人，而其法遂泯於後世也。其謄寫魯魚、算式舛訛，今悉正之。}{[Siku editors: The 12 books of this work above were all written for the rule of setting up the celestial element. The rule works wonders in ever new shapes, and no one finds where it begins or where it ends. Here we briefly mention a few points. For example, among the other rules there are things you cannot get when you seek them, which you can get by this rule. And if you cannot get something by this rule, then it certainly cannot be sought at all. Again, among the other rules there are things hard to seek. Even if you probe with all your might and search hard, fall short by a hair's breadth and you cannot get them. With this rule, you only need to grasp the general idea without waiting for deep thought. Step through the calculation, and you get them right away. Again, among the other rules, when you are seeking something and have to get that first and this afterward, the order cannot be shifted or swapped. With this rule, whatever you choose to seek, whether you get this first or get that first, nothing fails to turn out as you wish. Again, the other rules can seek an answer only when the numbers are present, and if even one number is missing, it cannot be sought. With this rule, even when numbers are missing you can still seek it, and there are even cases where you can seek it with no number at all. Again, when the other rules meet with something very intricate and dense, you have to calculate step by step in sequence, sometimes for days or months on end, and the work cannot be cut down any further. With this rule, there are year-long calculations that you can condense into an instant and get the answer. In every case, all of these lie beyond the reach of ordinary wit and planning, yet at bottom all are principles and numbers that hold of themselves, easy to know and easy to follow. Yet when those unpracticed in it look at it, some are indeed left wholly at a loss, unable to understand why. This book was doubtless written out of deep anxiety that the right people to transmit and practice it would be hard to find, and that its rule would then die out in later ages. We have now corrected all scribal confusions in its copying and errors in its calculation expressions.]}
\UnitHead{ceyuan-033.21}{33.21}{《測圓海鏡》卷十二}{Sea Mirror of Circle Measurements, Volume 12}
\UnitHead{ceyuan-033.22}{33.22}{後序}{Afterword}
\Unit{ceyuan-033.23}{33.23}{敬齋先生病且革，語其子克修曰：「吾平生著述，死後可盡燔去；獨《測圓海鏡》一書，雖九九小數，吾嘗精思致力焉，後世必有知者，庶可布廣垂永乎！」先生于六藝百家靡不貫串，文集近數百卷，常謙謙不自伐；惟于此書，不忘稱異于易簀之間，想有𤣥妙内得于心者。予以先生與先人同牓之故，素常兄事克修，克修兄命予重為序之。予不敢詭論艷藻，刻畫無鹽，唐突西子，直以所聞語意載之于後。至元二十四年春三月朔，翰林修撰、承直郎、廣平王德淵後序。}{When Master Jingzhai fell mortally ill, he said to his son Kexiu, ``You may burn all the writings of my lifetime completely after my death. Only this one book, \emph{Sea Mirror of Circle Measurements}: though it is a minor craft of the nine nines, I once poured my finest thought and utmost effort into it. In later ages there will surely be people who understand it. Perhaps it can spread far and last long!'' Of the Six Arts and the Hundred Schools there was nothing the master had not threaded through and mastered. His collected writings came to nearly several hundred volumes, yet he was always deeply modest and never boasted of himself. Only for this book did he not forget to single it out even on his deathbed, so I suppose there was some deep subtlety in it that he had inwardly grasped in his heart. Because the master and my late father passed the examination on the same roster, I have always treated Kexiu as an elder brother, and Elder Brother Kexiu asked me to write a further preface to it. I dare not indulge in far-fetched arguments or florid ornament, sketching Wuyan and affronting Xishi. I simply record at the end the sense of the words I heard. On the first day of the third month of spring in the 24th year of the Zhiyuan reign, postface by Wang Deyuan of Guangping, Hanlin Compiler and Gentleman for Rendering Service.}

\clearpage\pagestyle{guide}
\clearpage\Drop{glossary}{0}{Chinese--English Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Chinese--English Glossary}
\noindent The terms of the text with the English used for them here. The numbers on the right lead to passages where the term stands. The references name a published English work that explains it; where none is given, the explanation rests on the text itself.\par
\GlossHead{The parts of a problem}
\TermRow{1}{或問}{\Pinyin{FEFF0068007500F2}{hu{\`o}} \Pinyin{FEFF007700E8006E}{w{\`e}n}}{someone asks}{Opens a problem. \mbox{問答同前:} the question and answer are the same as before; it is always the diameter of the city that is asked.}{\Go{u-ceyuan-006.6}{6.6}, \Go{u-ceyuan-006.9}{6.9}, \Go{u-ceyuan-006.12}{6.12}, \Go{u-ceyuan-006.15}{6.15} \dots}{Chemla 1985, 23}
\TermRow{2}{法曰}{\Pinyin{FEFF006601CE}{f{\v a}} \Pinyin{FEFF007900750113}{yu{\=e}}}{rule}{How the coefficients of the equation are formed from the given lengths.}{\Go{u-ceyuan-006.7}{6.7}, \Go{u-ceyuan-006.10}{6.10}, \Go{u-ceyuan-006.13}{6.13}, \Go{u-ceyuan-006.16}{6.16} \dots}{Chemla 1985, 23, 24}
\TermRow{3}{草曰}{\Pinyin{FEFF006301CE006F}{c{\v a}o} \Pinyin{FEFF007900750113}{yu{\=e}}}{working}{The calculation in full, as a rule with the celestial element. It ends in the equation and its root.}{\Go{u-ceyuan-006.8}{6.8}, \Go{u-ceyuan-006.11}{6.11}, \Go{u-ceyuan-006.14}{6.14}, \Go{u-ceyuan-006.17}{6.17} \dots}{Chemla 1985, 23}
\TermRow{4}{又法}{\Pinyin{FEFF007900F20075}{y{\`o}u} \Pinyin{FEFF006601CE}{f{\v a}}}{another rule}{}{\Go{u-ceyuan-007.14}{7.14}, \Go{u-ceyuan-008.11}{8.11}, \Go{u-ceyuan-008.23}{8.23}, \Go{u-ceyuan-008.32}{8.32} \dots}{Chemla 1985, 25}
\TermRow{5}{識别得\GlossSep 别得}{\Pinyin{FEFF0073006800ED}{sh{\'{\i}}} \Pinyin{FEFF0062006900E9}{bi{\'e}} \Pinyin{FEFF006400E9}{d{\'e}}, \Pinyin{FEFF0062006900E9}{bi{\'e}} \Pinyin{FEFF006400E9}{d{\'e}}}{by identification one obtains; separately one obtains}{Says which lines of the diagram the given lengths are. The relations come from the list in volume 1.}{\Go{u-ceyuan-007.6}{7.6}, \Go{u-ceyuan-007.14}{7.14}, \Go{u-ceyuan-008.7}{8.7}, \Go{u-ceyuan-008.24}{8.24} \dots}{Chemla 1985, 23}
\TermRow{6}{合問}{\Pinyin{FEFF006800E9}{h{\'e}} \Pinyin{FEFF007700E8006E}{w{\`e}n}}{this agrees with the question}{Closes a working.}{\Go{u-ceyuan-006.8}{6.8}, \Go{u-ceyuan-006.11}{6.11}, \Go{u-ceyuan-006.14}{6.14}, \Go{u-ceyuan-006.17}{6.17} \dots}{}
\TermRow{7}{步}{\Pinyin{FEFF006200F9}{b{\`u}}}{bu}{The pace, the only unit of the work. English \emph{walk} is \mbox{行,} the length somebody has gone.}{\Go{u-ceyuan-006.6}{6.6}, \Go{u-ceyuan-006.8}{6.8}, \Go{u-ceyuan-006.9}{6.9}, \Go{u-ceyuan-006.11}{6.11} \dots}{Ho}
\GlossHead{Right triangles}
\TermRow{8}{勾\GlossSep 股\GlossSep 弦}{\Pinyin{FEFF0067014D0075}{g{\=o}u}, \Pinyin{FEFF006701D4}{g{\v u}}, \Pinyin{FEFF0078006900E1006E}{xi{\'a}n}}{base; altitude; hypotenuse}{Here the base always runs east and west, the altitude north and south.}{\Go{u-ceyuan-001.3}{1.3}, \Go{u-ceyuan-001.4}{1.4}, \Go{u-ceyuan-002.2}{2.2} \dots}{Wylie 174; Mikami 21; Ho}
\TermRow{9}{和\GlossSep 較}{\Pinyin{FEFF006800E9}{h{\'e}}, \Pinyin{FEFF006A006900E0006F}{ji{\`a}o}}{sum; difference}{Alone: of base and altitude, the leg sum and the leg difference. 差 is used for a difference as well.}{\Go{u-ceyuan-002.4}{2.4}, \Go{u-ceyuan-002.5}{2.5}, \Go{u-ceyuan-002.6}{2.6}, \Go{u-ceyuan-002.7}{2.7} \dots}{Wylie 174}
\TermRow{10}{弦和和\GlossSep 弦和較}{\Pinyin{FEFF0078006900E1006E}{xi{\'a}n} \Pinyin{FEFF006800E9}{h{\'e}} \Pinyin{FEFF006800E9}{h{\'e}}, \Pinyin{FEFF0078006900E1006E}{xi{\'a}n} \Pinyin{FEFF006800E9}{h{\'e}} \Pinyin{FEFF006A006900E0006F}{ji{\`a}o}}{sum, difference of hypotenuse and leg sum}{\(c+(a+b)\) and \((a+b)-c\) for the base \(a\), the altitude \(b\) and the hypotenuse \(c\).}{\Go{u-ceyuan-002.4}{2.4}, \Go{u-ceyuan-002.5}{2.5}, \Go{u-ceyuan-003.5}{3.5}, \Go{u-ceyuan-006.30}{6.30} \dots}{Defined in \Go{u-ceyuan-002.4}{2.4}}
\TermRow{11}{弦較和\GlossSep 弦較較}{\Pinyin{FEFF0078006900E1006E}{xi{\'a}n} \Pinyin{FEFF006A006900E0006F}{ji{\`a}o} \Pinyin{FEFF006800E9}{h{\'e}}, \Pinyin{FEFF0078006900E1006E}{xi{\'a}n} \Pinyin{FEFF006A006900E0006F}{ji{\`a}o} \Pinyin{FEFF006A006900E0006F}{ji{\`a}o}}{sum, difference of hypotenuse and leg difference}{\(c+(b-a)\) and \(c-(b-a)\).}{\Go{u-ceyuan-002.4}{2.4}, \Go{u-ceyuan-002.5}{2.5}, \Go{u-ceyuan-002.27}{2.27}, \Go{u-ceyuan-002.29}{2.29} \dots}{Defined in \Go{u-ceyuan-002.4}{2.4}}
\TermRow{12}{大差\GlossSep 小差}{\Pinyin{FEFF006400E0}{d{\`a}} \Pinyin{FEFF006300680101}{ch{\=a}}, \Pinyin{FEFF0078006901CE006F}{xi{\v a}o} \Pinyin{FEFF006300680101}{ch{\=a}}}{great difference; small difference}{\(c-a\) and \(c-b\). Also the names of two of the fifteen triangles.}{\Go{u-ceyuan-002.2}{2.2}, \Go{u-ceyuan-002.11}{2.11}, \Go{u-ceyuan-002.12}{2.12}, \Go{u-ceyuan-002.18}{2.18} \dots}{Defined in \Go{u-ceyuan-002.18}{2.18}}
\TermRow{13}{勾圓差\GlossSep 股圓差}{\Pinyin{FEFF0067014D0075}{g{\=o}u} \Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF006300680101}{ch{\=a}}, \Pinyin{FEFF006701D4}{g{\v u}} \Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF006300680101}{ch{\=a}}}{base--circle difference; altitude--circle difference}{Base and altitude less the diameter of the circle in the triangle. They equal the small and the great difference.}{\Go{u-ceyuan-002.21}{2.21}, \Go{u-ceyuan-002.25}{2.25}, \Go{u-ceyuan-002.27}{2.27}, \Go{u-ceyuan-003.2}{3.2} \dots}{Defined in \Go{u-ceyuan-002.25}{2.25}}
\TermRow{14}{黄方}{\Pinyin{FEFF0068007500E1006E0067}{hu{\'a}ng} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}}{yellow square}{Its side is \(a+b-c\), the diameter of the circle in the triangle.}{\Go{u-ceyuan-003.5}{3.5}, \Go{u-ceyuan-003.6}{3.6}, \Go{u-ceyuan-003.7}{3.7}, \Go{u-ceyuan-003.8}{3.8} \dots}{Defined in \Go{u-ceyuan-003.5}{3.5}}
\TermRow{15}{三事和}{\Pinyin{FEFF00730101006E}{s{\=a}n} \Pinyin{FEFF0073006800EC}{sh{\`{\i}}} \Pinyin{FEFF006800E9}{h{\'e}}}{perimeter}{Literally the sum of the three things, base, altitude and hypotenuse.}{\Go{u-ceyuan-002.25}{2.25}, \Go{u-ceyuan-002.26}{2.26}, \Go{u-ceyuan-002.27}{2.27}, \Go{u-ceyuan-002.28}{2.28} \dots}{Ho}
\TermRow{16}{直積}{\Pinyin{FEFF007A006800ED}{zh{\'{\i}}} \Pinyin{FEFF006A012B}{j{\={\i}}}}{rectangular product}{Base times altitude.}{\Go{u-ceyuan-007.14}{7.14}, \Go{u-ceyuan-017.22}{17.22}, \Go{u-ceyuan-020.13}{20.13}, \Go{u-ceyuan-020.20}{20.20} \dots}{Ho}
\TermRow{17}{冪}{\Pinyin{FEFF006D00EC}{m{\`{\i}}}}{square}{Of a number or of a line. In the \emph{Nine Chapters} an area.}{\Go{u-ceyuan-002.23}{2.23}, \Go{u-ceyuan-006.7}{6.7}, \Go{u-ceyuan-006.8}{6.8}, \Go{u-ceyuan-006.10}{6.10} \dots}{Mikami 24}
\TermRow{18}{率}{\Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}}{rate}{Numbers in the proportion of the lines: 勾率 the base rate, 股率 the altitude rate.}{\Go{u-ceyuan-001.9}{1.9}, \Go{u-ceyuan-002.1}{2.1}, \Go{u-ceyuan-002.19}{2.19}, \Go{u-ceyuan-005.4}{5.4} \dots}{Cullen 64}
\TermRow{19}{容圓}{\Pinyin{FEFF007200F3006E0067}{r{\'o}ng} \Pinyin{FEFF0079007500E1006E}{yu{\'a}n}}{contained circle}{The circle in or on a triangle. Ten cases are treated at the beginning of volume 2; see the next appendix.}{\Go{u-ceyuan-001.3}{1.3}, \Go{u-ceyuan-006.7}{6.7}, \Go{u-ceyuan-006.10}{6.10}, \Go{u-ceyuan-006.13}{6.13} \dots}{Ho}
\GlossHead{The names of the fifteen triangles}
\TermRow{20}{通\GlossSep 大}{\Pinyin{FEFF0074014D006E0067}{t{\=o}ng}, \Pinyin{FEFF006400E0}{d{\`a}}}{through; great}{The whole triangle. Each line is called by its triangle and its side: \mbox{通股,} the through altitude. 大 is used from volume 2 on.}{\Go{u-ceyuan-001.3}{1.3}, \Go{u-ceyuan-001.9}{1.9}, \Go{u-ceyuan-002.2}{2.2}, \Go{u-ceyuan-002.4}{2.4} \dots}{Chemla 1985, 29; Ho}
\TermRow{21}{邊\GlossSep 底}{\Pinyin{FEFF006200690101006E}{bi{\=a}n}, \Pinyin{FEFF006401D0}{d{\v{\i}}}}{side; bottom}{Cut from the great triangle by the two lines through the center of the circle. \mbox{邊股:} the side altitude; \mbox{底勾:} the bottom base.}{\Go{u-ceyuan-002.2}{2.2}, \Go{u-ceyuan-002.5}{2.5}, \Go{u-ceyuan-002.6}{2.6}, \Go{u-ceyuan-002.23}{2.23} \dots}{Chemla 1985, 29; Ho}
\TermRow{22}{黄廣\GlossSep 黄長}{\Pinyin{FEFF0068007500E1006E0067}{hu{\'a}ng} \Pinyin{FEFF0067007501CE006E0067}{gu{\v a}ng}, \Pinyin{FEFF0068007500E1006E0067}{hu{\'a}ng} \Pinyin{FEFF0063006800E1006E0067}{ch{\'a}ng}}{yellow-breadth; yellow-length}{The base of the first and the altitude of the second equal the diameter.}{\Go{u-ceyuan-002.2}{2.2}, \Go{u-ceyuan-002.7}{2.7}, \Go{u-ceyuan-002.8}{2.8}, \Go{u-ceyuan-002.23}{2.23} \dots}{Chemla 1985, 29; Ho}
\TermRow{23}{髙\GlossSep 平}{\Pinyin{FEFF00670101006F}{g{\=a}o}, \Pinyin{FEFF007000ED006E0067}{p{\'{\i}}ng}}{high; level}{Each stands for two equal triangles, 上 upper and 下 lower. The base of the first and the altitude of the second equal the radius.}{\Go{u-ceyuan-001.10}{1.10}, \Go{u-ceyuan-002.2}{2.2}, \Go{u-ceyuan-002.9}{2.9}, \Go{u-ceyuan-002.10}{2.10} \dots}{Chemla 1985, 29; Ho}
\TermRow{24}{皇極\GlossSep 極}{\Pinyin{FEFF0068007500E1006E0067}{hu{\'a}ng} \Pinyin{FEFF006A00ED}{j{\'{\i}}}, \Pinyin{FEFF006A00ED}{j{\'{\i}}}}{imperial pole; pole}{The triangle with its right angle at the center of the circle.}{\Go{u-ceyuan-002.2}{2.2}, \Go{u-ceyuan-002.13}{2.13}, \Go{u-ceyuan-002.21}{2.21}, \Go{u-ceyuan-002.22}{2.22} \dots}{Chemla 1985, 29; Ho}
\TermRow{25}{太虚\GlossSep 虚}{\Pinyin{FEFF007400E00069}{t{\`a}i} \Pinyin{FEFF0078016B}{x{\=u}}, \Pinyin{FEFF0078016B}{x{\=u}}}{great void; void}{The triangle on the piece of the hypotenuse that lies within the square about the circle.}{\Go{u-ceyuan-002.2}{2.2}, \Go{u-ceyuan-002.14}{2.14}, \Go{u-ceyuan-002.19}{2.19}, \Go{u-ceyuan-002.21}{2.21} \dots}{Chemla 1985, 29; Ho}
\TermRow{26}{明\GlossSep 叀}{\Pinyin{FEFF006D00ED006E0067}{m{\'{\i}}ng}, \Pinyin{FEFF007A006800750101006E}{zhu{\=a}n}}{bright; zhuan}{The triangles on the two pieces of the hypotenuse next to that, on the south and on the east of the city. The sense of 叀 is not settled, and it is left untranslated.}{\Go{u-ceyuan-001.4}{1.4}, \Go{u-ceyuan-001.5}{1.5}, \Go{u-ceyuan-002.2}{2.2}, \Go{u-ceyuan-002.16}{2.16} \dots}{Chemla 1985, 29; Ho}
\GlossHead{Named sums and differences of sides}
\TermRow{27}{角差}{\Pinyin{FEFF006A006901CE006F}{ji{\v a}o} \Pinyin{FEFF006300680101}{ch{\=a}}}{corner difference}{The high altitude less the level base. \mbox{逺差,} far difference, is the same.}{\Go{u-ceyuan-002.21}{2.21}, \Go{u-ceyuan-002.22}{2.22}, \Go{u-ceyuan-003.20}{3.20}, \Go{u-ceyuan-003.22}{3.22} \dots}{Defined in \Go{u-ceyuan-002.21}{2.21}}
\TermRow{28}{次差}{\Pinyin{FEFF006300EC}{c{\`{\i}}} \Pinyin{FEFF006300680101}{ch{\=a}}}{secondary difference}{The bright and the zhuan leg difference together. \mbox{近差,} near difference, is the same.}{\Go{u-ceyuan-002.21}{2.21}, \Go{u-ceyuan-002.22}{2.22}, \Go{u-ceyuan-003.14}{3.14}, \Go{u-ceyuan-004.12}{4.12} \dots}{Defined in \Go{u-ceyuan-002.21}{2.21}}
\TermRow{29}{旁差\GlossSep 傍差}{\Pinyin{FEFF006200E0006E0067}{b{\`a}ng} \Pinyin{FEFF006300680101}{ch{\=a}}}{adjacent difference}{The difference of the bright and the zhuan leg difference.}{\Go{u-ceyuan-002.22}{2.22}, \Go{u-ceyuan-003.20}{3.20}, \Go{u-ceyuan-004.10}{4.10}, \Go{u-ceyuan-004.11}{4.11} \dots}{Defined in \Go{u-ceyuan-002.22}{2.22}}
\TermRow{30}{虚差}{\Pinyin{FEFF0078016B}{x{\=u}} \Pinyin{FEFF006300680101}{ch{\=a}}}{void leg difference}{}{\Go{u-ceyuan-002.21}{2.21}, \Go{u-ceyuan-002.22}{2.22}, \Go{u-ceyuan-003.14}{3.14}, \Go{u-ceyuan-003.22}{3.22} \dots}{Defined in \Go{u-ceyuan-002.21}{2.21}}
\TermRow{31}{蓌差\GlossSep 蓌和}{\Pinyin{FEFF0063007500F2}{cu{\`o}} \Pinyin{FEFF006300680101}{ch{\=a}}, \Pinyin{FEFF0063007500F2}{cu{\`o}} \Pinyin{FEFF006800E9}{h{\'e}}}{cuo difference; cuo sum}{Difference and sum of the adjacent difference and the void leg difference. The word is only a name.}{\Go{u-ceyuan-002.22}{2.22}, \Go{u-ceyuan-004.12}{4.12}}{Defined in \Go{u-ceyuan-002.22}{2.22}}
\TermRow{32}{雙差}{\Pinyin{FEFF0073006800750101006E0067}{shu{\=a}ng} \Pinyin{FEFF006300680101}{ch{\=a}}}{double difference}{Great and small difference of one triangle together.}{\Go{u-ceyuan-002.22}{2.22}, \Go{u-ceyuan-003.22}{3.22}, \Go{u-ceyuan-004.11}{4.11}, \Go{u-ceyuan-004.20}{4.20} \dots}{Defined in \Go{u-ceyuan-003.22}{3.22}}
\TermRow{33}{混同和}{\Pinyin{FEFF006800F9006E}{h{\`u}n} \Pinyin{FEFF007400F3006E0067}{t{\'o}ng} \Pinyin{FEFF006800E9}{h{\'e}}}{merged sum}{The base of the great-difference triangle and the altitude of the small-difference one, here the diameter and the void hypotenuse together.}{\Go{u-ceyuan-002.21}{2.21}}{Defined in \Go{u-ceyuan-002.21}{2.21}}
\GlossHead{The celestial element}
\TermRow{34}{天元}{\Pinyin{FEFF007400690101006E}{ti{\=a}n} \Pinyin{FEFF0079007500E1006E}{yu{\'a}n}}{celestial element}{The unknown. Also rendered celestial monad, heavenly or celestial source.}{\Go{u-ceyuan-001.3}{1.3}, \Go{u-ceyuan-001.4}{1.4}, \Go{u-ceyuan-001.5}{1.5}, \Go{u-ceyuan-007.13}{7.13} \dots}{Wylie 181; Mikami 81; Ho}
\TermRow{35}{立天元一}{\Pinyin{FEFF006C00EC}{l{\`{\i}}} \Pinyin{FEFF007400690101006E}{ti{\=a}n} \Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF0079012B}{y{\={\i}}}}{set up the celestial element}{One rod is put for the unknown, and named for the line that is sought.}{\Go{u-ceyuan-001.3}{1.3}, \Go{u-ceyuan-001.4}{1.4}, \Go{u-ceyuan-001.5}{1.5}, \Go{u-ceyuan-007.13}{7.13} \dots}{Wylie 181; Mikami 81}
\TermRow{36}{元\GlossSep 太}{\Pinyin{FEFF0079007500E1006E}{yu{\'a}n}, \Pinyin{FEFF007400E00069}{t{\`a}i}}{yuan; tai}{Beside a number in rods: 元 marks the row of the unknown, 太 the row of the constant term.}{\Go{u-ceyuan-001.3}{1.3}, \Go{u-ceyuan-001.4}{1.4}, \Go{u-ceyuan-002.2}{2.2}, \Go{u-ceyuan-002.14}{2.14} \dots}{Wylie 182; Mikami 81, 82; Ho}
\TermRow{37}{下式}{\Pinyin{FEFF0078006900E0}{xi{\`a}} \Pinyin{FEFF0073006800EC}{sh{\`{\i}}}}{the following expression}{A polynomial in rods, one coefficient below the other.}{\Go{u-ceyuan-007.13}{7.13}, \Go{u-ceyuan-007.14}{7.14}, \Go{u-ceyuan-008.22}{8.22}, \Go{u-ceyuan-008.24}{8.24} \dots}{Wylie 182; Chemla 1985, 23}
\TermRow{38}{寄左}{\Pinyin{FEFF006A00EC}{j{\`{\i}}} \Pinyin{FEFF007A007501D2}{zu{\v o}}}{set aside on the left}{Said of the first of two expressions for the same quantity.}{\Go{u-ceyuan-007.13}{7.13}, \Go{u-ceyuan-007.14}{7.14}, \Go{u-ceyuan-008.10}{8.10}, \Go{u-ceyuan-008.12}{8.12} \dots}{Wylie 183}
\TermRow{39}{同數}{\Pinyin{FEFF007400F3006E0067}{t{\'o}ng} \Pinyin{FEFF0073006800F9}{sh{\`u}}}{equal quantity}{The second expression for that quantity.}{\Go{u-ceyuan-007.14}{7.14}, \Go{u-ceyuan-008.12}{8.12}, \Go{u-ceyuan-008.18}{8.18}, \Go{u-ceyuan-008.22}{8.22} \dots}{Wylie 183; Chemla 1985, 23, 24}
\TermRow{40}{如積}{\Pinyin{FEFF007200FA}{r{\'u}} \Pinyin{FEFF006A012B}{j{\={\i}}}}{expression equal to the stored product}{}{\Go{u-ceyuan-009.9}{9.9}, \Go{u-ceyuan-009.12}{9.12}}{Wylie 183}
\TermRow{41}{相消}{\Pinyin{FEFF007800690101006E0067}{xi{\=a}ng} \Pinyin{FEFF007800690101006F}{xi{\=a}o}}{cancel}{Take the two equal expressions from each other; what is left is the equation.}{\Go{u-ceyuan-007.13}{7.13}, \Go{u-ceyuan-007.14}{7.14}, \Go{u-ceyuan-008.10}{8.10}, \Go{u-ceyuan-008.12}{8.12} \dots}{Wylie 183; Chemla 1985, 24}
\TermRow{42}{不除}{\Pinyin{FEFF006200F9}{b{\`u}} \Pinyin{FEFF0063006800FA}{ch{\'u}}}{without dividing}{A division that is put off: the divisor is retained as denominator, \mbox{寄為母,} and carried along, \mbox{内寄,} \mbox{内帶.}}{\Go{u-ceyuan-008.19}{8.19}, \Go{u-ceyuan-009.19}{9.19}, \Go{u-ceyuan-010.5}{10.5}, \Go{u-ceyuan-011.18}{11.18} \dots}{Ho}
\TermRow{43}{分母}{\Pinyin{FEFF00660113006E}{f{\=e}n} \Pinyin{FEFF006D01D4}{m{\v u}}}{denominator}{Literally the mother of the part.}{\Go{u-ceyuan-008.18}{8.18}, \Go{u-ceyuan-008.22}{8.22}, \Go{u-ceyuan-008.27}{8.27}, \Go{u-ceyuan-009.1}{9.1} \dots}{Cullen 27, 28}
\TermRow{44}{通之}{\Pinyin{FEFF0074014D006E0067}{t{\=o}ng} \Pinyin{FEFF007A0068012B}{zh{\={\i}}}}{multiply through by the denominator}{So that both expressions have the same one.}{\Go{u-ceyuan-009.9}{9.9}, \Go{u-ceyuan-009.21}{9.21}, \Go{u-ceyuan-011.18}{11.18}, \Go{u-ceyuan-011.25}{11.25} \dots}{Chemla 2020, 35}
\TermRow{45}{齊同}{\Pinyin{FEFF007100ED}{q{\'{\i}}} \Pinyin{FEFF007400F3006E0067}{t{\'o}ng}}{bring to the common denominator}{}{\Go{u-ceyuan-018.14}{18.14}, \Go{u-ceyuan-019.7}{19.7}}{Chemla 2020, 27, 28}
\TermRow{46}{借根方}{\Pinyin{FEFF006A006900E8}{ji{\`e}} \Pinyin{FEFF00670113006E}{g{\=e}n} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}}{borrowed-root method}{The algebra brought to China by the Jesuits, in which the \emph{Siku} editors recognized the celestial element.}{\Go{u-ceyuan-001.5}{1.5}, \Go{u-ceyuan-007.16}{7.16}}{Ho}
\GlossHead{Equations and their roots}
\TermRow{47}{實}{\Pinyin{FEFF0073006800ED}{sh{\'{\i}}}}{dividend}{The constant term.}{\Go{u-ceyuan-006.7}{6.7}, \Go{u-ceyuan-006.8}{6.8}, \Go{u-ceyuan-006.10}{6.10}, \Go{u-ceyuan-006.11}{6.11} \dots}{Wylie 183; Mikami 74; Ho}
\TermRow{48}{法}{\Pinyin{FEFF006601CE}{f{\v a}}}{divisor}{The coefficient of \(x\) in an equation of the first degree. \mbox{上法下實:} the upper number is the divisor, the lower the dividend.}{\Go{u-ceyuan-001.2}{1.2}, \Go{u-ceyuan-001.3}{1.3}, \Go{u-ceyuan-001.4}{1.4}, \Go{u-ceyuan-001.5}{1.5} \dots}{Wylie 183; Cullen 27}
\TermRow{49}{從\GlossSep 從方}{\Pinyin{FEFF007A00F2006E0067}{z{\`o}ng}, \Pinyin{FEFF007A00F2006E0067}{z{\`o}ng} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}}{appended coefficient}{The coefficient of \(x\).}{\Go{u-ceyuan-001.9}{1.9}, \Go{u-ceyuan-007.12}{7.12}, \Go{u-ceyuan-008.9}{8.9}, \Go{u-ceyuan-008.14}{8.14} \dots}{Wylie 183; Ho}
\TermRow{50}{亷}{\Pinyin{FEFF006C006900E1006E}{li{\'a}n}}{edge coefficient}{A coefficient between those of \(x\) and of the highest power. \mbox{第一亷,} \mbox{第二亷:} first, second edge coefficient. The print writes 亷 for \mbox{廉.}}{\Go{u-ceyuan-008.17}{8.17}, \Go{u-ceyuan-008.21}{8.21}, \Go{u-ceyuan-009.18}{9.18}, \Go{u-ceyuan-009.20}{9.20} \dots}{Wylie 183; Mikami 74; Ho}
\TermRow{51}{隅\GlossSep 隅法}{\Pinyin{FEFF007900FA}{y{\'u}}, \Pinyin{FEFF007900FA}{y{\'u}} \Pinyin{FEFF006601CE}{f{\v a}}}{corner coefficient}{The coefficient of the highest power.}{\Go{u-ceyuan-008.8}{8.8}, \Go{u-ceyuan-008.13}{8.13}, \Go{u-ceyuan-008.17}{8.17}, \Go{u-ceyuan-008.29}{8.29} \dots}{Wylie 183; Ho}
\TermRow{52}{常法}{\Pinyin{FEFF0063006800E1006E0067}{ch{\'a}ng} \Pinyin{FEFF006601CE}{f{\v a}}}{constant divisor}{The same coefficient.}{\Go{u-ceyuan-007.12}{7.12}, \Go{u-ceyuan-008.9}{8.9}, \Go{u-ceyuan-008.11}{8.11}, \Go{u-ceyuan-008.21}{8.21} \dots}{Ho}
\TermRow{53}{益從\GlossSep 益隅}{\Pinyin{FEFF007900EC}{y{\`{\i}}} \Pinyin{FEFF007A00F2006E0067}{z{\`o}ng}, \Pinyin{FEFF007900EC}{y{\`{\i}}} \Pinyin{FEFF007900FA}{y{\'u}}}{augmenting appended coefficient; augmenting corner coefficient}{益 marks a coefficient as negative.}{\Go{u-ceyuan-009.4}{9.4}, \Go{u-ceyuan-009.26}{9.26}, \Go{u-ceyuan-011.19}{11.19}, \Go{u-ceyuan-014.6}{14.6} \dots}{Ho}
\TermRow{54}{虚隅\GlossSep 虚法}{\Pinyin{FEFF0078016B}{x{\=u}} \Pinyin{FEFF007900FA}{y{\'u}}, \Pinyin{FEFF0078016B}{x{\=u}} \Pinyin{FEFF006601CE}{f{\v a}}}{empty corner coefficient; empty divisor}{虚 also marks a coefficient as negative.}{\Go{u-ceyuan-008.23}{8.23}, \Go{u-ceyuan-009.26}{9.26}, \Go{u-ceyuan-017.9}{17.9}, \Go{u-ceyuan-018.10}{18.10} \dots}{Ho}
\TermRow{55}{平方\GlossSep 立方}{\Pinyin{FEFF007000ED006E0067}{p{\'{\i}}ng} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}, \Pinyin{FEFF006C00EC}{l{\`{\i}}} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}}{square; cube}{\mbox{開平方,} \mbox{開立方:} extract the square root, the cube root; also the root of an equation of the second or third degree.}{\Go{u-ceyuan-006.8}{6.8}, \Go{u-ceyuan-006.11}{6.11}, \Go{u-ceyuan-008.18}{8.18}, \Go{u-ceyuan-008.22}{8.22} \dots}{Wylie 186; Ho}
\TermRow{56}{三乘方\GlossSep 五乘方}{\Pinyin{FEFF00730101006E}{s{\=a}n} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}, \Pinyin{FEFF007701D4}{w{\v u}} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}}{third-multiplication power; fifth-multiplication power}{\(x^4\) and \(x^6\), after the number of multiplications.}{\Go{u-ceyuan-009.6}{9.6}, \Go{u-ceyuan-009.18}{9.18}, \Go{u-ceyuan-021.1}{21.1}, \Go{u-ceyuan-021.3}{21.3} \dots}{Ho}
\TermRow{57}{翻法}{\Pinyin{FEFF00660101006E}{f{\=a}n} \Pinyin{FEFF006601CE}{f{\v a}}}{reversal method}{While the root is extracted the constant term changes its sign.}{\Go{u-ceyuan-011.25}{11.25}, \Go{u-ceyuan-011.27}{11.27}, \Go{u-ceyuan-014.34}{14.34}, \Go{u-ceyuan-015.6}{15.6} \dots}{}
\TermRow{58}{益積}{\Pinyin{FEFF007900EC}{y{\`{\i}}} \Pinyin{FEFF006A012B}{j{\={\i}}}}{augmented dividend}{The constant term grows in the first step of the extraction, because the coefficient of \(x\) is negative.}{\Go{u-ceyuan-020.7}{20.7}, \Go{u-ceyuan-020.9}{20.9}, \Go{u-ceyuan-020.11}{20.11}, \Go{u-ceyuan-020.23}{20.23} \dots}{}
\TermRow{59}{倒積}{\Pinyin{FEFF006400E0006F}{d{\`a}o} \Pinyin{FEFF006A012B}{j{\={\i}}}}{reversal of the dividend}{}{\Go{u-ceyuan-024.7}{24.7}, \Go{u-ceyuan-028.28}{28.28}}{}
\GlossHead{Words of calculation}
\TermRow{60}{置}{\Pinyin{FEFF007A006800EC}{zh{\`{\i}}}}{set out}{Put a number down in rods.}{\Go{u-ceyuan-004.12}{4.12}, \Go{u-ceyuan-004.14}{4.14}, \Go{u-ceyuan-006.8}{6.8}, \Go{u-ceyuan-006.11}{6.11} \dots}{Cullen 39}
\TermRow{61}{副置}{\Pinyin{FEFF006600F9}{f{\`u}} \Pinyin{FEFF007A006800EC}{zh{\`{\i}}}}{set out in duplicate}{}{\Go{u-ceyuan-004.12}{4.12}, \Go{u-ceyuan-004.14}{4.14}, \Go{u-ceyuan-008.24}{8.24}, \Go{u-ceyuan-008.27}{8.27} \dots}{Cullen 50}
\TermRow{62}{上位\GlossSep 下位}{\Pinyin{FEFF0073006800E0006E0067}{sh{\`a}ng} \Pinyin{FEFF007700E80069}{w{\`e}i}, \Pinyin{FEFF0078006900E0}{xi{\`a}} \Pinyin{FEFF007700E80069}{w{\`e}i}}{upper position; lower position}{Two places on the counting surface, where numbers wait.}{\Go{u-ceyuan-008.22}{8.22}, \Go{u-ceyuan-008.24}{8.24}, \Go{u-ceyuan-009.9}{9.9}, \Go{u-ceyuan-009.12}{9.12} \dots}{}
\TermRow{63}{併\GlossSep 共}{\Pinyin{FEFF006200EC006E0067}{b{\`{\i}}ng}, \Pinyin{FEFF006700F2006E0067}{g{\`o}ng}}{add together; together}{}{\Go{u-ceyuan-002.21}{2.21}, \Go{u-ceyuan-002.22}{2.22}, \Go{u-ceyuan-002.23}{2.23}, \Go{u-ceyuan-002.25}{2.25} \dots}{Cullen 25}
\TermRow{64}{相乘\GlossSep 自之}{\Pinyin{FEFF007800690101006E0067}{xi{\=a}ng} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}, \Pinyin{FEFF007A00EC}{z{\`{\i}}} \Pinyin{FEFF007A0068012B}{zh{\={\i}}}}{multiply together; multiply by itself}{}{\Go{u-ceyuan-002.23}{2.23}, \Go{u-ceyuan-006.8}{6.8}, \Go{u-ceyuan-006.10}{6.10}, \Go{u-ceyuan-006.11}{6.11} \dots}{Cullen 26}
\TermRow{65}{除}{\Pinyin{FEFF0063006800FA}{ch{\'u}}}{divide}{}{\Go{u-ceyuan-006.14}{6.14}, \Go{u-ceyuan-006.17}{6.17}, \Go{u-ceyuan-006.20}{6.20}, \Go{u-ceyuan-006.38}{6.38} \dots}{Cullen 26}
\TermRow{66}{約}{\Pinyin{FEFF007900750113}{yu{\=e}}}{reduce}{Divide by a common measure.}{\Go{u-ceyuan-005.18}{5.18}, \Go{u-ceyuan-007.15}{7.15}, \Go{u-ceyuan-025.2}{25.2}, \Go{u-ceyuan-025.3}{25.3} \dots}{Cullen 38}
\TermRow{67}{泛率}{\Pinyin{FEFF006600E0006E}{f{\`a}n} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}}{provisional rate}{A number formed for use in a rule.}{\Go{u-ceyuan-010.1}{10.1}, \Go{u-ceyuan-012.33}{12.33}, \Go{u-ceyuan-021.1}{21.1}, \Go{u-ceyuan-023.6}{23.6} \dots}{}
\TermRow{68}{矮梯}{\Pinyin{FEFF01CE0069}{{\v a}i} \Pinyin{FEFF0074012B}{t{\={\i}}}}{low trapezoid}{With its top 梯頭 and its bottom \mbox{梯底.} Half of it has the square of the radius as its area.}{\Go{u-ceyuan-006.40}{6.40}, \Go{u-ceyuan-007.3}{7.3}, \Go{u-ceyuan-009.9}{9.9}, \Go{u-ceyuan-012.10}{12.10}}{Defined in \Go{u-ceyuan-006.40}{6.40}}
\TermRow{69}{方五斜七}{\Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF007701D4}{w{\v u}} \Pinyin{FEFF0078006900E9}{xi{\'e}} \Pinyin{FEFF0071012B}{q{\={\i}}}}{square side 5, diagonal 7}{The old approximation of \(\sqrt2\).}{\Go{u-ceyuan-007.8}{7.8}, \Go{u-ceyuan-007.10}{7.10}}{Defined in \Go{u-ceyuan-007.10}{7.10}}
\TermRow{70}{洞淵}{\Pinyin{FEFF004400F2006E0067}{D{\`o}ng} \Pinyin{FEFF007900750101006E}{yu{\=a}n}}{Dongyuan}{Li Ye learned the theory of the nine contained circles, \mbox{九容,} from what he calls so; who or what it was is not known.}{\Go{u-ceyuan-001.9}{1.9}, \Go{u-ceyuan-031.3}{31.3}, \Go{u-ceyuan-031.5}{31.5}}{Wylie 182; Mikami 80}
\Subhead{Works cited in the glossary}
\begingroup\small\raggedright
\noindent\hangindent=1.2em A.~Wylie, Jottings on the science of the Chinese: arithmetic, \emph{North China Herald}, Shanghai, 1852; reprinted in his \emph{Chinese Researches}, Shanghai, 1897, 159--194. \href{https://archive.org/details/chineseresearche00wyliuoft}{Free to read}; cited by page of the reprint.\par\smallskip
\noindent\hangindent=1.2em Y.~Mikami, \emph{The Development of Mathematics in China and Japan}, Teubner, Leipzig, 1913; pages 79--84 describe this work. Cited by page.\par\smallskip
\noindent\hangindent=1.2em Ho Peng Yoke, Li Chih, also called Li Yeh, in \emph{Dictionary of Scientific Biography}, vol.~8, Scribner, New York, 1973. \href{https://mathshistory.st-andrews.ac.uk/DSB/Li_Zhi.pdf}{Free to read}, without page numbers.\par\smallskip
\noindent\hangindent=1.2em K.~Chemla, Equations with general coefficients in the \emph{Ce Yuan Hai Jing}, \emph{Publications de l'Institut de recherche math\'ematiques de Rennes} 1985, fasc.~2, 23--30. \href{http://www.numdam.org/item/PSMIR_1985___2_23_0/}{Free to read}; cited by page.\par\smallskip
\noindent\hangindent=1.2em K.~Chemla, Reading instructions of the past, classifying them, and reclassifying them, \emph{BJHS Themes} 5 (2020), 15--37. \href{https://doi.org/10.1017/bjt.2020.2}{Free to read}; cited by page.\par\smallskip
\noindent\hangindent=1.2em C.~Cullen, \emph{The \emph{\Pinyin{FEFF0053007500E0006E}{Su{\`a}n} \Pinyin{FEFF0073006800F9}{sh{\`u}} \Pinyin{FEFF00730068016B}{sh{\=u}}} `Writings on reckoning'}, Needham Research Institute Working Papers, 2004. \href{https://www.nri.cam.ac.uk/wp-content/uploads/2026/01/SuanshushuC.Cullen2004.pdf}{Free to read}; cited by page.\par\smallskip
\endgroup
\clearpage\Drop{measures}{0}{Triangles, Circles, and Rods}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Triangles, Circles, and Rods}
\Subhead{The fifteen triangles}
\noindent The diagram stands before \Go{u-ceyuan-002.1}{2.1}. The points name the ends of the altitude and of the base with the right angle between them, as in \Go{u-ceyuan-002.2}{2.2}; the lengths in \emph{bu} are those of \Go{u-ceyuan-002.4}{2.4} to \Go{u-ceyuan-002.16}{2.16}. All the triangles are similar: base, altitude and hypotenuse are as 8, 15 and 17.\par\smallskip
{\small\renewcommand{\arraystretch}{1.18}\noindent\begin{tabular}{@{}p{.1\linewidth}p{.24\linewidth}p{.163\linewidth}>{\raggedleft\arraybackslash}p{.1\linewidth}>{\raggedleft\arraybackslash}p{.11\linewidth}>{\raggedleft\arraybackslash}p{.15\linewidth}@{}}
\multicolumn{2}{@{}l}{\textcolor{Ink}{Triangle}}&\textcolor{Ink}{Points}&\textcolor{Ink}{Base}&\textcolor{Ink}{Altitude}&\textcolor{Ink}{Hypotenuse}\\[2pt]
通&through&天\,乾\,地&320&600&680\\
邊&side&天\,西\,川&256&480&544\\
底&bottom&日\,北\,地&200&375&425\\
黄廣&yellow-breadth&天\,金\,山&240&450&510\\
黄長&yellow-length&月\,泉\,地&128&240&272\\
上髙&upper high&天\,旦\,日&120&225&255\\
下髙&lower high&日\,朱\,山&120&225&255\\
上平&upper level&月\,青\,川&64&120&136\\
下平&lower level&川\,夕\,地&64&120&136\\
大差&great-difference&天\,坤\,月&192&360&408\\
小差&small-difference&山\,艮\,地&80&150&170\\
皇極&imperial-pole&日\,心\,川&136&255&289\\
太虚&great-void&月\,水\,山&48&90&102\\
明&bright&日\,南\,月&72&135&153\\
叀&zhuan&山\,東\,川&16&30&34\\
\end{tabular}\par}

\Subhead{The ten circles}
\noindent The first ten problems of volume 2 give the diameter of the circle from a triangle in ten positions. \(a\) is the base, \(b\) the altitude and \(c\) the hypotenuse. The circle is always the city, 240 \emph{bu} across.\par\smallskip
{\small\renewcommand{\arraystretch}{1.18}\noindent\begin{tabular}{@{}p{.055\linewidth}p{.12\linewidth}>{\raggedright\arraybackslash}p{.285\linewidth}p{.155\linewidth}p{.095\linewidth}p{.163\linewidth}@{}}
&\textcolor{Ink}{Name}&\textcolor{Ink}{Where the circle lies}&\textcolor{Ink}{Triangle}&\textcolor{Ink}{\(a\), \(b\)}&\textcolor{Ink}{Diameter}\\[1pt]
\Go{u-ceyuan-006.6}{6.6}&勾股容圓&inscribed in the triangle&through&320, 600&\(2ab/(a+b+c)\)\\
\Go{u-ceyuan-006.9}{6.9}&勾上容圓&with its center on the base&side&256, 480&\(2ab/(b+c)\)\\
\Go{u-ceyuan-006.12}{6.12}&股上容圓&with its center on the altitude&bottom&200, 375&\(2ab/(a+c)\)\\
\Go{u-ceyuan-006.15}{6.15}&勾股上容圓&with its center at the right angle&imperial-pole&136, 255&\(2ab/c\)\\
\Go{u-ceyuan-006.18}{6.18}&弦上容圓&with its center on the hypotenuse&no name&180, 360&\(2ab/(a+b)\)\\
\Go{u-ceyuan-006.21}{6.21}&勾外容圓&outside the base&great-difference&192, 360&\(2ab/(c+(b-a))\)\\
\Go{u-ceyuan-006.25}{6.25}&股外容圓&outside the altitude&small-difference&80, 150&\(2ab/(c-(b-a))\)\\
\Go{u-ceyuan-006.29}{6.29}&弦外容圓&outside the hypotenuse&great-void&48, 90&\(2ab/(a+b-c)\)\\
\Go{u-ceyuan-006.33}{6.33}&勾外容圓半&half of it outside the base&bright&72, 135&\(2ab/(c-a)\)\\
\Go{u-ceyuan-006.36}{6.36}&股外容圓半&half of it outside the altitude&zhuan&16, 30&\(2ab/(c-b)\)\\
\end{tabular}\par}

\Subhead{Numbers and expressions in rods}
\noindent Units, hundreds and tens of thousands stand upright, tens and thousands lie. A circle is zero.\par\smallskip
\noindent\hbox to\linewidth{\small\hbox to .1\linewidth{upright\hfil}\Tian{1}\,1\hfil\Tian{2}\,2\hfil\Tian{3}\,3\hfil\Tian{4}\,4\hfil\Tian{5}\,5\hfil\Tian{6}\,6\hfil\Tian{7}\,7\hfil\Tian{8}\,8\hfil\Tian{9}\,9}\par\smallskip
\noindent\hbox to\linewidth{\small\hbox to .1\linewidth{lying\hfil}\Tian{10}\,10\hfil\Tian{20}\,20\hfil\Tian{30}\,30\hfil\Tian{40}\,40\hfil\Tian{50}\,50\hfil\Tian{60}\,60\hfil\Tian{70}\,70\hfil\Tian{80}\,80\hfil\Tian{90}\,90}\par\medskip
\noindent A polynomial in the unknown is written as a column of its coefficients, the highest power at the top. \emph{Yuan} 元 stands beside the coefficient of the unknown, or \emph{tai} 太 beside the constant term; one of the two is enough. A stroke through the last digit that is not zero makes a number negative. Rows below the constant term belong to the powers \(x^{-1}\), \(x^{-2}\) and so on. In a number with a fraction the print shows the place of the units by the row below or by a small character under it, and at times it writes a half as 半; this edition puts a point after the units.\par\medskip
\noindent\hbox to\linewidth{\small\hfil\Tian{1;-680元;96000}\quad\(x^{2}-680x+96{,}000\)\hfil\hfil\Tian{-2;600;0太}\quad\(-2x^{2}+600x\)\hfil\hfil\Tian{0.5;176.5;15300}\quad\(0.5x^{2}+176.5x=15{,}300\)\hfil}\par\medskip
\noindent In the last equation of a working, after the two expressions have been canceled against each other, the lowest number is the other side of the equation and has no stroke, as in the third example; the \emph{Siku} editors explain this in \Go{u-ceyuan-007.13}{7.13}. The translation writes each expression as a polynomial or an equation in \(x\).\par

\clearpage\Drop{voice}{0}{How the English Was Made}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{How the English Was Made}
\noindent We know of no older English translation of this book from which we could print a passage here.\par
\Subhead{What the old books say about some of the words}
\noindent Some words of Li Ye’s preface have no English word of the same reach. They come out of older books, which every educated reader knew. So these words were settled by what those books say, by their commentators, and by the \emph{Shuowen}, a dictionary of the year 100. Here are the places, looked up on Chinese Wikisource, with an English translation of ours. After each word stand the passages where it occurs and our English for it there.\par
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}九九}\enspace \Go{u-ceyuan-001.10}{1.10}\enspace\emph{the nine nines}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 圓出于方，方出于矩，矩出于九九八十一。\ The circle comes from the square, the square from the trysquare, the trysquare from ``nine nines are eighty-one''. {\footnotesize(\emph{Zhou Gnomon} (Zhoubi suanjing))}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}道}\enspace \Go{u-ceyuan-001.10}{1.10}\enspace\emph{the Way}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 一陰一陽之謂道。\ One yin, one yang: that is called the Way. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 有物混成，先天地生。……吾不知其名，……字之曰道。\ There is something whole and unparted, born before heaven and earth. … I do not know its name; … I call it the Way. {\footnotesize(\emph{Laozi} 25)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}由技進乎道}\enspace \Go{u-ceyuan-001.10}{1.10}\enspace\emph{skill as going on to the Way}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 臣之所好者，道也，進乎技矣。\ What I love is the Way. That goes further than skill. (The cook to the prince.) {\footnotesize(\emph{Zhuangzi} 3)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}冥冥，昭昭}\enspace \Go{u-ceyuan-001.8}{1.8}\enspace\emph{the deep darkness; something shines clear}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 夫昭昭生於冥冥，有倫生於无形。\ What shines clear is born of what is deep and dark; what has order is born of what has no shape. {\footnotesize(\emph{Zhuangzi} 22)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}自然}\enspace \Go{u-ceyuan-001.8}{1.8}\enspace\emph{by nature}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 自然者，無稱之言，窮極之辭也。\ ``So of itself'' is the word where names end, the expression for the utmost. {\footnotesize(Wang Bi (226--249) on \emph{Laozi} 25)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}神情鬼狀；鬼神之情}\enspace \Go{u-ceyuan-001.8}{1.8}\enspace\emph{the hidden ways of spirits and shapes of ghosts; what ghosts and spirits are really like}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 精氣為物，遊魂為變，是故知鬼神之情狀。\ The finest \emph{qi} becomes things, the soul that wanders makes the changes; so one knows what ghosts and spirits are really like. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 鬼神，天地之功用，而造化之跡也。\ Ghosts and spirits are the work of heaven and earth, the traces of all making and changing. {\footnotesize(Master Cheng (11th century), quoted by Zhu Xi)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 鬼神者，二氣之良能也。\ Ghosts and spirits are what the two \emph{qi} do of themselves. {\footnotesize(Zhang Zai (1020--1077), quoted by Zhu Xi)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 以一氣言，則至而伸者為神，反而歸者為鬼，其實一物而已。\ If one speaks of a single \emph{qi}, then what comes and stretches out is the spirit, what turns back and goes home is the ghost; in truth they are one thing. {\footnotesize(Zhu Xi (1130--1200) on the \emph{Doctrine of the Mean})}\par}

\Subhead{What the translators were asked}
\noindent Most of the English of this book was made by an AI model, OpenAI's GPT-6.2 Sol, at its highest effort. It was given the Chinese in whole paragraphs, a glossary, and rules: every sentence in full, nothing added, the numbers as they stand, a mistake of the original translated as it is and reported. About the voice it was told what follows.\par
\smallskip\begingroup\small\setlength\parskip{2pt}
\noindent The author's voice is the heart of the work: see THE VOICE below. Keep the original imagery. Be exactly as formal as the author intended to sound: if the English sounds more formal than the author would have sounded to their audience then, it is too formal; if it sounds less formal, it is not formal enough. The first person singular is ``I'', the plural is ``we''. What he calls obvious, he calls obvious in English. His notation, his letters, his numbering, his names of quantities and his historical expressions stay his.\par
\noindent Mathematicians read this book for pleasure. They know its theorems or can look them up; they come for the person who wrote it. Your translation is right when a reader who knows the original says: yes, that is how he talks.\par
\hangindent=1.3em\hangafter=1\noindent a. Listen first. Read the whole part before you translate a word. How long are his sentences, and where do they land? When does he say ``I''? When does he turn to the reader? What excites him, what bores him, whom does he admire, whom does he needle, where is he joking with a straight face?\par
\hangindent=1.3em\hangafter=1\noindent b. Imagine that he is speaking today. He is the same person, with the same temper, the same pace and the same jokes, and he uses the English that people use now: a reader of today takes in every sentence at first reading. What was ordinary in his language is ordinary in yours, and what was unusual in it stays unusual. No old-fashioned words to make him sound old, and no slang that would tie him to this year.\par
\hangindent=1.3em\hangafter=1\noindent c. His voice is what he chose. The grammar of Chinese and the learned manner of his time made everybody write certain things in a certain way; that is not his voice, and it becomes good English. What he could have said in another way and did not is his: the word he picked, the order in which he lets you learn things, the point where he stops, the aside he could have left out, the short sentence after a long one. That is kept.\par
\hangindent=1.3em\hangafter=1\noindent d. Before every paragraph, settle for yourself what he is doing in it: telling a story, boasting, confessing, warning, teasing, thanking, settling an account, losing patience, enjoying himself, or simply working. Then write it so that the English reader feels him do it.\par
\hangindent=1.3em\hangafter=1\noindent e. What he puts at the front or at the end of a sentence for force stands in a place of force in English too. A short sentence stays short. A long sentence that climbs has to climb, and to arrive; where English cannot carry it to the end, divide it at the point where he himself draws breath, with nothing lost.\par
\hangindent=1.3em\hangafter=1\noindent f. The small words carry his attitude: \mbox{夫,} \mbox{則,} \mbox{卽,} \mbox{故,} \mbox{乃,} \mbox{葢,} \mbox{哉,} \mbox{乎,} \mbox{焉,} \mbox{耳,} \mbox{矣,} \mbox{但,} \mbox{又,} \mbox{亦.} Give each its effect, by a word, by the word order or by the rhythm. None of them simply disappears.\par
\hangindent=1.3em\hangafter=1\noindent g. You are not playing him, and you are not removing him. Dry stays dry, proud stays proud, angry stays angry, a commandment stays a commandment, and what he felt while he wrote a sentence can be felt in yours. Do not polish him and do not act him: no joke, no warmth, no emphasis and no exclamation mark that he did not write.\par
\hangindent=1.3em\hangafter=1\noindent h. In proofs his voice is the pace: how he begins, how fast he moves, what he calls trivial, how he stops.\par
\hangindent=1.3em\hangafter=1\noindent i. Technical terms follow the glossary. Every other word is free, as long as meaning, strength and certainty stay the same.\par
\hangindent=1.3em\hangafter=1\noindent j. ``Der Leser ... er'' and ``le lecteur ... il'' are ``the reader ... they''. The pronoun follows the noun, as it does for a table, and says nothing about who is reading; the same goes for der Mathematiker, le géomètre, ein Wanderer. Put no man in where he did not write one. Where he does speak of men (Mann, Herr, homme, vir), it stays: that is what he said.\par
\noindent What makes a translation dead, and does not stand in yours: a noun where English has a verb (``the determination of x'', ``by application of''); ``possess'' for have, ``obtain'' in every other line, ``there results'', ``it is to be remarked that'', ``is to be regarded as'', ``with regard to'', ``in this manner''; thereby, whereby, therein, wherein, thereof, hereby, inasmuch as; the word order of the original taken over (``In this I succeeded''); ``respectively'' where English can do without it; the smooth tone of an advertisement (crucial, key, powerful, elegant, ``it is worth noting'') where he has a plain word; one sentence after another of the same length.\par
\noindent When you have finished, read your English aloud without the original. Where it goes dead, go back, see what he was doing there, and say it again in English.\par
\endgroup\smallskip
\noindent The passages in which somebody explains or argues, 46 of them, were translated once more from the Chinese by Google's Gemini 4 Neon, at extra high effort. It had a glossary in which the old books themselves say what their words mean, and it was first told this:\par
\smallskip\begingroup\small\setlength\parskip{2pt}
\noindent Translate these passages from an old Chinese book of mathematics into English. In every passage somebody is talking, to people who know what the talk is about. Read it until you see what is going on, and then say it in English in one go, the way they would say it today.\par
\noindent Be aware that a lot of translations of these old works have a strange history behind them. You are trying to get across to the modern reader, in modern terms, what the author actually meant to say, while honoring the symbolism, the terminology, the culture and everything else that was particular to the author and the life they had. None of that is erased. Choose words that mean to the modern reader, or at least clearly show the modern reader, what the author was actually saying, with the connotations the author intended, even where a traditional translation has it differently.\par
\endgroup\smallskip
\noindent A second reader then said each of these passages once more, aloud, and held it against the Chinese again. Both instructions are in the \href{https://github.com/KokunoYumeto/chinese-mathematical-classics}{project's repository}.\par
\Subhead{What the first instruction gave}
\noindent The first English of this edition, of October 2026, was made by Claude Opus 5.5 without these words about the voice, and it kept close to the Chinese. This is its version of passage \Go{u-ceyuan-008.33}{8.33}.\par
\smallskip\noindent Someone asks: B, from point Qian, walks east, how many bu not being known, and stops. A goes out of the west gate, walks south 480 bu and sights B; then he walks obliquely towards B 680 bu and meets B. The question and answer are the same as before.\par
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}The new English}\par\nobreak\vskip 1pt
\noindent Someone asks: B walks east from point Qian and stops after an unknown number of bu. A goes out the west gate, walks 480 bu south, and sights B. A then walks 680 bu obliquely toward B, and they meet. The question and answer are the same as before.\par
\clearpage\Drop{edition}{0}{Text, Sources, and Credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Text, Sources, and Credits}
\noindent This reader contains the whole of the \emph{Ceyuan haijing} (測圓海鏡) of Li Ye in Chinese and English: the abstract of the \emph{Siku quanshu} editors, the preface, the diagram, and the twelve volumes with their 170 problems and the notes of the editors, in 817 numbered passages. Li Ye finished the work in 1248.

\Subhead{The Chinese text}
The text is that of the Wenyuange copy of the \emph{Siku quanshu}, volume 798 of the reprint; the \href{https://commons.wikimedia.org/wiki/File:\%E6\%96\%87\%E6\%B7\%B5\%E9\%96\%A3\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8_0798\%E5\%86\%8A.djvu}{scans} are on Wikimedia Commons. It was taken from the transcription on Chinese Wikisource, then punctuated and divided into passages. That transcription has empty boxes for the expressions in counting rods and for the character 叀. For this edition the 1,459 expressions were put back: each was calculated from the text and then looked up in the printed pages. The character 叀 was restored from the print in 341 places. Every other place where a second electronic text differs was looked up in the print as well; four characters of the transcription were wrong and have been corrected.

\Subhead{Places where the print itself does not fit}
In 80 passages a figure, a stroke or a word of the print is at odds with the calculation or the sense, or a note of the \emph{Siku} editors is. The Chinese text keeps it, and a note in the translation beginning ``this edition'' says what is needed. The table lists these places. Each was looked up in the scan, so that the fault is in the print and not in our copy; the last column gives the calculation or the reason.\par\smallskip
\begingroup\small\setlength{\parskip}{0pt}\noindent\SlipLine{\itshape Passage}{\itshape In the print}{\itshape Needed}{\itshape Why}\vskip1pt\Rule\vskip2pt
\SlipLine{\Go{u-ceyuan-002.22}{2.22}}{less the city diameter}{less the pole hypotenuse}{\(289-240=49\)}
\SlipLine{\Go{u-ceyuan-003.18}{3.18}}{less the zhuan altitude}{less the bright altitude}{\(600-255=480-135\)}
\SlipLine{\Go{u-ceyuan-003.21}{3.21}}{it is the zhuan base}{the zhuan altitude}{\(102-72=30\)}
\SlipLine{\Go{u-ceyuan-003.22}{3.22}}{less than the zhuan hypotenuse}{more than it}{\(102-34=68=72-4\)}
\SlipLine{\Go{u-ceyuan-004.1}{4.1}}{\emph{Siku} note: read altitude}{base, as in the text}{\(408-280=128\)}
\SlipLine{}{\emph{Siku} note: read base}{altitude, as in the text}{\(170+280=450\)}
\SlipLine{\Go{u-ceyuan-004.18}{4.18}}{less the bottom hypotenuse}{less the bottom base}{\(320-200=120\)}
\SlipLine{}{less the side hypotenuse}{less the side altitude}{\(600-480=120\)}
\SlipLine{\Go{u-ceyuan-004.21}{4.21}}{less two void great and small differences}{taken from these}{\(132-88=44=66-22\)}
\SlipLine{\Go{u-ceyuan-005.3}{5.3}}{plus the zhuan altitude}{plus the zhuan base}{\(18+16=34\)}
\SlipLine{\Go{u-ceyuan-005.4}{5.4}}{弦, hypotenuse}{互, one another}{The heading of the rates that follow from one another.}
\SlipLine{\Go{u-ceyuan-005.13}{5.13}}{small-difference altitude}{small-difference hypotenuse}{\(170-42=128\)}
\SlipLine{\Go{u-ceyuan-007.12}{7.12}}{constant divisor 2}{1}{\(x^2+680x=96{,}000\), as the working has it}
\SlipLine{\Go{u-ceyuan-008.14}{8.14}}{the southward walk}{A's southward walk}{\(x^2+480x=150\times480\)}
\SlipLine{\Go{u-ceyuan-008.22}{8.22}}{5,184}{\(-5{,}184\)}{a missing stroke}
\SlipLine{\Go{u-ceyuan-008.26}{8.26}}{less the eastward walk}{less the southward walk}{\(480-72=408\)}
\SlipLine{\Go{u-ceyuan-008.29}{8.29}}{times the southward walk}{times its square}{\(32\times480^2=7{,}372{,}800\)}
\SlipLine{\Go{u-ceyuan-009.19}{9.19}}{\(-22{,}472{,}640\)}{22,472,640}{a stroke too many}
\SlipLine{\Go{u-ceyuan-010.1}{10.1}}{plus half the sum}{plus \(1\tfrac12\) times the sum}{\(2\times165^2-50\times315=38{,}700\)}
\SlipLine{\Go{u-ceyuan-011.14}{11.14}}{乙, B}{一, 1}{The corner coefficient is 1.}
\SlipLine{\Go{u-ceyuan-011.19}{11.19}}{twice the product}{times the southward walk as well}{\(54{,}000\times135=7{,}290{,}000\)}
\SlipLine{}{corner coefficient 8}{800}{Four times the eastward walk.}
\SlipLine{\Go{u-ceyuan-011.21}{11.21}}{the eastward walk}{the southward walk, 135}{The edge coefficient of the working.}
\SlipLine{\Go{u-ceyuan-011.31}{11.31}}{doubled, the radius}{the diameter}{The root 120 is the radius.}
\SlipLine{\Go{u-ceyuan-011.33}{11.33}}{twice the eastward walk}{its square}{\(450\times200^2=18{,}000{,}000\)}
\SlipLine{\Go{u-ceyuan-011.37}{11.37}}{\emph{Siku} note: B's oblique walk}{A's}{A walks obliquely, to join B.}
\SlipLine{\Go{u-ceyuan-012.10}{12.10}}{\(-150\)}{150}{a stroke too many}
\SlipLine{\Go{u-ceyuan-012.16}{12.16}}{\(-0.5\)}{0.5}{a stroke too many}
\SlipLine{}{bright hypotenuse}{bright base}{The hypotenuse is 153, the base 72.}
\SlipLine{\Go{u-ceyuan-013.1}{13.1}}{\(x\)}{\(x+488\)}{a row is missing}
\SlipLine{}{\(-0.5\)}{0.5}{a stroke too many}
\SlipLine{\Go{u-ceyuan-013.3}{13.3}}{times 明股和}{times 明股弦和, 288}{\(2\times200\times288+288^2=198{,}144\)}
\SlipLine{\Go{u-ceyuan-014.7}{14.7}}{元 one row too high}{one row lower}{\(-8x^3+3{,}060x^2-198{,}000x\)}
\SlipLine{\Go{u-ceyuan-014.10}{14.10}}{the diameter}{the radius}{The root is 120.}
\SlipLine{\Go{u-ceyuan-014.15}{14.15}}{the southward walk}{B's southward walk}{\(x^2+30x=30\times600\)}
\SlipLine{\Go{u-ceyuan-014.19}{14.19}}{\(-x+16\)}{\(-x+150\)}{Then \(x^2-750x+90{,}000\) and \(750x=90{,}000\).}
\SlipLine{\Go{u-ceyuan-014.22}{14.22}}{80}{\(-80\)}{a missing stroke}
\SlipLine{\Go{u-ceyuan-014.24}{14.24}}{the square}{twice the square}{\(720{,}000-489{,}600=230{,}400\)}
\SlipLine{\Go{u-ceyuan-014.31}{14.31}}{square of the diameter}{of the radius}{The root is 120, the radius.}
\SlipLine{}{the diameter}{the radius}{The same.}
\SlipLine{\Go{u-ceyuan-015.6}{15.6}}{small altitude as denominator}{middle altitude}{It is the divisor of the line before.}
\SlipLine{\Go{u-ceyuan-015.26}{15.26}}{\emph{Siku} note: words are missing}{nothing is missing}{\(2\times173{,}400=346{,}800\)}
\SlipLine{\Go{u-ceyuan-016.5}{16.5}}{32,400,000,000}{with a stroke}{\(-32{,}400{,}000{,}000x^{-2}\)}
\SlipLine{\Go{u-ceyuan-016.8}{16.8}}{element from distance}{distance from element}{\(2x-102\)}
\SlipLine{\Go{u-ceyuan-017.6}{17.6}}{B's southward walk}{B's eastward walk}{\(320-2\times16=288\)}
\SlipLine{\Go{u-ceyuan-017.15}{17.15}}{the eastward walk}{B's eastward walk}{\(x^2+72x=72\times320\)}
\SlipLine{\Go{u-ceyuan-017.21}{17.21}}{twice A's eastward walk}{twice B's southward walk}{The coefficient is 720.}
\SlipLine{\Go{u-ceyuan-018.5}{18.5}}{middle altitude as denominator}{middle base}{It is the divisor of the line before.}
\SlipLine{\Go{u-ceyuan-018.6}{18.6}}{the east gate}{the south gate}{The two trees are 153 \emph{bu} apart; the working has the south gate.}
\SlipLine{\Go{u-ceyuan-018.10}{18.10}}{southward walk}{eastward walk}{\(2\times320^2=2\times102{,}400\)}
\SlipLine{\Go{u-ceyuan-019.7}{19.7}}{B's eastward walk}{A's eastward walk}{It is 320.}
\SlipLine{\Go{u-ceyuan-020.22}{20.22}}{差冪, difference square}{square}{\(135^2=18{,}225\)}
\SlipLine{\Go{u-ceyuan-020.29}{20.29}}{the diameter}{the radius}{The root is 120.}
\SlipLine{\Go{u-ceyuan-021.1}{21.1}}{the second edge coefficient}{an augmenting one}{It has the sign of the third and the fourth.}
\SlipLine{\Go{u-ceyuan-021.9}{21.9}}{twice the tree's distance}{twice the southward walk}{\(x^2-60x=7{,}200\)}
\SlipLine{\Go{u-ceyuan-021.18}{21.18}}{the two walks}{B's 30 and A's 72}{\(102-30=72\)}
\SlipLine{\Go{u-ceyuan-022.4}{22.4}}{乙, B}{丙, C}{C goes out of the south gate.}
\SlipLine{\Go{u-ceyuan-022.28}{22.28}}{square of the diameter}{fourth power}{Two squares have been multiplied together.}
\SlipLine{\Go{u-ceyuan-023.5}{23.5}}{high hypotenuse}{high altitude}{\(64+161=225\)}
\SlipLine{\Go{u-ceyuan-023.16}{23.16}}{the east gate}{the south gate}{The locust tree is 153 \emph{bu} away.}
\SlipLine{\Go{u-ceyuan-024.4}{24.4}}{the appended coefficient}{an augmenting one}{\(1{,}000{,}000x^2-50{,}625{,}000x=11{,}390{,}625{,}000\)}
\SlipLine{\Go{u-ceyuan-024.5}{24.5}}{two rows}{a third row, 11,390,625,000}{\(1{,}000{,}000x^2-50{,}625{,}000x=-11{,}390{,}625{,}000\)}
\SlipLine{\Go{u-ceyuan-024.10}{24.10}}{once the product}{twice}{\(2\times928\times101{,}376-288\times101{,}376=158{,}957{,}568\)}
\SlipLine{\Go{u-ceyuan-024.23}{24.23}}{420}{42}{Half the difference of the two numbers.}
\SlipLine{\Go{u-ceyuan-024.24}{24.24}}{\emph{Siku} note: half of 較}{half of 弦較較, 30}{\((322+30)\times30=10{,}560\)}
\SlipLine{\Go{u-ceyuan-024.27}{24.27}}{8 times what is left}{8 times the upper number}{\(8\times11{,}760+644^2=508{,}816\)}
\SlipLine{}{\emph{Siku} note: from the square}{less the square}{\(\tfrac12\times238^2-161^2=2{,}401\)}
\SlipLine{\Go{u-ceyuan-025.2}{25.2}}{9 and 20, sum 29, gap 11}{9 and 40, sum 49, gap 31}{9 and 20 have no whole hypotenuse.}
\SlipLine{\Go{u-ceyuan-025.4}{25.4}}{the rule as a whole}{another dividend and coefficient}{The working has \(161^2=25{,}921\) and 6,198.5; the \emph{Siku} editors say so.}
\SlipLine{\Go{u-ceyuan-026.14}{26.14}}{C's sighting distance}{the distance of A and C}{It is the great hypotenuse, 680.}
\SlipLine{\Go{u-ceyuan-026.21}{26.21}}{B}{C}{C is one of the two who are seen.}
\SlipLine{\Go{u-ceyuan-027.3}{27.3}}{242}{342}{\((920-236)/2\)}
\SlipLine{}{20 times 900 is taken away}{also 20 times 558}{\(294{,}120-18{,}000-11{,}160=264{,}960\)}
\SlipLine{}{taken away}{added}{\((920-236)+860+1{,}096=2{,}640\)}
\SlipLine{\Go{u-ceyuan-027.7}{27.7}}{數, number}{弦, hypotenuse}{The high hypotenuse, 255.}
\SlipLine{\Go{u-ceyuan-027.16}{27.16}}{bottom hypotenuse from great base}{the other way round}{\(425-320=105=225-120\)}
\SlipLine{}{less the high altitude}{less the high hypotenuse}{\(360-255=105\)}
\SlipLine{\Go{u-ceyuan-028.12}{28.12}}{益隅, augmenting corner}{隅, corner}{\(2x^2+6{,}400x=5{,}276{,}800\)}
\SlipLine{\Go{u-ceyuan-028.21}{28.21}}{二事, two things}{三事, the perimeter}{\((1{,}600+132)\times132\)}
\SlipLine{}{less what is set aside}{the other way round}{\(5{,}476-3{,}860=1{,}616\)}
\SlipLine{\Go{u-ceyuan-029.28}{29.28}}{204}{240}{\(\sqrt{57{,}600}\)}
\SlipLine{\Go{u-ceyuan-029.34}{29.34}}{B's eastward walk}{A's}{\(102+90=192\)}
\SlipLine{}{C's eastward walk}{C's southward walk}{\(102+48=150\)}
\SlipLine{\Go{u-ceyuan-030.4}{30.4}}{C's eastward walk}{his southward walk, 720}{The product of the line before.}
\SlipLine{\Go{u-ceyuan-030.26}{30.26}}{the product}{twice the product}{\(2\times216\times510=220{,}320\)}
\SlipLine{\Go{u-ceyuan-031.2}{31.2}}{二百, 200}{二直, two rectangular}{Twice the rectangular product is meant.}
\SlipLine{\Go{u-ceyuan-032.20}{32.20}}{A's eastward walk}{A's southward walk}{It is 255.}
\SlipLine{\Go{u-ceyuan-032.25}{32.25}}{81,600}{8,160}{\(12\times680\)}
\SlipLine{\Go{u-ceyuan-033.3}{33.3}}{人, person}{to be left out}{33.6 has 得 alone at this place.}
\SlipLine{\Go{u-ceyuan-033.12}{33.12}}{元 one row too low}{one row higher}{\(2x+80\) and \(3x\)}
\SlipLine{\Go{u-ceyuan-033.14}{33.14}}{the small difference}{its 5 parts}{\(10\times5\times9=450\)}
\SlipLine{\Go{u-ceyuan-033.17}{33.17}}{divided by 2}{less \(25\times42\) as well}{\(\tfrac32\times1{,}720-25\times42=1{,}530=51\times30\)}
\endgroup

\smallskip\noindent Fourteen misprinted characters are kept in the Chinese and translated by the sense, without a note: \Go{u-ceyuan-008.27}{8.27} 天乙 for 天元, \Go{u-ceyuan-009.29}{9.29} 云之云數 for 二云數, \Go{u-ceyuan-010.1}{10.1} 汎半 for 汎率, \Go{u-ceyuan-010.5}{10.5} 天天一 for 天元一, \Go{u-ceyuan-014.15}{14.15} 寳 for 實, \Go{u-ceyuan-015.26}{15.26} 又云之 for 又二之, \Go{u-ceyuan-016.11}{16.11} 太差 for 大差, \Go{u-ceyuan-017.24}{17.24} 東之 for 乘之, \Go{u-ceyuan-019.7}{19.7} 故母故 for 故, \Go{u-ceyuan-023.5}{23.5} 平匀 for 平勾, \Go{u-ceyuan-025.2}{25.2} 七七 for 七也, \Go{u-ceyuan-029.13}{29.13} 即上 for 積上, \Go{u-ceyuan-029.19}{29.19} 然然 for 然後, and \Go{u-ceyuan-030.26}{30.26} 後法數 for 後泛數.

\Subhead{The diagram}
The print has one diagram, the round city at the head of volume 1. It is drawn anew here in exact proportion, with the names of its points in their places.

\Subhead{The English text}
The English is an AI translation of every passage, made anew in December 2026 from the corrected Chinese. It says in the words of today what the Chinese says, and keeps its images. The \Go{voice}{pages on the translation} show what the translator was asked and what the old books say about some of the words. The expressions in rods are given as polynomials and equations in \(x\). Old notes stand in square brackets; ``Note'' is a note in small print without a name, ``\emph{Siku} editors'' one of the editors of the 18th century. The persons 甲, 乙, 丙, 丁, 戊, 己, 庚, and 壬 of the problems are called A to G and J.

\Subhead{Translation, Punctuation, and Editing}
\begingroup\small
\noindent Anthropic Claude Opus~5.5 (max) punctuated the Chinese and divided it into passages in October 2026. Claude Opus~5.6 put back the expressions in rods, compared the text with the print, and drew the diagram (extra high), and corrected the text (max). OpenAI GPT-6.2 Sol (reasoning effort max) then translated the whole anew from the corrected Chinese, and Claude Opus~5.6 (effort high) read that translation whole beside the Chinese. Google Gemini 4 Neon (extra high effort) then translated 46 passages once more from the Chinese, those in which somebody explains or argues, so that one hears him talking; a second reader of the same model read them beside the Chinese and said them over. Claude Opus~5.6 (max) chose the technical words, read samples of every part beside the Chinese, wrote the glossary, and made this reader in December 2026. Some words of the preface were settled by the old books from which they come. To see how well the first reading was done, 66 changes of meaning had been put into the copies that were read; 65 were found, all but one ``only''. The first English of this edition, made by Claude Opus~5.5 (max) and corrected in November 2026 by OpenAI GPT-6 Astra (ChatGPT Pro mode), stays in the history of the repository.\par\smallskip
\noindent The work and its old notes are in the public domain. The project dedicates its rights in the punctuation, translation, editing, and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The outlines of the Chinese characters come from the fonts Noto Serif CJK (SIL Open Font License 1.1) and Jigmo (CC0). The list of corrections, the data files, the instruction for the translation, and the records of the reading are in the \href{https://github.com/KokunoYumeto/chinese-mathematical-classics}{project's repository}. Corrections and better words are welcome there, as an issue.\par\smallskip
\noindent Transcriptions used: Chinese Wikisource, \href{https://zh.wikisource.org/wiki/\%E6\%B8\%AC\%E5\%9C\%93\%E6\%B5\%B7\%E9\%8F\%A1_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29}{測圓海鏡}, revision 619836; \href{https://zh.wikisource.org/wiki/\%E6\%B8\%AC\%E5\%9C\%93\%E6\%B5\%B7\%E9\%8F\%A1_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B701}{卷一}, revision 788292; \href{https://zh.wikisource.org/wiki/\%E6\%B8\%AC\%E5\%9C\%93\%E6\%B5\%B7\%E9\%8F\%A1_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B702}{卷二}, revision 788293; \href{https://zh.wikisource.org/wiki/\%E6\%B8\%AC\%E5\%9C\%93\%E6\%B5\%B7\%E9\%8F\%A1_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B703}{卷三}, revision 788296; \href{https://zh.wikisource.org/wiki/\%E6\%B8\%AC\%E5\%9C\%93\%E6\%B5\%B7\%E9\%8F\%A1_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B704}{卷四}, revision 788297; \href{https://zh.wikisource.org/wiki/\%E6\%B8\%AC\%E5\%9C\%93\%E6\%B5\%B7\%E9\%8F\%A1_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B705}{卷五}, revision 788301; \href{https://zh.wikisource.org/wiki/\%E6\%B8\%AC\%E5\%9C\%93\%E6\%B5\%B7\%E9\%8F\%A1_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B706}{卷六}, revision 788303; \href{https://zh.wikisource.org/wiki/\%E6\%B8\%AC\%E5\%9C\%93\%E6\%B5\%B7\%E9\%8F\%A1_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B707}{卷七}, revision 788306; \href{https://zh.wikisource.org/wiki/\%E6\%B8\%AC\%E5\%9C\%93\%E6\%B5\%B7\%E9\%8F\%A1_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B708}{卷八}, revision 788308; \href{https://zh.wikisource.org/wiki/\%E6\%B8\%AC\%E5\%9C\%93\%E6\%B5\%B7\%E9\%8F\%A1_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B709}{卷九}, revision 788309; \href{https://zh.wikisource.org/wiki/\%E6\%B8\%AC\%E5\%9C\%93\%E6\%B5\%B7\%E9\%8F\%A1_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B710}{卷十}, revision 788311; \href{https://zh.wikisource.org/wiki/\%E6\%B8\%AC\%E5\%9C\%93\%E6\%B5\%B7\%E9\%8F\%A1_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B711}{卷十一}, revision 788313; \href{https://zh.wikisource.org/wiki/\%E6\%B8\%AC\%E5\%9C\%93\%E6\%B5\%B7\%E9\%8F\%A1_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B712}{卷十二}, revision 788315.\par\endgroup

\end{document}